\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{longtable}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,mathtools,mathrsfs,fullpage}
\usepackage[shortlabels]{enumitem}
\usepackage[pagebackref,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{\ifnum#1>0\quad#2\fi}

\hypersetup{pdftitle={S1-equivariant loop cohomology, Floer theory and mirror symmetry},pdfsubject={Formal loops, source rotation, mirror symmetry and the equivariant Loop--Floer comparison}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\AddToHook{cmd/@thm/before}{\setlist[enumerate]{font=\bfseries}}
\newcommand{\vct}{\mathbf v}
\newcommand{\hocolim}{\operatorname*{hocolim}}
\newcommand{\gr}{\operatorname{gr}}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}
\renewcommand{\themaintheorem}{\Alph{maintheorem}}
\hypersetup{bookmarksdepth=2}
\makeatletter
\renewcommand*\l@section{\@tocline{1}{0pt}{1pc}{}{\small}}
\makeatother

\title{$S^1$-equivariant loop cohomology,\\ Floer theory and mirror symmetry}
\author[Nero Budur]{Nero Budur
  \lowercase{(contributor)}\textsuperscript{*}}
\thanks{\textsuperscript{*}The AI content has not been
verified by a human. There is no author yet.}
\address{Department of Mathematics, KU Leuven, Celestijnenlaan 200B,
3001 Leuven, Belgium; YMSC, Tsinghua University, 100084 Beijing, China;
BCAM, Mazarredo 14, 48009 Bilbao, Spain}
\email{nero.budur@kuleuven.be}
\date{January 5, 2027}
\begin{document}

\begin{abstract}
This paper continues the \emph{Loops and mirrors} project on the use of  formal loops in algebraic, symplectic, and enumerative geometry. Here we develop \(S^1\)-equivariant loop cohomology and prove
the equivariant Loop--Floer comparison between
\(S^1\)-equivariant loop cohomology and \(S^1\)-equivariant
symplectic cohomology of smooth complex affine varieties.
We obtain new results in symplectic geometry, mirror symmetry
and enumerative geometry.

One of the main achievements of the project is the intrinsic
construction of mirrors by formal loops. The Loop--Floer
comparison identifies the loop mirror with the affine mirror
determined by degree-zero symplectic cohomology. For positive
log Calabi--Yau pairs with maximal boundary we used the loop
mirror to establish the conjectured agreement of this symplectic
construction with the enumerative construction of Gross and
Siebert when all curve parameters equal one.

In Part~I we show that for such pairs a single ternary
operation on equivariant loop cohomology, with the unit and
volume class marked, determines the entire coordinate ring
of the loop mirror, even when it is singular. All values of
this operation vanish in periodic loop cohomology.
When the loop mirror is smooth we compute its cohomology
from the mixed Hodge structure of the original variety.

In Part~II we identify the circle action on formal loops with
that on Hamiltonian orbits, for both linear and quadratic
Hamiltonians, proving the equivariant version of the Loop-Floer isomorphisms. With the same markings, the ternary operation
on equivariant symplectic cohomology determines the mirror.
We also prove the comparison of cyclic homologies
predicted by homological mirror symmetry for smooth loop
mirrors and for minimal resolutions of singular surface loop
mirrors. We extend periodic localization beyond the log
Calabi--Yau case, refine a prediction of Seidel, prove
new cases of a prediction of Li on cyclic quasi-dilations,
and answer questions of Zhao on the wrapped Fukaya category
in two geometrically distinct situations.

In Part~III we recover Deligne's weight filtration from
equivariant Floer theory under a purity hypothesis. We prove
new cases of mirror \(P=W\), detect singularities of loop
mirrors and, under suitable smoothness hypotheses, compute
monodromy and the variation of mixed Hodge structure in
families of loop mirrors. For Fano varieties with suitable
anticanonical boundary, earlier work in the project recovers
Gromov--Witten theory in every genus from finitely many marked
moments. Here we recover the requisite enumerative data by
iterating a single equivariant operation on an auxiliary
variety. On the complement itself we obtain contact bounds
independent of the Betti numbers when the boundary intersections
are connected. For the degree-five del Pezzo surface with
pentagon boundary, ten values of the ternary bracket on simple
contacts suffice.
\end{abstract}
\maketitle
\begingroup\small
\setlength{\baselineskip}{11pt}
\vspace*{-1.4\baselineskip}
\tableofcontents
\endgroup

\section{Introduction}

\subsection{Formal loops, rotation and mirror symmetry}

A loop in a topological space can be rotated by changing the
point from which one starts traversing it. In string topology,
Chas and Sullivan \cite{CS} combined this action of the circle
with a product obtained by joining loops. There is a related
operation in symplectic geometry. A periodic trajectory of a
Hamiltonian system comes with a point from which time is measured,
and one can move this point around the trajectory. The resulting
rotation enters the construction of equivariant symplectic
cohomology \cite{SeidelBiased,BOGysin,BO,Ganatra}.

This paper continues \emph{Loops and mirrors} \cite{LM}, which
initiated the \emph{Loops and Mirrors} project. The starting
point of the project is that formal loops on a complex
algebraic variety carry a surprising amount of information
about its symplectic geometry, mirror symmetry and enumerative
geometry.

In \cite{LM} we introduced the loop cohomology \(LH^*(X)\)
of a smooth complex affine variety \(X\), together with a
multiplication, called the \emph{fusion product}, and an
operation induced by rotation. We proposed that this algebraic
construction computes symplectic cohomology. This became the
Loop--Floer conjecture of \cite{LM}, subsequently proved in
\cite{LF}. In particular, there is an isomorphism
\[
                     LH^*(X)\simeq SH^*(X)
\]
respecting the products and the Batalin--Vilkovisky (BV)
operators induced by rotation.

One of the main motivations for introducing loop cohomology
was mirror symmetry. For a positive log Calabi--Yau pair
\((M,D)\) with maximal boundary as in
Section~\ref{intro:mirror-setup}, put \(X=M\setminus D\)
and choose a volume form \(\Omega\) with
\(\operatorname{div}_M\Omega=-D\). In \cite[Section~16]{LM}
we constructed the \emph{loop mirror}
\[
                 Y=\operatorname{Spec}LH^0_\Omega(X;\mathbb C).
\]
This construction uses only formal loops on \(X\) and their
fusion product. In degree zero the Loop--Floer comparison
\cite[Theorem~1.1]{LF} gives
\[
            \boxed{Y\simeq\operatorname{Spec}SH^0_\Omega(X;\mathbb C).}
\]
\textbf{Thus the loop mirror is the affine mirror of \(X\)
determined by its symplectic geometry.}

This identification holds in every dimension and allows
singular mirrors. Throughout this paper we call \(Y\) the
loop mirror, or simply the mirror.

When \(Y\) is smooth, the polyvector comparison
\cite[Theorem~1.8]{LM} and the Loop--Floer comparison give
an isomorphism of BV algebras
\[
 SH^*_\Omega(X;\mathbb C)
       \simeq \Gamma(Y,\textstyle\bigwedge^\bullet T_Y).
\]
The symplectic product becomes the exterior product of
polyvector fields and the BV operator becomes divergence
with respect to the mirror volume form. Thus the geometry
of the loop mirror accounts for the entire symplectic
cohomology algebra of \(X\).

The proposal to recover the affine mirror of a log Calabi--Yau
surface from degree-zero symplectic cohomology goes back to
Gross, Hacking and Keel \cite[Conjecture~0.12]{GHKfirst}.
Gross and Siebert \cite[Conjecture~1.28]{GS} conjectured that
their enumerative theta algebra becomes isomorphic to
degree-zero symplectic cohomology after suitable base change.

It is through the loop mirror that we established this
identification for positive log Calabi--Yau pairs with maximal
boundary. We first compared the loop and enumerative theta
algebras for smooth loop mirrors \cite[Theorem~1.9(ii)]{LM}.
In \cite[Theorem~E]{ILMCyc} we removed the smoothness
assumption and identified the coefficients of products of
loop theta functions with counts of punctured logarithmic
rational curves in each numerical curve class. Setting all
curve parameters equal to one and applying the Loop--Floer
comparison gives the conjectured symplectic identification
\cite[Corollary~1.5]{LF}.

We have also constructed mixed Hodge structures on loop
cohomology \cite{DR}.

In the projective case we defined loop cohomology and
conjectured that it computes small quantum cohomology
\cite[Definition~1.1 and Conjecture~1.2]{LMP}. We proved this
in \cite[Theorem~A]{LFP}. Incidence conditions on rotating
formal loops recover the small quantum connection in divisor
directions, the small \(J\)-function and all genus-zero
descendants with at most two insertions in nonzero numerical
curve classes \cite[Theorem~D and Corollary~8.2]{LFP}.
The comparison extends to big quantum cohomology with its
paired graded connection \cite[Theorem~E]{BigLM}.

In this paper we take the project further by incorporating
the full action of the circle on formal loops. We construct
three versions of \(S^1\)-equivariant loop cohomology and
prove the \textbf{equivariant Loop--Floer comparison}
\[
          LH^{*,\diamond}_{S^1}(X)
             \simeq SH^{*,\diamond}_{S^1}(X),
          \qquad \diamond\in\{-,\infty,+\},
\]
for smooth complex affine varieties. The three versions
correspond to negative cyclic, periodic and cyclic cohomology.
The comparison identifies the circle actions on the underlying
complexes and the natural maps from the cohomology of \(X\).

The passage to equivariant cohomology brings new geometric
information. Already for the complement of a smooth plane
cubic, the BV operator vanishes on every loop cohomology
class of degree three, yet no nonzero such class lifts to
negative cyclic loop cohomology. In another direction,
classes of \(X\) that disappear upon passing to loop cohomology
can have nonzero equivariant images. As we will see, these
images contain information about the weights of the classes,
the cohomology of the mirror and its variation in families.

To introduce the geometry behind these constructions, recall
that a \emph{formal loop} on \(X\) is a map
\[
             \gamma:\operatorname{Spec}\mathbb C(\!(t)\!)\longrightarrow X.
\]
For affine \(X\) this amounts to solving its defining equations
in Laurent series. No convergence is required. For
\(\lambda\in S^1\subset\mathbb C^*\), the substitution
\(t\mapsto\lambda t\) gives a new solution. This is rotation
of the source of the loop.

Consider first \(X=\mathbb C^*\). Every formal loop has a unique
expression
\[
        \gamma(t)=a t^m(1+b_1t+b_2t^2+\cdots),
        \qquad a\in\mathbb C^*,\quad m\in\mathbb Z.
\]
At \(t=0\) the loop approaches \(0\) in \(\mathbb P^1\) if
\(m>0\), and \(\infty\) if \(m<0\). If \(m=0\) it extends
across the origin with value \(a\) in \(X\). Rotation acts on
the leading coefficient by
\[
                       a\longmapsto \lambda^m a.
\]
Thus the order of contact with the boundary has a topological
meaning. During one turn of the parameter, the leading coefficient
winds \(m\) times around the origin.

Another operation on formal loops is visible in the same
example. Put two punctures at \(s_1,s_2\) on a line and consider
\[
                     (t-s_1)^{m_1}(t-s_2)^{m_2}.
\]
When the punctures come together their orders add. The fusion
product of \cite{LM} is a cohomological version of this collision.
For \(\mathbb C^*\), with volume form \(dx/x\), there is one
degree-zero basis element \(e_m\) for each winding, and
\[
                  e_{m_1}e_{m_2}=e_{m_1+m_2}.
\]
Writing \(x=e_1\), we obtain the Laurent polynomial ring in
\(x\). Thus the loop mirror of \(\mathbb C^*\) is again
\(\mathbb C^*\). In general the multiplication of loop theta
functions can acquire terms of lower contact order, whose
coefficients encode counts of rational curves. By the
comparisons recalled above, the same multiplication describes
collisions of formal loops, pair-of-pants products of Hamiltonian
orbits and the enumerative geometry of rational curves.

In this paper we establish further mirror symmetry results
by retaining the full circle action on formal loops.

\textbf{In Part~I} we recover this multiplication without
taking any of the three products as input. We use a single operation
on equivariant loop cohomology with three inputs. Applied to
the volume class and two functions, it detects their product
up to a constant. Taking one function to be the unit detects
the other up to a constant.
Associativity then recovers every missing constant. All values
of this operation disappear in periodic loop cohomology.
When \(Y\) is smooth, comparing two computations
of periodic loop cohomology expresses the cohomology of \(Y\)
in terms of the weights on the cohomology of \(X\).

\textbf{In Part~II} we prove the equivariant Loop--Floer
comparison. It lets us reconstruct the same loop mirror
from the corresponding operation on equivariant symplectic cohomology.
It also connects the geometry of Lagrangians in \(X\) to
the algebraic geometry of the mirror. Over \(\mathbb C\) we identify the
three cyclic homologies of the wrapped Fukaya category of \(X\)
with those of perfect complexes on the smooth mirror or,
for a singular surface mirror, on its minimal resolution.

\textbf{In Part~III} we use Hamiltonian dynamics to study
both \(X\) and its mirror. Under a purity hypothesis,
equivariant Floer continuation determines the entire weight
filtration on the cohomology of \(X\). We prove new cases of
mirror \(P=W\) and give a symplectic criterion for smoothness
of the affine surface mirror. Varying the curve parameters
lets us study how the cohomology of loop mirrors changes
in families.
Finally, we return to the curve counts encoded by fusion.
We separate individual curve classes by recording how loops
wind in punctured line bundles. For Fano varieties admitting
a suitable anticanonical boundary, iterating one fixed
equivariant operation on an auxiliary variety finitely many
times determines Gromov--Witten theory in every genus.
On the complement itself, when the boundary intersections
are connected, the way the components meet bounds the contact
needed to recover the entire mirror multiplication. For the
degree-five del Pezzo surface with pentagon boundary, ten
values of the ternary operation using only the unit, the
volume class and the five simple contacts suffice to recover
the curve counts in every genus.

\newcommand{\introdivision}[2]{%
  \par
  \addvspace{1.2\baselineskip}%
  \pdfbookmark[2]{Introduction to Part #1. #2}{intro-part-#1}%
  \begingroup\centering\bfseries Introduction to Part #1.\quad #2\par\endgroup\nobreak}
\introdivision{I}{Equivariant loop cohomology, mirror reconstruction and cohomological mirror~symmetry}

\subsection{From loop cohomology to equivariant loop cohomology}
\label{intro:loops}

For a formal loop in \(\mathbb C^*\) the winding determines
both the pole order and the speed of rotation of the leading
coefficient. To follow these two features for a general variety
we first separate loops according to how they approach infinity.

Throughout, \(X\) is smooth complex affine of positive dimension
\(n\). We use rational coefficients, with extension to
\(\mathbb C\) when comparing with algebraic differential forms.
To study loops in families one uses the functor
\(\mathscr L X(R)=X(R(\!(t)\!))\) on complex algebras \(R\).
We first describe the filtration of this space at complex points.

Choose a smooth projective compactification \(M\) such that
\(D=M\setminus X=\bigcup_iD_i\) is a reduced simple normal
crossings divisor supporting an ample divisor
\(A=\sum_i k_iD_i\), with \(k_i\) positive integers. By
properness a loop \(\gamma\) extends uniquely to a map from
the formal disk to \(M\). Pulling back a local equation of
\(D_i\) gives a power series of order \(v_i\ge0\). Its order
is zero when the centre of the disk lies outside \(D_i\).
We measure the pole by the weighted sum
\[
                          w(\gamma)=\sum_i k_i v_i .
\]
For \(\mathbb C^*\subset\mathbb P^1\) with both boundary
coefficients one, \(w(\gamma)=|m|\).

The bound \(w(\gamma)\le P\) selects a space of loops
\(F_P\mathscr L X\). Even for \(\mathbb C^*\) it leaves
infinitely many coefficients \(b_j\) free. Using local
presentations with finite-dimensional factors,
\cite[Definition~3.18]{LM} constructs normalized Borel--Moore
complexes \(B_P\) of these spaces. The normalization compensates
for the change of dimension when more coefficients are retained.
The closed inclusions for increasing pole bounds induce forward
maps by proper pushforward, giving a diagram
\[
                  B_0\longrightarrow B_1\longrightarrow
                  B_2\longrightarrow\cdots .
\]
The loop complex of \cite[Definition~4.1]{LM} and its cohomology
are
\[
          B=\hocolim_P B_P,\qquad
          LH^*(X)=H^*(B)=\operatorname*{colim}_P H^*(B_P).
\]
The homotopy colimit assembles the stages at the level of
complexes. In particular every loop cohomology class
has a representative at some finite pole bound. The complexes
are graded by parity. A nowhere vanishing algebraic volume form
\(\Omega\) on \(X\) gives an integer grading, indicated when
needed by a subscript \(\Omega\).

The first stage consists of \emph{arcs}, the loops extending to
a formal disk in \(X\) itself. The contraction
\(\gamma(t)\mapsto\gamma(st)\), \(1\ge s\ge0\), takes an arc to
its centre and commutes with rotation. With the normalization
above, centre evaluation identifies \(B_0\) with the cochain
complex of \(X\) \cite[Theorem~4.2 and Lemma~12.6]{LM}. The
corresponding \emph{arc map}
\[
                    H^*(X;\mathbb Q)\longrightarrow LH^*(X)
\]
takes \(1\) to the fusion unit. We will keep this map
throughout, since even a class in its kernel can have a
nonzero equivariant image.

Rotation preserves the pole bound. Proposition~12.4 of
\cite{LM} constructs a coherent circle action on the whole
diagram \(B_\bullet\). This includes the compatibility of
successive rotations with their composition and all the higher
homotopies relating these compatibilities. Evaluating the
action on the fundamental cycle of the circle gives the
degree \(-1\) BV operator \(\Delta\) on
loop cohomology. The Loop--Floer comparison \cite{LF}
identifies the product and this operator with their symplectic
counterparts.

To see what information can be lost in passing to \(\Delta\),
consider lifting a class of \(LH^*(X)\) equivariantly.
On a complex \(K\) with circle action, such as \(B_P\) or \(B\),
one can record the action by a differential
\[
       D_u=d+u\delta_1+u^2\delta_2+\cdots,\qquad D_u^2=0.
\]
Here \(u\) is the degree-two generator of
\(H^*(BS^1;\mathbb Q)=\mathbb Q[u]\), and \(\delta_1\)
induces \(\Delta\). For a series
\(x_0+ux_1+u^2x_2+\cdots\) to be a cocycle the first three
equations are
\[
       dx_0=0,\qquad dx_1=-\delta_1x_0,\qquad
       dx_2=-\delta_1x_1-\delta_2x_0 .
\]
The first obstruction to lifting \([x_0]\) is
\(\Delta[x_0]\). Even when it vanishes, the third equation
can give a further obstruction. This happens for the complement
of a smooth plane cubic. We will also give a purity
criterion under which the full action can be modelled on
loop cohomology with differential \(u\Delta\).

We use \(S^1\)-equivariant loop cohomology as a collective
name for three theories. They answer different questions about
the same differential \(D_u\). For a circle complex \(K\) write
\[
 K^-=(K[[u]],D_u),\qquad K^\infty=K^-[u^{-1}],\qquad
 K^+=K^\infty/uK^- .
\]
We take power series in each total degree, following the
conventions of cyclic homology and equivariant Floer theory
\cite[Remark~8.1]{SeidelBiased}, \cite{Ganatra}. For \(K=B\)
we use the following names.
\begin{itemize}
\item The \emph{negative cyclic loop complex} \(B^-\) keeps all
the lifting equations. Its cohomology
\(LH^{j,-}_{S^1}(X)=H^j(B^-)\) is \emph{negative cyclic loop
cohomology}. Reduction modulo \(u\) takes a lift to its class
in \(LH^j(X)\).
\item The \emph{periodic loop complex} \(B^\infty\) allows
division by \(u\). In \emph{periodic loop cohomology}
\(LH^{j,\infty}_{S^1}(X)=H^j(B^\infty)\), every class killed by
a power of \(u\) has disappeared.
\item The \emph{cyclic loop complex} \(B^+\) retains only
\(x_0+u^{-1}x_1+\cdots+u^{-r}x_r\), with the differential
taken modulo positive powers. Its cohomology
\(LH^{j,+}_{S^1}(X)=H^j(B^+)\) is \emph{cyclic loop cohomology}.
This is the homotopy orbit construction. Its Floer counterpart
will provide the marking map in Part~II.
\end{itemize}
Thus the superscript \(+\) denotes the cyclic theory, even
though its representatives involve nonpositive powers of \(u\).
Without a superscript \(-,\infty,+\), \emph{loop cohomology}
means \(LH^j(X)=H^j(B)\). In the volume grading we write
\(B_\Omega^\diamond\) and \(LH^{j,\diamond}_{S^1,\Omega}(X)\)
for \(\diamond\in\{-,\infty,+\}\). We suppress \(\Omega\) on
the complexes when the grading is clear.

For a path-connected space, Goodwillie
\cite[Theorem~V.1.1]{Goodwillie} and Burghelea--Fiedorowicz
\cite{BurgheleaFiedorowicz} computed the equivariant homology
of continuous free loops from the cyclic homology of chains
on based loops. For simply connected spaces of finite type,
Jones \cite[Theorem~A]{JonesCyclic} gave a cohomological
comparison using cochains on the space itself. See Ungheretti
\cite{Ungheretti} for a correction to the proof. More recently,
Rivera and Tolosa \cite[Theorem~1]{RiveraTolosa} constructed
from the singular chains of any space a mixed complex modelling
chains on its free loop space with their rotation operator.
Here we apply the cyclic constructions to the formal loop
complex of \cite{LM}, keeping the contact filtration and
the arc map.

Two bounds will occur throughout the paper. The pole bound \(P\)
limits contact with the boundary. Working modulo \(u^N\) limits
the number of lifting equations. At any fixed \(N\) we can take
the pole limit before or after solving the finite equivariant
problem at the level of complexes. Passing to the whole series
requires more care.

\newtheorem{introresult}{Theorem}[maintheorem]
\newtheorem{mirrorresult}{Theorem}
\renewcommand{\themirrorresult}{\mirrorletter.\arabic{mirrorresult}}

\subsection{Recovering the cohomology of \texorpdfstring{\(X\)}{X} from rotating loops}
\label{intro:contact}

For a circle action on a compact manifold, the localization
theorem identifies equivariant cohomology after inverting
\(u\) with that of the fixed points \cite[Section~3]{ABLoc}.

For free loop spaces this principle can fail dramatically.
Goodwillie \cite[Corollary~V.3.3]{Goodwillie} showed that
after inverting \(u\) the rational equivariant cohomology of
the free loop space of a path-connected space depends only
on its fundamental group. Thus \(S^2\) and a point give the
same answer. For smooth loops on a manifold, Jones and Petrack
\cite{JonesPetrack} recovered the cohomology of the constant
loops by using a different completion of equivariant de Rham
theory. See Cieliebak and Volkov
\cite[Theorems~2.22 and~2.26]{CieliebakVolkov} for both results.

The formal loops fixed by rotation are again the constant
loops, which form a copy of \(X\). At every finite pole bound
localization holds.
The difficulty is that successive coefficients of a single
equivariant lift may require larger and larger pole bounds.
When we allow loops of arbitrary pole order, even the unit
can disappear. For the affine line with volume form \(dx\),
loop cohomology already vanishes by \cite[Example~4.8]{LM}.
Proposition~\ref{prop:eq-affine-line} shows that allowing
arbitrary poles before localization gives
\[
             LH^{*,\infty}_{S^1,dx}(\mathbb A^1)=0.
\]
Here \(dx\) has a double pole at infinity. Our first theorem shows that
localization holds when the volume form has at most simple
poles, as in the applications to mirror symmetry below.

\begin{maintheorem}[Periodic loop cohomology and localization]
\label{intro:loc}
Let \(X=M\setminus D\) be smooth complex affine, with
compactification as in Section~\ref{intro:loops}. Let
\(\Omega\) be a nowhere vanishing algebraic volume form on
\(X\) with at most simple poles along \(D\). Then the arc
map induces an isomorphism
\[
 H^*(X;\mathbb Q)(\!(u)\!)\ \xrightarrow{\ \sim\ }\
                  LH^{*,\infty}_{S^1,\Omega}(X).
\]
\end{maintheorem}

Thus the cohomology of \(X\) determines periodic loop
cohomology even when the loops have arbitrarily high pole
order. For a smooth mirror \(Y\) we will compute the
same periodic loop cohomology using differential forms on
\(Y\). Comparing the two answers will give the de Rham
cohomology of \(Y\) in terms of the weights on \(H^*(X)\)
(Theorem~\ref{intro:smooth}).

For the precise statements and proofs see
Theorem~\ref{thm:contactfixed} and
Corollary~\ref{cor:boundedlocalization}. The theorem describes
the contribution of each contact with the boundary and proves
localization at every finite pole bound. The corollary gives
a more general criterion for passing to arbitrary poles.

\emph{Previous work.}
Increasing the pole bound from \(P-1\) to \(P\) adds a
\emph{contact layer} of weight \(P\) to the loop complex.
In \cite[Theorem~4.2 and Proposition~12.16]{LM} we described
these layers in terms of leading normal directions and
computed the induced BV operator. Rotation acts on each
direction with weight equal to its contact order.
Here we compute the equivariant cohomology of each layer.
Theorem~\ref{intro:loc} gives a condition on the poles of
\(\Omega\) under which localization still holds when we
allow arbitrary poles \emph{before} completing in \(u\)
and then inverting \(u\).

For each nonzero contact with the boundary, rotation acts
with finite stabilizers on the space of leading normal
directions. Up to a degree shift, the contribution to
negative cyclic loop cohomology is the rational cohomology
of the quotient. It is bounded in degree and hence killed
by a power of \(u\). Thus at each finite pole bound only
the arcs survive localization.

When \(\Omega\) has at most simple poles, the contact layers
have no cohomology in negative degrees. Since the coefficient
of \(u^r\) in total degree \(j\) has degree \(j-2r\), only
finitely many lifting equations matter in each degree,
uniformly in the pole bound.

The classes lost upon localization carry geometric information.
On \(\mathbb C^*\), negative cyclic loop cohomology retains
one class killed by \(u\) for every nonzero winding.
More surprisingly, the ternary operation that recovers the
entire mirror multiplication takes values in classes killed
by \(u\). We turn to its construction.

\subsection{When a product fails to lift}
\label{intro:fusion-lifts}

Fusion gives the multiplication of functions on the mirror.
To use it equivariantly we would like to multiply two lifts.
There is already a difficulty on \((\mathbb C^*)^2\) with its
logarithmic volume form. Let \(x,y\) denote the two basic
winding monomials and \(\eta_1,\eta_2\) the degree-one classes
dual to the coordinate circles. On the summand of winding
\((m_1,m_2)\), rotation contracts exterior forms with this
vector (Proposition~\ref{prop:eq-tori}). The classes
\(x\eta_2\) and \(y\) both lift to negative cyclic loop
cohomology, as we will see below. Their product fails even
the first lifting test,
\[
                 \Delta(xy\eta_2)=xy\ne0 .
\]
Thus no multiplication on negative cyclic loop cohomology
can in general make reduction a ring homomorphism. In this
example the obstruction remembers the monomial \(xy\).
We will use precisely this information to recover products.

\emph{The two maps that measure the obstruction.}
For an oriented circle bundle one can pull a cohomology
class back from the base or integrate a class on the total
space along the circle. Together with multiplication by the
Euler class these maps form the Gysin exact sequence.
Let \(ES^1\) be a contractible space with a free circle
action, for example the infinite sphere. For a space \(Z\)
with a circle action, the bundle
\[
               ES^1\times Z\longrightarrow ES^1\times_{S^1}Z
\]
has total space homotopy equivalent to \(Z\) and base computing
equivariant cohomology. Pullback forgets equivariance.
Integrating and then pulling back measures the effect of
one turn of the circle.

For the formal loop complex of Section~\ref{intro:loops} the
same sequence comes from reduction modulo \(u\). In integer
degrees we suppress the volume subscript. The relevant part is
\[
 LH^{j-2,-}_{S^1}(X)\xrightarrow{u}LH^{j,-}_{S^1}(X)
 \xrightarrow{p}LH^j(X)\xrightarrow{e}LH^{j-1,-}_{S^1}(X)
 \xrightarrow{u}LH^{j+1,-}_{S^1}(X).
\]
Here \(p\) takes the constant coefficient. For a cocycle
\(z\) of the loop complex, applying \(D_u\) to the constant
series \(z\) gives a multiple of \(u\). The connecting map is
\[
             e([z])=[u^{-1}D_u z],\qquad pe=\Delta .
\]
By exactness, \(e([z])=0\) precisely when \([z]\) admits a
single power series lift solving all the equations. Thus
\(e([z])\) is the full obstruction and \(\Delta[z]\) its
first test.

Exactness also gives \(\operatorname{im}e=\ker u\). Thus the
first layer of \(u\)-torsion in negative cyclic loop cohomology
consists precisely of the obstructions to lifting.

On \(\mathbb C^*\), let \(e_m\) be the class of winding \(m\)
and let \(\eta\) integrate to one around the circle. Then
\(pe(e_m\eta)=m e_m\). Although the quotient of the leading
coefficient circle is a point for every \(m\ne0\), the
Gysin maps remember the winding number.

For a smooth connected affine curve of genus \(g\) with
\(r\) punctures, \(2g-2+r>0\), and a nowhere vanishing
algebraic volume form, each positive winding at each puncture
contributes one rational class killed by \(u\).
The separation of the contact loci and the factor \(m\)
in the BV operator for winding \(m\) are given in
\cite[Propositions~23.2 and~23.4(iii)]{LM}.
Proposition~\ref{prop:punctured-equ} identifies the class
killed by \(u\) and recovers \(m\) from the connecting map.

For two negative cyclic classes \(a,b\), the obstruction to
lifting the product of their reductions is therefore
\[
                     g_2(a,b)=e\bigl(p(a)p(b)\bigr).
\]
On the torus take \(a=e(x\eta_1\eta_2)\) and \(b=e(y\eta_2)\).
Then \(p(a)=x\eta_2\), \(p(b)=y\) and \(p(g_2(a,b))=xy\).
We have both the promised lifts and a nonzero operation on them.

\emph{Why brackets with several inputs occur.}
In string topology Chas and Sullivan
\cite[Sections~1 and~6]{CS} wanted to join closed curves
without choosing a starting point on each one. They let a mark
run around each input curve, join the curves where the marks
meet, and erase the mark on the output. Marking and erasing are
the two maps in the circle sequence in homology. The same
construction allows several curves to meet at once.

In the cyclic loop complex \(B^+\), multiplication by \(u\)
is surjective and its kernel consists of the constant terms.
The resulting Gysin sequence in cyclic loop cohomology
contains the segment
\[
 LH^{j-1,+}_{S^1}(X)\xrightarrow{u}LH^{j+1,+}_{S^1}(X)
 \xrightarrow{p}LH^j(X)\xrightarrow{e}LH^{j,+}_{S^1}(X)
 \xrightarrow{u}LH^{j+2,+}_{S^1}(X).
\]
Here the connecting map \(p\) plays the role of marking.
The inclusion \(e\) of constant terms plays the role of
erasing the mark.
Placing \(LH^{j+1,+}_{S^1}(X)\) in degree \(j\), denoted by
the shift \([1]\), gives the same degrees as before, zero for
\(p\) and \(-1\) for \(e\). Again \(pe=\Delta\) and \(ep=0\).
In both theories we can therefore apply \(p\) to each input,
fuse all the resulting classes, and apply \(e\) once. Write
\(g_s\) for the operation on \(s\) inputs obtained in this way.

Getzler \cite[Introduction and Theorem~4.5]{Getzler} asked
what structure corresponds to a BV algebra on passing to
circle-equivariant cohomology in topological conformal field
theory. The geometry of spheres with marked points led him
to a \emph{gravity algebra}. It has a bracket for every
number of inputs \(s\ge2\). The binary bracket satisfies the
graded Jacobi identity after a shift. The higher identities
relate the different ways of grouping inputs. For example,
on even classes in our convention, bracketing three inputs
before a fourth gives
\[
 \begin{aligned}
 g_2(g_3(a,b,c),d)={}&g_3(g_2(a,b),c,d)+g_3(g_2(a,c),b,d)\\
                    &+g_3(g_2(b,c),a,d).
 \end{aligned}
\]
The signs for arbitrary degrees are given in
Section~\ref{sec:gysin-brackets}.

For us there is a geometric reason to keep the ternary
bracket. It tests a triple product in a single step, even
when the first two factors cannot be multiplied equivariantly.
In the setting of Theorem~\ref{intro:reconstruction}, insert
the volume class into the binary and ternary brackets and
use lifts of mirror functions \(f,g\) for the other inputs.
After reduction and comparison with forms on the smooth
locus of the mirror, we obtain \(df\) and \(d(fg)\), up to a
common sign. Inserting the unit in the ternary bracket gives
the binary bracket. Thus the ternary bracket supplies both
differentials and, as we will see, determines even the
constants lost by differentiation.

\emph{Keeping track of contact.}
On the torus the product \(xy\eta_2\) fails to lift, yet its
obstruction gives back the monomial \(xy\) after reduction.
This suggests using the obstructions themselves to recover
multiplication. For mirror symmetry we need to follow them
from the boundary calculation to equivariant loop cohomology.
Indeed the boundary gives the leading terms of products,
while the curve counts can occur in terms of smaller contact
weight.

The \emph{contact spectral sequence} starts with the cohomology
of the separate contact layers, with arcs in column zero.
The differential on page \(r\) lowers contact weight by \(r\).
Taking its cohomology gives the next page. At convergence
the surviving classes describe the successive quotients of
the contact filtration on cohomology.

\begin{maintheorem}[Equivariant fusion]\label{intro:operations}
Let \(X\) and its compactification be as in Section~\ref{intro:loops}.
Negative cyclic loop cohomology \(LH^{*,-}_{S^1}(X)\) and
shifted cyclic loop cohomology \(LH^{*,+}_{S^1}(X)[1]\)
carry natural gravity algebra structures. Their operations
are given by
\[
 g_s(a_1,\ldots,a_s)=e\bigl(p(a_1)\cdots p(a_s)\bigr),
                   \qquad s\ge2,
\]
where \(p,e\) are the respective Gysin maps and the product
is fusion in loop cohomology.

These operations respect the contact filtration. In the
logarithmic grading \(\operatorname{div}_M\Omega=-D\), both
theories are computed by convergent spectral sequences of
gravity algebras. On the first page each positive contact
contributes the cohomology of the corresponding circle quotient in
Theorem~\ref{thm:contactfixed}.
\end{maintheorem}

Even when two lifts cannot be multiplied, we can start
computing the obstruction at the boundary. The torus bracket
above, for instance, is already visible in weight two on the
first page (Example~\ref{ex:gravity-symbol}). Theorem~\ref{intro:operations}
lets us follow such brackets through every differential.
For inputs of weights \(P_1,\ldots,P_s\) that survive to
the limit, we obtain their bracket modulo terms of weight
less than \(P_1+\cdots+P_s\).

The full statement is Theorem~\ref{thm:eq-structure}. It gives
the precise grading and convergence hypotheses, the maps
relating the two spectral sequences, the exact triangles,
the external product and compatibility with parallel transport
in families.

\emph{Previous work on the operations.}
Chas and Sullivan \cite[Theorems~6.1 and~6.2]{CS} proved
the Lie identity for the string bracket and constructed
higher operations. Westerland \cite[Theorem~1.1, Corollary~2.9
and \S7.4]{Westerland} established gravity structures for
both the homotopy orbits and the homotopy fixed points of
rotation on free loops. For an algebra with BV structure
on Hochschild cohomology, Abbaspour
\cite[Proposition~8.4]{Abbaspour} gives the formula
\(e(p(a_1)\cdots p(a_s))\) in every arity on cyclic and
negative cyclic cohomology. Chen, Eshmatov and Liu
\cite[Theorem~1.1(1) and (2.5)]{CEL} constructed gravity
operations in negative cyclic homology. Wang
\cite[Lemmas~5.1--5.2, Example~7.1 and Lemma~7.2]{Wang}
gives the algebraic construction from a BV product and
Gysin maps, proves its naturality and applies it to both
versions of string topology. W.~Li and Zhang
\cite[Proposition~5.15 and Remark~5.16]{LiZhang} use a
related construction for Tamarkin categories.

For formal loops, \cite[Theorems~12.12, 14.1 and~14.3]{LM}
establishes the BV algebra structure, the external product
and compatibility with parallel transport. Here we compute
the gravity brackets while keeping the contributions from
different boundary contacts separate. The brackets commute
with parallel transport. The equivariant external product
will let us extract an individual curve count with a single
binary bracket on an auxiliary variety
(Section~\ref{intro:curve-counts}).

\emph{Previous work on spectral sequences.}
For free loops on a simply connected closed oriented manifold,
Cohen, Jones and Yan \cite[Theorem~1]{CJY} made the spectral
sequence of evaluation at a point multiplicative for the
loop product. For formal loops, \cite[Theorem~1.2]{LM} gives
a spectral sequence of unital BV algebras converging to
\(LH^*(X)\). Both fusion and rotation are defined on every
page. In families, the pages from \(E_1\) onward form a
multiplicative spectral sequence of admissible variations of
mixed Hodge structure \cite[Theorem~1.3]{DR}. For a fixed
polarized compactification this nonequivariant sequence
stabilizes at a single finite page in all contact weights
and degrees \cite[Theorem~1.4(1)]{DR}. A parallel construction
in symplectic geometry is the multiplicative spectral
sequence of Ganatra and Pomerleano
\cite{GP}, to which we return in Part~II.

Equivariantly, even two classes that lift can have a product
that does not. Theorem~\ref{intro:operations} shows what
remains of fusion in this situation. On every page, the
Gysin maps turn the product on the BV page into brackets
with any number of inputs on the two equivariant pages.
In Part~II the equivariant Loop--Floer comparison will allow
us to realize a prediction of Seidel about these brackets
in equivariant symplectic cohomology
(Theorem~\ref{intro:filtered}).

There is a precise measure of what the first test misses.
An obstruction invisible to \(\Delta\) must be both divisible
by \(u\) and killed by \(u\). Every such class occurs.

\begin{proposition}[Lifting beyond the BV obstruction]
\label{intro:beyond-bv}
In the setting of Section~\ref{intro:loops}, use the negative
cyclic Gysin maps. Then \(e\)
induces an isomorphism
\[
 \frac{\ker(\Delta:LH^j(X)\to LH^{j-1}(X))}
      {p(LH^{j,-}_{S^1}(X))}
 \ \xrightarrow{\ \sim\ }\
 \ker\bigl(u:LH^{j-1,-}_{S^1}(X)\to LH^{j+1,-}_{S^1}(X)\bigr)
       \cap u LH^{j-3,-}_{S^1}(X).
\]
\end{proposition}

Indeed \(pe=\Delta\), and exactness identifies
\(\operatorname{im}e\) with \(\ker u\) and \(\ker p\) with
\(\operatorname{im}u\) (Proposition~\ref{prop:beyond-bv}).
The cubic complement will give an example where the quotient in degree three is all of \(LH^3_\Omega(X)\).

\subsection{Reconstructing the loop mirror from one equivariant operation}
\label{intro:mirror-setup}

The gravity brackets of Theorem~\ref{intro:operations} on
negative cyclic loop cohomology take values in \(\ker u\).
These values vanish upon localization. Yet for the mirrors
considered here, the ternary bracket alone, together with the
volume class and the unit, determines the entire coordinate
ring of the mirror. Once the theta functions are marked,
the constant coefficients of their products give counts
of rational curves through a point.

Let \(M\) be a smooth connected projective \(n\)-fold over
\(\mathbb C\), \(n>0\), and \(D\) a reduced simple normal
crossings divisor supporting an ample divisor. Suppose that
\(\operatorname{div}_M\Omega=-D\) and some \(n\) components of
\(D\) meet. Thus \(\Omega\) has simple poles along the boundary
and \(D\) has a zero-dimensional stratum. We call this a
\emph{positive log Calabi--Yau pair with maximal boundary}.
Put \(X=M\setminus D\). The affine loop mirror of \(X\),
introduced in \cite[Section~16]{LM}, is
\[
                   Y=\operatorname{Spec}LH^0_\Omega(X;\mathbb C).
\]
Two comparisons identify its ring of functions with the
symplectic and enumerative mirror algebras. Write
\(R^{\mathrm{GS},1}_{M,D}\) for the Gross--Siebert theta
algebra over \(\mathbb Q\) with \(Q^\beta=1\) for every
numerical curve class \(\beta\). We have
\[
 \boxed{
 \underbrace{SH^0_\Omega(X;\mathbb C)}_{\text{symplectic}}
 \xleftarrow[\text{Loop--Floer}]{\sim}
 \underbrace{LH^0_\Omega(X;\mathbb C)}_{\text{formal loops}}
 \xrightarrow[\text{enumerative comparison}]{\sim}
 \underbrace{R^{\mathrm{GS},1}_{M,D}\otimes_{\mathbb Q}\mathbb C}
            _{\text{enumerative}} .}
\]
The left arrow takes fusion to the pair-of-pants product
\cite[Theorem~1.1]{LF}. The right arrow identifies the loop
theta basis \cite[Theorems~1.5--1.6]{LM} and its multiplication
with those of Gross and Siebert \cite[Theorem~E(ii)--(iii)]{ILMCyc}.
Thus the loop cohomology algebra identifies the symplectic
and enumerative mirror algebras even for singular \(Y\)
\cite[Corollary~1.5]{LF}.

Contacts and connected components of the corresponding
strata index the theta functions. The zero contact gives
the unit \(1\). A constant coefficient is the coefficient
of \(1\) in this basis. Our reconstruction takes none of
the three multiplications as input.

Work over \(\mathbb C\) and suppress the field in the notation.
The contact degrees give \(LH^j_\Omega(X)=0\) for \(j<0\).
By the Gysin sequence, reduction
\[
             p:LH^{0,-}_{S^1,\Omega}(X)\longrightarrow\mathcal O(Y)
\]
is a linear isomorphism. We retain the vector space on the
left with its unit and the lift
\(\omega\in LH^{n,-}_{S^1,\Omega}(X)\) of the volume class
\([\Omega]\) by the equivariant arc map. For
\(a,b\in LH^{0,-}_{S^1,\Omega}(X)\) consider
\[
      \mathcal D(a)=g_2(\omega,a),\qquad
      \mathcal T(a,b)=g_3(\omega,a,b)
           \qquad\text{in }LH^{n-1,-}_{S^1,\Omega}(X).
\]
By Theorem~\ref{intro:operations}, \(g_3(x,1,y)=g_2(x,y)\)
since \(p(1)=1\). In particular \(\mathcal D(a)=\mathcal T(1,a)\).
Writing \(f=p(a)\) and \(g=p(b)\), reduction and the comparison
with differential forms on the smooth locus of \(Y\)
\cite[Theorem~B]{ILMCyc} give \(df\) and \(d(fg)\), up to a
common sign. Every choice of the missing constant in \(fg\)
gives the same differential. Associativity relates these
choices for different products.

\begin{maintheorem}[Rigidity and reconstruction from gravity]\label{intro:reconstruction}
For a positive log Calabi--Yau pair with maximal boundary as
above, use the logarithmic volume grading and complex coefficients.
The ternary bracket \(g_3\) with the marked unit and volume
class determines the coordinate ring of \(Y\) and its first
Nash ideal. More precisely, \(\ker\mathcal D=\mathbb C1\).
There is a unique associative
bilinear multiplication on \(LH^{0,-}_{S^1,\Omega}(X)\) with
the given unit satisfying
\[
                    \mathcal D(ab)=\mathcal T(a,b).
\]
Under reduction this is the coordinate ring multiplication
of \(Y\). Iterating \(g_2=g_3(-,1,-)\) on \(\omega\) with
\(n\) functions gives generators of the first Nash ideal of \(Y\).
Both conclusions allow singular mirrors.
\end{maintheorem}

\emph{Previous work.}
The problem of recovering mirror multiplication from curve
counts goes back to the Frobenius structure conjecture of
Gross, Hacking and Keel \cite[Conjecture~0.8]{GHKfirst}.
Gross and Siebert \cite[Remark~9.3]{GS} distinguish two
forms of the conjecture. The weak form
asks for the constant terms of products of theta functions.
The strong form asks whether these terms determine the
multiplication. For affine log Calabi--Yau varieties containing
an open split torus, Keel and Yu \cite[Theorem~1.2(1)--(2)]{KY}
proved nondegeneracy of the trace pairings and uniqueness of the
multiplication over their curve ring. Johnston
\cite[Theorem~1.1 and Corollary~1.2]{JohnstonComparison}
used the two- and three-input traces to compare this construction
with the Gross--Siebert mirror under his semipositivity
hypothesis. Indeed, if the two-input pairing is nondegenerate,
knowing the pairing of a product with every third function
determines the product.

For loop mirrors the two traces determine multiplication
modulo the radical, the subspace pairing to zero with every
function. This gives the comparison with the Gross--Siebert
algebra modulo the radical \cite[Proposition~18.7 and
Theorem~19.13]{LM}. For smooth loop mirrors the radical
vanishes by \cite[Theorem~18.6]{LM}. Theorems~D and~E of
\cite{ILMCyc} compare the traces by numerical curve class
and establish nondegeneracy also for singular loop mirrors.

Bhargava used associativity to recover the constant
coefficients in multiplication tables for quartic and
quintic rings \cite[(23)]{BhargavaIII}, \cite[(22)]{BhargavaIV}.
Fisher and Radi\v{c}evi\'c \cite[Remark~2.9 and \S3]{FR}
give the coefficient comparison for finite-dimensional
commutative unital algebras of dimension at least three.

In Theorem~\ref{intro:reconstruction} the ternary bracket on
negative cyclic loop cohomology supplies the differentials
of functions and of their products. We recover multiplication
modulo constants on the entire coordinate ring of the loop
mirror. Associativity and the marked unit then force all
constants simultaneously, even for a singular mirror.

Here is how associativity restores the missing constants for
\(\mathbb C^*\). Normalize the volume class to have period one.
Then \(\mathcal D(e_m)=m e_m\) and
\(\mathcal T(e_i,e_j)=(i+j)e_{i+j}\). The factor \(m\)
also occurs in Seidel's bracket on the cotangent cylinder
(see Section~\ref{intro:localization-dilations}).
Any candidate product
has \(e_1e_{-1}=c\,1\), \(e_{-1}e_2=e_1+a\,1\) and
\(e_1e_1=e_2+b\,1\) for scalars \(a,b,c\). Comparing the
coefficient of \(e_2\) in
\((e_1e_{-1})e_2=e_1(e_{-1}e_2)\) forces \(c=1\).
Section~\ref{sec:rec-gravity} gives the general argument.

The ideal in the last assertion measures the image of top
differentials in the dualizing sheaf. On the regular locus the
generators are ratios of wedges \(df_1\wedge\cdots\wedge df_n\)
to the mirror volume form. Its blow-up is the Nash blow-up.
The description by brackets on the loop cohomology algebra
is \cite[Corollary~1.1]{ILMCyc}. Here the binary operation on
negative cyclic loop cohomology gives the ideal inside the
reconstructed ring.

\subsection{Higher rotation and purity}
\label{intro:purity-section}

The contact filtration separates classes according to their
behaviour at the boundary. The filtration by powers of \(u\)
instead tests whether a loop cohomology class lifts. In the
integer grading, with \(LH^*_\Omega(X)\) bounded below, the
second filtration gives a strongly convergent spectral sequence
for negative cyclic loop cohomology
(Proposition~\ref{prop:u-adic-sequence}),
\[
 E_1^{p,j-p}=u^p LH^{j-2p}_\Omega(X)
        \quad\Longrightarrow\quad LH^{j,-}_{S^1,\Omega}(X),
 \qquad p\ge0,\quad d_1=u\Delta .
\]
The first differential tests rotation, the second tests the
next lifting equation after a solution of the first has been
chosen, and so on. In the logarithmic grading the same
calculation with \(p\in\mathbb Z\) computes periodic loop
cohomology, since only finitely many loop degrees occur.

Higher obstructions can occur arbitrarily late. Compactify
\(\mathbb A^n\), \(n\ge2\), by a hyperplane. Up to a common
degree shift, each layer of exact pole order \(P>0\) has the
cohomology of \(S^{2n-1}\) and negative cyclic cohomology
\(\mathbb Q[[u]]/(u^n)\). Its BV operator vanishes, yet the
first nonzero differential in the spectral sequence for
powers of \(u\) occurs on page \(n\)
(Section~\ref{sec:eq-affine-line}).

This calculation concerns a single contact layer. A higher
obstruction can survive on the entire loop complex even
for a surface.
Take \(X=\mathbb P^2\setminus E\) for a smooth plane cubic
\(E\), with \(A=E\) and \(\operatorname{div}\Omega=-E\).
In degree three the BV operator vanishes identically. Thus
\emph{every} class lifts modulo \(u^2\). The next equation
gives the opposite answer.

\begin{example}[The complement of a smooth plane cubic]
\label{intro:plane-cubic}
For this \(X\) in the logarithmic grading over \(\mathbb Q\),
the negative cyclic and shifted cyclic contact spectral
sequences of Theorem~\ref{intro:operations} both degenerate
at \(E_1\). Yet only zero in \(LH^3_\Omega(X)\) lifts modulo
\(u^3\).
Write \(P=\mathbb Q[z]\), where \(z\) lifts the first winding
class, so that \(LH^0_\Omega(X)=P\) and \(LH^3_\Omega(X)=Pc\)
for a generator \(c\). In the spectral sequence for the powers
of \(u\) in the periodic loop complex the differential after
\(u\Delta\) satisfies
\[
      d_2(fc)=u^2 D(f),\qquad D:P\longrightarrow P,\qquad
      \ker D=0,\quad \dim\operatorname{coker}D=1 .
\]
Over the graded ring \(\mathbb Q[[u]]\), negative cyclic loop
cohomology \(LH^{*,-}_{S^1,\Omega}(X)\) has free rank three
and infinitely many independent summands of each of the forms
\(\mathbb Q[[u]]/(u)\) and \(\mathbb Q[[u]]/(u^2)\), up to shifts.

\emph{Previous work.}
For a cubic boundary, the BV contact spectral sequence for
loop cohomology already degenerates by \cite[Theorem~1.4]{LM},
since \(E\) is linearly equivalent to three times a line.
The calculation of \cite[Theorem~9.1]{DR} gives the full BV
algebra \(LH^*_\Omega(X)\). Its comparison with the BV
algebra of Hamiltonian orbits in \cite[Proposition~12.1]{ILMCyc}
is recalled in Section~\ref{intro:localization-dilations}.
Here we prove degeneration for both equivariant contact
sequences by extending inversion
on \(E\) to the pair (Proposition~\ref{prop:plane-contact}).
It leaves room for a nonzero higher differential in the
filtration by powers of \(u\).

On the layer of winding \(m>0\) the normal Euler number
\(E^2=9\) gives the coefficient \(\pm m^2/9\). Localization
determines the kernel and cokernel globally without an explicit
formula for \(D\) on polynomials
(Proposition~\ref{prop:plane-secondary} and
Corollary~\ref{cor:plane-negative}).

Thus both equivariant contact spectral sequences degenerate
at \(E_1\), although the spectral sequence for the powers of
\(u\) has a differential \(d_2\) of infinite rank. The summands
of length two rule out a model for the circle action on loop
cohomology with differential \(u\Delta\) alone, since in
that model \(u\) kills all torsion.
\end{example}

\medskip\noindent\textbf{A purity criterion for the vanishing of higher obstructions.}
We return to an arbitrary smooth complex affine variety
\(X=M\setminus D\) as in Section~\ref{intro:loops}, with
\(\operatorname{div}_M\Omega=-D\). Example~\ref{intro:plane-cubic}
shows that the existence of a logarithmic volume form alone
does not rule out higher obstructions. We now give a sufficient
condition for the BV operator to determine the entire circle
action after forgetting the contact filtration. This condition
comes from mixed Hodge theory.

We will use two meanings of weight. The contact weight in
Section~\ref{intro:loops} measures the pole order of a loop.
Deligne's weights describe how the boundary contributes to
the cohomology of an open variety.

For a smooth projective variety, cohomology in degree \(j\)
is pure of weight \(j\). For a smooth open variety \(X\),
Deligne \cite{DeligneCyc} constructs an increasing filtration
\(W\) on \(H^j(X;\mathbb Q)\) with weights between \(j\) and
\(2j\). On a punctured smooth projective curve, for instance,
the classes in \(H^1\) inherited from the compact curve have
weight one. Integration around the punctures detects the
quotient of weight two.

Each weight quotient \(\gr^W_m\) decomposes over \(\mathbb C\)
into Hodge types \((a,b)\) with \(a+b=m\). The mixed Hodge
structures of \cite{DR} allow us to ask which types occur
in \(LH^q_\Omega(X)\). Our purity condition says that only
type \((q,q)\) occurs, so the weight is \(2q\). A morphism
between pure Hodge structures of different weights is zero.
We will use this fact to rule out higher differentials.

Even after inverting \(u\), we can ask which periodic classes
have representatives beginning in power \(p\).
The negative cyclic loop complex thus gives a decreasing
filtration on periodic loop cohomology,
\[
 U^p LH^{m,\infty}_{S^1,\Omega}(X)=\operatorname{im}\bigl(
 H^m(u^p B^-)\longrightarrow LH^{m,\infty}_{S^1,\Omega}(X)\bigr),
 \qquad p\in\mathbb Z .
\]

\refstepcounter{maintheorem}\label{intro:forms}
\begin{introresult}[Purity criterion]\label{intro:purity}
In the setting of Section~\ref{intro:loops}, assume
\(\operatorname{div}_M\Omega=-D\) and suppose each
\(LH^q_\Omega(X;\mathbb Q)\) is a union of pure Hodge
structures of type \((q,q)\). Maximal boundary is unnecessary.
After forgetting the contact filtration there is an equivalence
of rational circle complexes
\[
                      B_\Omega\simeq \bigl(LH^\bullet_\Omega(X;\mathbb Q),0,\Delta\bigr)
\]
inducing the identity on loop cohomology. Thus the spectral
sequences for the powers of \(u\) in the negative cyclic and
periodic loop complexes degenerate at \(E_2\). Periodic loop
cohomology carries a mixed Hodge structure for which
\[
 U^p LH^{m,\infty}_{S^1,\Omega}(X)
           =W_{2(m-p)} LH^{m,\infty}_{S^1,\Omega}(X).
\]
In particular \(H^*(X)\) is Hodge--Tate, meaning that its
weight quotients are sums of Tate structures.
\end{introresult}

\emph{Previous work.}
Cirici and Horel \cite{CH} use purity to prove formality for
singular chains with additional structure. In cyclic homology,
Kaledin \cite[Theorem~5.4]{Kaledin} proved degeneration at
\(E_1\) of the Hodge-to-de Rham spectral sequence for smooth
proper differential graded algebras in characteristic zero.
Here the first differential \(d_1=u\Delta\) can be nonzero.

The mixed Hodge theory of \cite{DR} concerns the loop
cohomology algebra and its BV operator. We lift the entire system of finite
approximations to mixed Hodge theory, including the pole maps,
restriction in the \(u\)-adic precision, the arc map and
multiplication by \(u\) of type \((1,1)\)
(Proposition~\ref{prop:cyclic-Hodge}). After passage to all poles,
the weights in each finite range of powers of \(u\) force all
higher differentials to vanish. We use this
to remove the higher rotation operators over \(\mathbb Q\) and to identify the
filtration \(U\) with the weight filtration.

The equivalence concerns the circle action and requires no
multiplicative splitting. Every \(\Delta\)-cycle now lifts.
Two sources of information
remain. The image of negative cyclic loop cohomology
distinguishes \(U^0\) inside periodic loop cohomology, and the
equivariant arc map can still have nonconstant terms in \(u\).
The next two results interpret these phenomena geometrically.

\subsection{Cohomological mirror symmetry for loop mirrors}

Theorem~\ref{intro:reconstruction} recovers the mirror ring
from operations whose values vanish upon localization.
We now turn to what survives.

Periodic loop cohomology recovers \(H^*(X)\) by
Theorem~\ref{intro:loc}. For a smooth mirror \(Y\),
purity gives a second description using differential forms
on \(Y\). Comparing the two via the filtration \(U\) gives
the de Rham cohomology of \(Y\) from the mixed Hodge
structure of \(X\).

\begin{introresult}[Cohomology of a smooth loop mirror]\label{intro:smooth}
Let \((M,D,\Omega)\) be a positive log Calabi--Yau pair with
maximal boundary as in Theorem~\ref{intro:reconstruction}.
Let \(X=M\setminus D\) and suppose its loop mirror \(Y\)
is smooth. Over \(\mathbb C\), after forgetting contact, the
loop complex with its circle action has the model
\[
  K^q=\Gamma(Y,\Omega_Y^{n-q}),\qquad
  \delta_0=0,\quad\delta_1=d_{\rm dR},\quad\delta_i=0\ (i>1).
\]
The \(u\)-torsion in \(LH^{*,-}_{S^1,\Omega}(X;\mathbb C)\)
consists of exact forms and is killed by \(u\).
There are vector-space isomorphisms
\begin{equation}\label{intro:column}
 H^{n-q}_{\rm dR}(Y)\simeq
     \bigoplus_{j\equiv q\ (2)}\gr^W_{j+q}H^j(X;\mathbb C).
\end{equation}
For \(k=n-q\), the summand \(j=q\) corresponds to
\(F_{\rm Hdg}^k H^k(Y)\), represented by logarithmic forms on
any smooth projective simple normal crossings compactification
of \(Y\). This subspace maps isomorphically onto
\(\gr^W_{2k}H^k(Y;\mathbb C)\).
\end{introresult}

\emph{Previous work.}
For a smooth affine variety over \(\mathbb C\), the
Hochschild--Kostant--Rosenberg isomorphism
\cite[Theorem~5.2]{HKR} identifies Hochschild homology of
its coordinate ring with differential forms. Under the
normalized isomorphism Connes' operator corresponds to
exterior differentiation \cite[(2.7) and proof of Theorem~2.9]{LodayQuillen}.
For an equivariant version see To\"en and Vezzosi
\cite[Theorem~4.1 and Corollary~4.2(i)]{TV}.

In Theorem~\ref{intro:smooth} the circle acts on formal loops
of \(X\), while the differential forms live on its mirror \(Y\).
The comparison of \cite[Theorem~1.8]{LM}
identifies the loop cohomology algebra with global polyvector
fields on \(Y\). Contracting with the mirror volume form turns
the BV operator into exterior differentiation, with the grading
sign of Section~\ref{sec:intrinsic-smooth}.

Here purity lets us pass from the BV operator to a model
for the full circle action on the global loop complex. The
filtration \(U\) then identifies each de Rham group of \(Y\),
including its top Hodge step, in terms of \(X\).
One consequence answers a prediction of Harder, Katzarkov
and Przyjalkowski \cite[Remark~1.4]{HKPCyc}. Their mirror
\(P=W\) conjecture predicts Hodge--Tate cohomology on the side
opposite an affine mirror. Here \(Y\) is affine. We obtain
this prediction for \(X\) in every dimension, without assuming
that the loop mirror of \(Y\) is \(X\).

Indeed, the polyvector comparison makes \(LH^\bullet_\Omega(X;\mathbb C)\)
torsion-free over \(\mathcal O(Y)\). By \cite[Theorem~1.5]{DR}
this gives the purity required in Theorem~\ref{intro:purity}.
After inverting \(u\) the differential \(u d_{\rm dR}\)
computes de Rham cohomology with the indicated reversal of
degrees. Taking the graded pieces for \(U\) in the two
descriptions of periodic loop cohomology gives
\eqref{intro:column}. For a smooth surface mirror this yields
\[
      H^2_{\rm dR}(Y)\simeq H^0(X;\mathbb C)\oplus W_2H^2(X;\mathbb C).
\]

\emph{Surface mirrors.}
If \(Y\) is singular, resolving it introduces exceptional
curves. The classes on the resolution that restrict to zero on
those curves have a particularly simple source on \(X\).
To locate them, let \(a:H^*(X)\to LH^*_\Omega(X)\) be the arc
map. In dimension two the degree bounds of
\cite[Theorem~C and its proof]{ILMCyc} eliminate all higher
rotation operations on the cohomology model even for a singular
mirror. In this model the equivariant arc map has the form
\[
                    a+uc,\qquad c:H^2(X)\longrightarrow LH^0_\Omega(X).
\]
Changing the model can alter \(c\). Its restriction to
\(\ker a\) in degree two, taken modulo \(\Delta LH^1_\Omega(X)\), is
intrinsic. The next theorem identifies this \emph{secondary
arc map} on the minimal resolution.

\begin{introresult}[The minimal resolution of a surface loop mirror]\label{intro:surface}
With the hypotheses of Theorem~\ref{intro:reconstruction}
and \(n=2\), allow \(Y\) to be singular. Let \(Z\to Y\) be its
minimal resolution and let
\(E_i\) be its irreducible exceptional curves. After forgetting
contact the circle complex over \(\mathbb C\) is modelled by the
\v Cech complex of forms on \(Z\), with one class in
\(H^1(Z,\Omega_Z^1)\) for each \(E_i\). The identification on
this summand involves a choice of bases. Put
\(K=\ker(H^2(X;\mathbb Q)\xrightarrow{\rm arc}LH^2_\Omega(X;\mathbb Q))\). Then
\[
 \begin{aligned}
 H^1(X;\mathbb C)&\simeq H^1_{\rm dR}(Z),\\
 H^0(X;\mathbb C)\oplus K_{\mathbb C}
   &\simeq\ker\!\left(H^2_{\rm dR}(Z)\xrightarrow{\rm res}
                     \bigoplus_i H^2_{\rm dR}(E_i)\right).
 \end{aligned}
\]
The second map takes \(1\) to the class of the mirror volume
form \(\eta\). On \(K_{\mathbb C}\) it is the secondary arc map.
\end{introresult}

\emph{Previous work.}
Gross and Siebert \cite[Construction~1.21]{GS} discuss
whether to resolve a singular enumerative mirror. For
surfaces, Lai and Zhou \cite[Theorem~1.8 and Proposition~6.21]{LZ}
describe the compactified mirror family and its fibre over
the identity. Using this description, the proof of
\cite[Theorem~C, p.~49]{ILMCyc} identifies \(Z\) with the
surface appearing in the homological mirror symmetry results
of Hacking and Keating \cite[Theorems~1.1--1.2]{HK} and
Varolg\"une\c{s} \cite[Theorems~1.10 and~1.12, Case~1]{Varolgunes},
and computes the degree-two torsion over the loop mirror ring.

Theorem~\ref{intro:surface} determines how classes of \(X\)
reach the cohomology of \(Z\). Those lost under the arc map
in degree two give, through the next coefficient in \(u\),
exactly the classes needed alongside the volume class to span
the kernel of restriction to the exceptional curves.

To compute the secondary arc map, divide the equivariant arc image by
\(u\) in periodic loop cohomology. Represent the resulting degree-zero
rotation class in \(LH^0_\Omega(X;\mathbb C)/\Delta LH^1_\Omega(X;\mathbb C)\)
by a function \(f\) on \(Y\). Its image on \(Z\) is
\([f\eta]\). Thus every nonzero \(x\in K_{\mathbb C}\) gives a
nonzero de Rham class whose restriction to every exceptional
curve vanishes. Section~\ref{sec:cyclic-surface} shows that
this secondary map accounts for all the additional information
in the equivariant arc map up to equivalence inducing the
identity on loop cohomology.

\introdivision{II}{The equivariant Loop--Floer comparison and its symplectic consequences}

\subsection{From formal loops to Hamiltonian orbits}

The cubic complement of Part~I has classes that pass the first
lifting test and fail the second. On surfaces with maximal
boundary, a class of \(X\) can have zero image in loop cohomology
and contribute to the cohomology of the resolved mirror through
the next coefficient of its arc image. To detect both phenomena
in symplectic geometry we must understand how Hamiltonian orbits
rotate and how classes of \(X\) enter the calculation.

We return to an arbitrary smooth complex affine variety \(X\)
of positive dimension \(n\). An affine embedding equips \(X\)
with an exact symplectic form by restriction from complex
Euclidean space. Symplectic cohomology \(SH^*(X)\) studies this
geometry by following periodic trajectories of Hamiltonian
systems. It grew out of the work of Floer and Hofer
\cite{FloerHofer} and Viterbo \cite{ViterboI} on symplectic
homology. We use the cohomological conventions of \cite{LF}.

For a Hamiltonian depending periodically on time, the generators
of the Floer complex are trajectories returning to their initial
point after one period. Its differential counts solutions of the
Floer equation on a cylinder joining two such trajectories.
A Hamiltonian that is small in the interior gives a copy of
the Morse complex computing \(H^*(X)\). Far out on the end one
can take Hamiltonians linear in a radial coordinate. As the
slope increases, longer boundary orbits enter the calculation.
Continuation maps compare the complexes at successive slopes.
Assembling them by a mapping telescope gives the complex
\(SC^*_{\rm lin}(X)\) computing \(SH^*(X)\), together with a
map from the small-Hamiltonian complex.

Choose a smooth projective compactification \(M\) with reduced
simple normal crossings boundary \(D=\bigcup_iD_i\) supporting
an ample divisor \(A=\sum_i k_iD_i\), \(k_i>0\), as in Part~I.
The normal torus bundles of the contact calculation for
formal loops \cite[Theorem~4.2]{LM} also enter the logarithmic
cohomology of \((M,D)\). Ganatra and Pomerleano
\cite[(1.3)--(1.4) and Remark~1.1]{GPLog} introduced the
logarithmic Piunikhin--Salamon--Schwarz (PSS) map to relate
classes on these bundles to families of Hamiltonian orbits.
Their original map takes admissible classes to positive
symplectic cohomology, computed by quotienting out the
low-energy generators. For the pairs they call topological,
all classes are admissible and the map lifts canonically
to \(SH^*(X)\).

In \cite[Theorem~1.1 and Corollary~1.2]{GP} they filter the
orbits by their winding about the components of \(D\).
Logarithmic PSS identifies the first page of the resulting
multiplicative spectral sequence with logarithmic cohomology.
The sequence converges to \(SH^*(X)\). The Leibniz rule lets
one test degeneration on algebra generators. For example,
the sequence degenerates for the complement of a smooth plane
cubic. Agreement on the first page leaves open what happens
when trajectories connect different contact layers.

The first comparisons in the project concerned positive log
Calabi--Yau surfaces with maximal boundary. For smooth loop
mirrors, \cite[Theorem~1.10]{LM} identifies the graded algebras
over \(\mathbb C\). Allowing singular mirrors,
\cite[Theorem~C(i)--(ii)]{ILMCyc} identifies the degree-zero
rings and the reflexive hulls in higher degrees.

The Loop--Floer conjecture \cite[Conjecture~1.3]{LM} was proved
for smooth complex affine varieties in
\cite[Theorems~1.1--1.2]{LF}. For compatible contact
filtrations the comparison identifies
\[
                        LH^*(X)\simeq SH^*(X)
\]
as filtered unital BV algebras over \(\mathbb Q\). It also
identifies the products and BV operators on every page of
the contact spectral sequences. The collision of two
punctures corresponds to the Floer product defined using a
sphere with three punctures, called the pair-of-pants product.
Rotating the formal parameter once corresponds to rotating a
time marker at an end of a Floer cylinder. For time-dependent
Hamiltonians the perturbation data vary with the marker
\cite[Section~3]{SeidelSolomon}.

\subsection{The equivariant comparison}

The identification of BV operators compares precisely the first
lifting test. In the cubic example this test says nothing in
degree three. To compare the next test one needs the actions on
cochains through order \(u^2\). To follow the successive images
of a class of \(X\), one also needs the equivariant map from
the small Hamiltonian. Its constant orbits play the role of arcs.

For the Floer telescope \(C=SC^*_{\rm lin}(X)\) with marker rotation,
write \(SH^{*,\diamond}_{S^1}(X)=H^*(C^\diamond)\), using
\(-,\infty,+\) for the negative, periodic and orbit constructions,
respectively. As for loop cohomology, the subscript \(\Omega\)
indicates the grading of a volume form.

\refstepcounter{maintheorem}\label{intro:circle}
\begin{introresult}[Filtered equivariant Loop--Floer comparison]
\label{intro:filtered}
Let \(X=M\setminus D\) be smooth complex affine of positive
dimension with the compactification and ample divisor of
Section~\ref{intro:loops}.
Use its finite-type Liouville structure, the compatible contact
filtrations, regularization and cofinal choices of \cite{LF},
and the marker action of Section~\ref{sec:eq-bounds}. Over
\(\mathbb Q\) there is an equivalence of filtered circle complexes
\[
                   B_\bullet\simeq SC^*_{\rm lin}(X)_\bullet .
\]
It gives logarithmic PSS on the first pages of the contact
spectral sequences, takes the arc map to continuation from
small Hamiltonians and induces the filtered unital BV algebra
isomorphism \(LH^*(X)\simeq SH^*(X)\). In integer
degrees it identifies the two equivariant contact spectral
sequences of Theorem~\ref{thm:eq-structure}\textup{(iii)--(iv)} with their Floer
counterparts, with the gravity operations on every page.
In particular,
\[
          LH^{*,\diamond}_{S^1}(X)\simeq SH^{*,\diamond}_{S^1}(X),
          \qquad \diamond\in\{-,\infty,+\},
\]
compatibly with \(u\), the Gysin and periodicity sequences,
the gravity operations and the finite \(u\)-adic spectral
sequences. The comparison holds in parity and in the compatible
integer gradings of a nowhere vanishing algebraic volume
form \(\Omega\) on \(X\).
\end{introresult}

\emph{Previous work on the comparison.}
For a cotangent bundle \(T^*Q\), Viterbo
\cite[Theorem~3.1]{ViterboII} already stated a rational
\(S^1\)-equivariant comparison with the continuous free loop
space of \(Q\). Abouzaid
\cite[Theorem~4.1.1 and Corollary~6.1.2]{AbouzaidViterbo}
proved the BV algebra isomorphism with the appropriate local
coefficients. Under their framing
hypotheses, C\^ot\'e and Kartal
\cite[Theorems~6.1--6.2]{CoteKartal} proved a Borel
\(S^1\)-equivariant equivalence between the symplectic
cohomology spectrum of \(T^*Q\) and a Thom spectrum over
the free loop space of \(Q\).

Theorem~\ref{intro:filtered} compares Hamiltonian orbits on
a smooth complex affine variety \(X\) with formal algebraic
loops in \(X\) itself. On the first contact page it gives
the logarithmic PSS identification of Ganatra and Pomerleano
\cite{GP}, building on their construction in \cite{GPLog}. The discussion after
\cite[Conjecture~1.3]{LM} suggests a comparison of filtered
complexes compatible with products and rotation. We answer
the rotation part of that question. The equivalence respects
the contact filtration, identifies the full circle actions and
takes the arc map to continuation from small Hamiltonians.
In particular,
the image of each class of \(X\) in negative cyclic loop
cohomology agrees with its image under equivariant Floer
continuation at every precision in \(u\), compatibly as the
precision increases. For the products we use the comparison
of \cite[Theorems~1.1--1.2]{LF} on cohomology and on the
contact pages.

\emph{Seidel's prediction.}
Seidel \cite[Section~8b, after (8.11)]{SeidelBiased} predicted
a gravity algebra on equivariant symplectic cohomology.
For the corrected grading of the bracket see the second
erratum to \cite{SeidelBiased}.
Y.~Li \cite[Definition~60 and the following discussion]{LiCyclic}
uses the binary bracket and explicitly identifies it as part
of this structure. Latschev and Oancea \cite[Theorem~6.9]{LO}
give a Lie bialgebra on reduced equivariant symplectic
homology under their Weinstein hypotheses.

By identifying the Gysin maps and the products used in
Theorem~\ref{intro:operations}, Theorem~\ref{intro:filtered}
realizes Seidel's prediction in the orbit theory for smooth
complex affine varieties. In the logarithmic grading we can
also follow every bracket through all the pages of the
contact spectral sequence. This holds in both the orbit and
the negative theories.

\emph{Equivariant spectral sequences.}
Seidel \cite[(8.8)--(8.9)]{SeidelBiased} described the
filtration by powers of \(u\) and, for free Reeb circle
actions, a second spectral sequence involving the orbit space.
Here the Reeb flow describes the dynamics on the contact
boundary of a Liouville domain. Kwon and van Koert
\cite[Theorem~8.15]{KvK} obtained equivariant Morse--Bott
spectral sequences for periodic Reeb flows under their
hypotheses on the filling and the linearized flow.
Our comparison identifies the contributions of the different
boundary contacts and the differentials between them with
those for formal loops.

For the plane cubic complement in
Example~\ref{intro:plane-cubic}, both equivariant
contact spectral sequences for the linear Floer model
therefore degenerate at \(E_1\)
(Corollary~\ref{cor:floer-contact-gravity}).
The secondary differential for the powers of \(u\) survives
the comparison as well (Theorem~\ref{intro:floer-consequences}).

To retain \(1,u,\ldots,u^d\) we replace the classifying space
\(\mathbb P^\infty\) of the circle by \(\mathbb P^d\), with
cohomology \(\mathbb Q[u]/(u^{d+1})\). Restriction to a
hyperplane forgets the last coefficient. Extension from a
second, transverse hyperplane represents multiplication by \(u\).
Compatibility with both maps lets us assemble the finite
comparisons into a comparison of circle complexes
(Sections~\ref{sec:finite-models} and~\ref{sec:finite-borel}).
The product comparison on \(LH^*(X)\) and \(SH^*(X)\), together
with the two Gysin maps, suffices to compare the equivariant
operations.

\subsection{Linear and quadratic Hamiltonians}

The linear Hamiltonians allow us to compare successive contact
bounds. Ganatra's comparison with cyclic homology of the wrapped
Fukaya category \cite{Ganatra} uses a single Hamiltonian growing
quadratically on the end. Orbits of arbitrarily large length
then occur in the same complex. To use a calculation in both
settings we must control the passages to infinite slope and to
infinite precision in \(u\). As the affine line in Part~I shows,
interchanging such limits can even make the unit disappear.

\begin{introresult}[Change of Hamiltonian model]\label{intro:linear-quad}
On a finite-type Liouville completion use compatible regular
data as in Section~\ref{sec:quadratic-bridge}. Let
\(SC^*_{\rm lin}\) be the telescope for a cofinal sequence of
radial Hamiltonians linear at infinity, with the projective
parameters of Section~\ref{sec:eq-bounds}. Let \(SC^*_{\rm quad}\)
be Ganatra's direct-sum Floer complex for a quadratic Hamiltonian
with its action defined by decorated cylinders. Over \(\mathbb Q\)
there is an equivalence of circle complexes
\[
                       SC^*_{\rm lin}\simeq SC^*_{\rm quad}
\]
inducing the continuation identification on symplectic cohomology
and preserving the map from small Hamiltonians. It holds in
parity and with compatible integer gradings. For \(X\) as in
Theorem~\ref{intro:filtered}, the comparison with the quadratic
model holds after forgetting the contact filtration.
\end{introresult}

\emph{Previous work.}
Bourgeois and Oancea \cite{BOGysin,BO} constructed the Gysin
sequence and compared models of equivariant symplectic homology.
Ganatra \cite[Proposition~5 and Remark~41]{Ganatra} constructs
coherent continuation maps and relates the parameter spaces
for rotation. In particular Remark~41 explains the agreement
of the circle actions for common choices of Floer data.
Li \cite[Section~4.1]{Li} discusses both growth
conditions, the direct limit in the orbit theory and the
equivariant PSS map. Here a single sequence of cutoffs works
for \emph{all} orders of the circle action. This gives the
equivalence before completion, with the map from the interior
preserved throughout.

For suitable quadratic data and a cofinal sequence of linear
cutoffs, the decorated complexes satisfy
\[
            C_0\subset C_1\subset\cdots\subset SC^*_{\rm quad},
            \qquad SC^*_{\rm quad}=\bigcup_{m\ge0}C_m .
\]
Here \(C_0\) is the interior Morse complex with trivial action.
The continuation maps between successive cutoffs and into the
quadratic complex are inclusions. An action estimate confines
trajectories with inputs inside a cutoff, uniformly in the
number of markers and the separation of continuation regions.

\subsection{Localization, higher rotation and cyclic quasi-dilations}
\label{intro:localization-dilations}

For a small Hamiltonian the constant orbits compute \(H^*(X)\).
What remains of this cohomology when we include orbits of
arbitrarily large length? In periodic equivariant symplectic
cohomology the answer follows from the localization theorem
for formal loops.

\begin{corollary}[Periodic localization in Floer theory]
\label{intro:floer-localization}
Let \(X=M\setminus D\) and \(\Omega\) be as in
Theorem~\ref{intro:loc}, so that \(\Omega\) has at most simple
poles along \(D\). Use its integer grading and the Floer data
of Theorems~\ref{intro:filtered} and~\ref{intro:linear-quad}.
In either Hamiltonian model, equivariant continuation from
small Hamiltonians induces an isomorphism
\[
 H^*(X;\mathbb Q)(\!(u)\!)\ \xrightarrow{\ \sim\ }\
              SH^{*,\infty}_{S^1,\Omega}(X).
\]
In each model we complete the full Floer complex in \(u\)
and then invert \(u\).
\end{corollary}

\emph{Previous work.}
Seidel \cite[Remark~8.1]{SeidelBiased} pointed out the
difficulties of localization in infinite dimensions. Zhao
\cite[Theorem~1.1 and Section~8]{Zhao} proved rational
localization for Liouville domains by inverting \(u\) at
each finite Hamiltonian slope and then taking the direct
limit. He also showed that for the disk the periodic theory
of the full telescope vanishes. Independently, Albers,
Cieliebak and Frauenfelder \cite[Theorem~1.1(c)--(d)]{ACF}
distinguished two orders of limits in symplectic Tate homology.
One gives a rational fixed point formula, the other the
localization of equivariant symplectic homology. See also
\cite[Remark~1.2]{Zhao}. For symplectic \(\mathbb C^*\)-manifolds
Ritter and \v Zivanovi\'c \cite[Theorem~1.14]{RZ} prove
localization for free weights.

The closest precedent for
Corollary~\ref{intro:floer-localization} is due to Pomerleano.
For affine log Calabi--Yau varieties he observed
\cite[proof of Lemma~5.28]{Pomerleano} that boundedness of
the Floer degrees allows one to interchange periodic
localization and the direct limit over Hamiltonian slopes.
Thus Zhao's localization theorem also computes the periodic
symplectic cohomology of the full Floer complex in this case.

Corollary~\ref{intro:floer-localization} extends this conclusion
to the \emph{log nef} pairs of Pomerleano
\cite[Definition~3.1]{Pomerleano}. Writing
\(\operatorname{div}_M\Omega=-\sum_i a_iD_i\), we allow \(a_i\leq1\) for every \(i\), whereas the log
Calabi--Yau case has \(a_i=1\) for every \(i\).
The contact degrees can now be unbounded above. A uniform
lower bound suffices, as is also suggested by the Floer
grading of Ganatra and Pomerleano
\cite[(3.15) and (3.30)]{GP}.

Here we prove localization using formal loops. The equivariant
Loop--Floer comparison identifies the resulting isomorphism
with continuation from small Hamiltonians, both for the
linear telescope and for a single quadratic Hamiltonian.
See the \hyperlink{proof-floer-localization}{proof in
Section~\ref*{sec:quadratic-bridge}}.

For example, consider the three-punctured sphere
\[
 X=\mathbb P^1\setminus\{0,1,\infty\},\qquad
 \Omega=\frac{dz}{z(z-1)}.
\]
The form has simple poles at \(0\) and \(1\) and is regular
and nonvanishing at infinity. The compactifying pair is
log nef and has \(\deg(K_M+D)=1\). For winding \(m>0\) the shifts
at \(0,1,\infty\) are \(0,0,2m\), respectively
(Section~\ref{sec:punctured-curves}). Thus they are bounded
below and unbounded above.

\medskip\noindent\textbf{Higher rotation and singular mirrors.}
Localization loses every class killed by a power of \(u\).
Among these classes, those that survive multiplication by
\(u\) can reveal singularities of the mirror.
Gross and Siebert \cite[Construction~1.21, before Remark~1.22]{GS}
ask when the enumerative mirror is nonsingular. By the
comparison of \cite[Theorem~E]{ILMCyc}, we can test their
fibre with all curve parameters equal to one using the
affine loop mirror. The smooth mirror model of Part~I puts
a restriction on torsion in equivariant symplectic cohomology.
Violating it forces that fibre to be singular.

\begin{introresult}[Consequences for equivariant Floer theory]
\label{intro:floer-consequences}
Let \(X=M\setminus D\) be as in Theorem~\ref{intro:filtered}.
Use the grading of \(\Omega\), rational coefficients and either
Floer circle complex \(C\) of Theorem~\ref{intro:linear-quad},
forgetting contact. Write \(\Delta_{\rm F}\) for the BV operator
on \(SH^*_\Omega(X)\).
\begin{enumerate}[(i)]
\item For \(X=\mathbb P^2\setminus E\) with \(E\) a smooth cubic
and \(\operatorname{div}_{\mathbb P^2}\Omega=-E\), the first
differential of the periodic Floer spectral sequence vanishes
on the degree-three row. The secondary differential from this
row to the degree-zero row is injective with one-dimensional
cokernel. Negative equivariant symplectic cohomology
\(H^*(C^-)\) has infinitely many independent summands
\(\mathbb Q[[u]]/(u^2)\), up to grading shifts.
\item Under the hypotheses of Theorem~\ref{intro:purity},
\(C\simeq (SH^*_\Omega(X),0,\Delta_{\rm F})\) as circle
complexes. All \(u\)-torsion in \(H^*(C^-)\) is killed by \(u\).
Under the smooth mirror hypotheses of Theorem~\ref{intro:smooth},
\(C\) over \(\mathbb C\) therefore has the model of algebraic
differential forms on \(Y\).
\item For a connected positive log Calabi--Yau pair with
maximal boundary and \(\operatorname{div}_M\Omega=-D\), the
existence of \(\xi\in H^*(C^-)\) with \(u^2\xi=0\) and
\(u\xi\ne0\) forces the affine loop mirror to be singular.
\end{enumerate}
\end{introresult}

\emph{Previous work.}
Pomerleano and Seidel
\cite[Corollary~1.2.4 and Remark~1.2.9]{PSDivisor} describe
the \(u\)-module of a \(q\)-deformed equivariant symplectic
cohomology for smooth anticanonical complements.
For the plane cubic complement the BV algebra was computed
in \cite[Theorem~9.1]{DR} on formal loops and in
\cite[Example~11.1]{LF} on Hamiltonian orbits.
A noncanonical isomorphism of these graded BV algebras
over \(\mathbb C\) was already established in
\cite[Proposition~12.1]{ILMCyc}, without a claim of
compatibility with the pole and action filtrations.
The BV operator vanishes in degree three. Part~\textup{(i)}
shows that the secondary differential on this row in the
undeformed theory is injective
with one-dimensional cokernel. In both Hamiltonian models
we obtain infinitely many independent classes killed by
\(u^2\) on which \(u\) acts nontrivially.

For his analytic Strominger--Yau--Zaslow (SYZ) mirrors,
Groman \cite[Theorem~1.1(iii)--(iv)]{Groman} identifies
relative symplectic cohomology on his charts with reflexive
polyvector fields, compatibly with restriction. Given
compatible normalized BV-closed top classes, he identifies
the BV operator with divergence for the resulting volume
form. As he explains in \cite[Section~1.4]{Groman}, gluing
local Floer complexes requires a comparison at the level
of complexes compatible with both rotation and restriction.

For a smooth loop mirror as in Theorem~\ref{intro:smooth},
\cite[Theorem~1.8]{LM} and \cite[Theorem~1.1]{LF} already
identify \(SH^*_\Omega(X;\mathbb C)\) with global polyvector
fields and the BV operator with divergence.
Part~\textup{(ii)} gives a model for the full circle action
by differential forms with the de Rham differential in
both Hamiltonian models. Compatibility with local restriction maps for
analytic descent remains a separate question.

In the model of \textup{(ii)} the negative differential is
\(u\Delta_{\rm F}\), which gives the torsion bound
(Corollary~\ref{cor:rotation-floer}). The cubic in \textup{(i)}
has nonmaximal boundary. The implication in \textup{(iii)}
is one-sided. For surfaces with maximal boundary even a
singular mirror gives only torsion killed by \(u\), by the
resolved model of Theorem~\ref{intro:surface}. We give a
criterion for smoothness in this case after
Theorem~\ref{intro:weight-test}.

\medskip\noindent\textbf{Cyclic quasi-dilations and Li's conjecture.}
Seidel \cite[Lecture~19, (19.5)]{SeidelLectures} generalized the
dilations of Seidel and Solomon \cite{SeidelSolomon} by allowing
the BV operator to take a prescribed invertible value. In Li's
notation \cite[(1.1)]{Li}, a \emph{quasi-dilation} consists of
\(b\in SH^1_\Omega(X)\) and a unit \(h\in SH^0_\Omega(X)\) with
\(\Delta_{\rm F}b=h\). The Gysin sequence for the orbit
complex gives a second way to obtain a unit. Marking a point
on an orbit defines a map
\[
                  \mathbf B:H^1(C^+)\longrightarrow SH^0_\Omega(X)
\]
whose image contains \(\Delta_{\rm F}SH^1_\Omega(X)\).
Theorems~\ref{intro:filtered} and~\ref{intro:linear-quad}
identify its source with cyclic loop cohomology \(LH^{1,+}_{S^1,\Omega}(X)\).
A class marking a unit \(h\) gives a \emph{cyclic quasi-dilation}.
We use Li's terminology \cite[Definition~61]{LiCyclic}, in
which a cyclic dilation requires \(h=1\). The earlier terminology
\cite[Definition~28]{Li} allowed an arbitrary unit.

Li \cite[Conjecture~73]{Li} proposed that the existence of
such units is governed by the logarithmic Kodaira dimension,
which measures the growth of sections of multiples of \(K_M+D\).
In logarithmic Kodaira dimension zero he predicts that
a cyclic quasi-dilation exists exactly when there is a
quasi-dilation with value different from \(1\). In log
general type he predicts that no cyclic quasi-dilation exists.
For log Calabi--Yau surfaces with maximal boundary he proved
that the two existence conditions agree and explicitly expected
the same in higher dimensions \cite[Proposition~11 and the
discussion following it]{Li}. His argument uses the fact
that only degrees zero through two occur. Purity gives a way
to dispense with this dimension bound.

\begin{corollary}[Cases of Li's Conjecture~73]
\label{intro:li-cases}
Let \(X=M\setminus D\) be connected and use either Floer model
as in Theorem~\ref{intro:floer-consequences}. Write
\(\operatorname{div}_M\Omega=-\sum_i a_iD_i\). If every
\(a_i\le1\), then \(1\notin\operatorname{im}\mathbf B\).
\begin{enumerate}[(i)]
\item Under the hypotheses of Theorem~\ref{intro:purity},
\[
       \operatorname{im}\mathbf B=\Delta_{\rm F}SH^1_\Omega(X).
\]
Thus quasi-dilations and cyclic quasi-dilations have the same
possible values in every dimension. Under the hypotheses of
Theorem~\ref{intro:smooth}, over \(\mathbb C\), these are
exactly the units \(f\in\mathcal O(Y)^\times\) for which
\(f\eta\) is exact, where \(\eta\) is the mirror volume form.
\item If every \(a_i<1\), then \(X\) has log general type,
\(SH^0_\Omega(X)=\mathbb Q\cdot 1\) and \(\mathbf B=0\).
In particular no cyclic quasi-dilation exists.
\end{enumerate}
\end{corollary}

\emph{Previous work.}
Seidel \cite[Lecture~19, (19.1)--(19.2)]{SeidelLectures}
interpreted the equation \(\Delta_{\rm F}b=f\) on a smooth
affine mirror as exactness of \(f\eta\). Part~\textup{(i)}
extends this test to cyclic quasi-dilations. It proves new
cases of the second clause of Li's Conjecture~73 and determines
the \emph{entire image} of marking, including its noninvertible
values. Indeed, in the model of
Theorem~\ref{intro:floer-consequences}\textup{(ii)} an orbit
cocycle \(\sum_{r\ge0}u^{-r}x_r\) marks precisely
\(\Delta_{\rm F}x_0\).

For positive log Calabi--Yau pairs the unit coefficient of
\(\Delta a\) vanishes for \(a\in LH^1_\Omega(X)\) by
\cite[Proposition~18.5]{LM}. Thus \(1\notin\operatorname{im}
\Delta_{\rm F}\) by \cite[Theorem~1.1]{LF}. Here we exclude
\(1\) from the potentially larger image of marking whenever
\(\Omega\) has at most simple poles.

Li \cite[p.~214]{Li} explains the exclusion of \(1\) by
uniruledness and obtains further obstructions from exact
Lagrangians \cite[Theorem~12 and Remark~72]{Li}. Zhou's
obstruction to semi-dilations already excludes \(1\) in
nonnegative log Kodaira dimension. Combined with Li's
argument it settles the log-general-type clause
\cite[Corollary~3.29 and the paragraph following it]{Zhou}.
Under the strict pole inequalities in \textup{(ii)}, the
grading of Ganatra and Pomerleano
\cite[Theorem~1.1 and (3.15)]{GP} puts every positive contact
in degree at least two. Thus \(SH^0_\Omega(X)=\mathbb Q1\)
and the exclusion of \(1\) forces marking to vanish.
Corollary~\ref{cor:li-marking} gives a direct proof using
the periodic localization of
Corollary~\ref{intro:floer-localization}.

\begin{example}[Rotation on an algebraic torus]\label{intro:tori}
The marking map can miss \(1\) and still attain other units.
Take \(X=\mathbb C^*\) with volume form \(dx/x\), let \(z\)
be the winding-one monomial and let \(\eta\) be the degree-one
arc class of period one. In winding \(m\) the equivariant
differential is
\[
                    D_u(\eta z^m)=mu z^m.
\]
Thus \(\Delta(\eta z)=z\), so marking attains \(z\). In winding
zero rotation is trivial, so marking misses \(1\).
In Theorem~\ref{intro:enumerative} we use this same winding
to retain a curve count that differentiation would otherwise erase.
\end{example}

For \((\mathbb C^*)^n\) the winding vector determines rotation
in all coordinates. Theorem~\ref{thm:eq-torus-floer} gives the
common circle model for formal loops and both Floer complexes
and computes all three equivariant theories winding by winding.

\emph{Previous work.}
For the cotangent bundle comparison see the discussion after
Theorem~\ref{intro:filtered}. On \(T^*S^1\), Seidel
\cite[second erratum to \S8b]{SeidelBiased} computes
\([x\partial_x,x^m]=mx^m\) and observes that for \(m\ne0\)
the bracket survives in equivariant symplectic cohomology.
See \cite[Section~8]{Zhao} for the annulus and
\cite[Section~1.3 and Appendix~A]{MR} for string operations
and tropical multiplicities. For algebraic tori,
\cite[Propositions~12.15 and~22.1(i)]{LM} computes the BV
operator on loop cohomology in every winding.
Here the winding of a formal loop identifies the free
homotopy class of the Hamiltonian orbit
in both models. Rotation of the leading coefficients gives
the entire circle action (Proposition~\ref{prop:eq-tori}),
including the multiplicity and sign used in Part~III.

\subsection{Mirror reconstruction and the wrapped Fukaya category}
\label{intro:wrapped-reconstruction}

The Loop--Floer comparison identifies the ring of functions
on the loop mirror with degree-zero symplectic cohomology.
We now recover even the multiplication on this ring from
the ternary bracket on equivariant symplectic cohomology.
The small-Hamiltonian
map supplies the unit and the volume class needed to apply
Theorem~\ref{intro:reconstruction} directly in Floer theory.

For the same mirror we establish a prediction of homological
mirror symmetry at the level of cyclic homology. The quadratic
model connects formal loops to the wrapped Fukaya category.
Its objects are exact Lagrangians
with auxiliary data. A cyclic string of morphisms between
such objects gives a Hochschild chain. The open--closed map
counts punctured disks with these inputs on the boundary
and a Hamiltonian orbit at the interior puncture.
Ganatra's equivariant enhancement \cite{Ganatra} keeps track
of rotation of the inputs. Filtering by powers of \(u\)
gives spectral sequences from Hochschild homology \(HH_*\)
to negative cyclic, periodic and cyclic homology, denoted
respectively by \(HC^-_*,HC^\infty_*,HC^+_*\).

Homological mirror symmetry predicts an equivalence between
the wrapped category, after passing to perfect modules, and
perfect complexes on the geometric mirror \(Z\). A perfect
complex is locally a bounded complex of algebraic vector
bundles of finite rank. Such an equivalence would identify
the cyclic homologies on both sides. We prove this consequence
directly. The open--closed map and the equivariant Loop--Floer
comparison lead from the wrapped category to formal loops.
Theorems~\ref{intro:smooth} and~\ref{intro:surface} then lead
from formal loops to differential forms on \(Z\).

Zhao \cite[slide~10, Questions~1--2]{ZhaoHodge} asked when
the Hochschild-to-cyclic spectral sequence of the wrapped
Fukaya category degenerates and, if it changes after \(E_1\),
on which later page it stabilizes. The purity criterion and
the cubic complement of Part~I give two different answers.

\begin{maintheorem}[Mirror reconstruction and cyclic homology of the wrapped Fukaya category]
\label{intro:floer-applications}
Let \(X\) be as in Theorem~\ref{intro:filtered}, with
\(n=\dim X\) and a nowhere vanishing algebraic volume form
\(\Omega\). Use its integer grading and forget contact.
In \textup{(ii)--(iii)} let \(\mathcal W(X)\) be the full
wrapped Fukaya category of the affine Weinstein manifold
over \(\mathbb Q\), with graded Spin branes as in
Corollary~\ref{cor:wrapped-cyclic}.
\begin{enumerate}[(i)]
\item Under the hypotheses of Theorem~\ref{intro:reconstruction},
the ternary bracket \(g_3\) on \(SH^{*,-}_{S^1,\Omega}(X;\mathbb C)\)
with the marked unit and volume class determines the multiplication
on \(SH^0_\Omega(X;\mathbb C)\). In particular, it determines
the mirror
\[
 Y=\operatorname{Spec}LH^0_\Omega(X;\mathbb C)
       \simeq\operatorname{Spec}SH^0_\Omega(X;\mathbb C)
\]
and its first Nash ideal. The conclusion holds in either
Hamiltonian model and allows singular mirrors.
\item For every \(j\) there are isomorphisms over \(\mathbb Q\)
\[
 HC^\diamond_{j-n}(\mathcal W(X))\simeq
 LH^{j,\diamond}_{S^1,\Omega}(X),\qquad
 \diamond\in\{-,\infty,+\},
\]
compatibly with \(u\), the Gysin sequences and periodicity.

Under the additional hypotheses of \textup{(i)}, take \(Z=Y\)
if \(Y\) is smooth. In dimension two we also allow \(Y\) to
be singular and take \(Z\to Y\) to be its minimal resolution.
Write \(\mathcal W(X)_{\mathbb C}\) for the same category
with morphisms extended to \(\mathbb C\), and
\(\operatorname{Perf}(Z)\) for the dg category of perfect
complexes on \(Z\). For every \(k\in\mathbb Z\) we then have
\[
 HC^\diamond_k(\mathcal W(X)_{\mathbb C})
      \simeq HC^\diamond_k(\operatorname{Perf}(Z)),
      \qquad \diamond\in\{-,\infty,+\},
\]
with the same compatibilities.
\item All three Hochschild-to-cyclic spectral sequences of
\(\mathcal W(X)\) degenerate by \(E_2\) under the purity
hypothesis of Theorem~\ref{intro:purity}. For the complement
of a smooth plane cubic as in Example~\ref{intro:plane-cubic}
they degenerate exactly at \(E_3\). Here \(d_2\) has infinite
rank and the class corresponding to the Floer unit survives.
\end{enumerate}
\end{maintheorem}

For the precise statements and proofs see
Corollary~\ref{cor:both-models} for \textup{(i)},
Corollaries~\ref{cor:wrapped-cyclic} and~\ref{cor:cyclic-mirror}
for \textup{(ii)}, and Corollary~\ref{cor:zhao-degeneration}
for \textup{(iii)}.

\emph{Previous work on reconstruction.}
Gross, Hacking and Keel \cite[Conjecture~0.12]{GHKfirst}
proposed recovering the mirror of a log Calabi--Yau surface
from \(SH^0\). Gross and Siebert \cite[Conjecture~1.28]{GS}
asked for an identification of their theta algebra after
base change with \(SH^0\).
Pascaleff \cite{Pascaleff} studied \(SH^0\) for log
Calabi--Yau surfaces. For positive log Calabi--Yau pairs,
Pomerleano \cite[Theorems~1.2 and~4.25]{Pomerleano} identified
the associated graded ring with the face algebra of the
boundary and constructed canonical basis lifts in characteristic
zero. Groman \cite[Theorem~1.1]{Groman} reconstructs an analytic
SYZ mirror from relative symplectic cohomology and restriction
maps.

For the pairs in \textup{(i)}, \cite[Theorems~1.5--1.6]{LM}
constructs the theta basis of \(LH^0_\Omega(X)\) and identifies
its associated graded ring with the boundary face algebra.
For smooth loop mirrors, \cite[Theorem~1.9(ii)]{LM} identifies
\(LH^0_\Omega(X)\) with the Gross--Siebert theta algebra at
\(Q^\beta=1\). Theorem~E of \cite{ILMCyc} removes the
smoothness assumption and retains numerical curve classes.
Specializing and applying the Loop--Floer comparison gives
the identification with \(SH^0_\Omega(X)\) at \(Q^\beta=1\)
\cite[Corollary~1.5]{LF}. Iterated BV brackets on symplectic
cohomology give the first Nash ideal of the mirror
\cite[Corollary~3.4]{ILMCyc}.

The proposal of Gross, Hacking and Keel starts with the ring
\(SH^0_\Omega(X)\). In \textup{(i)} we recover the
pair-of-pants multiplication itself, including all lower
contact terms, from \(g_3\) and the two marked classes.
Thus the same data determine the loop mirror and its first
Nash ideal in either Hamiltonian model.

For an algebraic torus, Mandel and Ruddat
\cite[Lemma~1.2]{MR} identify their higher brackets on
BV-closed polyvector fields with Getzler's gravity operations.
They conjectured a correspondence between higher brackets on
mirror polyvector fields and the operations of Chas and
Sullivan, and described the marking map for tori
\cite[Remark~5.8 and Observation~A.3]{MR}.
For a smooth loop mirror as in Theorem~\ref{intro:smooth}
we obtain a Floer version. Let \(\eta\) be the mirror volume
form and \(p\) reduction or marking. Identify \(SH^*_\Omega(X;\mathbb C)\)
with polyvector fields by the BV comparisons
\cite[Theorem~1.8]{LM} and \cite[Theorem~1.1]{LF}.
In our symmetric convention,
\[
 p\,g_s(a_1,\ldots,a_s)
   =\operatorname{div}_\eta
         \bigl(p(a_1)\wedge\cdots\wedge p(a_s)\bigr).
\]
Indeed \(pe=\Delta_{\rm F}\), so this is their bracket
up to the sign in \cite[(38)]{MR}. In the model
with differential \(u\Delta_{\rm F}\), reduction reaches
every divergence-free polyvector field, whereas marking
has image \(\operatorname{im}\Delta_{\rm F}\).
This comparison uses equivariant Floer theory and makes
no identification with the continuous free loop space of \(X\).

\emph{Cyclic homology and the surface comparison.}
For a finite-type Weinstein manifold, Chantraine, Dimitroglou
Rizell, Ghiggini and Golovko \cite[Corollary~1.4 and (2)]{CDGG}
proved the open--closed isomorphism for the full wrapped
category. Ganatra's equivariant comparison
\cite[Theorem~1 and Corollary~1]{Ganatra} therefore identifies
its three cyclic homologies with the corresponding Floer
theories.

For affine log Calabi--Yau varieties, Pomerleano
\cite[Lemma~5.28]{Pomerleano} used this comparison to recover
the two-periodic cohomology of \(X\) from the periodic cyclic
homology of its wrapped Fukaya category. Combining
Theorem~\ref{intro:floer-applications}\textup{(ii)} with
Corollary~\ref{intro:floer-localization} extends his formula
over \(\mathbb Q\) to log nef pairs
(Corollary~\ref{cor:wrapped-log-nef}). In our grading we obtain
\[
 HC^\infty_{j-n}(\mathcal W(X))
       \simeq \bigl(H^*(X;\mathbb Q)(\!(u)\!)\bigr)^j .
\]

Theorems~\ref{intro:filtered} and~\ref{intro:linear-quad}
take the comparison to formal loops, preserving the spectral
sequences for powers of \(u\) from \(E_1\) onwards. For the
mirrors in \textup{(ii)}, Keller's comparison
\cite[\S5.2]{Keller} and equivariant
Hochschild--Kostant--Rosenberg theory
\cite[Theorem~4.1 and Corollary~4.2(i),(iii)]{TV}
identify the mixed complex of perfect complexes with the
same model of forms that we obtain from rotation. This gives
the cyclic homology prediction of homological mirror symmetry
in every dimension for smooth loop mirrors.

For surfaces there is also a categorical explanation for
the minimal resolution \(Z\) in Theorem~\ref{intro:surface}.
Hacking and
Keating \cite[Theorems~1.1--1.2]{HK} identify the derived
wrapped Fukaya category of a Weinstein model with the derived
category of coherent sheaves on the interior of a pair with
distinguished complex structure. Varolg\"une\c{s}
\cite[Theorems~1.10 and~1.12, Case~1]{Varolgunes} identifies
the symplectic manifold of the affine Looijenga interior with
this model. The geometric mirror is \(Z\) by
\cite[proof of Theorem~C]{ILMCyc}.

An enhanced wrapped equivalence gives the cyclic comparison
with \(\operatorname{Perf}(Z)\) even when the affine mirror
\(Y\) is singular. The formal loop
calculation also identifies the map from \(H^*(X)\). In
degree two, classes killed by continuation reappear through
the secondary arc map of Theorem~\ref{intro:surface}. Together
with the volume class they account for all the classes
vanishing on the exceptional curves.

The two conclusions of
Theorem~\ref{intro:floer-applications}\textup{(i)--(ii)}
concern the same mirror. The first reconstructs \(Y\) from
equivariant symplectic cohomology. The second identifies
cyclic invariants of the wrapped Fukaya category of \(X\)
with those of perfect complexes on \(Y\) when it is smooth,
or on its minimal resolution in the singular surface case.
We obtain both results through formal loops, without assuming
an equivalence of the two categories.

\emph{Degeneration for the wrapped Fukaya category.}
Kaledin \cite[Theorem~5.4]{Kaledin} proved degeneration at
\(E_1\) in the smooth proper case in characteristic zero.
Ganatra \cite[Theorem~4]{Ganatra} proved degeneration for
smooth proper Fukaya subcategories of compact symplectic
manifolds under his hypotheses. Wrapped categories need
not be proper.

In the Floer spectral sequence for powers of \(u\), nonzero
differentials can occur arbitrarily late. For the
Fermat Milnor fibre \(\sum_{i=0}^m x_i^k=1\), \(m\ge k\ge2\),
Zhou's computation of the order of dilation detects a first
differential hitting the unit on page \(k-1\)
\cite[Remark~2.11, Proposition~3.8 and Theorem~5.4]{Zhou}.
For \(m=k=3\) see also Li's earlier calculation of the affine
Fermat cubic threefold \cite[Theorem~7]{Li} and
\cite[Remark~5.5]{Zhou}.

Theorem~\ref{intro:floer-applications}\textup{(iii)} answers
Zhao's questions under a geometric purity hypothesis and for
the complement of a smooth plane cubic. In the
latter case the unit survives, yet the second differential
is injective from the degree-three row to the degree-zero row
with one-dimensional cokernel whenever both columns occur.
Both equivariant \emph{contact} spectral sequences already
degenerate at \(E_1\) (Example~\ref{intro:plane-cubic}).

\introdivision{III}{Hodge theory, mirror families and curve counting}

\subsection{Deligne weights from Hamiltonian orbits}\label{intro:weights}

Two classes of \(X\) may both vanish under continuation to
symplectic cohomology and yet contribute to different cohomology
groups of the mirror. We show how to distinguish them by following
the map from small Hamiltonians of Part~II one coefficient
further.

Recall the weight filtration \(W\) of
Section~\ref{intro:purity-section} on \(H^j(X;\mathbb Q)\).
We seek to recover its individual subspaces from Hamiltonian
orbits. The key is to keep the map from small Hamiltonians
as we increase the precision in \(u\).

Let \(C\) be the linear or quadratic Floer circle complex of
Theorems~\ref{intro:filtered} and~\ref{intro:linear-quad}, with
the volume grading and without the contact filtration. Lift
a class of \(H^j(X;\mathbb Q)\) as a constant series at the
small Hamiltonian and apply equivariant continuation. Denote
the resulting map by \(\rho_j\) and its truncations by
\[
 \rho_j^{(p)}:H^j(X;\mathbb Q)\xrightarrow{\rho_j}H^j(C^-)
               \longrightarrow H^j(C^-/u^p C^-),\qquad p\ge1.
\]
Thus \(\rho_j^{(1)}\) is continuation to
\(SH^j_\Omega(X;\mathbb Q)\), and \(\rho_j^{(2)}\) retains
one more coefficient. In the setting of the next theorem,
degree four is the first in which this extra coefficient can
separate two weights in the kernel of continuation. We find
\[
 W_4H^4(X)=\ker\rho_4^{(2)}
              \ \subseteq\ W_6H^4(X)=\ker\rho_4^{(1)} .
\]
For a smooth mirror as in Theorem~\ref{intro:smooth}, the
pieces of weights four and six contribute to \(H^n(Y)\)
and \(H^{n-2}(Y)\), respectively, by \eqref{intro:column}.

\begin{maintheorem}[Deligne weights from successive Floer approximations]
\label{intro:weight-test}
Let \(X=M\setminus D\) be a smooth complex affine \(n\)-fold,
\(n>0\), with \(M\) smooth projective and \(D\) a reduced simple
normal crossings divisor supporting an ample divisor.
Suppose \(\operatorname{div}_M\Omega=-D\) and each
\(LH^q_\Omega(X;\mathbb Q)\) is a union of pure Hodge structures
of type \((q,q)\), as in Theorem~\ref{intro:purity}.
This holds in particular under the hypotheses of
Theorem~\ref{intro:smooth}. For either Floer model above,
\(j\ge0\) and \(p\ge1\),
\[
 W_{2j-2p}H^j(X;\mathbb Q)=\ker\rho_j^{(p)}
                    =\rho_j^{-1}\bigl(u^p H^{j-2p}(C^-)\bigr).
\]
For \(j\ge2\) reduction modulo \(u^{\lfloor j/2\rfloor}\)
suffices to determine the entire weight filtration in degree
\(j\). In degrees zero and one the only possible weights are
zero and two, respectively.

A single graded map suffices in all degrees. Put
\(N=\max(1,\lfloor n/2\rfloor)\) and extend the maps
\(\rho_j^{(N)}\) on constants \(u\)-linearly to
\[
 s_N:H^*(X;\mathbb Q)[u]/(u^N)\longrightarrow H^*(C^-/u^NC^-).
\]
For \(1\le p\le N\), projection \(\operatorname{pr}_0\) to the
constant term gives
\[
 W_{2j-2p}H^j(X;\mathbb Q)
  =\operatorname{pr}_0\!\left((\ker(u^{N-p}s_N))^j\right),
\]
where the superscript \(j\) denotes the degree-\(j\) part.
\end{maintheorem}

\emph{Previous work.}
Ritter and \v Zivanovi\'c
\cite[Definition~2.24 and Lemma~2.28]{RZ} study filtrations
pulled back from \(u\)-divisibility modulo torsion in Floer
theory for manifolds with a \(\mathbb C^*\)-action.
Szab\'o and \v Zivanovi\'c \cite[Theorem~4.4]{SZ} prove equality
of ranks for the Floer and multiplicity filtrations in their
Higgs moduli spaces and coincidence with the \(P=W\) filtration
for Painlev\'e~VI.

The case \(p=1\) of Theorem~\ref{intro:weight-test} already
follows from the mixed Hodge structures of
\cite[Theorem~1.2 and (1.1)]{DR} and the comparison of
\cite[Theorems~1.1--1.2 and Lemma~8.1]{LF}. Continuation is
the edge map from the contact-zero column \(H^j(X)\).
No differential leaves it. Those entering it come from total
degree \(j-1\). Since the contact shifts vanish, their sources
are subquotients of cohomology in degree \(j-1\) of smooth
varieties and have weights at most \(2j-2\).
Thus \(\ker\rho_j^{(1)}\subseteq W_{2j-2}H^j(X)\).
Purity of the target of weight \(2j\) gives equality.

Higher truncations separate the weights \emph{inside} this
kernel. The single map \(s_N\) recovers every rational weight
subspace of \(H^*(X)\), retaining torsion throughout and
requiring no Hodge structure on the Floer groups as input.

The bound concerns the powers of \(u\). Hamiltonian slopes
remain unbounded. By Part~II the map \(\rho_j\) corresponds
to the arc map into negative cyclic loop cohomology
\(LH^{j,-}_{S^1,\Omega}(X;\mathbb Q)\). The weights of the
finite approximations to the negative cyclic loop complex
control torsion before passage to periodic loop cohomology.

The assertion about \(s_N\) lets us compare two varieties
of the same dimension satisfying the hypotheses of
Theorem~\ref{intro:weight-test}. If graded \(u\)-linear
isomorphisms of the sources and targets intertwine their
maps \(s_N\), reduction at the source
preserves every weight subspace. Indeed, even for a source
isomorphism \(A_0+uA_1+\cdots\), projection of the kernel
picks out \(A_0\) (Corollary~\ref{cor:finite-arrows}).

In degree two, continuation already determines the weights.
In Section~\ref{intro:coefficient-families} we will see how
its first equivariant correction detects variation of the
mirror in families.

We return to Gross and Siebert's smoothness question
\cite[Construction~1.21]{GS}. On surfaces with maximal
boundary the torsion test of Theorem~\ref{intro:floer-consequences}
cannot distinguish a smooth mirror from a singular one.
The rank of a single linear map decides the question for
the distinguished fibre \(Q^\beta=1\). We now allow \(Y\)
to be singular and drop the purity assumption.

\begin{corollary}[A symplectic criterion for smoothness of the surface loop mirror]
\label{intro:surface-criterion}
Under the assumptions of Theorem~\ref{intro:surface}, let
\(r_y\) count the irreducible exceptional curves over \(y\in Y\)
on the minimal resolution. Use complex coefficients, put
\(R=SH^0_\Omega(X;\mathbb C)\) and let
\(a=\rho_2^{(1)}:H^2(X;\mathbb C)\to SH^2_\Omega(X;\mathbb C)\).
Then
\[
 \begin{gathered}
  W_2H^2(X)=a^{-1}(\operatorname{tors}_R SH^2_\Omega(X)),\\
  0\longrightarrow\ker a\longrightarrow W_2H^2(X)
       \xrightarrow{\ a\ }\operatorname{tors}_R SH^2_\Omega(X)
       \longrightarrow0,\qquad
  \operatorname{rank}a=1+\sum_y r_y .
 \end{gathered}
\]
In particular the loop mirror \(Y\) is smooth exactly when
\(a\) has rank one.
\end{corollary}

\emph{Previous work.}
For positive Looijenga pairs, Gross, Hacking and Keel
\cite[Corollary~6.11]{GHK} proved smoothness of the generic
fibre. Lai and Zhou \cite[Proposition~6.21 and Remark~6.22]{LZ}
describe the locus of fibres with Du Val singularities as the
union of the hypertori \(\varphi(\alpha)=1\) indexed by roots
\(\alpha\). Their criterion already decides smoothness at the
identity. Since the identity lies on every such hypertorus,
the distinguished fibre is smooth exactly when there are no roots.

The dimension of the \(R\)-torsion in \(SH^2_\Omega(X)\)
counts the exceptional curves \cite[Theorem~C(iii)]{ILMCyc}.
The proof of \cite[Theorem~10.1, p.~54]{LF} places the
corresponding loop cohomology classes in contact zero.
Corollary~\ref{intro:surface-criterion} identifies their
preimage under continuation and recovers the count from
\(\operatorname{rank}a\) alone, without the \(R\)-module
structure, root system or equations for the mirror.
One further coefficient, in \(\rho_2^{(2)}\), gives the
secondary map of Theorem~\ref{intro:surface} on \(\ker a\).
Together with the unit it accounts for the whole kernel of
restriction to the exceptional curves on the resolution
(Corollary~\ref{cor:surface-rank}).

Return to the smooth mirror case of Theorem~\ref{intro:smooth}.
Then \eqref{intro:column} computes the Betti numbers of \(Y\)
from successive quotients of the kernels in
Theorem~\ref{intro:weight-test} and identifies the contribution
of the top Hodge step
(Corollary~\ref{cor:floer-columns}). In equal dimensions,
isomorphic maps \(s_N\) therefore give equal Betti numbers
for the smooth mirrors.
The next problem is to distinguish the individual mixed Hodge
numbers.

\subsection{The mirror \texorpdfstring{\(P=W\)}{P=W} conjecture}

For compact Calabi--Yau mirror pairs one expects a symmetry
of Hodge numbers, with one Hodge index reversed. For open
varieties this leaves out the weights. Harder, Katzarkov and
Przyjalkowski \cite[Section~1]{HKPCyc} motivate a refinement
by comparing two surface examples. For a rational surface
with an anticanonical cycle of rational curves the proposed
mirror is affine of dimension two. For a smooth anticanonical
curve on a del Pezzo surface the proposed mirror has a
one-dimensional affinization, the
spectrum of its global functions. These dimensions can already
be seen on the original surfaces. Two boundary components can
meet in the first example. The second has just one
boundary component. Equivalently, the cones over the dual intersection
complexes of the two boundaries have dimensions two and one.

Their mirror \(P=W\) conjecture \cite[Conjecture~1.2]{HKPCyc}
predicts a numerical identity for a homological mirror
pair. It relates two filtrations suggested by this observation. Residues along
boundary intersections compute the weights on one side.
Cutting the other side by level sets of global functions
gives the perverse filtration of the affinization map.

More precisely, for a smooth \(n\)-fold \(U\) with proper
affinization map, embed the affine base in affine space and
take successive general hyperplane sections. Let \(U_i\) be
the inverse image of the section of codimension \(i\), with
\(U_0=U\). By the flag description of de Cataldo and Migliorini
\cite[Theorem~4.1.3]{DCM}, the perverse Leray filtration is
given, in the indexing of \cite[Definition~1.1]{HKPCyc}, by
\[
 P_rH^s(U)=\ker\bigl(H^s(U)\longrightarrow H^s(U_{r+1})\bigr).
\]
With \(F\) the Hodge filtration, set
\[
 PW_U(h,t,w,p)=\sum_{a,b,r,s}
   \dim\gr_F^a\gr^W_{s+b}\gr^P_r H^s(U;\mathbb C)
                   \ h^at^sw^bp^r .
\]
Thus \(t\) records cohomological degree, \(w\) the excess of
weight over degree, and \(p\) the position in the flag. For
affine \(U\) the perverse exponent on \(H^s\) is \(\dim U-s\).
Mirror \(P=W\) exchanges the last two filtrations in the
precise numerical sense below.

Call \(X,Y\) \emph{reciprocal} if both admit positive log
Calabi--Yau compactifications with maximal boundary as in
Section~\ref{intro:mirror-setup} and each is the smooth affine
loop mirror of the other for the given volumes. The cohomological
mirror symmetry theorem (Theorem~\ref{intro:smooth}) gives the sum
of the mixed Hodge numbers in each degree of \(Y\). The full
mirror polynomial identity specifies how this sum is distributed
among Hodge and weight degrees.

\refstepcounter{maintheorem}\label{intro:pw}
\edef\mirrorletter{\themaintheorem}
\begin{mirrorresult}[The numerical mirror \(P=W\) identity]\label{intro:pw-basic}
Let \((M,D,\Omega)\) be a positive log Calabi--Yau pair of
dimension \(n\) with maximal boundary as in
Section~\ref{intro:mirror-setup}. Put \(X=M\setminus D\) and
let \(Y=\operatorname{Spec}LH^0_\Omega(X;\mathbb C)\) be its
affine loop mirror. If \(Y\) is smooth, then
\[
                 PW_Y(1,t,1,p)=t^n PW_X(t^{-2},t,p,1).
\]
The full identity
\[
        PW_{Y'}(h,t,w,p)=h^nt^n PW_X(h^{-1}t^{-2},t,p,w)
\]
holds in the following cases and in cases \textup{(iii)--(vi)}
of Theorem~\ref{intro:pw-further}.
\begin{enumerate}[(i)]
\item \(n=2\) and \(Y'\) is the minimal resolution of the
possibly singular mirror \(Y\).
\item \(n\le5\), \(Y'=Y\), and \(X,Y\) are reciprocal.
\end{enumerate}
\end{mirrorresult}

\emph{Previous work.}
Harder, Katzarkov and Przyjalkowski
\cite[Remark~1.4 and Theorem~2.4]{HKPCyc} explain the
Hodge--Tate prediction for the mirror of an affine variety
and establish the identity for smooth anticanonical complements
in Fano surfaces and threefolds with specified compactified
Landau--Ginzburg mirrors. Lee \cite[Example~2.15]{Lee}
computes the polynomial for algebraic tori. For hybrid
Landau--Ginzburg models he deduces mirror \(P=W\) from a
conjectural comparison of Hochschild homology diagrams
compatible with monodromy, under a Hodge--Tate hypothesis
\cite[Conjecture~5.13 and Corollary~5.14]{Lee}.

For surfaces, Lai and Zhou's description of the compactified
mirror family \cite[Theorem~1.8]{LZ} already gives the deformation
type of the resolved pair. Together with the residue sequence
and semismallness of the resolution, this gives a geometric
route to the surface polynomial. We compute it explicitly
from the resolved circle model, where the unit and the secondary
arc map account for the degree-two classes vanishing on the
exceptional curves (Corollary~\ref{cor:cyclic-surface-hkp}).

In higher dimensions Theorem~\ref{intro:pw-basic} proves new
cases of the numerical prediction of
\cite[Conjecture~1.2, equation~(2)]{HKPCyc}. For reciprocal
smooth loop mirrors we obtain the full identity through dimension
five. For smooth loop mirrors we prove the displayed specialization
in every dimension without reciprocity. These conclusions require
no assumption of homological mirror symmetry.

We can now read the mixed Hodge numbers of the mirror directly
from the map of Theorem~\ref{intro:weight-test} on \(X\).
Write \(h^{a,b}(H^k)=\dim_{\mathbb C}\gr_F^a\gr^W_{a+b}H^k_{\mathbb C}\).

\begin{corollary}[Mirror Hodge numbers from Floer theory]
\label{intro:floer-hodge}
With \(X,Y\) as in Theorem~\ref{intro:pw}, suppose \(Y\)
is smooth and the full identity holds for \(X,Y\). Take
\(\mathcal F_j^0=H^j(X;\mathbb Q)\) and
\(\mathcal F_j^p=\ker\rho_j^{(p)}\) for \(p\ge1\) in either
Floer model of Theorem~\ref{intro:weight-test}. For \(0\le k\le n\),
\(0\le 2d\le k\) and \(j=n-k+2d\), the mixed Hodge numbers of
\(H^k(Y)\) are given by
\[
 h^{k-d,k-d}\bigl(H^k(Y)\bigr)
       =\dim_{\mathbb Q}\bigl(\mathcal F_j^d/\mathcal F_j^{d+1}\bigr),
\]
with all other types zero.
\end{corollary}

In particular, for reciprocal pairs through dimension five,
\(s_N\) on \(X\) alone determines every mixed Hodge number of
\(Y\) (Corollary~\ref{cor:floer-hodge}).
More generally two such maps that are isomorphic give the same
mirror mixed Hodge numbers in equal dimensions whenever both
full identities hold. The rational extensions between the
weight pieces require further information.

In the surface case the exceptional curves enter both the
cohomology of the resolution and the computation for its
affinization map. For reciprocal pairs the reason for the
dimension bound is elementary. Arrange the unknown multiplicities
in an array indexed by the cohomological degrees \(j,k\) of
\(X,Y\). Applying \eqref{intro:column} in both directions gives
the column sums and the row sums. The top Hodge step fixes
the entries with \(j+k=n\). For \(n\le5\) one can then solve
successively for the remaining entries using a row or column
with a single unknown.

\subsection{Monodromy and Hodge structures of families of loop mirrors}
\label{intro:coefficient-families}

Dimension six is the first in which the row and column sums
leave an ambiguity for reciprocal mirrors. Add \(t\) in positions
\((4,4)\) and \((6,6)\) and subtract \(t\) in positions \((4,6)\)
and \((6,4)\). Every sum stays the same. To distinguish contributions within a
column we vary the coefficients of the mirror ring. Even
when the Hodge numbers stay constant, transport around a
closed path can act nontrivially on cohomology, and the Hodge
filtration can move. We will use both effects.

Retain the pair and the loop mirror \(Y\) of
Theorem~\ref{intro:pw}, allowing \(Y\) to be singular.
The family of loop mirrors of \cite[Sections~7--8]{ILMCyc}
records each numerical curve class \(\beta\) by a monomial
\(Q^\beta\) and has fibre \(Y\) at \(Q^\beta=1\). The comparison
of \cite[Theorem~E(ii)--(iii)]{ILMCyc} identifies this family
with the Gross--Siebert family over the numerical curve ring.
Thus the monodromy and Hodge filtrations we compute below
also describe the corresponding enumerative families.

A line bundle
\(L\) on \(M\) gives a one-parameter family of rings by setting
\(Q^\beta=z^{-L\cdot\beta}\) for \(z\in\mathbb C^*\). Their
spectra form a family \(p_L:\mathcal Y_L\to\mathbb C^*\)
with fibre \(Y\) at \(z=1\). Transporting cohomology once
around the origin gives an operator called monodromy.

When the total space is smooth the answer in one parameter is
particularly simple. Under the rational identification below,
the logarithm of monodromy is cup product by \(c=c_1(L|_X)\)
on the indicated weight quotients. In degree \(n\) there is
also a complex identification of the span of the moving top
line. In this identification, for \(z=e^{2\pi\mathrm i\tau}\),
the line is
\[
                  \bigl[1-\tau c+\tfrac12\tau^2c^2-\cdots\bigr].
\]
The series terminates by dimension. These periods describe
the variation of cohomology in a family. The quantum period
considered later is a generating series of curve counts.

For \(r\ge1\) choose any line bundles \(L_1,\ldots,L_r\) on
\(M\) and form the \emph{coefficient family}
\[
 p:\mathcal Y\longrightarrow T=(\mathbb C^*)^r,\qquad
 Q^\beta=\prod_i z_i^{-L_i\cdot\beta}.
\]
The geometric reason these parameters enter a calculation
with formal loops is that \(\mathcal Y\) is itself a loop
mirror. On \(X\) take the fibre product of the restrictions
of the \(L_i\) with their zero sections removed. The winding
construction of \cite[Theorem~8.1]{ILMCyc}, extended to arbitrary
line bundles in Section~\ref{subsec:moment-torus}, gives the
assertion. On this larger space we can rotate both the source
of the loop and the individual line bundle fibres.

For \(0\le k\le n\) group the terms in \eqref{intro:column}
with \(q=n-k\). Suppressing Tate twists, put
\[
 A_{X,d}^k=\gr^W_{2(n-k+d)}H^{n-k+2d}(X;\mathbb Q),\qquad
 A_X^k=\bigoplus_{d\ge0} A_{X,d}^k,\qquad
 C_i=c_1(L_i|_X)\smile- .
\]
Each \(C_i\) increases \(d\) by one. The spaces and operators
make sense even if the fibre at \(1\) is singular.

Gross and Siebert's smoothness question takes a different
form for families. One can ask about the distinguished
fibre, the general fibre or the total space. Pomerleano
\cite[Appendix~C, Corollary~C.3]{Pomerleano} exhibited a
threefold mirror family with no smooth fibre. Here a single
Hodge type on \(X\) can obstruct smoothness of the distinguished
fibre and of the total space for every choice of parameters.

\begin{corollary}[A Hodge obstruction to smoothness]
\label{intro:hodge-obstruction}
With \(X,Y\) as in Theorem~\ref{intro:pw}, if a weight
quotient of \(H^*(X;\mathbb Q)\) contains a Hodge type
\((a,b)\) with \(a\ne b\), then \(Y\) is singular and so is
the total space \(\mathcal Y\) for \emph{every} choice of
\(L_1,\ldots,L_r\). In dimension three,
\(H^3(M;\mathbb Q)\ne0\) suffices for this conclusion.
\end{corollary}

This gives a partial answer in every dimension to
\cite[Construction~1.21]{GS}. The obstruction concerns
the total space and the fibre at \(1\). It leaves open
whether the general fibre is smooth.
Theorem~\ref{intro:smooth} forces Hodge--Tate cohomology
on a variety with smooth loop mirror. Applying it to
the product of punctured line bundles and descending by the
Gysin sequence gives the obstruction for the whole family.
In dimension three, rationality of the boundary components
\cite[Proposition~2.11]{LutzTorelli} gives \(W_3H^3(X)=H^3(M)\).
For example, take a smooth cubic curve in a coordinate
plane of \(\mathbb P^3\), transverse to the other planes and
avoiding the vertices. Blow up this curve and take the four
strict transforms as boundary.
The cubic contributes its first cohomology, up to a Tate twist,
to \(H^3(M)\) (Corollary~\ref{cor:family-obstruction} and
Example~\ref{ex:cubic-blowup}).

For the next results we assume smoothness of the total space
and allow singular fibres. The family is affine, so even over
the locus of smooth fibres we must justify the use of parallel
transport.

\refstepcounter{maintheorem}\label{intro:family}
\begin{introresult}[Simultaneous monodromy]\label{intro:monodromy}
For \(X,Y\) as in Theorem~\ref{intro:pw}, let
\(p:\mathcal Y\to T\) be the coefficient family of
\(L_1,\ldots,L_r\) on \(M\) defined above. Suppose its total
space \(\mathcal Y\) is smooth. In every degree \(k\),
\(R^kp_*\mathbb Q\) and \(R^kp_!\mathbb Q\) are unipotent
local systems on all of \(T\) underlying variations of mixed
Hodge structure. Base change holds for \(R^kp_!\mathbb Q\)
at every fibre and for \(R^kp_*\mathbb Q\) at every smooth fibre.
For \(0\le k\le n\), the rational local system \(R^k p_*\mathbb Q\)
is isomorphic to the one with fibre \(A_X^k\) and positive
coordinate monodromies
\[
                             T_i=\exp(C_i).
\]
\end{introresult}

\emph{Previous work.}
For surfaces Gross, Hacking and Keel
\cite[Conjecture~0.20]{GHKfirst} predicted trivial monodromy
on the quotient of integral second homology by the torus
cycle. Gross and Siebert \cite[Section~5.1]{GSLogII} relate
monodromy in toric degenerations to cup product with the
radiance obstruction of the underlying affine geometry.

For varying pairs \((M,D)\), see \cite[Theorem~14.3]{LM}
for parallel transport on loop cohomology and
\cite[Theorem~1.3 and Corollary~7.4]{DR} for the variation of
mixed Hodge structure. Here the pair is fixed and the mirror
coefficients vary. By \cite[Corollary~7.22]{ILMCyc} a fibre
is isomorphic to \(Y\) whenever \(Q^\beta\) depends only on
the numbers \(D_i\cdot\beta\). These fibrewise isomorphisms
alone do not determine monodromy.

When the total space is smooth, Theorem~\ref{intro:monodromy}
identifies the logarithms of
\emph{all} coordinate monodromies with cup products by the
corresponding Chern classes on the weight quotients of \(X\).
A single rational change of basis works for all parameters
in each degree. The description of the direct image holds
even in the presence of singular fibres.

Moreover \(H^*(\mathcal Y,p^*\mathcal L_\chi)=0\) for every
nontrivial rank-one complex character \(\chi\) of \(\pi_1(T)\),
where \(\mathcal L_\chi\) is its local system.
The compactly supported statement restricts the singularities
of every fibre. An isolated singular point would contribute
nonzero vanishing cohomology on a general one-parameter
smoothing. Local constancy rules this out
(Corollary~\ref{cor:no-isolated-fibres}). In particular, every
fibre with finite singular locus is smooth.

Over a base of dimension greater than one the cohomology
local systems can leave extensions between degrees undetermined.
We recover these extensions from the closed boundary
intersections \(D_I=\bigcap_{j\in I}D_j\), with \(D_\varnothing=M\).

\begin{introresult}[The direct image]\label{intro:direct}
Under the assumptions of Theorem~\ref{intro:monodromy},
\(Rp_*\mathbb Q_{\mathcal Y}\) is represented in the rational
constructible derived category on \(T\) by a complex of local
systems with fibre
\[
                  \bigoplus_{|I|=n-k}H^*(D_I;\mathbb Q)
                   \quad\text{in degree }k,\qquad 0\le k\le n,
\]
and alternating Gysin differential for the inclusions that
omit one index. On the summand for \(I\), monodromy in the
positive \(i\)-th coordinate direction is
\(\exp(c_1(L_i|_{D_I})\smile-)\).
\end{introresult}

\emph{Previous work.}
Deligne's calculation of the weights on \(X\)
\cite[Section~3.2]{DeligneCyc} already uses these boundary intersections
and Gysin maps. Morgan \cite[Corollary~9.7]{Morgan} recovers
the complex homotopy type of \(X\) from the cohomology of
these strata with products and Gysin maps. Cirici and Horel
\cite[Theorem~8.11]{CH} prove functorial \(E_1\)-formality
over \(\mathbb Q\) for Sullivan forms.

Here \emph{all} cohomology groups of each \(D_I\) occur
together in a single degree, with the indicated monodromies.
The result determines the full rational derived
direct image of the mirror family, including its extensions.
For instance, pull this complex back by a homomorphism of
tori with winding vectors \(\ell_a\in\mathbb Z^r\). Its derived
global sections are given by the Koszul complex for cup
products by \(\sum_i\ell_{ai}c_1(L_i)\) on the displayed
Gysin complex (Theorem~\ref{thm:moment-derived}). At a singular
value we keep the distinction between the stalk of
\(Rp_*\mathbb Q_{\mathcal Y}\) and the cohomology of the fibre.

Even a full description of the rational direct image leaves
the variation of the Hodge filtration to be determined.
Write \(V^k=(R^kp_*\mathbb Q)_1\) for the stalk, using this
convention also at a singular fibre, and \(N_i=\log T_i\).
On the universal cover \(z_i=e^{2\pi\mathrm i\tau_i}\), use
parallel transport from \(\tau=0\) to express the moving
filtration \(F(\tau)\) on the fixed vector space
\(V^k_{\mathbb C}\). We call these flags \emph{marked}
to specify that we compare them in this fixed space.

\begin{introresult}[Hodge filtration and periods]\label{intro:periods}
Under the assumptions of Theorem~\ref{intro:monodromy},
for \(0\le k\le n\) the filtration in this frame satisfies
\[
                F(\tau)=\exp\Big(-\sum_i\tau_iN_i\Big)F(0).
\]
Each \(N_i\) has Hodge bidegree \((-1,-1)\), and the top step
\(F^k V^k_{\mathbb C}\) maps isomorphically to
\(\gr^W_{2k}V^k_{\mathbb C}\). There is an identification of
\(A_{X,0}^k\otimes\mathbb C\) with \(F^k V^k_{\mathbb C}\)
that extends to an isomorphism of graded polynomial modules
\[
 \mathbb C[C_1,\ldots,C_r](A_{X,0}^k\otimes\mathbb C)
       \simeq \mathbb C[N_1,\ldots,N_r]F^k V^k_{\mathbb C}
\]
taking \(C_i\) to \(N_i\). Both generating spaces have degree
zero. Degree \(d\) on the right lies in the Deligne subspace
of type \((k-d,k-d)\).

In degree \(n\) the span of the moving top line identifies
with the complex subalgebra of \(H^{2*}(X;\mathbb C)\)
generated by \(c_i=c_1(L_i|_X)\). Its period map is
\[
                 \tau\longmapsto
                  \left[\exp\left(-\sum_i\tau_i c_i\right)\right].
\]
If some \(c_i\ne0\), continuum many isomorphism classes of
rational mixed Hodge structures occur on \(H^n\) of smooth
fibres. Each occurs on a Zariski dense set of parameters.
\end{introresult}

\emph{Previous work.}
The exponential law and the bidegrees of the \(N_i\) follow
from Hain and Zucker's theory of unipotent variations
\cite[Theorem~1.6]{HainZucker}, \cite[(4.11)]{HainZuckerGuide}.
For the explicit description on a torus see Elduque, Herrad\'on
Cueto, Maxim and Wang \cite[Remark~2.2 and Theorem~2.3]{EHMW}.

For anticanonical pairs on rational surfaces, Friedman
\cite[Proposition~3.12]{Friedman} uses Carlson's extension theory
\cite{CarlsonSurface} to describe the mixed Hodge structure
of the complement in degree two by the period homomorphism.
Looijenga \cite{Looijenga} computed the differential of the
period map for deformations of the pair. See
\cite[Theorems~3.14, 3.16 and Corollary~3.15]{Friedman} for the
cup product formula and the local isomorphism.

For surface mirrors, Gross, Hacking and Keel
\cite[Conjecture~0.20]{GHKfirst} also predicted that
exponentiating normalized periods recovers the corresponding
characters of the base torus. Ruddat and Siebert
\cite[Theorem~1.7]{RS} compute period integrals on cycles
constructed from tropical data. Using their formulas, Lai
and Zhou \cite[Lemma~2.14 and Propositions~6.16, 6.21]{LZ}
recover torus characters in this way for exceptional classes
and prove that the marked period map of the compactified
surface mirror family is an isomorphism. They also identify
the period point after forgetting the boundary marking.
It is the restriction of the base character to the sublattice
\(D^\perp\subset\operatorname{Pic}(M)\) of classes orthogonal
to every boundary component
\cite[Proposition~6.21]{LZ}. Gross, Hacking and Keel
\cite[Lemma~2.5 and Proposition~2.6]{GHKModuli} describe
this restriction as the quotient by changes of the
boundary marking.

Here the arc map on the product of punctured line bundles
identifies the generators of the moving part in every degree
and \emph{all} their relations. Consequently the motion of a
single line in middle degree detects the variation of every
marked flag (Corollary~\ref{cor:vmhs-line}). The initial
filtration \(F(0)\) remains an input, and the integral
normalization of periods in \cite[Conjecture~0.20]{GHKfirst}
is a separate issue.

Let \(T_0\subset T\) be the connected subtorus whose rational
cocharacter space is the kernel of
\((a_i)\mapsto\sum_i a_i c_i\), and put \(\pi:T\to T/T_0\).
Two marked top lines agree modulo deck transformations exactly
when the two parameters have the same image under \(\pi\).
The same test decides equality of all the marked flags together.

There is also a rational constraint. Consider the locus where
the top line is rational, the locus where the middle mixed
Hodge structure splits by weight over \(\mathbb Q\), and the
locus where all degrees split simultaneously. Each is empty or
a single translate of \(\pi^{-1}((T/T_0)_{\rm tors})\). The
three loci are nested, so any two nonempty ones coincide.
This comparison concerns marked Hodge structures. No
Torelli statement for the underlying varieties is implied.

We can now locate the first variation of the top line in
the equivariant Floer calculation of Section~\ref{intro:weights}.
Suppose that the fibre \(Y\) at \(1\) is also smooth. The
classes \(c_i\) come from \(H^2(M)\), hence have weight two
when nonzero. By Theorem~\ref{intro:weight-test}
they all vanish under continuation to \(SH^2_\Omega(X)\). The coefficient
of \(u\) distinguishes precisely the directions in which the
top period varies.

\begin{corollary}[Infinitesimal mirror periods]
\label{intro:infinitesimal-periods}
Under the assumptions of Theorem~\ref{intro:periods}, suppose
also that the fibre \(Y\) at \(1\) is smooth. Let
\(\mathrm{Per}_{\rm top}\) be the period map of the top line in
the coordinates \(\tau_i\). For either Floer model of
Theorem~\ref{intro:weight-test}, with complex coefficients,
\[
 \ker\!\bigl((d\mathrm{Per}_{\rm top})_0\bigr)
    =\left\{(a_i)\in\mathbb C^r\,\middle|\,
       \rho_2^{(2)}\Big(\sum_i a_i c_i\Big)=0\right\}.
\]
Thus the rank of the differential is the dimension of the
span of the classes \(\rho_2^{(2)}(c_i)\).
\end{corollary}

The restricted Chern classes already give the kernel of the
derivative. The Floer calculation locates their first nonzero
images, in \(SH^0_\Omega/\Delta_{\rm F}SH^1_\Omega\) at order
\(u\) (Corollary~\ref{cor:period-directions}). More generally,
given the cup products on \(X\), put \(x=P(c_1,\ldots,c_r)\)
for a homogeneous polynomial \(P\) of degree \(d\ge1\). Then
\[
 \rho_{2d}^{(d)}(x)=0,\qquad
 \rho_{2d}^{(d+1)}(x)=0\ \Longleftrightarrow\
 x=0\ \Longleftrightarrow\ P(N_1,\ldots,N_r)F^n(0)=0 .
\]
Thus the next coefficient tests every homogeneous relation
among the derivatives of the exponential lift of the top line
(Corollary~\ref{cor:period-relations}).

\subsection{Further cases of mirror \texorpdfstring{\(P=W\)}{P=W}}
\label{intro:more-pw}

We return to the ambiguity in the Hodge numbers. For reciprocal
pairs in dimension six it suffices to know one more column,
the one for \(k=6\).
Theorem~\ref{intro:periods} tells us how to determine a column
from its first entry whenever cup products with the classes
\(c_i\) generate it. Even without generation, the dimensions
of kernels of powers of monodromy can bound sums of entries.
For reciprocal pairs the row sums give additional constraints.

\begin{mirrorresult}[Further cases of the mirror polynomial identity]
\label{intro:pw-further}
Let \(X,Y\) be as in Theorem~\ref{intro:pw-basic}. Use the coefficient
families and operators \(C_i\) of
Section~\ref{intro:coefficient-families}, with
\(c_i=c_1(L_i|_X)\). The full polynomial identity holds
in each of the following cases.
\begin{enumerate}[(i),start=3]
\item \(Y'\) is any smooth fibre of a coefficient family with
smooth total space for which each \(A_X^k\) is generated by
\(A_{X,0}^k\) under the operators \(C_i\) together.
\item In any dimension, \(Y'=Y\), the pair \(X,Y\) is reciprocal,
and for each \(0\le k\le n\) there is a line bundle \(L\) on
\(M\), possibly depending on \(k\), such that all fibres of
\(p_L\) are smooth and the maps
\[
 c_1(L|_X)\smile-: A_{X,d}^k\longrightarrow A_{X,d+1}^k
              \qquad (d\ge0,\ 2d+2\le k)
\]
are surjective.
\item \(n=6\), \(Y'=Y\), and \(X,Y\) are reciprocal. On
\emph{one} side, say \(X\), there are line bundles whose
coefficient family has smooth total space and whose restricted
Chern classes generate
\(\bigoplus_d W_{2d}H^{2d}(X;\mathbb Q)\) as an algebra.
\item \(n=3\) and \(Y'\) is any smooth fibre of a coefficient
family with smooth total space for which \(c_i\) span
\(W_2H^2(X;\mathbb Q)\). In particular it suffices that the \(L_i\) generate
\(\operatorname{Pic}(M)\otimes\mathbb Q\) and the total
space be smooth.
\end{enumerate}
\end{mirrorresult}

\emph{Further cases of the conjectural identity.}
Cases \textup{(iii)} and \textup{(vi)} prove the full
numerical prediction of \cite[Conjecture~1.2]{HKPCyc} for
\emph{every} smooth fibre of the given family. They require
no construction of \(X\) as a mirror of that fibre. In \textup{(iii)} the comparison from \(X\)
determines every column (Corollary~\ref{cor:vmhs}).
In dimension three only the middle column needs a generation
assumption. In lower degrees the top Hodge step and the total
dimension leave at most one multiplicity to find
(Corollary~\ref{cor:pw-threefold}).

In \textup{(iv)} we can choose a different bundle for each
column. Even without surjectivity, the kernel dimensions of
powers of the cup products give inequalities on sums of
entries. If the resulting finite system has only one
nonnegative integral solution, the identity follows
(Corollary~\ref{cor:moment}).

For \textup{(v)}, join a row to a column by an edge for each
unknown entry. A generated column is determined by
Theorem~\ref{intro:periods}, as is a generated row using the
other mirror. Delete these vertices. If the remaining graph
has no cycles, removing a vertex with a single edge determines
one entry at a time. In dimension six, knowing just the last
column breaks the only possible cycle
(Corollary~\ref{cor:moment-six}).

\subsection{Individual curve counts from equivariant operations}
\label{intro:curve-counts}

Seidel \cite[Remark~8.3]{SeidelBiased} proposed two ways in
which equivariant symplectic cohomology of a smooth divisor
complement might detect the number of lines through a general
point, one using a differential and the other a bracket.
In the Fano case of
our theorem, consider a numerical curve class \(\beta\) of
anticanonical degree two. We will read
\[
                    2\left\langle[\mathrm{pt}]\right\rangle_{0,1,\beta}
\]
as one coordinate of an equivariant class. Here the invariant
counts rational curves in class \(\beta\) through a general
point, in the sense of Gromov--Witten theory.
Theorem~\ref{intro:enumerative} realizes this enumerative aim
class by class for our pairs, using the negative theory on
an auxiliary space. Seidel's proposed formulas for the specific
maps (8.12) and (8.13) remain separate questions. For the grading
of his bracket see the second erratum in \cite{SeidelBiased}.

Theorem~\ref{intro:floer-applications}\textup{(i)} recovers the
mirror ring at \(Q^\beta=1\), where contributions from different
curve classes have been added together. Here we separate them.
In the example above, the count occurs in the coefficient of
the unit in a product of theta functions. Among the operations of
Theorem~\ref{intro:operations}, \(g_2(\omega,-)\) with the
volume class acts by differentiation on functions on the
mirror and hence loses precisely that coefficient.
In Theorem~\ref{intro:reconstruction} we recovered all the
constants together by associativity. To extract an individual count directly,
we use the same punctured line bundles that gave the monodromies
in Theorem~\ref{intro:monodromy}. A constant contributed by
a curve now acquires a winding recording its numerical class.

Let \(X=M\setminus D\) for a positive log Calabi--Yau pair of
dimension \(n>0\) with maximal boundary and volume form
\(\Omega\), as in Theorem~\ref{intro:reconstruction}.
Choose line bundles \(L_1,\ldots,L_r\) on \(M\) whose classes
form a basis of \(N^1(M)_{\mathbb Q}\), the space of divisors
modulo numerical equivalence with rational coefficients. Put
\[
        V=L_1^\times|_X\times_X\cdots\times_X L_r^\times|_X,
        \qquad \ell(\beta)=(L_i\cdot\beta)_i ,
\]
where \(L_i^\times\) denotes removal of the zero section.
A contact label on \(V\) consists of a base contact \(p\),
including its stratum component, and a vector \(a\in\mathbb Z^r\)
of fibre windings. In a product with zero input windings the
contribution of class \(\beta\) has output winding
\(-\ell(\beta)\) by \cite[Theorem~8.1]{ILMCyc}. This vector
determines \(\beta\) and is nonzero for a nonzero numerical
class. Thus differentiation on the larger mirror sees the
desired coefficient.

Use complex coefficients and the volume form
\(\Omega_V=\Omega\wedge\bigwedge_i d\log w_i\) in local fibre
coordinates \(w_i\). In negative cyclic loop cohomology write
\[
 x_{p,a}\in LH^{0,-}_{S^1,\Omega_V}(V),\qquad
 \omega_V\in LH^{n+r,-}_{S^1,\Omega_V}(V)
\]
for the unique degree-zero lift of the corresponding theta
function and the arc lift of the volume class, respectively.
By Theorem~\ref{intro:reconstruction} the classes
\[
 b_{p,a}=g_2(\omega_V,x_{p,a})\in LH^{n+r-1,-}_{S^1,\Omega_V}(V),
                    \qquad (p,a)\ne(0,0),
\]
are linearly independent. We write \([b_{p,a}]\) for the
corresponding coordinate on their span.

For two prescribed contacts we count rational curves with
those contacts passing through a general point of \(X\).
For \(d\ge2\) contacts the count includes \(\psi_{\rm out}^{d-2}\),
where \(\psi_{\rm out}\) is the first Chern class of the
cotangent line at the marked point mapping to the general
point. Such insertions are called \emph{descendants}.
The counts are defined by integration against virtual classes,
summing over curve classes with the given numerical class.

When \(M\) is Fano, its \emph{quantum period} collects
one-point descendants of rational curves in \(M\). Here we
use stable maps to \(M\) with no prescribed boundary contacts.
Writing \(m_\beta=-K_M\cdot\beta\) for the anticanonical degree
of an effective numerical curve class, we set
\[
 \Pi_M(T)=1+\sum_{m_\beta\ge2}
   \left\langle\psi^{m_\beta-2}[\mathrm{pt}]\right\rangle_{0,1,\beta}
   T^{m_\beta}.
\]
Multiplying each coefficient of \(T^m\) by \(m!\) gives
the \emph{regularized quantum period}. Several classes can have
the same degree. The winding on \(V\) lets us read off
each of their contributions separately.

\begin{maintheorem}[Gravity and descendants]\label{intro:enumerative}
Let \((M,D,\Omega)\) satisfy the assumptions of
Theorem~\ref{intro:reconstruction}, and take \(V\) and the
marked classes above over \(\mathbb C\). For a nonzero effective numerical
class \(\beta\) and \(d\ge2\) ordered nonzero contacts \(p_i\),
the genus-zero logarithmic point descendant with output of
contact zero is
\[
 L_\beta(p_1,\ldots,p_d)=
 [b_{0,-\ell(\beta)}]\,g_{d+1}(\omega_V,x_{p_1,0},\ldots,x_{p_d,0}).
\]
For \(d=2\) the coefficient at \(b_{s,-\ell(\beta)}\) is the
class-\(\beta\) Gross--Siebert structure constant with output
\(s\). This assertion also holds for \(\beta=0\) when \(s\ne0\).

If \(M\) is Fano, put \(\mathcal W=\sum_i x_{e_i,0}\), where
\(e_i\) denotes simple contact with \(D_i\). For
\(m=-K_M\cdot\beta\ge2\), the class-\(\beta\) coefficient of
the regularized quantum period is
\[
 m!\left\langle\psi^{m-2}[\mathrm{pt}]\right\rangle_{0,1,\beta}
    =[b_{0,-\ell(\beta)}]\,
       g_{m+1}(\omega_V,\underbrace{\mathcal W,\ldots,\mathcal W}_{m}).
\]
Here the descendant on the left uses stable maps to \(M\).

The formulas hold in negative cyclic loop cohomology and
negative equivariant symplectic cohomology of \(V\), including
when the mirror is singular. With the marked linear external
product maps, the binary bracket on \(V\times\mathbb C^*\)
alone suffices.
\end{maintheorem}

\emph{Previous work.}
The unit coefficient identity grew out of the Frobenius
structure conjecture of Gross, Hacking and Keel
\cite[Conjecture~0.8]{GHKfirst}. Gross and Siebert
\cite[Conjecture~9.2 and Theorem~9.4]{GS} formulated it for
their enumerative mirror and proved it for two and three inputs.
Mandel \cite[Theorem~1.5]{MandelCluster} treated cluster pairs.
Keel and Yu \cite[Theorem~1.2]{KY} used rational curve counts
for affine log Calabi--Yau varieties containing an open torus.
Johnston \cite[Theorem~1.3]{JohnstonRoot} proved the descendant
identity for arbitrary products. For Fano pairs, Mandel
\cite{MandelPeriod} deduced period formulas from the Frobenius
structure conjecture and Johnston \cite[Theorem~1.1]{Johnston}
proved the period identity for the Gross--Siebert mirror
used here.

In loop cohomology the unit coefficient is the \emph{sum}
of the logarithmic point descendants over curve classes,
even for singular mirrors \cite[Theorem~1.9(i)]{LM}.
Theorems~D, E and~8.1 of \cite{ILMCyc} compare the products
by numerical class and separate classes by winding.
On \(SH^0_\Omega(X)\), \cite[Corollary~1.4]{LF} gives the
summed formula and recovers the regularized quantum
period in the Fano case.

Seidel \cite[Remark~8.3]{SeidelBiased} proposed detecting
the number of lines through a point using equivariant
symplectic cohomology.
Tonkonog \cite{Tonkonog} related constant terms of powers
of disk potentials of monotone
Lagrangian tori to descendants. More generally, under his
hypotheses on a monotone Liouville subdomain, he obtained
scalar descendants by evaluating an operation on repeated
Borman--Sheridan classes in positive equivariant symplectic
cohomology \cite[Theorem~1.4, restated as Theorem~5.1]{Tonkonog}.
In the proof of \cite[Lemma~6.5]{Tonkonog} he refines the
identity by curve class for products of projective spaces,
using the relative classes of disks with boundary on a torus.

Theorem~\ref{intro:enumerative} gives an equivariant
refinement of the Frobenius formula. A single \emph{vector}
in negative cyclic loop cohomology
records the individual curve counts for the given inputs.
For two contacts its coordinates also give every nonconstant
output of the Gross--Siebert product by numerical class. The
whole vector is killed by \(u\) and disappears in periodic loop
cohomology. On the Floer side we obtain it from the Gysin maps
and the pair-of-pants product, with the theta labels supplied
by Theorem~\ref{intro:filtered}.

The extra factor \(\mathbb C^*\) serves a different purpose
from the punctured bundles. The latter separate curve classes.
The extra winding allows a single binary bracket to multiply
functions, retaining even the constant term. On \(\mathbb C^*\)
let \(\eta\) be the degree-one arc class of period one and
\(z\) the winding-one function, so that \(\Delta(\eta z)=z\)
by Example~\ref{intro:tori}. Denote lifts to negative cyclic
loop cohomology by hats, using the arc lift for \(\eta\).
For \(f,g\in LH^0_{\Omega_V}(V)\) put
\[
 J(f)=\widehat f\boxtimes\widehat\eta,\qquad
 K(g)=\widehat g\boxtimes\widehat z .
\]
In the symmetric convention we have
\[
                        g_2(J(f),K(g))=K(fg).
\]
Indeed both sides reduce to \(fg\boxtimes z\), and reduction
is injective in degree zero (Corollary~\ref{cor:binary-curve}).
To determine a whole quantum period, we can even fix the
left input.

\begin{corollary}[The numerical period and higher genera from one binary operation]
\label{intro:binary-period}
Under the hypotheses of Theorem~\ref{intro:enumerative} with
\(M\) Fano, choose the \(L_i\) to give a basis of the free
divisor lattice. Retain \(n,r\), the coordinates of \(-K_M\)
in this basis and \(b=\dim H^{\rm even}(M;\mathbb C)\).
Let \(W_0\) be the reduction of \(\mathcal W\). Starting with
\(v_0=K(1)\), take
\[
 v_{m+1}=g_2(J(W_0),v_m),\qquad 0\le m<b(2b-1-n).
\]
In either theory the resulting vectors, with their theta and
winding coordinates in \(\operatorname{im}K\), determine the
entire quantum period by numerical curve class, with no
smoothness or spectral assumption on the mirror.

Suppose further that some maximal anticanonical boundary
\(D'\) on \(M\), possibly different from \(D\), is admissible.
The same vectors determine the Poincar\'e pairing, all stable
Gromov--Witten classes in cohomology and all numerical
descendants in every genus, by numerical curve class.
\end{corollary}

Here admissibility means that the loop mirror of
\(M\setminus D'\) is smooth and that for some choice of
nonzero weights the weighted sum of its simple theta functions
has a reduced critical scheme whose points these functions
separate \cite[\S1.1]{EMS}. Only the existence of \(D'\) is
needed for the higher genera.

The scalar bound comes from \cite[Theorems~D(i) and~5.1]{EMS}.
Our binary operation supplies all the required coefficients.
Indeed \(v_m=K(W_0^m)\). Its coordinate at zero base contact
and winding \(-\ell(\beta)\), divided by \(m!\), gives the
one-point descendant in class \(\beta\) of anticanonical degree
\(m\ge2\) (Corollary~\ref{cor:binary-finite}). Given the existence
of \(D'\), the argument in the proof of \cite[Corollary~21.9]{EMS}
recovers the theory in every genus from this numerical period.
If the classes of the components of \(D'\) are specified, we
also obtain the integral period data of its mirror
(Corollary~\ref{cor:binary-closed}).

In one case we can dispense with the punctured line bundles
entirely. Suppose the loop mirror of \(X\) is smooth and the
sum of its simple theta functions has nondegenerate critical
points with pairwise distinct critical values. On
\(X\times\mathbb C^*\) just the coefficient of \(K(1)\) in
each iterate suffices for the all-genus conclusion
(Corollary~\ref{cor:binary-diagonal}, using
\cite[Corollary~21.8]{EMS}).

We illustrate the separation by winding on the degree-five
del Pezzo surface. For its
pentagon boundary, let \(F,F'\) be the classes of the two
pencils in Section~\ref{sec:gravity-enumerative}.
For \(j,k\ge0\) and \(s=j+k>0\), writing repetitions of
contacts as powers, we obtain
\[
 L_{jF+kF'}(e_1^s,e_3^j,e_4^k)=\binom{s}{j},\qquad
 \left\langle\psi^{2s-2}[\mathrm{pt}]\right\rangle_{0,1,jF+kF'}
                    =\frac{1}{(j!)^2(k!)^2}.
\]
The second formula specializes \cite[Corollary~10.1]{EMS}
to intersection numbers \((s,0,j,k,0)\). The first gives
the ordered logarithmic coefficient directly from gravity.
For \(j=k=1\) this coefficient is two.
Summing over the twelve orderings gives the regularized
coefficient \(24\), and division by \(4!\) gives the
one-point descendant \(1\).

\subsection{Finite reconstruction of quantum periods and Gromov--Witten theory}

We now work on \(X\) itself. The same pentagon illustrates
how little contact information can suffice. The general
bound for recovering the weighted quantum period is \(77\)
in this example. The incidence of the boundary lowers the
bound to two. In fact ten values of the ternary bracket
using only simple contacts, the unit and the volume class
determine Gromov--Witten theory in every genus.

To see how the quantum period arises from multiplication,
return to \(X=\mathbb C^*\), the complement of \(0,\infty\)
in \(M=\mathbb P^1\).
The simple contacts give \(x,x^{-1}\). There are
\(\binom{2d}{d}\) ways to obtain winding zero in a word of
length \(2d\), and none in odd length. The moment formula
of \cite[Theorem~2.1]{EMS} gives
\[
 [x^0](x+x^{-1})^{2d}=\binom{2d}{d},\qquad
 \Pi_{\mathbb P^1}(T)=
 \sum_{d\ge0}\frac{\binom{2d}{d}}{(2d)!}\,T^{2d}
 =\sum_{d\ge0}\frac{T^{2d}}{(d!)^2}.
\]
Here the same winding that described rotation at the start
of the paper selects a coefficient counting curves.

Let \(M\) be a smooth connected projective Fano \(n\)-fold,
\(n>0\), and \(D=\sum_iD_i\) a reduced simple normal crossings
anticanonical divisor with a zero-dimensional stratum.
Set \(X=M\setminus D\), choose a volume form with
\(\operatorname{div}_M\Omega=-D\) and use complex coefficients.
As in Section~\ref{intro:curve-counts}, put
\(m_\beta=-K_M\cdot\beta\). Recording the intersection of
each curve class with each component of \(D\) gives the
\emph{weighted quantum period}
\[
 \Pi(T,\lambda)=1+\sum_{m_\beta\ge2}
 \left\langle\psi^{m_\beta-2}[\mathrm{pt}]\right\rangle_{0,1,\beta}
 T^{m_\beta}\prod_i\lambda_i^{D_i\cdot\beta}.
\]
Setting all \(\lambda_i=1\) gives the quantum period \(\Pi_M(T)\).
Classes with the same boundary intersections contribute to
the same monomial. Theorem~\ref{intro:enumerative} separates
such classes on the larger space \(V\).

In \(LH^{0,-}_{S^1,\Omega}(X)\) let \(\theta_i\) be the lifts
of the simple contacts and let \(\epsilon\) extract the unit
coefficient in the lifted theta basis. Transport multiplication
from \(LH^0_\Omega(X)=\mathcal O(Y)\) by reduction and write
\(W_\lambda=\sum_i\lambda_i\theta_i\). The \(m\)-th
\emph{moment} is \(\epsilon(W_\lambda^m)\), a polynomial in
independent boundary weights. Dividing it by \(m!\) gives
the coefficient of \(T^m\) in the weighted period.

To reduce the contact bounds we retain the vectors before
applying \(\epsilon\). A linear relation among products of
simple contacts gives an equation of \(Y\) directly. We
recover these products from the following linear data.

Use polarization \(D\), so contact is the sum of the orders
along its components. Let \(F_s\subset LH^{0,-}_{S^1,\Omega}(X)\)
be the subspace of contact at most \(s\). For \(N\ge1\) retain
the filtered vector space through \(F_N\), with
\(1,\epsilon|_{F_N},\theta_i\). For the volume class
\(\omega\) of Theorem~\ref{intro:reconstruction} also retain
the maps from \(F_N\) to \(LH^{n-1,-}_{S^1,\Omega}(X)\) given by
\[
  \mathcal D(a)=g_3(\omega,1,a)=g_2(\omega,a),\qquad
  T_i(a)=g_3(\omega,\theta_i,a)\quad\text{for each }i.
\]
The bound \(N\) applies to the contact of the variable input
\(a\). We keep the images in a common target, which can be
replaced by their linear span. These are the \emph{marked data}
at level \(N\).

\begin{maintheorem}[Finite determination from bounded contact]\label{intro:finite-gravity}
For a smooth connected projective Fano \(n\)-fold \(M\),
\(n>0\), with reduced simple normal crossings anticanonical
boundary \(D\) having a zero-dimensional stratum, use
\(X,\Omega\), polarization \(D\) and complex coefficients as
above. Take the marked data in negative cyclic loop cohomology
or in the contact-filtered Floer model of
Theorem~\ref{intro:filtered}. In either case it suffices to
compose all the displayed maps with reduction at \(u=0\).

\begin{enumerate}[(i)]
\item Given \(n\) and \(b=\dim H^{\rm even}(M;\mathbb C)\), take
\(N=b(2b-1-n)\). These data determine the entire weighted
quantum period \(\Pi(T,\lambda)\).
\item Suppose every nonempty intersection of components of \(D\)
is connected. Then \(N=n+1\) suffices to determine the entire
filtered coordinate ring of the loop mirror, its unit
coefficient functional and
\(\Pi(T,\lambda)\). More precisely one can take \(N=h\) for
any positive integer \(h\) bounding the sizes of minimal sets
of components with empty intersection.
\item In \textup{(i)} suppose also that \(Y\) is smooth and
that for some choice of weights with every \(\lambda_i\ne0\)
the critical scheme of \(W_\lambda\) is finite and reduced,
with its points separated by their tuples of theta values.
The same data determine the graded rational cohomology of \(M\)
with its unit, the classes \([D_i]\), the cup product, the
Poincar\'e pairing and the small quantum product up to unique
marked graded isomorphism. They determine all stable
Gromov--Witten classes in cohomology and all numerical
descendants in every genus, by numerical curve class.
In particular the anticanonical volume is determined. On
compatible logarithmic sheets at the trivial curve character
the data also determine the integral lattice of initial
classes of oscillatory integrals, its signed pairing and its
map to absolute period germs at infinity as in
\cite[Theorem~E(ii)]{EMS}.

In \textup{(ii)} smoothness of \(Y\) suffices for all these
conclusions with the smaller bound stated there. With the
bound of \textup{(i)}, smoothness also suffices for every
surface pair and whenever \(D\) has exactly \(n\ge2\)
components and every nonempty proper subset of them has
connected intersection.
\end{enumerate}
\end{maintheorem}

\emph{Previous work.}
Kontsevich and Manin \cite[Section~3]{KM} reconstruct genus
zero under divisor generation. For Fano threefolds of Picard
rank one and index one, Przyjalkowski
\cite[Proposition~6.2.2]{Przy} gives a birational recovery of
counting-matrix parameters from five coefficients. Givental
\cite[Conjecture~1]{Givental} proposed higher-genus formulas
for semisimple theories. Teleman's classification
\cite{Teleman} gives reconstruction of the homogeneous
semisimple theory from genus zero. Our direct inputs are
\cite[Theorems~D and~E]{EMS}, which bound the number of scalar
moments needed to determine the rest and, under further
hypotheses, recover Gromov--Witten theory from them.
In particular, with connected intersections,
\cite[Theorem~8.4]{EMS} obtains equations of the mirror from
weighted moments through order \(b(b+n+1)/2\).

On the symplectic side, \cite[Corollary~1.1]{EMS} already
recovers Gromov--Witten theory in every genus for an admissible
boundary from finitely many weighted unit coefficients of
products in \(SH^0_\Omega(X)\). One can use the simple contact
classes or the primitive caps of logarithmic PSS theory, with
the same marked trace. Here we recover the requisite
multiplication and its unit coefficients from values of the
ternary bracket on inputs of bounded contact.

Pomerleano \cite[Theorem~1.2]{Pomerleano} identifies the
associated graded of \(SH^0\) with the face algebra. Its
relations record which sets of boundary components fail to
meet. We use the corresponding face product for loop cohomology
\cite[Theorems~1.5--1.6]{LM} to bound the contact needed to
recover \emph{all lower terms} of the relations.
With connected intersections, Theorem~\ref{intro:finite-gravity}
recovers the entire filtered ring and extends \(\epsilon\) to
all contacts, even for a singular mirror. The common contact
bound \(h\) is independent of the Betti numbers. The inputs are
marked vectors, which carry more information than scalar moments.
Reduction of the outputs modulo \(u\) suffices. The higher
genera follow by reconstruction from the resulting moments
(Corollary~\ref{cor:finite-gravity}). The contact bounds impose
no cutoff on Hamiltonian slopes.

The common target lets us restore the missing constants
within the same contact bound. For \(v\in F_{N-1}\),
Theorem~\ref{intro:reconstruction} determines
\(m_i(v)=\theta_i v-\epsilon(\theta_i v)1\) in \(F_N\) from
\(\mathcal D(m_i(v))=T_i(v)\) and \(\epsilon(m_i(v))=0\).
Commutativity gives
\[
 T_i(m_j(v))-T_j(m_i(v))
    =\epsilon(\theta_i v)\mathcal D(\theta_j)
      -\epsilon(\theta_j v)\mathcal D(\theta_i).
\]
For \(i\ne j\) the two vectors on the right are independent.
Reading off the two scalars gives the missing coefficients
and hence the first \(N\) moments by finite linear algebra
(Proposition~\ref{prop:bounded-multiplication}).

With connected intersections, the highest-degree relations are
generated by the squarefree monomials for the minimal empty
intersections. Each has at most \(n+1\) factors, since after
removing one component the others meet. The vectors determine
the lower terms in these relations and hence a filtered
presentation. To recover \(\epsilon(f)\), the chamber formula
of \cite[Theorem~2.1 and \S2.2]{EMS} integrates \(f\) against
a volume form on a torus in the smooth locus. The filtration
determines a degeneration from which we recover the torus.
Dividing by the integral for \(1\) removes the scale of the form.

For smooth \(Y\), the Jacobian ring of the weighted potential
computes projective loop cohomology \cite[Theorem~F]{LMP}
and small quantum cohomology, with \([D_i]\mapsto
[\lambda_i\theta_i]\) \cite[Theorem~E]{LFP}. The critical
scheme is finite flat over the weight torus. With connected
intersections the simple theta functions embed the mirror,
so generic smoothness gives the critical-point condition
in \textup{(iii)}
\cite[\S3.1 and \S3.3, before Proposition~3.4]{EMS}
(Theorem~\ref{thm:connected-gravity}). The further cases of
automatic separation in \textup{(iii)} follow from
\cite[Theorem~9.1]{EMS}, including two boundary curves meeting
twice on a del Pezzo surface. We can also determine exactly
which integral cycles have identically zero absolute period
as the weights vary independently
(Corollary~\ref{cor:gravity-period-kernel}).

For the degree-five del Pezzo pentagon, Gross, Hacking
and Keel \cite[Examples~3.7 and~6.12]{GHK} computed the
theta products and described the fibre at the identity.
Example~9.1 of \cite{LFP} identifies this fibre with the
loop mirror, matching the five boundary theta functions.
Cyclic incidence and the first three weighted moments
determine its equations \cite[Section~10.2]{EMS}.
Here \(n=2\), \(b=7\), \(h=2\) and the mirror is smooth.
We recover the equations and the trace from the five values
\(g_3(\omega,\theta_i,1)\) and the five values
\(g_3(\omega,\theta_{i-1},\theta_{i+1})\), with indices
modulo five. The latter pairs are precisely the disjoint
pairs of components. Associativity recovers all five
constants in the mirror equations from these ten vectors.
This gives the all-genus conclusion using only contact one
in each function input (Corollary~\ref{cor:pentagon-gravity}).

\subsection{Organization}

Part~I proves Theorems~\ref{intro:loc}--\ref{intro:forms}.
Sections~\ref{sec:circleobject}--\ref{sec:eqgravity} develop the
equivariant loop complexes, operations and contact spectral sequences,
Sections~\ref{sec:eq-affine-line}--\ref{sec:plane}
compute examples, and Sections~\ref{sec:cyclic-weights}--\ref{sec:rec-gravity}
treat purity, cohomological mirror symmetry and reconstruction
of the affine loop mirror.

Part~II proves Theorems~\ref{intro:circle} and~\ref{intro:floer-applications}.
Sections~\ref{sec:eq-conjecture}--\ref{sec:finite-borel} compare
the filtered circle actions. Section~\ref{sec:quadratic-bridge}
compares the two Hamiltonian models, proves periodic localization
and the stated cases of Li's conjecture, and compares cyclic
homology of the wrapped Fukaya category with that of perfect
complexes on the smooth mirror or the resolved surface.
Section~\ref{sec:eq-tori} computes the common model for tori.

Part~III proves Theorems~\ref{intro:weight-test}--\ref{intro:finite-gravity}.
Sections~\ref{sec:weight-test}--\ref{sec:pw} recover weights
and mirror Hodge numbers. Sections~\ref{sec:moment}--\ref{subsec:vmhs}
study monodromy, singularities and periods and complete
the proof of the numerical mirror \(P=W\) results in
Theorem~\ref{intro:pw}. Sections~\ref{sec:gravity-enumerative}--\ref{sec:finite-gravity}
extract curve counts and prove finite determination.

\begingroup
\renewcommand{\addcontentsline}[3]{}
\subsection*{AI use}
AI was an essential collaborator in the development of the
project on {\it Loops and mirrors}, which was conceived, guided,
and curated by N.~Budur. This paper is part of the project.
Its AI-generated content has not yet been verified.

\subsection*{Acknowledgements}
The work was supported by KU Leuven
Methusalem METH/21/03 and FWO grants G0B3123N and G021127N.
The project used LLMs available with a ChatGPT Pro subscription.
\endgroup

\begingroup
\setlength{\LTpre}{\baselineskip}
\setlength{\LTpost}{.5\baselineskip}
\setlength{\LTleft}{0pt}
\setlength{\LTright}{0pt}
\newcommand{\resultrow}[2]{%
  \raggedright #1 & \raggedright #2\tabularnewline
  \noalign{\vskip .21em}\hline
  \noalign{\vskip .21em}}
\linespread{.96}\small
\begin{longtable}{@{}p{.504\linewidth}@{\hspace{.036\linewidth}}p{.46\linewidth}@{}}
\multicolumn{2}{@{}p{\linewidth}@{}}{%
  \pdfbookmark[2]{Main results and the role of loop cohomology}{intro-results}%
  \label{tab:loop-results}%
  {\centering\normalsize\bfseries Table~\thetable.\quad Main results and the role of loop cohomology\par}
  \medskip
  \noindent We indicate where formal loops supply the main geometric input and
  where they let us reconstruct invariants from limited data. We distinguish
  earlier results of the \emph{Loops and mirrors} project from applications of
  the full circle action. The cited statements specify the hypotheses and markings.\par\smallskip}\tabularnewline
\resultrow{\textbf{Result}}{\textbf{Role of loop cohomology}}
\endfirsthead
\resultrow{\textbf{Result} \textit{(continued)}}{\textbf{Role of loop cohomology}}
\endhead
\resultrow{%
  \textbf{1. Localization and fusion}
  (Theorems~\ref{intro:loc},~\ref{intro:operations}).
  If \(\Omega\) has at most simple poles, periodic loop
  cohomology is \(H^*(X)((u))\). In the logarithmic grading the
  contact spectral sequences carry gravity brackets.}{%
  \textbf{Central to the formal-loop theory.}
  Rotation and a uniform degree bound give
  localization. The Gysin maps turn fusion
  into brackets on every page.}
\resultrow{%
  \textbf{2. Mirror reconstruction}
  (Theorems~\ref{intro:reconstruction},~\ref{intro:floer-applications}(i)).
  With the unit and volume class marked, the ternary bracket
  determines the mirror ring and first Nash ideal, even for
  singular mirrors.}{%
  \textbf{Decisive for identifying the reconstruction data.}
  Modulo \(u\), the BV comparisons
  \cite{ILMCyc,LF} give \(df\) and \(d(fg)\) up to sign on the
  smooth locus. Associativity restores the constants.}
\resultrow{%
  \textbf{3. Mirror cohomology} (Theorem~\ref{intro:forms}).
  The weights on \(H^*(X)\) determine the cohomology of a
  smooth loop mirror. For surface mirrors we also treat
  the minimal resolution.}{%
  \textbf{Decisive for the general weight comparison.}
  Under purity, powers of \(u\) recover the weights
  on \(X\). Arc classes give the top Hodge step on
  a smooth mirror.}
\resultrow{%
  \textbf{4. Equivariant Loop--Floer comparison}
  (Theorems~\ref{intro:filtered},~\ref{intro:linear-quad}).
  For smooth affine \(X\)
  we identify equivariant loop and symplectic cohomology in
  all three versions. The linear model retains contact.}{%
  \textbf{Central to Theorem~\ref{intro:filtered}.}
  The comparison identifies
  the circle actions and takes the arc map to continuation
  from small Hamiltonians. Theorem~\ref{intro:linear-quad}
  uses Floer theory alone.}
\resultrow{%
  \textbf{5. Higher rotation} (Theorem~\ref{intro:floer-consequences},
  Corollary~\ref{intro:li-cases}).
  For a smooth plane cubic complement, the periodic Floer
  differential \(d_2\) has infinite rank. Under purity,
  quasi-dilations and cyclic quasi-dilations have the same
  possible values.}{%
  \textbf{Decisive for the purity criterion.}
  Purity rules out higher obstructions in all
  dimensions, giving cases of Li's conjecture.
  For the cubic the normal Euler class accounts
  for \(d_2\) on each positive contact layer.}
\resultrow{%
  \textbf{6. Wrapped Fukaya categories}
  (Theorem~\ref{intro:floer-applications}(ii)--(iii)).
  All three cyclic homologies agree with those of perfect
  complexes on the smooth mirror or resolved surface.
  The Hochschild-to-cyclic sequences degenerate by \(E_2\)
  under purity and at \(E_3\) for the cubic complement.}{%
  \textbf{Central to the general proof.}
  Ganatra's open--closed map \cite{Ganatra} and the
  Loop--Floer comparison lead to the loop complex.
  Its model by forms gives the cyclic comparison
  \cite{Keller,TV} without assuming homological
  mirror symmetry.}
\resultrow{%
  \textbf{7. Deligne weights from Hamiltonian orbits}
  (Theorem~\ref{intro:weight-test}). Under purity a single
  equivariant continuation map truncated modulo
  \(u^{\max(1,\lfloor n/2\rfloor)}\) determines the full
  weight filtration on \(H^*(X;\mathbb Q)\).}{%
  \textbf{Decisive for recovering the full filtration.}
  In \(H^4(X)\) the test modulo \(u\) already detects \(W_6\) by \cite{DR,LF}. The equivariant arc map
  modulo \(u^2\) detects \(W_4\) inside \(W_6\).}
\resultrow{%
  \textbf{8. Numerical mirror \(P=W\)}
  (Theorems~\ref{intro:pw-basic} and~\ref{intro:pw-further}).
  The full polynomial identity holds for resolved surface
  mirrors, smooth reciprocal pairs through dimension five
  and further families, including threefolds without
  reciprocity.}{%
  \textbf{Decisive for the higher-dimensional comparison.}
  Periodic loop cohomology gives
  sums of mixed Hodge numbers. Reciprocity or
  Chern class actions separate the entries. For
  surfaces one can also use \cite{LZ} and residues.}
\resultrow{%
  \textbf{9. Mirror families} (Theorem~\ref{intro:family},
  Corollary~\ref{intro:infinitesimal-periods}).
  For smooth total space we compute monodromy, the rational
  derived direct image and the variation of the Hodge
  filtration given its initial value.}{%
  \textbf{Decisive for simultaneous monodromy and the
  derived direct image.} Source and fibre rotations
  give one rational Gysin complex for
  \(Rp_*\mathbb Q_{\mathcal Y}\) on which all monodromy
  logarithms act by cup product with Chern classes.}
\resultrow{%
  \textbf{10. Curve counts} (Theorem~\ref{intro:enumerative},
  Corollary~\ref{intro:binary-period}).
  A bracket separates logarithmic descendants by numerical
  class. For Fano varieties with an admissible boundary,
  finitely many marked iterates of one binary operator
  determine the theory in every genus.}{%
  \textbf{Decisive for reconstruction from marked
  equivariant operations.} Fibre windings \cite{ILMCyc}
  separate numerical classes. An extra winding
  preserves the constant term. Johnston's formula
  \cite{Johnston} gives the period and \cite{EMS} recovers all genera.}
\resultrow{%
  \textbf{11. Bounded contact} (Theorem~\ref{intro:finite-gravity},
  Corollary~\ref{cor:pentagon-gravity}).
  If each nonempty boundary intersection is connected,
  contact through \(n+1\) gives the mirror ring and weighted
  period. For the degree-five del Pezzo pentagon, ten
  marked values of \(g_3\) suffice in every genus.}{%
  \textbf{Central to reconstruction from bounded
  equivariant data.} The face algebra \cite{LM,Pomerleano}
  gives the bound \(n+1\) via minimal nonfaces.
  Brackets modulo \(u\) and associativity recover
  the lower terms in the relations. The chamber
  formula \cite{EMS} recovers the trace at every order.}
\end{longtable}
\endgroup

\part{Equivariant loop cohomology, mirror reconstruction and cohomological mirror~symmetry}

\section{Source rotation on the pole diagram}
\label{sec:circleobject}

We recover the circle action on the pole-stage diagram from \cite[Proposition~12.4]{LM} and check its compatibility with the arc inclusion. The pole transitions and the inclusion of arcs are the geometric input for the Gysin and localization theorems.

We use $k=\mathbb Q$ throughout this section.
Let $X$ be a smooth affine complex variety of positive dimension $n$.
Choose a smooth projective compactification $M$ with reduced simple normal
crossings boundary $D=\bigcup_{i\in I}D_i$ supporting an ample divisor
$A=\sum_i k_iD_i$, $k_i>0$. For the integer grading fix a nowhere
vanishing algebraic volume form $\Omega$ on $X$ and write
$\operatorname{div}_M\Omega=-\sum_i a_iD_i$. For a contact vector
$\vct\in\mathbb Z_{\geq0}^{I}$ put
\[
  I(\vct)=\{i:v_i>0\},\qquad w(\vct)=\sum_i k_i v_i,\qquad
  \mu_\Omega(\vct)=2\sum_i(1-a_i)v_i.
\]
Without the form one can carry out the construction in the derived
category of two-periodic $k$-complexes, omitting the even shifts $\mu_\Omega(\vct)$.
Products in completion are always taken in the chosen grading.

For a complex algebra $R$ the formal-loop functor is
$\mathscr L X(R)=X(R(\!(t)\!))$. At a complex point the pole bound
$P$ means that the extension of the loop to $M$ has contact vector
$\vct$ of weight at most $P$. Write $F_P\mathscr L X$ for the corresponding
pole stage. Its normalized dualizing complex is $\omega_{P,\Omega}$ in
the volume grading and $\omega_P^{\rm per}$ in parity.
We use the analytic topology and the normalized cochains of
\cite[Definitions~3.18 and~4.1]{LM}:
\[
 \begin{aligned}
 B_{\Omega,P}&=R\Gamma(F_P\mathscr L X,\omega_{P,\Omega}),
 & B_\Omega&=\hocolim_P B_{\Omega,P},\\
 B_P&=R\Gamma(F_P\mathscr L X,\omega_P^{\rm per}),
 & B&=\hocolim_P B_P.
 \end{aligned}
\]
Here $LH^j_\Omega(X)=H^j(B_\Omega)$ and $LH^\epsilon(X)=H^\epsilon(B)$
for $j\in\mathbb Z$ and $\epsilon\in\mathbb Z/2$. In statements valid in
either grading we write $B_P,B$ for the chosen diagram and its colimit.
The equivariant parameter $u$ is the Euler class of the circle, also
in the parity grading.
On a finite-factor chart the normalization is the pullback of the dualizing
complex of its finite factor shifted by minus twice the volume index.
Smooth refinement changes that index by the relative dimension. Purity
therefore identifies the two normalizations. The pole maps are the
proper traces for closed inclusions. In particular this construction
retains support and grading information that would be lost by taking
ordinary cochains of the entire space of formal loops.

\begin{proposition}[Geometric circle object]
\label{prop:geometriccircle}
The pole diagram has a geometric lift to
$\operatorname{Fun}(BS^1\times N(\mathbb Z_{\geq0}),\mathcal D(k))$
in the volume grading, with $\mathcal D_{\rm per}(k)$ as target in parity.
Here $BS^1$ is the classifying space of the topological circle and $N$
denotes the nerve of the ordered set. Its colimit in the pole
variable gives $B$ a coherent circle action. The fundamental
operation on $H^*(B)$ is the BV operator on loop cohomology with counterclockwise
orientation. The arc inclusion $C^*(X;k)\longrightarrow B$ is a
map of circle objects for the trivial action on the source.
The unfiltered circle object is independent of the polarized
compactification under the cofinal pole comparisons.
\end{proposition}

\begin{proof}
The geometric input is \cite[Proposition~12.4]{LM}.
For $\lambda\in\mathbb C^*$ the substitution $r_\lambda\gamma(t)=
\gamma(\lambda t)$ multiplies the $t^j$ coefficient by $\lambda^j$.
It preserves each pole bound and contact order. Transport of finite-factor
charts along this automorphism, comparison on common refinements and
duality of normalized traces produce the action over $\mathbb C^*$.
The same comparisons over $(\mathbb C^*)^r$ implement all compositions.
Restricting the parameters to $(S^1)^r$ gives the asserted lift.
Colimits of functors out of $BS^1$ are pointwise. Evaluation on the
oriented one-cycle is precisely \cite[Definition~12.5]{LM}.
On the arc stage the homotopy $\gamma(t)\mapsto\gamma(st)$,
$0\leq s\leq1$, and the normalized jet comparisons commute with the
entire action, so center evaluation gives the trivial circle object
as in the proof of \cite[Lemma~12.6]{LM}. Finally the cofinal
comparisons of \cite[Proposition~11.8]{LM} use common larger pole
bounds and proper traces for inclusions inside the same loop functor.
These inclusions commute with $r_\lambda$ as families, hence with all the
parameter diagrams just described. Their interleaved colimits identify
the circle objects. The numerical pole filtrations use their respective
choices of $A$.
\end{proof}

\section{Equivariant loop complexes and exact sequences}\label{sec:cyclic-theories}

We construct negative cyclic, periodic and cyclic loop cohomology
and prove the Gysin and periodicity assertions of Theorem~\ref{thm:eq-structure}\textup{(i)}. Finite approximations in the circle variable $u$ allow us to determine when completion commutes with the pole colimit.

Work over a field $k$ of characteristic zero. We use cohomological degrees
and $K[s]^j=K^{j+s}$. Let $K$ be a complex with coherent circle
action. In a circle-complex model write $\delta_0=d$ and
$\delta_i:K^j\to K^{j+1-2i}$, with
$\sum_{i+j=m}\delta_i\delta_j=0$ for $m\geq 0$.
An equivariant morphism is represented by a series
$f(u)=\sum_{i\geq0}u^if_i$ of degree zero intertwining the total
differentials, where $|u|=2$. A strict mixed complex has
$\delta_i=0$ for $i\geq2$. These models and their derived interpretation
are described in \cite[\S\S2.2--2.3]{Ganatra}.

\begin{definition}\label{def:three-flavors}
Put $D=\sum_{i\geq0}u^i\delta_i$. The negative cyclic, periodic and cyclic
complexes of $K$ are, respectively,
\[
 K^-=(K[[u]],D),\qquad K^\infty=K^-[u^{-1}],\qquad
 K^+=K^\infty/uK^- .
\]
Here $(K[[u]])^j=\prod_{i\geq0}u^iK^{j-2i}$ in the integer grading.
In parity grading we use the full product in the given parity.
In the cyclic complex $K^+$ representatives are polynomials in
$u^{-1}$, with powers of $u$ at most zero. For the normalized loop complex $B$,
we call $B^-$ the \emph{negative
cyclic loop complex}, $B^\infty$ the \emph{periodic loop complex}
and $B^+$ the \emph{cyclic loop complex}. Their cohomology groups
are negative cyclic, periodic and cyclic loop cohomology, respectively.
In the volume and parity gradings we write
\[
 LH^{j,\diamond}_{S^1,\Omega}(X)=H^j(B_\Omega^\diamond),\qquad LH^{\epsilon,\diamond}_{S^1}(X)=H^\epsilon(B^\diamond),
 \qquad \diamond\in\{-,\infty,+\}.
\]
\end{definition}

The three constructions model homotopy fixed points, the periodic
(Tate) construction, and homotopy orbits, respectively. The convention
$K^\infty/uK^-$ puts the $u^0$ copy of $K$ in its original degree in
the orbit complex. Here $j\in\mathbb Z$ and $\epsilon\in\mathbb Z/2$.
Removal of the arc sector gives a further relative construction
(Proposition~\ref{prop:arc-triangle}). We write $LH^-_{S^1,\Omega}(X)$ for negative cyclic loop cohomology in all degrees.

\begin{proposition}\label{prop:cyclic-sequences}
There are three natural short exact sequences of complexes
\begin{align*}
0&\longrightarrow K^-[-2]\xrightarrow{u}K^-
        \xrightarrow{e} K\longrightarrow0,\\
0&\longrightarrow K\xrightarrow{i}K^+
        \xrightarrow{u}K^+[2]\longrightarrow0,\\
0&\longrightarrow K^-[-2]\xrightarrow{u}K^\infty
        \longrightarrow K^+\longrightarrow0.
\end{align*}
They induce the two Gysin sequences and the cyclic periodicity sequence.
For the first Gysin sequence the connecting map
$\partial:H^j(K)\to H^{j-1}(K^-)$ satisfies
$e\partial=[\delta_1]$. For the second one the connecting map,
reindexed as $M:H^j(K^+)\to H^{j-1}(K)$, satisfies
$Mi=[\delta_1]$ with the same sign convention.
\end{proposition}
\begin{proof}
Evaluation $e$ takes the constant coefficient, and $i$ includes the
constant term modulo $uK^-$. Multiplication by $u$ on $K^+$ is
surjective with kernel $iK$. These descriptions prove exactness.
A cocycle $x\in K^j$ lifts to $x\in (K^-)^j$ in the first
sequence, with $u^{-1}Dx=\delta_1x+u\delta_2x+\cdots$.
In the second sequence lift $i(x)$ by $u^{-1}x$; its differential
modulo $uK^-$ is $\delta_1x$. This computes both connecting maps.
\end{proof}

\begin{proposition}\label{prop:u-adic-sequence}
Let $K_N=K^-/u^NK^-$ for $N\geq1$.
Its $u$-adic spectral sequence has columns $0\leq p<N$ and,
in total degree $j$,
\[
 E_1^{p,j-p}=u^pH^{j-2p}(K),\qquad
 d_1(u^px)=u^{p+1}[\delta_1]x .
\]
It converges to $H^*(K_N)$. The complete tower satisfies
\[
 0\longrightarrow\varprojlim\nolimits_N^1 H^{j-1}(K_N)
 \longrightarrow H^j(K^-)
 \longrightarrow\varprojlim_N H^j(K_N)\longrightarrow0 .
\]
In the integer grading, if $H^*(K)$ is bounded below, the complete
spectral sequence converges strongly in each degree.
\end{proposition}
\begin{proof}
The $p$-th filtration quotient is $u^p(K,d)$, and the component of
$D$ increasing filtration by one is $u\delta_1$. The tower maps
are degreewise surjective, hence its ordinary inverse limit computes
the derived inverse limit. The displayed exact sequence is the
Milnor sequence. If $H^*(K)$ vanishes in degrees below $b$, the
cohomology in degrees $j$ and $j+1$ of the fibre $u^N K$ of
$K_{N+1}\to K_N$ vanishes for $2N>j+1-b$. Thus the towers stabilize
degreewise and only finitely many columns can contribute in each degree.
\end{proof}

\subsection{Completion and the pole filtration}
\label{sec:completion-pole}
For a circle object $K$, write
$T_N(K)=K^-/u^NK^-$ for the truncated negative cyclic complex.
There are natural maps
\[
 \operatorname*{hocolim}_P B_P^-\longrightarrow B^-,
 \qquad
 \operatorname*{hocolim}_P B_P^\infty\longrightarrow B^\infty .
\]
For $T_N$ the corresponding map is an equivalence by finite
filtration with graded pieces $u^p B_P$. For $B^+$ the statement
follows by exhausting by the finite subcomplexes of powers
$u^{-m},\ldots,u^0$. Thus the potential discrepancy for $B^-$
is precisely the exchange of a filtered colimit and a derived
inverse limit. If the $H^*(B_P)$ have a common lower bound in the
integer grading, the stabilization estimate in
Proposition~\ref{prop:u-adic-sequence} is uniform in $P$. Both
displayed maps are then quasi-isomorphisms, the second by localization.
For a fixed exhaustion one may also retain
$H^*(\operatorname*{hocolim}_P B_P^\infty)$ as the periodic loop cohomology obtained by localizing
at each pole bound. Zhao's Hamiltonian-stage periodic theory provides the
symplectic precedent \cite[Theorem~1.1]{Zhao}. Its rational
localization theorem concerns the stated order of operations.
For the effect of interchanging limits in symplectic Tate
homology see \cite[Theorem~1.1]{ACF}.

\section{Finite circle approximations and the two hyperplanes}\label{sec:finite-models}

We give a geometric model for reduction modulo \(u^{d+1}\).
It will let us retain the Hodge structures in Part~I and the
Loop--Floer comparison at order zero in Part~II. Restriction and Gysin extension
use different hyperplanes. We first explain algebraically why the
two maps together detect an equivariant lift.

\subsection{Two maps and a finite lifting lemma}\label{sec:eq-lift}

Put
\[
  O_d(K)=T_{d+1}(K)[2d]=u^{-d}K^-/uK^- ,\qquad d\ge0 .
\]
We have \(K^+=\operatorname{colim}_d O_d(K)\) via inclusions
\(i:O_{d-1}\to O_d\). For \(d>0\) the short exact sequences
\begin{equation}\label{eq:borel-orbit-triangle}
   0\longrightarrow K\longrightarrow O_d(K)
          \xrightarrow{q} O_{d-1}(K)[2]\longrightarrow0
\end{equation}
use multiplication by \(u\). Write \(U=iq\), an endomorphism
of degree two. We will first obtain maps in a \emph{finite
line} of pole stages \(0,\ldots,P\). A strict filtration means
an increasing sequence of subcomplexes. When using derived
arrows we take the derived category of complexes of diagrams,
inverting objectwise quasi-isomorphisms; an arrow adds one more
diagram direction of length one. Thus a morphism of derived
arrows induces a specified morphism of their fibres.

\begin{lemma}[Finite lifting]\label{lem:eq-lift}
Let \(A,C\) be strictly filtered circle complexes in a finite
line, with \(d>0\). Suppose we have a morphism of derived
arrows from \(q_A\) to \(q_C\) with components
\[
      f:O_d(A)\longrightarrow O_d(C),\qquad
      g:O_{d-1}(A)\longrightarrow O_{d-1}(C)
\]
where the common shift on the second component is suppressed.
Suppose also \(fi=ig\) in the derived category of the line.
Then there is a filtered circle morphism through \(u^d\), that
is, modulo \(u^{d+1}\), whose underlying map is the given fibre
map in the derived category of the line. On \(O_d\), its
composite into \(C^+\) is homotopic to the composite of \(f\)
into \(C^+\).
\end{lemma}

\begin{proof}
A complex of a finite line with degreewise injective arrows
computes derived maps out of it by ordinary chain maps and
homotopies, even when unbounded or periodic. Indeed a closed
map into an objectwise acyclic diagram is nullhomotopic:
proceed along the line, extending each homotopy as a graded
map and correcting the residual closed map on the quotient.
There one uses that an acyclic complex of vector spaces
is contractible. This works in all degrees. For an arrow
out of such diagrams replace its source arrow by the mapping
cylinder inclusion. The same argument applies first to its
first row, then to the quotient of the second row by the
first, which is a cone and again has injective pole arrows.
Writing out a map from the cylinder, our morphism is thus
represented by filtered chain maps \(f,g\) and a homotopy
\(h\) with
\[
           qf-gq=Dh+hD,\qquad |h|=1 ,
\]
where \(D\) denotes the appropriate differential. Choose also
\(l\) with \(fi-ig=Dl+lD\), of degree \(-1\). Then
\[
             Uf-fU=Dk+kD,\qquad k=ih-lq .
\]
Use the target orbit complex \(C^+\). On its graded space let
\(V\) multiply the polynomial representative by \(u^{-1}\);
this is a filtered right inverse to \(U\), not generally a chain
map. Put
\[
 S=\sum_{j=0}^{d}V^{j+1}kU^j,\qquad
 F=f-DS-SD .
\]
Since \(U^{d+1}=0\) on the source, \(US-SU=k\).
Thus \(F\) strictly commutes with \(U\) and its image lies
in \(\ker U^{d+1}=O_d(C)\). Such a map is exactly a series
\(\sum_{j=0}^d u^j F_j\) modulo \(u^{d+1}\): on \(u^{-d}x\)
read the coefficients of \(u^{-d},\ldots,1\), and apply \(U\)
to obtain the other columns. The chain equation is precisely
the circle morphism equation through this order.

For the fibre, use pairs \((a,b)\) with differential
\((Da,qa-Db)\). On \(x\in A=\ker U\) the specified map to
the target fibre is \((fx,hx)\). Since \(Sx=Vihx\in O_d(C)\)
and \(qSx=hx\), the homotopy \((Sx,0)\) changes this pair to
\((Fx,0)\), as required.
\end{proof}

The use of a \emph{derived arrow} in the lemma is important.
A commutative square of cohomology groups alone would not
specify the desired comparison on the underlying complexes.

\subsection{The geometric model on the loop side}

Let \(E_d=S^{2d+1}\) be the unit sphere in \(\mathbb C^{d+1}\).
We use the right principal action \(z\mapsto z\lambda\) on
\(E_d\), and write \(Z_j\) for the \(j\)-th coordinate point
in \(\mathbb P^d\), numbered from zero. For the pole stage
\(S=F_P\mathscr L X\) use the associated family
\[
        \mathcal S_d=(E_d\times S)/\bigl((z,\gamma)
                    \sim(z\lambda,r_\lambda\gamma)\bigr).
\]
Here \(r_\lambda\gamma(t)=\gamma(\lambda t)\). In local unit
frames of the projective space use the normalized coefficient
complex of \(S\) pulled back from the fibre. Equivalently, on
a finite chart with factor \(\mathbb P^d_{\rm loc}\times Y\)
use its absolute dualizing complex shifted by \(-2d-2c_\pi\),
where \(c_\pi\) is the fibre normalization index in
\cite[Section~2]{LF}; use the corresponding periodization
in parity. These are \emph{relative} coefficients, denoted
by \(\mathcal A_d\). The comparisons on overlaps use the
entire families of multiplier changes, not their actions on
individual stalk cohomologies. They exist with all cocycles by
\cite[Sections~9 and~12]{LM}; local unit frames and their
transition functions can be chosen semialgebraic. In particular
the section complex over a frame chart is the cochain complex
of that chart with constant coefficients \(B_P\). On changing
a frame \(z\) to \(z\lambda\), pullback from the new to the old
coordinates is \(r_\lambda^!\). Thus these are precisely the
sections with the coherent action of
Proposition~\ref{prop:geometriccircle} over \(\mathbb P^d\).

Here are the finite approximations and all maps we will use:
\begin{equation}\label{eq:borel-actions}
  R\Gamma(\mathcal S_d,\mathcal A_d)
                 \simeq T_{d+1}(B_P).
\end{equation}
Restriction to \(z_d=0\) is reduction modulo \(u^d\).
The oriented Gysin map from \(z_0=0\), in the convention
below, is multiplication by \(u\) from \(T_d\) to \(T_{d+1}\).
After the shifts defining \(O_d\) these maps are respectively
the arrow \(q\) in \eqref{eq:borel-orbit-triangle} and the
inclusion \(O_{d-1}\to O_d\). The fibre of restriction to
\(z_d=0\) is computed by support at \(Z_d\): replacing the
complement of \(Z_d\) by that projective hyperplane is a
deformation retraction of the base. This fibre map is the
inclusion of the highest power \(u^dB_P\).

For clarity we justify the assertions including the sign. Use
\(u=c_1(\mathcal O(-1))\), the negative of the complex
hyperplane class, for the right frame convention. The unit
sphere of \(d+1\) copies of the dual tautological line over
\(\mathbb P^\infty\) is
\((E_\infty\times E_d)/S^1\) with diagonal action. Its
projection to \(\mathbb P^d\) has contractible fibre and the
map to \(\mathbb P^\infty\) classifies the given frame bundle.
The Thom triangle with coefficients in the circle object
therefore computes the left side of \eqref{eq:borel-actions}
as the cofiber of \(u^{d+1}:B_P^-[-2d-2]\to B_P^-\);
use minus the complex orientation on each of the dual lines.
Here \(B_P^-\) is the derived fixed point complex, acted on by
the Euler class as in \cite[Section~2.2, (2.23)--(2.26)]{Ganatra}.
For a coordinate inclusion the map of disk--sphere pairs is the
identity on the disk term and on the Thom term multiplies by
the Euler class of the omitted line, by the zero-section formula.
The wrong-way map has these two entries reversed: it is Thom
extension in the extra coordinate, identity on the Thom term
and multiplication by its Euler class on the disk term.
This gives the two quotient maps and the triangle
\eqref{eq:borel-orbit-triangle} including the connecting map.
Permuting coordinates does not change the comparisons, by a
unitary isotopy. The argument works before periodization and also
directly with periodic coefficients, using the finite-dimensional
Thom shifts. To check the sign independently, in the fibre
\(S^1\) with its standard positive rotation the associated
bundle at \(d=1\) is the Hopf sphere by
\([z,a]\mapsto za^{-1}\). The positive fibre angle of \(a\)
is minus the Hopf angle. The connection of period one on the
Hopf sphere has curvature the positive hyperplane class
(use \(\operatorname{Im}\sum\bar z_i\,dz_i/(2\pi)\)).
Thus the angular class has differential \(u\), in agreement
with \(u\Delta\) and positive rotation.

One can check the scalar variable on an ordinary resolution.
Normalized singular chains of the abelian circle, with
shuffle product followed by multiplication, are graded
commutative. A positive fundamental cycle gives a dg
algebra quasi-isomorphism from
\(\Lambda=\mathbb Q[e]/e^2,\ |e|=-1\), to these chains.
On a strict dg module use the free resolution of the
augmentation with generators \(p_j\), \(j\ge0\), of
degrees \(-2j\) and \(d p_j=-e p_{j-1}\), with
\(p_{-1}=0\). Applying module Hom gives \(K[[u]]\)
with differential \(d+u e\); precomposition with
\(p_j\mapsto p_{j-1}\) is multiplication by \(u\).
This gives the natural action by the degree-two generator
of the scalar fixed-point algebra, with the sign fixed
by the preceding Hopf calculation. Passing from strict
modules to series models preserves this action by
composition in the derived category of circle modules
\cite[Sections~2.1--2.3]{Ganatra}.

We record why these descriptions apply to the derived arrows
of Lemma~\ref{lem:eq-lift}, not only to individual groups.
First use integer-graded scalar coefficients and write
\(R=\mathbb Q[u]\). A chosen cochain representing \(u\)
gives an associative quasi-isomorphism
\(R\to C^*(\mathbb P^\infty)\), since there is just one
generator. For the sphere projection \(p\) over
\(\mathbb P^\infty\), \(Rp_*\mathbb Q\) is built by a single
cone from shifted constants. For any local system of complexes
\(\mathcal E\) the natural tensor map
\[
 R\Gamma(\mathcal E)\otimes_R^{\mathbf L}
       R\Gamma(Rp_*\mathbb Q)
       \longrightarrow R\Gamma(\mathcal E\otimes Rp_*\mathbb Q)
\]
is an equivalence: this holds for the constant scalar
factor and is stable under shifts and cones. The right side
is the section complex on the sphere with pulled-back
coefficients, by the projection formula on local charts.
Restriction, oriented extension and the support triangles
are obtained by tensoring the corresponding scalar maps.
In particular the coefficient factor may be the whole pole
diagram, also in parity, with its completed fixed-point
complex acted on by \(R\); the scalar comparisons are made
before periodization.

After the shifts let \(Q_d=(R/u^{d+1})[2d]\). The scalar
restriction is \(Q_d\to Q_{d-1}[2]\). In the resolution
of \(Q_d\) the two free generators have degrees \(-2d,1\),
the differential of the second being \(u^{d+1}\) times
the first. Consequently every degree-zero map to the
indicated even quotients is determined by its map on
cohomology, and
\[
 \operatorname{Hom}^{-1}_{D(R)}(Q_d,Q_{d-1}[2])=0 .
\]
Indeed the target is concentrated in even degrees
\(-2d,\ldots,-2\). Hence the identification of the
restriction arrow with the stated quotient arrow has no
ambiguity in its homotopy class once its two components are
fixed, by the mapping-cylinder description. Its fibre is
\(R/u\); the support at the point gives precisely the
identification with this fibre since its scalar image is
\(u^d\), with the orientation already specified. Tensoring
now gives the asserted identification of the derived arrow
and its fibre. The map \(i\) need only be identified as a
separate morphism in the derived category of the line.

\section{Contact strata and periodic localization}\label{sec:contactloc}

We prove Theorem~\ref{intro:loc}. On a positive contact layer, rotation acts on the leading normal coefficients with weights given by the contact orders. The cohomology of the resulting quotient determines exactly which layers survive periodic localization.

For a circle object $K$ let $K^{hS^1}$ denote its homotopy fixed
points, the derived limit over $BS^1$. Write $u$ for the oriented
generator of $H^2(BS^1;k)$ and use $K^{hS^1}[u^{-1}]$ for its
localization. Both functors are exact: the first preserves finite
limits in stable categories and the second is localization of modules.
For $J\ne\varnothing$ put
\[
  D_J^\circ=\bigcap_{j\in J}D_j\setminus\bigcup_{i\notin J}D_i,
  \qquad S_J^\circ=\prod_{j\in J,\,D_J^\circ}
           S(N_{D_j/M}|_{D_J^\circ}).
\]
The product here is the fiber product of unit normal circle bundles
over $D_J^\circ$. Write $K_J=(S^1)^J$. For $\vct\ne0$, $J=I(\vct)$, let
$H_{\vct}$ be the image of $S^1\to K_J$, $\lambda\mapsto(\lambda^{v_j})$,
and put $Q_{\vct}=S_J^\circ/H_{\vct}$; contact components may equivalently be indexed
separately. The residual torus $K_J/H_{\vct}$ acts freely on $Q_{\vct}$ with
quotient $D_J^\circ$.

\begin{theorem}[Contact description and localization]
\label{thm:contactfixed}
For $P>0$ put $\gr_P B=\operatorname{cofib}(B_{P-1}\to B_P)$. There are
equivalences
\[
 \gr_P B\simeq\bigoplus_{w(\vct)=P} C^*(S_{I(\vct)}^\circ;k)[-\mu_\Omega(\vct)],
 \qquad
 (\gr_P B)^{hS^1}\simeq\bigoplus_{w(\vct)=P} C^*(Q_{\vct};k)[-\mu_\Omega(\vct)].
\]
The first equivalence is equivariant for the circle actions of weights
$\vct$. In the second, the $u$-action is induced by the classifying map
of the Borel construction, transferred along its rational cochain
equivalence with $Q_{\vct}$. In particular the finite pole filtration of
$B_P^{hS^1}$ has these complexes as its positive-weight layers and
$C^*(X;k)[[u]]$ as its weight-zero layer. Arc inclusion induces
\[
   C^*(X;k)(\!(u)\!)\ \xrightarrow{\ \sim\ }\ B_P^{hS^1}[u^{-1}]
   \qquad(P\geq0).
\]
The pole colimit of the localized stages has cohomology $H^*(X;k)(\!(u)\!)$.
\end{theorem}

\begin{proof}
The underlying contact comparison is \cite[Theorem~4.2]{LM}.
Equivariance follows from the construction in the proof of
\cite[Proposition~12.16]{LM}, as we detail to keep track of the
action before evaluating it on its fundamental cycle.
In normal coordinates a loop has
$x_j(t)=t^{v_j}(c_j+O(t))$. Leading coefficient evaluation commutes
with rotation with weight $v_j$. Every jet truncation in the contact
comparison commutes with these substitutions. The relative affine
fiber orientations used in normalized purity are complex orientations,
preserved in families. Radial retraction of the nonzero normal
coefficients is equivariant. These statements also hold after
pullback over every $(S^1)^r$: the coefficient substitutions compose
by multiplication, and proper traces and purity comparisons compose
on the common refinements. This identifies the entire circle actions
on the first displayed objects. There are finitely many terms at
each $P$.

For cochains of a space $S$ the homotopy fixed object is the cochain
complex of $ES^1\times_{S^1}S$: this follows by applying cochains to
the bar construction. In the present case the map
$ES^1\times_{S^1}S_J^\circ\to Q_{\vct}$ has fiber $B\mu_g$, where
$g=\gcd(v_j:j\in J)$. Locally trivialize the principal
$H_{\vct}$-bundle $S_J^\circ\to Q_{\vct}$ to see this directly. The fiber has
rational cohomology $k$ in degree zero only, by averaging over its
finite group. The edge map is therefore an equivalence on rational
cochains. Each $Q_{\vct}$ is a torus bundle over a smooth finite-type
stratum, so its cohomology is bounded and finite dimensional.
Cup product by any positive-degree class on $Q_{\vct}$ is nilpotent.
This proves $(\gr_P B)^{hS^1}[u^{-1}]\simeq0$. In parity grading the same
argument precedes periodization on the bounded contact cochains;
equivalently, the finite-dimensional cohomology of $Q_{\vct}$ gives a
nilpotence bound for its Euler-class action in the periodized Borel
model. The latter assertion can be seen by splitting the integer
Borel model modulo $u^N$ into its parity degrees and taking the
limit: the bounded Borel cohomology and the truncation exact triangle
make the truncation images stabilize, and the shifted kernel terms
have zero inverse limit. Exactness on each successive pole triangle and
Proposition~\ref{prop:geometriccircle} now identify all localized
stages with the localized arc complex. The transition maps are the
identity through these identifications. Taking the filtered colimit
gives the last assertion.
\end{proof}

The pole spectral sequence at a fixed bound $P$ has finite filtration.
For the full diagram and the brackets on its pages see
Theorem~\ref{thm:eq-contact-gravity}. Passing to the unrestricted pole
colimit after forming homotopy fixed points is a separate operation
from taking the homotopy fixed points of $B$. At each finite
precision $u^N$ these operations commute: the finite equivariant
approximation has a filtration of length $N$ with ordinary cochains
as its shifted subquotients, and filtered colimits are exact.
The possible discrepancy occurs on taking the inverse limit in $N$.

\begin{corollary}[A bound for the order of the limits]
\label{cor:boundedlocalization}
Work with the integer grading. Suppose that the realized shifts
$\mu_\Omega(\vct)$ are bounded below independently of $\vct$. Then the canonical
map
\[
 \operatorname*{hocolim}_{P} B_P^{hS^1}
       \longrightarrow B^{hS^1}
\]
is an equivalence, and its periodic localization computes $H^*(X;k)(\!(u)\!)$. The hypothesis holds when
$\operatorname{div}_M\Omega=-D$, and more generally when every pole of
$\Omega$ on the boundary has order at most one.
\end{corollary}
\begin{proof}
Let $b\le0$ be a common lower bound. By the first contact description
and induction on $P$, the underlying complexes $B_P$ are
$b$-connective, i.e. have no cohomology in degrees less than $b$.
Their colimit is also $b$-connective. For a $b$-connective circle
object $K$, the fiber of the map from $K^{hS^1}$ to its $u^N$
approximation is $(b+2N)$-connective. Indeed, its finite tails have
successive quotients $K[-2j]$ for $j\ge N$, and the bottom
cohomology in each fixed degree stabilizes under truncation.
The inverse-limit exact sequence gives the stated bound.
Thus in each fixed degree the same finite approximation computes
both sides, uniformly in $P$. The finite approximations commute with
the filtered colimit. Localizing this equivalence commutes with that
colimit, so Theorem~\ref{thm:contactfixed} applies.
The last assertion follows from the formula for $\mu_\Omega(\vct)$.
\end{proof}

\section{The arc triangle, products of varieties, and families}
\label{sec:functorial}

We prove the arc triangle, external product and parallel transport assertions of Theorem~\ref{thm:eq-structure}\textup{(i), (v) and (vi)}. All three constructions use the action on the whole pole diagram. We also identify the first equivariant differential in the de Rham realization.

We take the same coefficients and grading on all complexes in a comparison.
For a smooth affine $X$, write $B_{>0}$ for the cofiber of the arc
inclusion $C^*(X;k)\to B$ in the category of circle objects. Its
finite-stage version is $\operatorname{cofib}(B_0\to B_P)$. We call this the
\emph{positive-contact} complex. This convention removes constant
Hamiltonian orbits on the Floer side of the comparison by using
the corresponding cofiber of the small-Hamiltonian map.

\begin{proposition}\label{prop:arc-triangle}
For each cyclic functor $(-)^\diamond$ of Definition~\ref{def:three-flavors}
there is a natural exact triangle
\[
 C^*(X;k)^\diamond\longrightarrow B^\diamond
       \longrightarrow B_{>0}^\diamond\longrightarrow C^*(X;k)^\diamond[1].
\]
The first term uses the trivial action. The three triangles commute with
both Gysin sequences and periodicity. The stagewise periodic positive-contact
theory vanishes. If the shifts $\mu_\Omega(\vct)$ are bounded below in the integer
grading, the periodic positive-contact theory of the colimit vanishes as well.
\end{proposition}
\begin{proof}
Homotopy orbits and homotopy fixed points preserve finite exact triangles,
by stability; localization preserves them as well. Apply these operations
to the circle-equivariant arc map of Proposition~\ref{prop:geometriccircle}.
All maps in Proposition~\ref{prop:cyclic-sequences} are natural in this
triangle. The vanishing assertions follow from
Theorem~\ref{thm:contactfixed} and Corollary~\ref{cor:boundedlocalization}.
\end{proof}

\subsection{External products}
For smooth affine varieties $X,Y$ write $B(X),B(Y)$ for their loop complexes. Let $R=C^*(BS^1;k)$, with the augmentation at a point. Over $k$ of
characteristic zero the polynomial differential graded algebra $k[u]$
models $R$ in integer degrees, using the oriented degree-two generator.
For $R$-modules the notation $M\widehat\otimes_R^{\mathbf L}N$
means the derived $u$-completion of $M\otimes_R^{\mathbf L}N$.
Thus it retains derived tensor products at every finite precision.
\begin{theorem}[Completed external product]\label{thm:kunneth}
In the volume grading and with product volume on $X\times Y$, there is a
natural equivalence
\[
 B(X)^{hS^1}\widehat\otimes_R^{\mathbf L}B(Y)^{hS^1}
       \simeq B(X\times Y)^{hS^1}.
\]
Reduction modulo $u$ is the external product on the underlying complexes.
\end{theorem}
\begin{proof}
On rectangular pole stages the normalized external product in the
proof of \cite[Theorem~14.1]{LM} is an equivalence after passage to the
cofinal colimit. Substitution in a pair of loops is simultaneous
substitution in both factors. External product of dualizing complexes,
complex orientations and proper traces commute with this identity over
each $(S^1)^r$. This gives the equivalence of underlying circle objects
$B(X)\otimes B(Y)\simeq B(X\times Y)$ for the diagonal action.

For circle objects $K,L$, taking limits gives the natural cup map
$K^{hS^1}\otimes_R^{\mathbf L}L^{hS^1}\to(K\otimes L)^{hS^1}$.
The first Gysin triangle identifies
$k\otimes_R^{\mathbf L}K^{hS^1}\simeq K$, since the resolution of
$k$ over $k[u]$ is the cone of multiplication by $u$. The identification
is evaluation at a point, so reduction of the cup map is the identity
of $K\otimes L$. Its cone is therefore acyclic modulo $u$, hence
modulo $u^N$ by induction along the powers of $u$. Taking derived
inverse limits proves the assertion, since homotopy fixed points are
derived complete by their power-series model.
\end{proof}

\subsection{Variation and de Rham realization}
Suppose $\pi:\mathcal M\to T$ is smooth projective, $T$ is smooth,
and $\mathcal D$ is a labeled relative SNC divisor supporting a
relatively ample boundary divisor with fixed positive integral
coefficients. Put $\mathcal X=\mathcal M\setminus\mathcal D$ and
use a nowhere-vanishing relative volume form for integral degrees.
\begin{proposition}\label{prop:family}
Parallel transport gives local systems of the three equivariant loop cohomology
theories and their finite $u$-approximations. It commutes with the
arc triangle, with the transition maps in pole bound and with the
gravity operations of Theorem~\ref{thm:eqgravity}.
\end{proposition}
\begin{proof}
The proof of \cite[Theorem~14.3, following (154)]{LM} constructs
the coherent action on the pole diagram in local systems on $T$.
View a local system as a functor on the fundamental $\infty$-groupoid
of $T$. Apply the pole colimit and each cyclic functor pointwise. This
description gives transport without interchanging a sheaf stalk with an
infinite product. The arc morphism and fusion on loop cohomology
commute with transport by the same theorem. The gravity formulas use
only fusion and natural Gysin morphisms.
\end{proof}

The de Rham realization gives a practical description over $\mathbb C$.
For each finite factor the compact-support period comparison is natural
for the trace and smooth pullback diagrams used in descent
\cite[Theorem~1.1 and the construction of rotation]{DR}.
One may in particular transport the Betti circle object across the
comparison of the de Rham pole diagrams. This gives all three complex
realizations, with analytic source rotation. At first order in $u$
the differential is $u\Delta_{\rm dR}$, where the geometric
operator extracts the $d\log\lambda$ coefficient of the rotation family,
with the unit-period normalization. Higher differentials may involve
successive primitives even in a strict mixed model, as the example
in Section~\ref{sec:plane} will show. Scalar extension to $\mathbb C$
here is performed on the input circle complex before completion.

\section{Fusion and the gravity operations}\label{sec:eqgravity}

We first construct the brackets of Theorem~\ref{intro:operations}
and then show how to compute them on the contact pages. The
same factorization of rotation through the Gysin maps works
in both settings.

\subsection{From the Gysin maps to brackets}
\label{sec:gysin-brackets}

Write $A=LH^*(X)$, with fusion product written by juxtaposition, and
let $\Delta$ denote counterclockwise rotation. We construct the
gravity operations of \cite{Getzler} by the transfer of
\cite[Lemmas~5.1--5.2]{Wang}, using the order-two BV identity
of \cite[Theorem~12.12]{LM}. For the corresponding formulas
in cyclic and negative cyclic cohomology see
\cite[Proposition~8.4]{Abbaspour}, and for both versions on
free loops see \cite[Theorem~1.1, Corollary~2.9 and \S7.4]{Westerland}.
We spell out the signs so the argument will apply on each
contact page.

For the cyclic loop complex use the orbit convention
$B^+=B(\!(u)\!)/uB[[u]]$, so a constant cochain defines a map
$I:B\to B^+$. For the two Gysin sequences write
$H^+=LH^{*,+}_{S^1}(X)$ and $H^-=LH^{*,-}_{S^1}(X)$.
Here and below $D$ denotes the circle differential in the
indicated model.
In the negative Gysin sequence let $p_-:H^-\to A$ be reduction and
$e_-:A^j\to (H^-)^{j-1}$ the connecting map, dividing the
differential of a lift by $u$. In the orbit Gysin sequence let
$e_+=H(I):A\to H^+$ and let $p_+:(H^+)^j\to A^{j-1}$ be obtained
by lifting an orbit cocycle along multiplication by $u$ and taking
the differential of the lift. Indeed the sequence in degree $j$ is
\[
  0\longrightarrow B^j\xrightarrow{I}(B^+)^j
   \xrightarrow{u}(B^+)^{j+2}\longrightarrow 0 .
\]
Let $G$ denote either $LH^{*,-}_{S^1}(X)$ or
$LH^{*,+}_{S^1}(X)[1]$, with degree $j+1$ in cyclic loop
cohomology placed in degree $j$. In either case $p:G\to A$ has degree zero
and $e:A\to G$ has degree $-1$. With the connecting maps just
specified,
\begin{equation}\label{eq:gysin-factor-rotation}
  pe=\Delta,\qquad ep=0,\qquad ue=0,\qquad pu=0 .
\end{equation}
For the first identity take a cocycle $c$ of $B$. In the negative cyclic
loop complex the constant term of $u^{-1}Dc$ is $\Delta_1c$;
in the cyclic loop complex $D(u^{-1}c)$ has constant term $\Delta_1c$
and all positive powers vanish. The remaining identities follow from
exactness.

\begin{theorem}[Equivariant fusion operations]\label{thm:eqgravity}
On negative cyclic loop cohomology $LH^{*,-}_{S^1}(X)$ and
shifted cyclic loop cohomology $LH^{*,+}_{S^1}(X)[1]$, the operations
\[
  g_k(a_1,\ldots,a_k)=e\bigl(p(a_1)\cdots p(a_k)\bigr),
     \qquad k\ge 2,
\]
form a gravity algebra in the symmetric convention. Each operation
has degree $-1$ on $G$, is graded symmetric, vanishes on any input
in $uG$, and takes values in $\ker u$. In particular
$\{a,b\}_G=(-1)^{|a|-1}g_2(a,b)$ is a Lie bracket of degree $-1$
on $G$. On unshifted $H^+$ the arity-$k$ operation has degree $-k$.
An equivariant comparison whose map on loop cohomology respects
fusion intertwines these operations.
\end{theorem}

\begin{proof}
For homogeneous $a_1,\ldots,a_k,b_1,\ldots,b_l$ write
$a_{\widehat i\widehat j}$ for the list with entries $i,j$ removed,
and $\epsilon_{ij}$ for the Koszul sign moving $a_i,a_j$, in that
order, to the front. The gravity identities in our convention read
\[
 \sum_{i<j}\epsilon_{ij}
     g_{k+l-1}\bigl(g_2(a_i,a_j),a_{\widehat i\widehat j},
                                      b_1,\ldots,b_l\bigr)
 =
 \begin{cases}
 g_{l+1}\bigl(g_k(a_1,\ldots,a_k),b_1,\ldots,b_l\bigr),&l>0,\\
 0,&l=0.
 \end{cases}
\]
Here $k\ge2$ and $k+l\ge3$. Put $x_i=p(a_i)$.
Equation~\eqref{eq:gysin-factor-rotation} gives $\Delta x_i=0$.
The BV order-two identity, applied successively to a product of such
elements, gives
\[
 \Delta(x_1\cdots x_k)
  =\sum_{i<j}\epsilon_{ij}\Delta(x_i x_j)
       x_1\cdots\widehat{x_i}\cdots\widehat{x_j}\cdots x_k .
\]
Indeed, the derived bracket is a biderivation and its value on two
$\Delta$-closed elements is their product followed by $\Delta$,
with the usual suspension sign. Multiplying by
$p(b_1)\cdots p(b_l)$ and applying $e$ gives the asserted relations,
including the case $l=0$ since $e\Delta=epe=0$. Graded symmetry and
the statements about $u$ are immediate from
\eqref{eq:gysin-factor-rotation}. The arity-three relation for
$g_2$ is the shifted Jacobi identity. Naturality follows from
naturality of both Gysin sequences and preservation of the product.
\end{proof}

The pole bounds also survive this transfer. Let $F_PG$ be the image of
the theory formed from the $P$-th pole stage in $G$ (with the same
shift in the orbit convention). For bounding integers $P_i$,\[
 g_k(F_{P_1}G,\ldots,F_{P_k}G)
        \subseteq F_{P_1+\cdots+P_k}G .\]
Indeed, $p$ restricts to each stage, fusion adds pole
bounds, and $e$ is natural for the inclusion of the output stage.
This assertion applies to finite-pole inputs irrespective of whether
the images $F_PG$ exhaust a completed theory.

For a concrete nonzero operation take $X=(\mathbb C^*)^2$ with its
logarithmic volume form. Denote the two fundamental winding
monomials by $x,y$ and the two normalized degree-one generators by
$\eta_1,\eta_2$. Fusion multiplies monomials and wedges the
generators; rotation on the $(m,n)$ summand is contraction by
$(m,n)$. For either choice of $G$ take
\[
 a=e(x\eta_1\eta_2),\qquad b=e(y\eta_2).
\]
Then $p(a)=x\eta_2$, $p(b)=y$, and
\[
    p\bigl(g_2(a,b)\bigr)=\Delta(xy\eta_2)=xy\ne0 .
\]
In particular $x\eta_2$ and $y$ both lift to negative cyclic loop
cohomology. Their fusion $xy\eta_2$ cannot lift since its rotation
is nonzero and $\Delta p=0$. Thus no multiplication on negative
cyclic loop cohomology can make reduction a homomorphism for
fusion in general. The transferred operation records this
obstruction.

In this example the first rotation already detects the
obstruction. The following quotient measures the obstruction
that remains when the first rotation vanishes.

\begin{proposition}[Lifting beyond the BV obstruction]
\label{prop:beyond-bv}
For negative cyclic loop cohomology the connecting homomorphism \(e_-\)
induces a natural isomorphism
\[
 \frac{\ker(\Delta:A^j\to A^{j-1})}{p_-(LH^{j,-}_{S^1}(X))}
   \ \xrightarrow{\ \sim\ }\
   \ker\bigl(u:LH^{j-1,-}_{S^1}(X)\to LH^{j+1,-}_{S^1}(X)\bigr)\cap uLH^{j-3,-}_{S^1}(X).
\]
In the logarithmic volume grading for the smooth plane cubic
complement of Section~\ref{sec:plane}
the numerator in degree three is all of \(A^3\) and the
denominator is zero. Under the hypotheses of
Theorem~\ref{thm:cyclic-purity} the quotient vanishes in every
degree.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:cyclic-sequences}, \(\ker e_-=p_-(LH^{j,-}_{S^1}(X))\)
and \(\operatorname{im}e_-=\ker u\) in degree \(j-1\).
The identity \(p_-e_-=\Delta\) implies
\(\Delta p_-=0\) and identifies the image of \(\ker\Delta\)
under \(e_-\) with \(\ker u\cap\ker p_-\). Indeed any element
of the intersection is \(e_-(x)\) with
\(\Delta x=p_-e_-(x)=0\). Exactness gives
\(\ker p_-=uLH^{j-3,-}_{S^1}(X)\) in that degree. All these maps are natural.

For the cubic, use the transferred model in the proof of
Corollary~\ref{cor:plane-negative}. Write \(A^3=k[z]c\) as in
Section~\ref{sec:plane}. For \(x=fc\) the differential of its
constant lift is \(u^2D(f)\), where \(D\) is injective by
Proposition~\ref{prop:plane-secondary}. Thus \(\Delta x=0\)
and \(e_-(x)=[uD(f)]\). In the degree-zero coefficient row
the boundaries are multiples of \(u^2\), so this last class
is nonzero for \(f\ne0\). Equivalently every such \(x\) lifts
modulo \(u^2\) and none lifts modulo \(u^3\), since higher
coefficients cannot cancel \(u^2D(f)\) in that row.
Under purity the model of Theorem~\ref{thm:cyclic-purity}
has differential \(u\Delta\) and induces the identity on
loop cohomology. Every \(\Delta\)-cycle then has a constant
lift.
\end{proof}

\subsection{The equivariant contact spectral sequences and their gravity operations}
\label{sec:eq-contact-gravity}

The pole bound and the power of \(u\) give different filtrations.
Proposition~\ref{prop:u-adic-sequence} starts with loop cohomology
and tests one lifting equation at a time. Here we solve the
equivariant problem separately on each contact layer and study
how the layers fit together. We prove the spectral sequence
assertions of Theorem~\ref{intro:operations}.

Work over \(k=\mathbb Q\) in the integer grading of
Section~\ref{sec:circleobject}. For a pole diagram \(K_\bullet\)
write \(E_r(K_\bullet)\) for its contact spectral sequence.
Our convention is
\[
 E_1^{-P,j+P}(K_\bullet)
   =H^j(\operatorname{cofib}(K_{P-1}\to K_P)),\qquad
 d_r:E_r^{-P,j+P}\longrightarrow E_r^{-P+r,j+P-r+1},
\]
where \(K_{-1}=0\). Thus the column index is minus the
contact weight and \(j\) is the total degree. A spectral
sequence of gravity algebras has the operations of
Theorem~\ref{thm:eqgravity} on each page, adding the contact
weights. They are maps of complexes of degree \(-1\) for
the page differential, and induce the operations of the
following page on cohomology. We use total degrees for signs.

\begin{theorem}[Equivariant contact spectral sequences]
\label{thm:eq-contact-gravity}
Let \(B_\bullet=B_{\Omega,\bullet}\) be the pole diagram of a
smooth complex affine variety with the compactification,
polarization and volume form of Section~\ref{sec:circleobject}.
The contact spectral sequences of \(B_\bullet^-\) and
\(B_\bullet^+[1]\) are spectral sequences of gravity algebras.
Their arc columns on the first page in total degree \(j\) are,
respectively,
\[
  \bigl(H^*(X;k)[[u]]\bigr)^j,\qquad
  \bigl(H^*(X;k)\otimes_k k[u^{-1}]\bigr)^{j+1}.
\]
Here \(k[u^{-1}]\) has powers \(0,-1,-2,\ldots\) of \(u\),
with multiplication by \(u\) killing the constant term.
For \(P>0\), both first pages have
\begin{equation*}\tag{\theequation a}\label{eq:eq-contact-column}
 E_1^{-P,j+P}\simeq
 \bigoplus_{w(\vct)=P}
 H^{j-\mu_\Omega(\vct)}(Q_{\vct};k),\qquad
 Q_{\vct}=S_{I(\vct)}^\circ/H_{\vct}.
\end{equation*}
On each page the operations are obtained by applying the
Gysin maps to the product on the corresponding BV page as in
\eqref{eq:page-gravity}. The connecting map of the periodicity
sequence gives a morphism from the shifted cyclic to the
negative cyclic spectral sequence preserving these operations. On the
first page it induces the above identification in positive
weight and is zero in weight zero.

Both spectral sequences converge strongly, with their
operations, to the cohomology of the respective pole
homotopy colimits. The shifted cyclic abutment is
\(LH^{*,+}_{S^1,\Omega}(X)[1]\). If the realized shifts are
uniformly bounded below, the negative cyclic abutment is
\(LH^{*,-}_{S^1,\Omega}(X)\). The periodic contact spectral
sequence has only its arc column from \(E_1\) onwards and
computes \(H^*(X;k)(\!(u)\!)\), identified under the same
bound with \(LH^{*,\infty}_{S^1,\Omega}(X)\).
\end{theorem}

\begin{proof}
\emph{The layers.}
Put \(L_P=\operatorname{cofib}(B_{P-1}\to B_P)\).
The three circle constructions are exact, so we may apply
each of them to \(L_P\) to compute the corresponding layer.
The equivariant contraction of the arc stage gives the two
weight-zero formulas. For \(P>0\), Theorem~\ref{thm:contactfixed}
gives \eqref{eq:eq-contact-column} for \(L_P^-\). Each summand
is killed by a power of \(u\), and there are finitely many
summands at this weight. Hence \(L_P^\infty\simeq0\).
The triangle
\[
 L_P^-[-2]\xrightarrow{u} L_P^\infty\longrightarrow L_P^+
            \longrightarrow L_P^-[-1]
\]
identifies \(H^{j+1}(L_P^+)\) with \(H^j(L_P^-)\) by its
connecting map. On the arc layer every cyclic cocycle in
the trivial action model lifts to a periodic cocycle, so
this connecting map vanishes there. The periodic assertion
at the level of pages follows as well.

\emph{The Gysin maps on the pages.}
Write \(A_r=E_r(B_\bullet)\) and use \(E_r\) for either
equivariant page, with the shift in the cyclic case. The
two Gysin triangles of Proposition~\ref{prop:cyclic-sequences}
are natural triangles of pole diagrams. Their maps, including
the connecting morphisms, therefore give maps of contact
spectral sequences
\[
       E_r\xrightarrow{p_r} A_r\xrightarrow{e_r} E_r
\]
of contact degree zero and total degrees \(0,-1\), respectively.
Indeed, these triangles give maps of the exact couples by
naturality for \(B_{P-1}\to B_P\to L_P\), with the sign
of the differential on a shifted complex. Thus \(p_r\)
commutes with \(d_r\) and \(e_r\) anticommutes with it.
On the first page these are the Gysin maps of the layers.
In particular
\[
 p_re_r=\Delta_r,\qquad e_rp_r=0,\qquad
 p_ru=0,\qquad ue_r=0
\]
hold for \(r=1\), where \(\Delta_r\) is the rotation on
\(A_r\). They hold on every subsequent page by passing to
cohomology. This argument uses exactness of the Gysin
sequences on the layers only.

\emph{Brackets.}
By \cite[Theorem~1.2 and Section~13]{LM}, \(A_r\) is a BV
algebra, \(d_r\) is a derivation of its product and the
operations on \(A_{r+1}\) are induced by those on \(A_r\).
Consequently
\begin{equation*}\tag{\theequation b}\label{eq:page-gravity}
 g_{s,r}(a_1,\ldots,a_s)
       =e_r\bigl(p_r(a_1)\cdots p_r(a_s)\bigr),\qquad s\ge2,
\end{equation*}
satisfies the gravity identities. Indeed \(\Delta_r p_r=0\),
so the order-two identity applied to the product of the
\(p_r(a_i)\) gives the sum over pairs in the proof of
Theorem~\ref{thm:eqgravity}. Applying \(e_r\) gives that
proof on the page, including the identity with no further
inputs since \(e_r\Delta_r=0\). See also
\cite[Lemma~5.1]{Wang}. The differential satisfies
\[
 d_r g_{s,r}(a_1,\ldots,a_s)=
 -\sum_{i=1}^s(-1)^{\sum_{h<i}|a_h|}
 g_{s,r}(a_1,\ldots,d_ra_i,\ldots,a_s).
\]
This follows by moving \(d_r\) past \(e_r\), using the
derivation rule, and moving it past each \(p_r\). The
induced operation is \(g_{s,r+1}\) by construction. Fusion
adds contact weights and the two maps preserve them. In
particular the operations use the entire diagram, since
the sum of the input bounds can exceed any one of them.

To check the comparison between the two theories, denote the
shifted periodicity connecting map by \(c_r\), and distinguish
the Gysin maps by subscripts \(+,-\). On the first page, in the layer \(L_P\),
lift a cyclic cocycle \(x\) to a Laurent polynomial
\(\widetilde x\) in the periodic complex. Then
\(c_1[x]=[u^{-1}D\widetilde x]\), since
\(D\widetilde x\in uL_P^-\). Its constant term represents
\(p_{+,1}[x]\), as is seen by using \(u^{-1}\widetilde x\)
as the lift for the cyclic Gysin sequence. Starting with a
constant cocycle gives \(c_1e_{+,1}=e_{-,1}\). Thus
\[
              p_{-,r}c_r=p_{+,r},\qquad c_re_{+,r}=e_{-,r}
\]
first on the layers and then on every page. Substitution
in \eqref{eq:page-gravity} proves compatibility.

\emph{Convergence and the limit operations.}
Represent each diagram by successive inclusions of
subcomplexes \(F_PK\), using mapping cylinders, with union
\(K\) representing its homotopy colimit. Put \(F_QK=0\)
for \(Q<0\). For fixed \(P,j\)
the first page is finite dimensional by the formulas above,
also for the arc column since \(H^*(X;k)\) is bounded and
finite dimensional. For \(r>P\) the condition
\(dx\in F_{P-r}K\) says that \(x\) is closed. Writing
\(Z_P^j=\ker(d:F_PK^j\to F_PK^{j+1})\), we then have
\[
 E_r^{-P,j+P}=
 \frac{Z_P^j}{Z_{P-1}^j+
       \bigl(Z_P^j\cap d(F_{P+r-1}K^{j-1})\bigr)} .
\]
The successive boundary spaces have increasing images in
the finite-dimensional term for \(r=P+1\), so they stabilize.
Every primitive in \(K\) has finite pole bound. The stable
quotient is therefore \(\gr_P H^j(K)\) for the exhaustive
filtration by the images of \(H^j(F_PK)\). This is strong
convergence in the sense of \cite[Definition~13.3]{LM}.
Naturality identifies the limiting Gysin maps with the
associated graded maps. The product on \(A_\infty\) is the
associated graded fusion product by \cite[Theorem~1.2]{LM}.
Formula~\eqref{eq:page-gravity} now gives exactly the
associated graded gravity operations formed on the pole
colimits. The identification with full cyclic loop cohomology
follows from the finite strings of nonpositive powers in
Section~\ref{sec:completion-pole}. For negative cyclic and
periodic loop cohomology apply Corollary~\ref{cor:boundedlocalization}.
\end{proof}

\begin{example}[The leading term of a bracket]\label{ex:gravity-symbol}
Compactify \((\mathbb C^*)^2\) by
\((\mathbb P^1)^2\) with all boundary coefficients one.
Take the two inputs of the torus calculation above in their
weight-one columns. In the logarithmic BV algebra their
images under \(p_1\) are \(x\eta_2\) and \(y\). Hence
\(p_1g_{2,1}(a,b)=xy\) in weight two. The obstruction to
multiplying these lifts is already visible on the first
page. In this example rotation preserves each winding
summand separately (Proposition~\ref{prop:eq-tori}), and
the class survives to the limit.
\end{example}

\subsection{The structure theorem for equivariant loop cohomology}
\label{sec:eq-structure}

In the full statement of Theorem~\ref{intro:operations},
periodicity relates the two Gysin factorizations of rotation
on cohomology and on every contact page.

\begin{theorem}[Structure of equivariant loop cohomology]
\label{thm:eq-structure}
Let \(X=M\setminus D\) be smooth complex affine of positive
dimension, with \(M\) smooth projective and \(D=\bigcup_iD_i\)
a reduced simple normal crossings divisor supporting an ample
divisor \(\sum_i k_iD_i\), \(k_i\in\mathbb Z_{>0}\).
Work over \(k=\mathbb Q\). Write \(B_\bullet\) for the pole
diagram for this polarization and \(B=\hocolim_P B_P\).
Use the parity grading or the integer grading of a nowhere
vanishing volume form \(\Omega\) on \(X\). We suppress
\(\Omega\) in the notation when either grading applies.
Put \(|u|=2\) and use \(K[s]^j=K^{j+s}\).

\begin{enumerate}[(i)]
\item \emph{Gysin, periodicity and arcs.}
There are natural exact triangles
\[
\begin{aligned}
 B^-[-2]&\xrightarrow{u}B^-\xrightarrow{\varepsilon}B
                     \xrightarrow{\partial_-}B^-[-1],\\
 B&\xrightarrow{I}B^+\xrightarrow{u}B^+[2]
                     \xrightarrow{\partial_+}B[1],\\
 B^-[-2]&\xrightarrow{u}B^\infty\xrightarrow{q}B^+
                     \xrightarrow{\partial_{\rm per}}B^-[-1].
\end{aligned}
\]
Here \(\varepsilon\) takes the constant coefficient, \(I\)
includes constant terms and \(q\) is the quotient modulo
\(uB^-\). For \(B_{>0}=\operatorname{cofib}(C^*(X;k)
\xrightarrow{\rm arc}B)\) and \(\diamond\in\{-,\infty,+\}\)
the triangles
\[
 C^*(X;k)^\diamond\xrightarrow{\operatorname{arc}^\diamond}
 B^\diamond\longrightarrow B_{>0}^\diamond
 \longrightarrow C^*(X;k)^\diamond[1]
\]
are compatible with the three triangles above. The circle
action on \(C^*(X;k)\) is trivial. All these triangles are
natural also at each pole bound.

\item \emph{Fusion.}
With the shifts in \textup{(i)} understood, the two pairs of
Gysin maps are
\[
\begin{aligned}
 LH^{j,-}_{S^1}(X)&\xrightarrow{p_-}LH^j(X)
                         \xrightarrow{e_-}LH^{j-1,-}_{S^1}(X),\\
 LH^{j+1,+}_{S^1}(X)&\xrightarrow{p_+}LH^j(X)
                         \xrightarrow{e_+}LH^{j,+}_{S^1}(X).
\end{aligned}
\]
These pairs come from \((\varepsilon,\partial_-)\) and
\((\partial_+,I)\), respectively. For \(\sigma\in\{-,+\}\),
\[
 p_\sigma e_\sigma=\Delta,\qquad e_\sigma p_\sigma=0,
 \qquad p_\sigma u=0,\qquad ue_\sigma=0 .
\]
On \(LH^{*,-}_{S^1}(X)\) and \(LH^{*,+}_{S^1}(X)[1]\),
respectively, the graded symmetric operations
\[
 g_s^\sigma(a_1,\ldots,a_s)=
 e_\sigma\bigl(p_\sigma(a_1)\cdots p_\sigma(a_s)\bigr),
 \qquad s\ge2,
\]
have degree \(-1\) and satisfy the gravity identities of
Theorem~\ref{thm:eqgravity}. They land in \(\ker u\) and
vanish on inputs divisible by \(u\). For the images \(F_P\) of the pole stages,
\[
 g_s^\sigma(F_{P_1},\ldots,F_{P_s})
       \subseteq F_{P_1+\cdots+P_s}\cap\ker u .
\]
The periodicity boundary
\(c=H^*(\partial_{\rm per}[1]):
 LH^{*,+}_{S^1}(X)[1]\to LH^{*,-}_{S^1}(X)\)
preserves these operations, with \(p_-c=p_+\) and \(ce_+=e_-\).

\item \emph{Contact pages and convergence.}
In \textup{(iii)} and \textup{(iv)} use the integer grading.
For \(\operatorname{div}_M\Omega=-\sum_i a_iD_i\) put
\[
 w(\vct)=\sum_i k_iv_i,\quad
 \mu_\Omega(\vct)=2\sum_i(1-a_i)v_i,\quad
 Q_{\vct}=S_{I(\vct)}^\circ/H_{\vct}\quad(\vct\ne0).
\]
Write
\[
 A_r=E_r(B_\bullet),\qquad
 E_r^-=E_r(B_\bullet^-),\qquad E_r^+=E_r(B_\bullet^+[1]).
\]
In total degree \(j\) the first pages have arc columns
\[
 (E_1^-)^{0,j}=\bigl(H^*(X;k)[[u]]\bigr)^j,\qquad
 (E_1^+)^{0,j}=\bigl(H^*(X;k)\otimes_k k[u^{-1}]\bigr)^{j+1},
\]
where \(u\) kills the constant term in \(k[u^{-1}]\).
For \(P>0\) both pages have
\[
 (E_1^\sigma)^{-P,j+P}\simeq
  \bigoplus_{w(\vct)=P}H^{j-\mu_\Omega(\vct)}(Q_{\vct};k).
\]
The differential \(d_r\) has bidegree \((r,1-r)\).
There is strong convergence
\[
\begin{aligned}
 (E_r^-)^{p,q}&\ \Longrightarrow\ H^{p+q}(\hocolim_P B_P^-),\\
 (E_r^+)^{p,q}&\ \Longrightarrow\ LH^{p+q+1,+}_{S^1,\Omega}(X).
\end{aligned}
\]
For \(B_\bullet^\infty\) only the arc column remains from
\(E_1\) onwards, with limit
\(H^*(\hocolim_P B_P^\infty)\simeq H^*(X;k)(\!(u)\!)\).
If the realized \(\mu_\Omega(\vct)\) are uniformly bounded
below, then
\[
 H^*(\hocolim_P B_P^\diamond)
      \xrightarrow{\sim} LH^{*,\diamond}_{S^1,\Omega}(X),
                   \qquad \diamond\in\{-,\infty\}.
\]

\item \emph{Gravity operations on the contact pages.}
Let \(\mu_r^{(s)}\) and \(\Delta_r\) be the iterated product
and rotation on the BV page \(A_r\). For every \(r\ge1\)
the maps
\[
 E_r^\sigma\xrightarrow{p_{\sigma,r}} A_r
             \xrightarrow{e_{\sigma,r}} E_r^\sigma,\qquad
 c_r:E_r^+\longrightarrow E_r^-
\]
preserve contact weight and have total degrees \(0,-1,0\),
respectively. They satisfy
\[
\begin{aligned}
 p_{\sigma,r}e_{\sigma,r}&=\Delta_r,&
 e_{\sigma,r}p_{\sigma,r}&=0,&
 p_{\sigma,r}u&=ue_{\sigma,r}=0,\\
 p_{-,r}c_r&=p_{+,r},&
 c_re_{+,r}&=e_{-,r}.&&
\end{aligned}
\]
The map \(c_1\) is zero on the arc column and identifies the
two positive columns at each weight \(P>0\).
Both sequences carry gravity operations
\[
 g_{s,r}^\sigma=e_{\sigma,r}\circ\mu_r^{(s)}
                     \circ p_{\sigma,r}^{\otimes s},\qquad
 c_r g_{s,r}^+=g_{s,r}^-\circ c_r^{\otimes s}.
\]
They add contact weights and satisfy
\[
 d_r g_{s,r}^\sigma(a_1,\ldots,a_s)
 =-\sum_{i=1}^s(-1)^{\sum_{h<i}|a_h|}
      g_{s,r}^\sigma(a_1,\ldots,d_ra_i,\ldots,a_s).
\]
Let \(g_{s,\mathrm{pole}}^\sigma\) be the operation in
\textup{(ii)} formed with the Gysin maps on the pole colimits
in \textup{(iii)}, filtered by the images \(F_P\) of the stages.
Then
\[
 H(g_{s,r}^\sigma)=g_{s,r+1}^\sigma,\qquad
 g_{s,\infty}^\sigma=\gr_F(g_{s,\mathrm{pole}}^\sigma).
\]
Thus the limit gives \(\gr_F(g_s^+)\) unconditionally and
\(\gr_F(g_s^-)\) under the lower bound in \textup{(iii)}.

\item \emph{External products.}
For smooth affine \(X_i\) with volume forms use their integer
gradings and the product volume form. Over \(R=C^*(BS^1;k)\)
there is an equivalence
\[
 B(X_1)^-\widehat\otimes_R^{\mathbf L}B(X_2)^-
      \xrightarrow{\ \sim\ } B(X_1\times X_2)^- .
\]
Here completion is derived \(u\)-adic. Reduction modulo \(u\)
gives the external product of loop complexes.

\item \emph{Families.}
Let \(\mathcal M\to T\) be smooth projective over a smooth
base, with labelled relative simple normal crossings divisor
\(\mathcal D=\bigcup_i\mathcal D_i\) supporting a relatively
ample divisor \(\sum_i k_i\mathcal D_i\) for fixed positive
integers \(k_i\). Put \(\mathcal X=\mathcal M\setminus\mathcal D\)
and choose a nowhere vanishing relative volume form on
\(\mathcal X\) for integer degrees. The assignments
\[
 t\longmapsto LH^{*,\diamond}_{S^1}(\mathcal X_t),\qquad
 t\longmapsto H^*\bigl(B(\mathcal X_t)^-/u^N B(\mathcal X_t)^-\bigr)
 \quad(N\ge1)
\]
are local systems. Parallel transport \(\tau_\gamma\) along a
path \(\gamma:t\to t'\) commutes with the pole transitions
and the triangles of \textup{(i)}, and
\[
 \tau_\gamma\circ g_{s,t}^\sigma
      = g_{s,t'}^\sigma\circ\tau_\gamma^{\otimes s}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}
For \textup{(i)} take the triangles of the short exact sequences
in Proposition~\ref{prop:cyclic-sequences} and apply
Proposition~\ref{prop:arc-triangle} to the arc map.

For \textup{(ii)}, the two factorizations of rotation are
\eqref{eq:gysin-factor-rotation}. Theorem~\ref{thm:eqgravity}
and the pole estimate following its proof give the gravity
identities, the degree and the bounds. To see compatibility
with \(c\), lift a cyclic cocycle \(x\) to \(\widetilde x\)
in \(B^\infty\). Then \(c[x]=[u^{-1}D\widetilde x]\), with
\(D\) the circle differential. Taking the constant coefficient
gives \(p_+[x]\) by lifting \(x\) along \(u\) with
\(u^{-1}\widetilde x\) modulo \(uB^-\). Taking \(x=I(z)\)
for a loop cocycle \(z\) gives \(e_-[z]\). These are the two
identities for \(c\), and substituting them into the bracket
formula proves preservation of all the operations.

For \textup{(iii)}, Theorem~\ref{thm:contactfixed} computes
the negative cyclic layers. On a positive layer the periodic
term vanishes, so the third triangle identifies the shifted
cyclic and negative cyclic columns. The convergence and
limit assertions follow from Theorem~\ref{thm:eq-contact-gravity}
and Corollary~\ref{cor:boundedlocalization}.

For \textup{(iv)}, the Gysin identities in \textup{(ii)}
hold on each layer, hence on successive pages by taking
cohomology. On arcs the action is trivial, so cyclic cocycles
lift to periodic cocycles and \(c_1=0\). In \eqref{eq:page-gravity},
\(d_r\) anticommutes with \(e_{\sigma,r}\), acts by the Leibniz
rule on the product and commutes with \(p_{\sigma,r}\), giving
the stated signs. At the limit this formula composes the
associated graded maps on the pole colimits by
Theorem~\ref{thm:eq-contact-gravity}.

Finally \(B(X_i)^-=B(X_i)^{hS^1}\), so
Theorem~\ref{thm:kunneth} gives \textup{(v)}.
Proposition~\ref{prop:family} gives \textup{(vi)} by applying
the circle constructions to the pole diagram in local
systems. Transport preserves fusion and the Gysin maps,
hence also their composites defining \(g_s^\sigma\).
\end{proof}

\section{Affine space and the order of localization}
\label{sec:eq-affine-line}

We prove the affine-line assertion preceding Theorem~\ref{intro:loc} by computing the equivariant Euler class of each pole inclusion. The same calculation in higher dimension gives a contact layer whose first nonzero equivariant differential occurs at filtration length $n$.

Consider $X=\mathbb A^1$ with volume $dx$ and the standard pole bound.

\begin{proposition}\label{prop:eq-affine-line}
For the affine line one has $B_{dx}^\infty\simeq0$ and
$H^*(\hocolim_P B_{dx,P}^\infty)\simeq k(\!(u)\!)$. Thus the negative cyclic, periodic and cyclic loop cohomology
of the affine line all vanish in this grading.
\end{proposition}

\begin{proof}
Retain coefficients $x_{-P},\ldots,x_N$ in the Laurent expansion of
$x$. This finite factor is a complex vector space with a linear circle
action of the indicated coefficient weights; its equivariant orientation
is canonical. Its normalized dualizing complex computes $k[2P]$ with
the trivial action, by equivariant contraction, compatibly with increasing
$N$. Passing from $P$ to $P+1$ is the inclusion of the hyperplane
$x_{-P-1}=0$ with complex normal line of weight $-P-1$.
The normalized proper trace is its Gysin map
\cite[Example~4.8]{LM}. Under equivariant contraction to the origin the
Gysin map is multiplication by the Euler class of the normal line.
In the frame convention of Section~\ref{sec:finite-models} the
line with coefficient of weight $w$ is $\mathcal O(w)$: for
$w=1$ the pair $(z,x)$ specifies the functional on the tautological
line sending $z$ to $x$. Thus its complex Euler class is $-wu$,
where $u=c_1(\mathcal O(-1))$. Here the normal Euler class is
$(P+1)u$. Indeed restriction to the origin pulls the complex Thom
class back to this class and induces an isomorphism for both
vector spaces. The orientation change used for the auxiliary
projective hyperplanes applies only to those hyperplanes.

After forgetting the action, the transition vanishes, so the filtered
colimit is acyclic. Forgetting the action detects equivalences of circle
complexes, whence its three derived equivariant theories vanish.
On individual periodic stages $(P+1)u$ is invertible over $k(\!(u)\!)$
after the indicated degree shift; their colimit is identified with
stage zero. In contrast, modulo $u^N$ every composite of $N$
successive transitions vanishes. This gives the discrepancy directly
on the pole system.
\end{proof}

\subsection{A contact stratum with a higher circle differential}
The same coordinates give a geometric instance in which the degree
$-1$ BV operator on a contact layer cannot determine its negative cyclic cohomology.
Take $X=\mathbb A^n$, $n\ge2$, and compactify by a hyperplane in
$\mathbb P^n$. The exact pole-$P$ stratum for $P>0$ has leading
coefficient in $\mathbb C^n\setminus0$. The remaining coefficients
are vector-space factors. For $dx_1\wedge\cdots\wedge dx_n$ the shift is $\mu=-2nP$. Up to this shift,
its circle complex therefore computes cochains on $S^{2n-1}$ with
the weight $-P$ scalar action. Indeed the finite coefficient factors
are smooth, so their normalized dualizing complexes are shifted
constant sheaves, and contraction to the leading coefficients is
equivariant.
In the Borel construction this is the sphere bundle of the direct
sum of $n$ copies of the weight-$-P$ line over $BS^1$. Its Euler
class is $(Pu)^n$. The Gysin sequence gives negative cyclic
cohomology $k[[u]]/(u^n)$, up to the common grading shift.

To fix the transgression sign, orient the sphere as the boundary
of the complex unit ball. Start over $\mathbb Q$, extend
the finite Borel models to $\mathbb R$, and let
$\theta=\operatorname{Im}\sum\bar z_j\,dz_j/(2\pi)$ on the sphere.
Then $\theta(d\theta)^{n-1}$ has integral one, by integration over
the Hopf fibres, and $\iota\theta=-P$. In the invariant Cartan
model with the sign of Section~\ref{sec:finite-models},
\[
 (d+u\iota)\left(\sum_{j=0}^{n-1}(Pu)^j
                \theta(d\theta)^{n-1-j}\right)=-(Pu)^n .
\]
Indeed consecutive terms cancel and $(d\theta)^n=0$. This also
computes the rational differential and hence its extension to
any field of characteristic zero. Thus
the oriented generator transgresses to $-P^n u^n$ in the
$u$-filtration. Its first BV
operator vanishes for degree reasons. The differential at filtration
length $n$ is indispensable on this stratum.

\section{Winding states on punctured curves}
\label{sec:punctured-curves}

We compute negative cyclic and periodic loop cohomology of a hyperbolic affine curve, as outlined in the discussion of the Gysin maps in Section~\ref{intro:fusion-lifts}. Each puncture contributes a weighted circle. Its multiplicity can be read from the Gysin connecting map and, on the three-punctured sphere, from fusion.

Let $C=\overline C\setminus D$, where $\overline C$ is a smooth
connected projective curve, $D$ is nonempty and finite, and
$2g(\overline C)-2+|D|>0$. Assume that a meromorphic one-form
$\Omega$ is regular and nowhere zero on $C$. Set
\[
 a_p=-\operatorname{ord}_p(\Omega),\qquad
 s_{p,m}=2(1-a_p)m\quad(p\in D,\ m\geq1).
\]
We use rational coefficients. Write $y_{p,m}$ for a generator of
degree $s_{p,m}$, and $\theta_p$ for the class evaluating to one on
the positive circle in a local coordinate at $p$.

\begin{proposition}\label{prop:punctured-equ}
As a graded $\mathbb Q[[u]]$-module the negative cyclic loop
cohomology of $C$ is
\[
 LH^-_{S^1,\Omega}(C)\cong H^*(C;\mathbb Q)[[u]]
 \oplus\bigoplus_{p\in D,\ m\geq1}\mathbb Q\,y_{p,m},
 \qquad u y_{p,m}=0.
\]
After inverting $u$ it is $H^*(C;\mathbb Q)(\!(u)\!)$.
For the Gysin connecting morphism
$\partial:LH_\Omega^j(C)\to LH^{j-1,-}_{S^1,\Omega}(C)$ coming from reduction modulo
$u$, the nonzero sector maps are
\[
 \partial(\theta_p y_{p,m})=m y_{p,m}.
\]
Here $y_{p,m}$ also denotes its reduction in loop cohomology.
\end{proposition}

\begin{proof}
By \cite[Propositions~23.2 and~23.4]{LM}, the arc locus and the
positive contact loci are clopen at every pole stage, and on each old
summand the transition is the identity trace. Rotation preserves this
decomposition. Scaling the arc variable by a real number in $[0,1]$
retracts the arc summand equivariantly to $C$ with trivial action.
At label $(p,m)$ a local coordinate is
$t^m(c_0+c_1t+\cdots)$ with $c_0\ne0$. The equivariant retraction
which removes the tail and normalizes $|c_0|$ leaves the weight-$m$
circle. Its normalizing shift places $1$ in degree $s_{p,m}$.
The Borel quotient of that circle has the homotopy type of
$B\mu_m$, with rational cohomology $\mathbb Q$ concentrated in degree
zero.

One must still account for completion after taking the union over
pole stages. On the two-dimensional cohomology model of each
positive sector the completed complex has differential
\[
 D(\theta_p y_{p,m})=mu\,y_{p,m},\qquad D(y_{p,m})=0.
\]
Indeed the first circle operation is slant with rotation of degree
$m$; every further transferred operation has degree at most $-3$
and vanishes on these two adjacent degrees. Transfer can be performed
separately on the clopen summands. In the completed direct sum the
coefficient of each power of $u$ has finite contact support. All
positive powers on the $y$-part are boundaries: divide their
coefficients by $m$ on each sector and lower the exponent of $u$ by
one. This preserves coefficientwise finite support and leaves exactly
the finite-support $u^0$ term. Lifting $\theta_p y_{p,m}$ and dividing
its differential by $u$ gives the connecting map.
\end{proof}

\paragraph{A once-punctured elliptic curve.}
Take $C=E\setminus\{p\}$ with a nonzero holomorphic differential on the
elliptic curve $E$. Then $s_{p,m}=2m$.
There are two degree-one arc classes and a single degree-zero arc
class. Consequently the Poincar\'e series of $LH^-_{S^1,\Omega}(C)$ is
\[
 \sum_{j\geq0}\dim_{\mathbb Q}LH^{j,-}_{S^1,\Omega}(C)s^j
     =\frac{1+2s+s^2}{1-s^2}.
\]
In each positive even degree the two generators have different
behavior under $u$: one continues the arc tower and the other
is the winding state at that degree.

\paragraph{A three-punctured sphere.}
Let $C=\mathbb P^1\setminus\{0,1,\infty\}$ and
$\Omega=dz/(z(z-1))$. Then $s_{0,m}=s_{1,m}=0$ and
$s_{\infty,m}=2m$. Thus $LH^{0,-}_{S^1,\Omega}(C)$ already contains two
countable families of $u$-torsion classes. The fusion product detects
the punctures separately. Write $r:LH^-_{S^1,\Omega}(C)\to LH^*_\Omega(C)$ for reduction
and view $b\in H^1(C;\mathbb Q)$ as an arc class in $LH^-_{S^1,\Omega}(C)$.
For $\ell_p$ a positively oriented small circle about $p$, the fusion
formula \cite[Proposition~23.4(ii)]{LM} gives
\[
 \partial\big(r(b)\star r(y_{p,m})\big)
    =m\langle b,[\ell_p]\rangle\,y_{p,m}.
\]
For the class pulled back from the positive generator of
$H^1(\mathbb C^*;\mathbb Q)$ by $z:C\to\mathbb C^*$, the three
coefficients at $0,1,\infty$ are $m,0,-m$. This calculation uses
fusion on loop cohomology between the two Gysin maps and
does not require a product on negative cyclic loop cohomology.

\paragraph{Local Floer comparison.}
The boundary Reeb circles of a compact core have zero-dimensional
contact distribution. All their iterates are therefore good orbits.
For the $m$-fold iterate, the local equivariant Floer calculation
of \cite[Proposition~6.2]{Zhao} gives a two-generator differential
with sole nonzero coefficient $\pm mu$. Orienting the generators to
fix the sign identifies its completed local complex with the
$(p,m)$ complex above. This checks the multiplicity in the Gysin map
at each individual end.

\section{A smooth plane cubic and a secondary differential}
\label{sec:plane}

We give the calculation for Example~\ref{intro:plane-cubic}. First we compute
the secondary differential for the powers of \(u\) on one
contact layer. The de Rham BV calculation and periodic
localization then determine its global rank and negative
cyclic loop cohomology. Finally we show why all differentials
between contact layers vanish.

Let $E\subset\mathbb P^2$ be a smooth cubic, $X=\mathbb P^2\setminus E$,
$A=E$, and $\operatorname{div}\Omega=-E$. A single positive contact
layer of order $m$ already exhibits an equivariant extension. Let
$S\to E$ be the unit circle bundle of the normal line. The effective
circle acts freely on $S$ and source rotation is its $m$th power.
Theorem~\ref{thm:contactfixed} identifies the negative cyclic cohomology
of the layer with $H^*(E;k)$; the action of $u$ on this space
is, up to the orientation convention, multiplication by
$c_1(N_{E/\mathbb P^2})/m$. In particular $u^2$ acts by zero and
$u$ acts nontrivially. Indeed the principal normal circle bundle has
Euler number $E^2=9$. Pullback of its Euler class to the homotopy
quotient factors through multiplication by $m$ on $H^2(BS^1)$,
up to the sign for a right versus a left bundle action.

Choose an angular connection form $\theta$ with unit circle period and
write $d\theta=e\,\pi^*\omega$ with $\int_E\omega=1$ and $|e|=9$,
choosing curvature and orientations consistently. After extension
to $\mathbb R$ use invariant forms and $d+u\iota$ for the Cartan
differential of the weight-$m$ action, so $\iota\theta=m$. Omit
$\pi^*$ from the notation. On the top class the calculation is
\[
 (d+u\iota)\left(\theta\wedge\omega-\frac{m}{e}u\theta\right)
          =-\frac{m^2}{e}u^2.
\]
The unit and the top class survive $d_1$ in the unrestricted
$u$-filtration of this layer. Indeed $H^1(S)$ is pulled back from
$E$, and $\omega$ is exact on $S$. Thus this coefficient computes a
nonzero $d_2$. It arises from the Euler class of the normal bundle.

There is a global consequence using the full BV computation in
\cite[Theorem~9.1]{DR}. Put $V=H^1(E;k)$, $P=k[z]$ with
$z$ a lift of the contact-one unit. Write the loop cohomology groups
in degrees $0,1,2,3$ as $P,P\otimes a(V),P\otimes b(V),Pc$.
The only nonzero component of rotation is
$\Delta(f(z)b(\alpha))=f'(z)a(\alpha)$, and $X$ has no further
loop degrees. Tate twists are suppressed here.
\begin{proposition}\label{prop:plane-secondary}
In the periodic $u$-spectral sequence of $X$, suppressing the
invertible powers of $u$, the only possible differential after
$d_1$ is
\[
          d_2(fc)=u^2 D(f),\qquad D:P\longrightarrow P.
\]
The $k$-linear map $D$ is injective with one-dimensional cokernel.
In particular the periodic loop complex of this smooth affine surface is
not obtained by putting $u\Delta$ on its loop cohomology algebra with
zero underlying differential.
\end{proposition}
\begin{proof}
The previous formula for $\Delta$ and surjectivity of differentiation
on $P$ give the $E_2$ coefficient spaces $P,0,V,Pc$ in degrees
$0,1,2,3$. The differential increasing the $u$ exponent by $r$ changes
the loop cohomology degree by $1-2r$. This proves the assertion about possible
differentials. The sequence converges degreewise: the tower of truncated negative cyclic loop complexes
has a uniform lower bound and loop cohomology is supported
in the four rows above. Localizing this spectral sequence is exact,
and the same four rows bound the resulting filtration in each degree.
By Corollary~\ref{cor:boundedlocalization}, its limit is
$H^*(X;k)(\!(u)\!)$. The Gysin sequence for $E\hookrightarrow\mathbb P^2$
gives $H^0(X)=k$, $H^2(X)\cong H^1(E)$ as vector spaces and
no other cohomology. Periodic loop cohomology vanishes in odd degrees, so
$\ker D=0$. In each even total degree the limit has dimension three, and its
contribution from the row $V$ has dimension two. This leaves
$\dim\operatorname{coker}D=1$.
\end{proof}

\begin{corollary}\label{cor:plane-negative}
Put $R=k[[u]]$ in the graded convention. As a graded $R$-module the
negative cyclic loop cohomology $LH^{*,-}_{S^1,\Omega}(X)$ of the
plane cubic complement is noncanonically
isomorphic to
\[
  R\ \oplus\ (V\otimes R)[-2]\ \oplus   (P\otimes V\otimes R/(u))[-1]\ \oplus   (\operatorname{im}D\otimes R/(u^2)).
\]
In this formula $P$, $V$ and $\operatorname{im}D$ in the tensor factors
are vector spaces in degree zero. Thus the winding contributions include
both length-one and length-two $u$-torsion.
\end{corollary}
\begin{proof}
Split the underlying complex onto its cohomology over $k$ and transfer
the complete differential by the homological perturbation lemma
\cite[\S2.4]{Crainic}. Modulo $u^N$ the transfer is a finite sum, and the sums are compatible in $N$.
On the resulting four-row model $\delta_1$ is the displayed rotation.
The only possible further component is $\delta_2:Pc\to P$, which
equals the map of Proposition~\ref{prop:plane-secondary} after the
factor $u^2$ is taken out. Indeed $\delta_1$ vanishes on $Pc$ and no
$\delta_1$-boundary enters degree zero in loop cohomology. This leaves two
disjoint two-term blocks. The first maps the degree-two $P\otimes V$
to degree one by $u$ times differentiation; the kernel of differentiation
is $V$ and its image is all of $P\otimes V$. The second maps the
degree-three $Pc$ to degree zero by $u^2D$. Choose a vector-space
complement of $\operatorname{im}D$ in $P$. Its dimension is one and
it gives the remaining free generator. Taking cohomology of the
two blocks proves the formula.
\end{proof}

\begin{proposition}[Contact degeneration for the plane cubic complement]
\label{prop:plane-contact}
Let \(E\subset\mathbb P^2\) be a smooth plane cubic,
\(X=\mathbb P^2\setminus E\), \(A=E\) and
\(\operatorname{div}\Omega=-E\). With rational coefficients
the contact spectral sequences for
\(LH^{*,-}_{S^1,\Omega}(X)\) and \(LH^{*,+}_{S^1,\Omega}(X)[1]\)
both degenerate at \(E_1\) as spectral sequences of gravity
algebras. Each positive column in total degree \(j\) is
\(H^j(E;k)\).
\end{proposition}

\begin{proof}
All contact shifts are zero, so the convergence and the
column description follow from
Theorem~\ref{thm:eq-contact-gravity}. To separate consecutive
degrees, choose a flex \(o\) as the origin of \(E\).
Inversion \(\iota\) preserves
\(\mathcal O_E(1)\simeq\mathcal O_E(3o)\). Since the
embedding is given by the complete linear system, \(\iota\)
extends to a projective involution of the pair. It preserves
each pole bound and commutes with source rotation. Its
pullback of \(\Omega\) is a nonzero constant multiple of
\(\Omega\), since their divisors coincide. Hence the volume
index is unchanged. Transport of the normalized traces as
in Proposition~\ref{prop:geometriccircle} gives an involution
of the pole diagram with its circle action. The normal
orientations used in the contact comparison are complex,
so on each positive column the action is just pullback on
\(H^j(E;k)\), namely \((-1)^j\).

Suppose \(d_r\) is the first nonzero differential in either
sequence. It raises total degree by one and commutes with
\(\iota\), so it vanishes between positive columns. No
differential leaves the arc column. In the negative cyclic
sequence every positive column is killed by \(u^2\), whereas
the arc column \(H^*(X;k)[[u]]\) is \(u\)-torsion-free.
Thus \(u\)-linearity rules out a differential into this
column.

For the shifted cyclic sequence the arc target of a
differential from total degree \(j\ge0\) is
\[
             \bigoplus_{a\ge0}u^{-a}H^{j+2+2a}(X;k).
\]
By the divisor Gysin sequence used in
Proposition~\ref{prop:plane-secondary}, only \(j=a=0\)
can contribute. The residue isomorphism
\(H^2(X;k)\simeq H^1(E;k)\) is equivariant for \(\iota\)
(we suppress the Tate twist). Inversion acts by \(-1\) on
this target and by \(+1\) on the source \(H^0(E;k)\).
This excludes the last possible differential. The gravity
operations therefore pass unchanged to the associated
graded in both cases.
\end{proof}

The nonzero \(d_2\) of Proposition~\ref{prop:plane-secondary}
measures a failure to solve the next lifting equation in
\(u\). It occurs already on a single winding layer, where the
Euler number is \(9\). The contact differentials instead link
\emph{different} layers. Their vanishing determines the
associated graded for contact and by itself gives no
splitting of the filtered \(k[[u]]\)-module.

\section{Weights and higher rotation}\label{sec:cyclic-weights}

The primary rotation of Section~\ref{sec:circleobject} need not
determine the higher operations. The example of a smooth plane
cubic in Section~\ref{sec:plane} illustrates the distinction.
Here we give a purity criterion that eliminates the higher
operations and identifies the filtration on periodic loop cohomology
with a weight filtration. We apply it to prove the smooth
circle model and the cohomology formula in Theorem~\ref{intro:forms}.

We work in the volume grading. Write \(B_P=B_{\Omega,P}\),
\(B=B_\Omega\), \(L^q=H^q(B)\), and let
\(H^q_\Delta(L)\) denote the homology in degree \(q\) of
the degree \(-1\) operator \(\Delta\). All cohomology groups
have rational coefficients unless otherwise indicated.
A Tate twist \((-1)\) increases weight by two.

\begin{proposition}[Hodge structures on the finite approximations]
\label{prop:cyclic-Hodge}
For every \(P\) the tower of derived restrictions
\(T_{d+1}(B_P)\to T_d(B_P)\) has a lift to bounded complexes
of mixed Hodge structures, compatible with the pole maps.
The \(u\)-filtration lifts, with successive quotients
\(B_P^{\rm H}(-p)[-2p]\) for \(0\le p\le d\), where
\(B_P^{\rm H}\) is the complex in \cite[Section~6.1]{DR}.
The maps multiplying by \(u\) lift with the shift and twist
of \(u\), namely degree two and type \((1,1)\).
The arc map lifts from the constant action on \(X\).
\end{proposition}

\begin{proof}
\emph{Descent of the whole rotation diagram.}
Use algebraic frames in \eqref{eq:borel-actions}. Write
\(E_d^{\rm alg}=\mathbb A^{d+1}\setminus0\); the associated
family on \(\mathbb P^d\) is obtained from
\(E_d^{\rm alg}\times F_P\mathscr L X\) by the identifications
\((z,\gamma)\sim(z\lambda,r_\lambda\gamma)\),
\(\lambda\in\mathbb G_m\). This notation means gluing on
the standard affine charts. We use Hodge modules only on
finite-type bases.

Here are the descent data explicitly. In degree \(r\) of
the frame nerve the base is
\[
           E_d^{\rm alg}\times\mathbb G_m^r .
\]
The \(r+1\) successive frames are \(z,z\lambda_1,\ldots,
z\lambda_1\cdots\lambda_r\). In each frame take the
relative compact-support object of
\cite[Sections~2 and~6.1]{DR}; in a finite factor its term is
\(g_!\mathbb Q_F(e)[2e]\), where \(g:F\to T\) is the map
to the base and \(e=\delta_{F/T}\) excludes the base dimension.
Transport the atlas of each frame to the first one by
the corresponding product of multipliers. These are families
of algebraic rotations preserving the relative indices by
\cite[Section~6.1]{DR}. Compare their trace nerves by the
multiple common refinement. Each comparison with one fewer
atlas is an equivalence by atlas descent in
\cite[Section~2]{DR}; the comparisons include any prescribed
finite chain of pole cuts. Deleting a frame forgets its atlas,
with transport to the next frame when the first one was
deleted. Repetition uses the diagonal. Multiplication and
insertion of the identity on the parameter factors give
these same operations by base change. Indeed the frames
are related by actual automorphisms of the presented family,
and the common fibre products of atlases commute with those
base changes. The coherent trace, refinement and base-change
diagrams of \cite[Section~2]{DR} apply before realization,
so this specifies the entire descent datum, not only its
first comparison on \(\mathbb G_m\).

Equivalently pull these comparisons back along the algebraic
sections of the frame bundle on the standard opens, with their
algebraic transition functions on the intersections, and
use Zariski descent. The resulting object \(E_{P,d}\) is
bounded since on each open it is the constant complex with
fibre the normalized compact-support object at pole \(P\).
Here one uses \cite[Theorem~4.1.1 and the discussion preceding
Proposition~4.1.4]{TubachCyc}; the bundle itself admits local
sections. Put
\[
 \mathcal H_{P,d}=\mathbb D_{\mathbb P^d}E_{P,d}(-d)[-2d],
 \qquad
 A_{P,d}=R\Gamma(\mathbb P^d,\mathcal H_{P,d}).
\]
Thus \(\mathcal H_{P,d}\) is locally pulled back from
\(B_P^{\rm H}\); duality has cancelled the dualizing factor
of the base. This description commutes with pulling the frame
bundle back to a smaller projective space: locally it is the
dual of a pulled-back finite complex, and the same assertion
on intersections follows by dualizing the comparison of
relative compact-support objects. On arcs the projection
to the centre is rotation invariant and the finite jet bundles
have affine fibres. The affine trace gives the constant
coefficient complex \(R\Gamma(X,\mathbb Q)\) over the
projective space, with its ordinary Hodge structure.

\emph{Rational comparison.}
By \cite[Proposition~4.2.6]{TubachCyc} rational realization
commutes with the displayed finite-type operations, including
the duality on bounded objects and proper direct image.
Pull the realized descent diagram back along the map of nerves
\[
      E_d\times(S^1)^r\longrightarrow
              E_d^{\rm alg}(\mathbb C)\times(\mathbb C^*)^r
\]
induced by the unit frames. Both nerves lie over the same
base and have local sections there. On degree \(r\) this
is exactly the restriction of the normalized rotation diagram
over \((\mathbb C^*)^r\) in
Proposition~\ref{prop:geometriccircle}. It uses all the
multipliers, not their actions on individual stalk cohomologies.
Consequently the section complex realizes
\eqref{eq:borel-actions} with the same circle object, as a
diagram in the pole bound and under coordinate inclusions.

\emph{The two hyperplanes.}
For \(d>0\), restriction to \(z_d=0\) gives
\(A_{P,d}\to A_{P,d-1}\). The complement of \(Z_d\)
retracts onto that hyperplane. Restriction from this complement
is an equivalence also in Hodge complexes, by conservativity
of rational realization and local constancy in the derived
sense. Purity at \(Z_d\) therefore identifies the fibre with
\(B_P^{\rm H}(-d)[-2d]\). For \(z_0=0\) use minus the
complex Gysin map
\[
          A_{P,d-1}(-1)[-2]\longrightarrow A_{P,d}.
\]
It exists by purity since coefficients are locally pulled
back from a point. Intersect this first-coordinate hyperplane
with the successive last-coordinate flags. The squares
are transverse until the disjoint point, so Gysin extension
restricts to the corresponding Gysin extension on each flag
and to zero at the disjoint point. The base-change comparisons
compose along the flag, by the functoriality of the Thom
class in the normal line. All arrows commute with the pole
maps.

The two maps realize reduction and multiplication by
\(u=c_1(\mathcal O(-1))\), respectively, by the scalar
Thom calculation following \eqref{eq:borel-actions}.
For precision, that calculation identifies the whole tower
of restrictions, since a line is freely generated by its
consecutive arrows. It identifies the extension as a map
of towers as well. Indeed, before tensoring with the circle
coefficients take \(R=\mathbb Q[u]\), \(D_j=R/u^{j+1}\).
In a square with the extension \(D_{j-1}[-2]\to D_j\)
followed by restriction to \(D_{j-1}\), the possible
ambiguity in the comparing homotopy lies in
\(\operatorname{Hom}^{-1}_{D(R)}(D_{j-1}[-2],D_{j-1})=0\):
the free resolution has generators in degrees \(2,2j+1\),
and the target has neither degree \(1\) nor degree \(2j\).
There are no relations between distinct paths of consecutive
arrows in the line. Tensoring this scalar comparison with
the fixed-point complex of the pole diagram now identifies
the squares with the quotient and multiplication squares.
Taking fibres of the maps to all shorter truncations thus
realizes the actual \(u\)-filtration, with the indicated
successive quotients and twists.
\end{proof}

\subsection{Purity and the periodic filtration}

Suppose now that \(\operatorname{div}_M\Omega=-D\).
Give the periodic loop cohomology group
\[
           V^m=LH^{m,\infty}_{S^1,\Omega}(X)=H^m(B^\infty)
\]
the decreasing filtration
\[
        U^p V^m=\operatorname{im}\bigl(
          H^m(u^p B^-)\longrightarrow V^m\bigr),\qquad p\in\mathbb Z .
\]
This need not be the filtration by powers on the arc side
of periodic localization.

\begin{theorem}[Purity criterion]\label{thm:cyclic-purity}
Assume that \(L^q\) is ind-pure of type \((q,q)\) for every \(q\).
Then \(V^m\) has a mixed Hodge structure with
\begin{align}
  \bigoplus_{j\equiv m\ (2)}
       H^j(X)\bigl((j-m)/2\bigr)
      &\ \xrightarrow{\ \sim\ }\ V^m ,
        \qquad x\longmapsto u^{(m-j)/2}\,\operatorname{arc}(x),
                     \label{eq:cyclic-arc}\\
  U^p V^m&=W_{2(m-p)} V^m,\qquad
  \gr_U^p V^m\simeq H_\Delta^{m-2p}(L)(-p).
                     \label{eq:cyclic-weight}
\end{align}
In particular \(X\) has Hodge--Tate cohomology and there is a
canonical isomorphism of pure Hodge structures
\begin{equation}\label{eq:cyclic-Delta}
  H_\Delta^q(L)\ \simeq\
     \bigoplus_{j\equiv q\ (2)}
       \bigl(\gr^W_{j+q}H^j(X)\bigr)\bigl((j-q)/2\bigr).
\end{equation}
As a circle complex over \(\mathbb Q\), \(B\) is equivalent to
\((L,0,\Delta)\), inducing the identity on loop cohomology.
This last assertion is unfiltered for contact and does not
assert a multiplicative splitting.
\end{theorem}

\begin{proof}
\emph{The two ends of the Laurent series.}
For each \(P\) the cohomology of \(B_P\) is supported
in \([0,2n]\), independently of \(P\). Indeed all shifts are
zero and the first contact page uses the cohomology of smooth
complex \(n\)-folds. The same holds for \(B\) by exactness.
For integers \(a\le b\) the finite window
\(u^aB^- /u^{b+1}B^-\) is computed in Hodge complexes by
\[
       \operatorname*{colim}_P A_{P,b-a}(-a)[-2a].
\]
Here and below filtered colimits of cohomology groups are taken
in ind-mixed Hodge structures. The upper endpoint increases by
using the restriction tower; to decrease the lower endpoint
with the upper one fixed use the shifted Gysin extension.
These are respectively inverse and direct systems, compatible
by Proposition~\ref{prop:cyclic-Hodge}.

For fixed \(m\), take \(b\) so large that \(2(b+1)>m+1\).
Then \(H^m(u^a B^-)\) is computed by this window; its omitted
tail has cohomology in degrees at least \(2(b+1)\), by
Proposition~\ref{prop:u-adic-sequence}. This bound holds
uniformly for the pole stages. Now decrease \(a\) until
\(2n+2(a-1)<m-1\). Adding any further column on the left
does not change degree \(m\), since that column has no
cohomology in degrees \(m-1,m\). Thus the window computes
\(V^m\) itself and also the filtration on it: inside the
window take the images from the subwindows starting at \(p\),
and outside the window the filtration is full or zero.
Equivalently one can take the inverse limit on the right
first, then the filtered colimit on the left. The same
bounds allow a single window for any finite range of total
degrees. This proves stabilization after completion on the
full pole colimit, not only after localization at a fixed
pole stage. On arcs the projective space has the usual basis
\(1,u,\ldots,u^d\) of Tate classes. The arc map is therefore
a morphism of mixed Hodge structures as in
\eqref{eq:cyclic-arc}. It is an isomorphism by
Corollary~\ref{cor:boundedlocalization}. In particular the
ind-object \(V^m\) is finite dimensional.

\emph{Weights.}
The finite window gives a spectral sequence in ind-mixed Hodge
structures. In total degree \(m\), writing \(q=m-2p\), its
first page and first differential are
\[
     u^p L^q(-p),\qquad d_1=u\Delta ,
\]
where the displayed \(u^p\) labels the column, not a second
twist. Its type is \((q+p,q+p)\). At a differential \(d_r\)
the new indices are \(p+r,q-2r+1\). The target type differs
from the source by \(1-r\) in each index. Subquotients retain
their types, so every \(d_r\), \(r\ge2\), vanishes.
Choose the window containing all potentially nonzero columns
in degrees \(m-1,m,m+1\) in its interior. Then \(E_2\) in
degree \(m\) is precisely the homology of the two-sided
\(u\Delta\), without an edge correction.
The graded pieces have weights \(2(m-p)\), strictly
decreasing as \(p\) increases. Strictness of \(W\) in short
exact sequences therefore gives \eqref{eq:cyclic-weight}.
This proves the Hodge--Tate assertion by
\eqref{eq:cyclic-arc}. Taking \(\gr^W_{2q}\) of that same
isomorphism for \(m=q\), and using \(p=0\) in
\eqref{eq:cyclic-weight}, gives \eqref{eq:cyclic-Delta}.
In particular the direct sum comes from the different
ordinary degrees on the arc side. No splitting of the
weight filtration on any \(H^j(X)\) is used.

\emph{Eliminating the higher operations.}
Split the underlying loop complex onto its cohomology over
\(\mathbb Q\) and transfer its circle differential. For a
contraction \((i,\pi,h)\) with \(dh+hd=1-i\pi\) and
perturbation \(\delta=D-d\), the transferred differential is
\(\pi\delta(1+h\delta)^{-1}i\), with inclusion
\((1+h\delta)^{-1}i\). These are the formulas of
\cite[\S2.4]{Crainic} with the opposite sign for the homotopy.
Since \(\delta\) is divisible by \(u\), the series are finite
modulo every power of \(u\) and compatible under truncation.
The resulting model on \(L[[u]]\) has differential
\(u\Delta+u^2 d_2+\cdots\), where here the \(d_i\) denote
coefficients of the differential.

Suppose all terms from \(u^2\) through \(u^{r-1}\) have
been removed. Squaring the differential gives
\(\Delta d_r+d_r\Delta=0\). The induced map of \(d_r\) on
\(H_\Delta(L)\), multiplied by \(u^r\), is the \(r\)-th
periodic differential: represent a class by a
\(\Delta\)-cycle and compute the first surviving coefficient.
The preceding changes of variables are the identity modulo
\(u\) and preserve the window spectral sequences. Thus this
induced map vanishes. Over the field, split the complex
\((L,\Delta)\) into homology and contractible pairs.
A map inducing zero on homology is nullhomotopic, so
\(d_r=\Delta h_r-h_r\Delta\), with \(|h_r|=2-2r\).
The change
\[
      D\longmapsto
      (1+u^{r-1}h_r)D(1+u^{r-1}h_r)^{-1}
\]
removes the coefficient of \(u^r\). The successive changes converge \(u\)-adically and
are the identity at \(u=0\). This is a circle
equivalence, not a conclusion from equality of periodic ranks.
\end{proof}

\section{Differential forms on the affine loop mirror}\label{sec:intrinsic-smooth}

We prove the cohomological mirror symmetry statements of Theorem~\ref{intro:forms}.
The smooth case identifies rotation with differentiation and
arcs with logarithmic forms. For surfaces we explain how the
exceptional curves of a resolution contribute when the mirror
is singular. Write \(n=\dim X\) and retain \(L^q=LH^q_\Omega(X)\).

Assume \(M\) connected, \(\operatorname{div}_M\Omega=-D\),
and that \(D\) has a zero-dimensional stratum. As throughout,
\(D\) supports an ample divisor. Put
\(Y=\operatorname{Spec}(L^0\otimes\mathbb C)\)
and assume \(Y\) smooth. We do not assume that the loop
mirror of \(Y\) is \(X\).

\begin{corollary}[The circle complex and mirror periods]
\label{cor:circle-deRham}
The conclusions of Theorem~\ref{thm:cyclic-purity} hold.
Over \(\mathbb C\), after forgetting the contact filtration,
the loop complex with its circle action has the mixed model
\[
  C^q=\Gamma(Y,\Omega_Y^{n-q}),\qquad d_0=0,\quad d_1=d_{\rm dR}.
\]
In particular there are canonical vector-space identifications
\begin{equation}\label{eq:cyclic-Y}
 H_{\rm dR}^{n-q}(Y)\ \simeq\
     \bigoplus_{j\equiv q\ (2)}
       \gr^W_{j+q}H^j(X;\mathbb C).
\end{equation}
In this model the negative cyclic loop cohomology
\(LH^{*,-}_{S^1,\Omega}(X;\mathbb C)\) is
\(\ker d_1\oplus uH(C,d_1)[[u]]\);
multiplication by \(u\) on the constant term passes to
cohomology. Thus the \(u\)-torsion is killed by \(u\)
and is identified with exact forms.
\end{corollary}

\begin{proof}
Theorem~1.8 of \cite{LM} identifies \(L^\bullet_{\mathbb C}\)
with global polyvectors on \(Y\), hence with a torsion-free
module. By \cite[Theorem~1.5]{DR}, \(L^q\) is ind-pure of type \((q,q)\).
Apply Theorem~\ref{thm:cyclic-purity}. In the notation of
\cite[Theorem~B]{ILMCyc}, let \(\sigma_q\) be the comparison
by iterated brackets and \(\eta\) the volume dual to the
symbol of the arc class of \(\Omega\). For
\(\xi=V_1\wedge\cdots\wedge V_q\) put
\(I_q(\xi)=\iota_{V_q}\cdots\iota_{V_1}\eta\).
The divergence convention is
\[
      I_{q-1}\sigma_{q-1}(\Delta a)
           =(-1)^{q-1}d_{\rm dR} I_q\sigma_q(a).
\]
Thus \(\beta_q=(-1)^{q(q-1)/2}I_q\sigma_q\)
intertwines \(\Delta\) and \(d_{\rm dR}\).
Since \(Y\) is smooth affine, its global forms compute
algebraic de Rham cohomology. This proves
\eqref{eq:cyclic-Y} from \eqref{eq:cyclic-Delta}, with Tate
lines suppressed using the unit-period convention. The map
on homology uses \(\beta\) and the canonical edge and
weight maps, not a choice of gauge. Finally, for the
differential \(u d_1\) every coefficient of a cycle is closed
and only the strictly positive coefficients are taken modulo
exact forms.
\end{proof}

\subsection{The top Hodge step on the loop mirror}\label{sec:cyclic-top}

The arc term from loop cohomology in \eqref{eq:cyclic-Y} can be
recognized on the mirror intrinsically. In this subsection
\(F^i_{\rm Hdg}\) denotes the Hodge filtration and \(F_P\)
the contact filtration.

\begin{proposition}[Arc classes and logarithmic forms]
\label{prop:cyclic-top}
In the setting of Corollary~\ref{cor:circle-deRham}, let
\(\overline Y\) be any smooth projective compactification of
\(Y\) with simple normal crossings complement \(E\).
For \(k=n-q\) the following maps are isomorphisms:
\begin{equation}\label{eq:cyclic-top}
 \gr^W_{2q}H^q(X;\mathbb C)
     \xrightarrow{\rm arc} F_0 L^q_{\mathbb C}
     \xrightarrow{\beta_q}
             H^0(\overline Y,\Omega^k_{\overline Y}(\log E)).
\end{equation}
The last space is \(F^k_{\rm Hdg}H^k(Y;\mathbb C)\)
and maps isomorphically to \(\gr^W_{2k}H^k(Y;\mathbb C)\).
Under \eqref{eq:cyclic-Y} this subspace corresponds to the
summand \(j=q\).
\end{proposition}

\begin{proof}
The arc inclusion factors through the top weight in degree
\(q\) since \(L^q\) is pure. By definition its image is
\(F_0L^q\). In the finite Laurent window for \(m=q\), the
arc class in column zero maps on \(E_2\) to its image under the
arc map modulo \(\Delta\)-boundaries. Consequently the
composite to \(H_\Delta^q(L)\) is precisely the inclusion
of the \(j=q\) summand of \eqref{eq:cyclic-Delta}: this
follows by functoriality and
\(U^1V^q=W_{2q-2}V^q\), since a class of lower weight maps
to \(U^1\). In particular the first arrow of
\eqref{eq:cyclic-top} is injective.

\emph{Detection on a maximal face.}
Refine the pair as in \cite[Section~17]{LM} and use its
contact polarization. The arc image is unchanged.
Write \(R=\mathcal O(Y)\), set
\(\mathcal R=\bigoplus_{P\ge0}F_P R\,s^P\) and
\(\mathcal Y=\operatorname{Spec}\mathcal R\).
Bracketing with a class in \(F_P L^q_{\mathbb C}\)
gives by homogenization a relative \(q\)-vector of
weight \(P\), namely \(s^P\sigma_q(a)\) off \(s=0\).
Here this means a multiderivation over \(\mathbb C[s]\);
its reduction is the iterated bracket on associated graded
groups with the same sign.

If \(a\ne0\) has least contact bound \(P\), this reduction
is nonzero on at least one maximal torus of the central
fibre. We recall the argument to distinguish this from
generic injectivity on \(Y\). The leading symbol belongs
to \(F^q_{\rm Hdg}\) by purity. In total degree \(q\)
the top Hodge step of the stable page injects into that
of the first page: incoming differentials have source
in total degree \(q-1\), where \(F^q_{\rm Hdg}\) is zero.
Strictness allows this argument on every page. On the first
page a nonzero coefficient at a contact vector restricts
nontrivially to some corner of its stratum, by the logarithmic
description and the lemma on evaluation at corners in
\cite[Theorem~5.3 and Lemma~7.2]{DR}. Multiply by the full corner monomial
and successively bracket with \(q\) incident ray variables
extracting a nonzero exterior coefficient. The product
restricts to the corner, and the brackets contract in
the corresponding normal directions and multiply by the
ray variables \cite[Lemmas~17.4--17.5]{LM}. No other vector
has the same resulting exponent; the chosen corner selects
one connected component of the original stratum. The result
survives by degree-zero degeneration, and the brackets are
\(R\)-linear in the polyvector argument. This proves detection.
For \(P=0\) the reduction, in logarithmic torus coordinates,
has constant coefficients, since the original exponent is
zero.

\emph{Extension to infinity.}
The Rees scheme is normal and Gorenstein, the central
Cartier divisor \(Z=(s=0)\) is reduced and semi-log-canonical,
and the smooth locus of the map to \(\mathbb A^1\) contains
every codimension-one point \cite[Sections~16--17]{LM}.
The pair \((\mathcal Y,Z)\) is log canonical by inversion
of adjunction \cite{KawakitaCyc}: the different on the
normalization is the reduced conductor, by adjunction for
a Gorenstein Cartier divisor with ordinary double crossings
in codimension one. Off \(Z\) the scheme is smooth.
The weight-zero generator of the relative dualizing line
can be normalized to restrict to \(\eta\) at \(s=1\),
by the volume calculation of \cite[Lemma~17.7]{LM}.
Denote it by \(\widetilde\eta\). On each maximal central
torus its restriction is a nonzero constant multiple of
the logarithmic volume: the dual \(n\)-vector from the
arc class of \(\Omega\) reduces to the nonzero corner
volume in the logarithmic frame.

For \(a\in F_0L^q_{\mathbb C}\), contract
\(d\log s\wedge\widetilde\eta\) first with its relative
multiderivation and then with the Euler field of the
Rees grading, including the sign giving \(\beta_q(a)\)
on \(s=1\). Do this on the relative smooth locus.
The Euler field takes \(s\) to \(s\), so the resulting
\(k\)-form is logarithmic there. On
\(Y\times\mathbb G_m\) it is the pullback of
\(\beta_q(a)\), since the Euler field is \(s\partial_s\)
in these product coordinates. By
\cite[Theorem~1.5]{GKKPCyc} this form extends
logarithmically to a log resolution isomorphic off \(Z\):
we have a logarithmic form outside codimension two, and
the indicated pushforward is reflexive. The non-klt locus
is supported on \(Z\). This argument extends the contracted
form itself, not just its wedge with \(d\log s\).

At the generic point of any component of \(E\), let
\(z\) be a uniformizer. Map its discrete valuation ring
to \(\mathcal Y\) by keeping the generic \(Y\)-point
and putting \(s=z^N\) for \(N\) sufficiently large.
Indeed there are finitely many homogeneous generators and
the degree-zero part is constant, so all of them become
regular. Lift to the resolution by properness. A local
boundary equation there pulls back to a power of \(z\)
times a unit; thus logarithmic differentials pull back
to logarithmic differentials. These morphisms from the
local ring extend near the generic point by finite
presentation. This proves the required extension to
\(\overline Y\), since logarithmic forms form a vector
bundle on that smooth pair.

\emph{The converse.}
Take \(\alpha\in H^0(\overline Y,\Omega^k(\log E))\)
and write its restriction as \(\beta_q(a)\) by the
smooth polyvector comparison. At every generic point
of \(Z\) the rational projection to \(\overline Y\) is
defined by properness. Its pullback of \(\alpha\) is
logarithmic there, by the same uniformizer argument.
Reducing modulo \(d\log s\) gives a regular relative
form there. Contracting inversely with the relative
generator gives a regular relative \(q\)-vector at all
these points. If \(a\) had strictly positive least bound
\(P\), its homogenization \(s^P\sigma_q(a)\) would thus
vanish at every generic point of \(Z\), contradicting
detection. This proves the second isomorphism of
\eqref{eq:cyclic-top}.

\emph{The weight on the mirror.}
By logarithmic Hodge theory
\cite[Section~3.2]{DeligneCyc} the global logarithmic
forms are closed and identify with \(F^k_{\rm Hdg}H^k(Y)\).
For a nonzero such \(\alpha\), choose a maximal component
of \(Z\) detecting \(a\), and take its open torus \(T\).
The open \(\mathcal Y\setminus(Z\setminus T)\) is smooth,
with smooth divisor \(T\) and complement
\(Y\times\mathbb G_m\). Its Gysin sequence gives an actual
morphism of mixed Hodge structures
\[
  H^{k+1}(Y\times\mathbb G_m)
         \xrightarrow{\operatorname{Res}} H^k(T)(-1).
\]
The image of \(d\log s\wedge\alpha\) is the class of the
relative reduction of \(\alpha\) up to the nonzero
period normalization. By detection in degree zero of the
contact filtration and the volume calculation it is a
nonzero constant combination of wedges of logarithmic
coordinates on \(T\). It is therefore nonzero in torus
cohomology, of weight \(2k+2\) with the twist. A class
\(\alpha\) of weight at most \(2k-1\) would give a source
class of weight at most \(2k+1\), a contradiction. Thus
\(F^k_{\rm Hdg}\) injects into the top weight. It surjects
by strictness, since the top weight is of type \((k,k)\).
\end{proof}

\subsection{The resolution of a surface loop mirror}\label{sec:cyclic-surface}

Retain the assumptions of Corollary~\ref{cor:circle-deRham} on
\((M,D,\Omega)\), take \(n=2\), but \emph{drop smoothness of \(Y\)}.
Write \(\pi:Z\to Y\) for the minimal resolution of the affine
loop mirror. The torsion of the loop cohomology algebra as
a module over the mirror ring \(L^0\) supplies precisely the
term missing if one uses only global forms on \(Z\).
In the cohomological mirror symmetry statement of
Theorem~\ref{intro:surface}, this torsion contributes
the classes of the exceptional curves on \(Z\).
It is distinct from the \(u\)-torsion of negative cyclic
loop cohomology.

Let \(P\subset H_2(M;\mathbb Z)\) be the lattice perpendicular to
the boundary classes. Write
\[
  K=\ker\!\left(H^2(X)\xrightarrow{\rm arc} L^2\right).
\]
We will see that \(K\) lies in the pure Tate structure
\(W_2H^2(X)\) and has dimension \(\operatorname{rank}P-\sum_y r_y\),
where \(r_y\) counts the irreducible exceptional curves above \(y\).

\begin{theorem}[The resolved circle model]\label{thm:cyclic-surface}
The circle object \(B\) is equivalent over \(\mathbb Q\) to
\((L,0,\Delta)\), inducing the identity on loop cohomology.
Its rotation homology has the following canonical descriptions
in mixed Hodge structures:
\[
  \begin{aligned}
    H^2_\Delta(L)&\simeq H^2(X)/K,&
    H^1_\Delta(L)&\simeq H^1(X),&
    H^0_\Delta(L)&\simeq H^0(X)\oplus K(1).
  \end{aligned}
\]
In particular the first quotient here retains its extension
of Hodge structures. In the identification
\(V^2=H^2(X)\oplus uH^0(X)\) of \eqref{eq:cyclic-arc},
\[
                 U^1 V^2= K\oplus uH^0(X).
\]
Over \(\mathbb C\), \(B\) has the mixed model
\[
  \check C^j(Z,\Omega_Z^p)
  \quad\text{in degree }2-p+j,\qquad
  d_0=\check\delta,\qquad d_1=(-1)^j d_{\rm dR}.
\]
The model uses a finite affine open cover. The comparisons forget
contact. On loop cohomology the free top summand and the
lower degrees are identified by signed contraction as in
Corollary~\ref{cor:circle-deRham}. Degree-two torsion maps to
\(H^1(Z,\Omega_Z^1)\), spanned by the exceptional divisor classes.
The identification on this summand involves a choice of bases.
\end{theorem}

\begin{proof}
\emph{The two columns.} By \cite[Theorem~C and its proof]{ILMCyc}
and the Loop--Floer comparison on cohomology,
\(L^q=0\) outside \(0\le q\le 2\).
Consequently every transferred coefficient of \(u^r\) for
\(r\ge2\) vanishes: its degree \(1-2r\) is at most \(-3\).
This gives the first assertion by the transfer in
Theorem~\ref{thm:cyclic-purity}, without any purity assumption.

The finite-window proof of \eqref{eq:cyclic-arc} uses only
boundedness and localization. It therefore applies here, and all
periodic differentials after \(u\Delta\) vanish by the same degree
bound. In total degree one there is only one surviving column,
giving the assertion about \(H^1_\Delta(L)\).
In total degree two we obtain the exact sequence
\[
  0\longrightarrow H^0_\Delta(L)(-1)
  \longrightarrow H^2(X)\oplus u H^0(X)
  \longrightarrow H^2_\Delta(L)\longrightarrow0.
\]
The image on the left is \(U^1 V^2\). On the right the map is
zero on \(uH^0(X)\); on \(H^2(X)\) it is the arc map to loop cohomology.
Indeed reduction in column zero gives that map, and
\(H^2_\Delta(L)=\ker(\Delta:L^2\to L^1)\), with no incoming
boundary. These are morphisms of mixed Hodge
structures by Proposition~\ref{prop:cyclic-Hodge}, proving the formulas.

For the assertion about \(K\), the boundary on the rational
compactification is a cycle of rational curves. Thus the residue
spectral sequence gives
\(W_2H^2(X)=\operatorname{Hom}_{\mathbb Q}(P\otimes\mathbb Q,\mathbb Q)(-1)\)
with untwisted dual of type \((0,0)\), and a single class of
weight four above it, from the cycle. This last quotient is
detected by the arc map: the logarithmic volume has nonzero
corner residue and its arc class survives by \cite[Theorem~1.5]{DR}.
Hence \(K\subset W_2H^2(X)\). By that same theorem the
weight-two part of \(L^2\) is its torsion. It lies in contact
zero since every positive contact contribution to degree two
on the first page is pure of weight four: it comes from a
two-torus, either over a corner or from a punctured normal
line over \(\mathbb G_m\). Strictness gives the assertion on
each contact cut. Thus \(W_2 H^2(X)\) surjects onto that torsion,
of dimension \(\sum_y r_y\) by the calculation below.

\emph{The missing forms.} The minimal resolution is crepant.
The proof of \cite[Theorem~C]{ILMCyc} identifies \(Z\) with
the distinguished interior of the wrapped mirror comparison
\cite[Theorems~1.1--1.2]{HK}, \cite[Theorems~1.10 and~1.12]{Varolgunes}.
That proof gives
\[
  H^j(Z,\Omega_Z^p)=0\quad
  (j>0,\ (p,j)\ne(1,1)),\qquad
  H^1(Z,\Omega_Z^1)\simeq
       \bigoplus_{y\in Y_{\rm sing}}\mathbb C_y^{\,r_y},
\]
where \(r_y\) counts the irreducible exceptional curves above \(y\)
and \(\mathbb C_y\) is its residue field. The latter isomorphism
is restriction to those curves in the degree bases. The Chern
classes of the exceptional divisors form a basis, since their
intersection matrices are nonsingular. The same proof identifies
global forms with the forms on the regular locus of \(Y\).
The comparison of \cite[Theorem~1.1]{LF} and
\cite[Theorem~C]{ILMCyc} makes \(L^1_{\mathbb C}\) reflexive
and identifies the torsion of \(L^2_{\mathbb C}\) as a module
with the displayed sum. Indeed the two degree-zero identifications
can differ by an automorphism of \(Y\), but this permutes the
Du Val points preserving the number of components on their
minimal resolutions. By \cite[Theorem~B]{ILMCyc} the signed
contraction used above now identifies \(L_{\mathbb C}\) modulo
torsion with the global forms, intertwining \(\Delta\) with
\(d_{\rm dR}\). Its kernel is concentrated in degree two
and killed by \(\Delta\), also by \cite[Theorem~1.5]{DR}.
The splitting in degree two is \(R u_\Omega\) and the torsion, where \(u_\Omega\)
is the arc image of \([\Omega]\).

Map the first part into the \v Cech complex by restricting global
forms. On the torsion choose the indicated \(R\)-module isomorphism
to \(H^1(Z,\Omega_Z^1)\), then lift linearly by the cocycles
\(d\log g_{ab}\) of the exceptional line bundles, refining the
cover to trivialize them. They are closed for both differentials.
This constructs a map of mixed complexes and it is an isomorphism
on \(d_0\)-cohomology by the displayed calculation.
\end{proof}

\begin{corollary}[The secondary arc map]\label{cor:cyclic-surface}
Write \(E_i\) for the exceptional curves. There are canonical
vector-space isomorphisms
\[
 \begin{aligned}
  H^1(X;\mathbb C)&\ \simeq\ H^1_{\rm dR}(Z),\\
  H^0(X;\mathbb C)\oplus K_{\mathbb C}
    &\ \simeq\
   \ker\!\left(H^2_{\rm dR}(Z)\xrightarrow{\rm res}
                    \bigoplus_i H^2_{\rm dR}(E_i)\right).
 \end{aligned}
\]
The second sends \(1\) to the class of \(\eta\).
For \(x\in K_{\mathbb C}\), take its equivariant arc image and
divide by \(u\) in periodic loop cohomology. Its class in
\(H^0_\Delta(L_{\mathbb C})\) has a representative \(f\in R\);
the image of \(x\) on the right is \([f\eta]\).
\end{corollary}

\begin{proof}
The ordinary de Rham total complex of \(Z\) is computed by
global forms together with one copy of \(\mathbb C\) in total
degree two for each exceptional curve, using the same closed
\v Cech cocycles. Indeed the inclusion of that direct sum is
an isomorphism on the first page for the bounded filtration by
form degree. On the extra summands restriction is invertible by
the intersection matrix; it kills global two-forms. Thus the
kernel is the quotient of global two-forms by differentials of
global one-forms. Apply the signed contraction of
Theorem~\ref{thm:cyclic-surface} in degrees zero and one.
Division by \(u\) takes \(U^1 V^2\) isomorphically to
\(U^0 V^0=H^0_\Delta(L)\) with the twist understood,
since \(U^1 V^0=0\).
The unit gives the volume by the arc map to loop cohomology. Neither
isomorphism uses the choice on the exceptional part.
\end{proof}

There is also a cochain interpretation of the division by \(u\).
Use the trivial circle model \(H^*(X)\) on arcs and the transferred
model \((L,0,\Delta)\) on loops. The equivariant arc map has
the form \(a+u c\), where \(a\) is the arc map to loop cohomology and
\(c:H^2(X)\to L^0\); all other terms vanish by degree.
On \(K\), \(c\) modulo \(\Delta L^1\) is exactly the map above.
This is all the additional information needed for the arrow up
to equivalence fixing loop cohomology. Indeed a change
\(1+u h\), \(h:L^2\to L^0\), commutes with \(u\Delta\)
and replaces \(c\) by \(c+ha\). It can kill \(c\) on any chosen
complement of \(K\). Changing the remaining representatives by
\(\Delta L^1\) is an equivariant homotopy, obtained by lifting their
differences linearly to \(L^1\). Thus the classes lost by the
arc map to loop cohomology reappear as an unavoidable first correction
to that very map.

\section{Recovering the affine loop mirror from gravity}
\label{sec:rec-gravity}

We prove Theorem~\ref{intro:reconstruction}. The ternary
bracket with the volume class detects a product of functions
on the mirror up to a constant. Inserting the unit as one
of the two functions gives the same information for a single
function. Associativity determines all the missing constants.

Use the positive log Calabi--Yau pair with maximal boundary of
Section~\ref{sec:intrinsic-smooth}, allowing the affine loop mirror \(Y\)
to be singular. Work over \(\mathbb C\). Write
\[
  A=LH^{0,-}_{S^1,\Omega}(X),\qquad
  \omega=\operatorname{arc}^-([\Omega])\in LH^{n,-}_{S^1,\Omega}(X).
\]
Here \(\operatorname{arc}^-\) takes the constant lift in the negative cyclic
complex for the trivial circle action on \(X\). The grading of the
contact layers implies \(LH^j_\Omega(X)=0\) for \(j<0\), hence
\(LH^{j,-}_{S^1,\Omega}(X)=0\) there by the finite approximations. Thus
\(p_-:A\to LH^0_\Omega(X;\mathbb C)\) is a linear isomorphism by
the Gysin sequence. For the proof we use the multiplication on \(A\)
induced by this isomorphism. The given vector \(1\in A\) is the
lift of the unit to negative cyclic loop cohomology by the arc map.

In the multiplication tables of \cite[(23)]{BhargavaIII} and
\cite[(22)]{BhargavaIV}, comparing one nonconstant coefficient
in the two expansions of a triple product recovers a missing
constant coefficient. Fisher and Radi\v{c}evi\'c
\cite[Remark~2.9 and \S3]{FR} use the same comparison in
arbitrary finite dimension at least three. Here we give a
basis-independent argument for the infinite-dimensional
algebra \(A\), where the ternary bracket supplies multiplication
modulo the unit.

\begin{theorem}[Reconstruction from the ternary bracket]
\label{thm:reconstruct}
Put
\[
 {\mathcal D}(a)=g_2(\omega,a),\qquad
 {\mathcal T}(a,b)=g_3(\omega,a,b)\qquad (a,b\in A).
\]
Then \(\ker{\mathcal D}=\mathbb C1\). There is a unique associative
bilinear multiplication on \(A\) with unit \(1\) satisfying
\[
                 {\mathcal D}(ab)={\mathcal T}(a,b).
\]
It is the degree-zero fusion product under reduction.
The map \(\mathcal T:A\times A\to LH^{n-1,-}_{S^1,\Omega}(X)\)
with the marked unit therefore determines \(Y\), even if we
retain only \(p_-\mathcal T\).
Rescaling the given map by a nonzero scalar does not affect
the construction.
\end{theorem}
\begin{proof}
For arbitrary negative cyclic classes \(x,y\), the formula
of Theorem~\ref{thm:eqgravity} and \(p_-(1)=1\) give
\[
          g_3(x,1,y)=e_-(p_-(x)p_-(y))=g_2(x,y).
\]
Thus \(\mathcal D=\mathcal T(1,-)\).
Write \(u_\Omega=p_-(\omega)\), using the notation of
\cite[Theorem~B]{ILMCyc}. By definition,
\[
  {\mathcal T}(a,b)=e_-(u_\Omega p_-(a)p_-(b))
                 ={\mathcal D}(ab),\qquad
  p_-{\mathcal D}(a)=\Delta(u_\Omega p_-(a)).
\]
On the smooth locus of \(Y\), the latter class corresponds under
contraction to \(d(p_-(a))\) up to sign by the divergence statement
of \cite[Theorem~B]{ILMCyc}. The mirror is integral of dimension
\(n>0\) by \cite[Theorem~A]{ILMCyc}. A regular function with zero
differential in its function field is constant. Conversely
\({\mathcal D}(1)=e_-p_-(\omega)=0\). This proves the kernel
assertion for both \(\mathcal D\) and \(p_-\mathcal D\),
including when the symbol map on loop cohomology has torsion kernel.

For a formula choose a splitting \(A=\mathbb C1\oplus E\).
Invert \({\mathcal D}|_E\) on its image and put
\[
 m(a,b)=({\mathcal D}|_E)^{-1}{\mathcal T}(a,b),\qquad a,b\in E .
\]
Write \(ab=m(a,b)+c(a,b)1\). The \(E\)-part of associativity gives
\[
 m(a,m(b,z))-m(m(a,b),z)=c(a,b)z-c(b,z)a .
\]
For \(a\ne0\), take \(z\) independent of \(a\) in \(E\), and apply
a linear functional taking \(z\) to one and \(a\) to zero.
Such a choice exists since a positive-dimensional affine integral
variety has infinitely many linearly independent functions.
This recovers \(c(a,b)\). For \(a=0\) it vanishes. Existence was
supplied by fusion, so the result is independent of the choices.
The same proof uses \(p_-\mathcal T\) and its unit insertion
\(p_-\mathcal D\), since their product identity and the kernel
of the latter are unchanged. A common nonzero factor cancels
in the formula for \(m\).
\end{proof}

\begin{corollary}[The Nash ideal]\label{cor:gravity-nash}
Using this multiplication, the ideal in \(A\) generated by the
values of the iterated binary operation \(g_2=g_3(-,1,-)\)
\[
  g_2(\cdots g_2(g_2(\omega,a_1),a_2)\cdots,a_n),
                \qquad a_i\in A,
\]
is the first Nash ideal, i.e. the ideal multiplying the dualizing
sheaf in the image of \(\bigwedge^n\Omega^1_Y\to\omega_Y\).
Its blow-up is the Nash blow-up of \(Y\).
\end{corollary}
\begin{proof}
Each inner output reduces to a \(\Delta\)-closed class, since
\(\Delta p_-=0\). On two such reductions \(p_-g_2\) is the
BV bracket on loop cohomology up to its degree sign. The last output has
degree zero, where reduction is invertible. Thus the generators
agree up to sign with the iterated symbols of \(u_\Omega\) in the
Nash ideal formula of \cite[Corollary~1.1]{ILMCyc}.
Indeed on the regular locus their values are the ratios of
\(da_1\wedge\cdots\wedge da_n\) to the dual volume. These wedges
generate the indicated image on the affine scheme, and the ratios
agree as functions by density. The graph of the quotient of the
top exterior power on the regular locus has closure the blow-up
of this image ideal, which is the Nash construction.
\end{proof}

\part{The equivariant Loop--Floer comparison and its symplectic consequences}

\section{The filtered comparison problem and its consequences}\label{sec:eq-conjecture}

We specify the equivariant refinement of the Loop--Floer comparison,
proved in Section~\ref{sec:finite-borel} for the indicated choices.
The criterion below reduces comparison of the three forms of equivariant loop
cohomology with their Floer counterparts to constructing a single equivariant lift.

Let $X$ be smooth complex affine with its finite-type Liouville
structure. Use compatible rational coefficients, parity gradings
or integer gradings from a volume form, and the compactification
and contact filtration in the original Loop--Floer conjecture.
Denote the Floer telescope with its coherent marker-rotation action
by $SC^*(X)$. Set $SH^{*,\diamond}_{S^1}(X)=
 H^*(SC^*(X)^\diamond)$ for the same three conventions as in
Definition~\ref{def:three-flavors}.

\begin{definition}[Equivariant Loop--Floer comparison]\label{conj:eq-loop-floer}
An equivariant comparison is an equivalence of the normalized loop and Floer complexes
with coherent circle action
\[
             B\simeq SC^*(X).
\]
In the filtered version this equivalence identifies
the contact filtrations, with the canonical logarithmic identification
on the first pages for the underlying complexes. On underlying cohomology it takes
the fusion unit and product to the Floer unit and pair-of-pants
product and realizes the filtered BV comparison of \cite[Conjecture~1.3]{LM}.
We require compatibility with the arc map and the canonical map from
small Hamiltonians under the cochain identification
$B_0\simeq C^*(X;k)$. More explicitly, the filtered version asks
for a comparison of the contact-filtered systems (allowing cofinal
choices of bounds) inducing the logarithmic comparison on the layers,
with their weighted source and marker circle actions. Its passage
to cohomology uses the contact indexing of the Loop--Floer conjecture.
\end{definition}

This strengthens the cohomological comparison by specifying
an equivariant lift. Given a model with maps $f_i:B\to SC^*(X)$
of degrees $-2i$, the lift equations in filtration degrees one and two
are the $u$ and $u^2$ coefficients of
\[
  \left(\sum_{r\ge0}u^r\delta_r^{\rm F}\right)
       \left(\sum_{i\ge0}u^if_i\right)
  =
       \left(\sum_{i\ge0}u^if_i\right)
       \left(\sum_{r\ge0}u^r\delta_r^{\rm L}\right).
\]
In particular $f_1$ witnesses compatibility of the two BV maps up
to cochain homotopy. Each successive equality controls the choices
at the preceding orders.

\begin{theorem}[Comparison criterion]\label{thm:equivariant-comparison}
An equivariant morphism between loop and Floer complexes whose
constant term is a quasi-isomorphism induces isomorphisms of the
negative cyclic, periodic and cyclic loop cohomology groups with
the corresponding equivariant symplectic cohomology groups,
commuting with $u$, both
Gysin sequences, the periodicity sequence and all the finite
$u$-adic spectral sequences. A compatible equivalence of cofinal
filtered stage diagrams also identifies their stagewise periodic
theories.
\end{theorem}
\begin{proof}
Modulo $u^N$, induction on $N$ and the graded pieces $u^p f_0$
give a quasi-isomorphism. The derived inverse limit gives the
comparison of negative cyclic loop cohomology with negative equivariant
symplectic cohomology, and localization gives the periodic comparison.
The third exact sequence of Proposition~\ref{prop:cyclic-sequences}
then compares cyclic loop cohomology with the Floer orbit theory. All maps come from the same
equivariant morphism and the same filtered diagrams, proving
compatibility. The last assertion follows by applying the periodic
functor objectwise and forming the homotopy colimit.
\end{proof}

We use the linear telescope for the filtered assertion. The passage to
the quadratic action of \cite{Ganatra} is made in
Section~\ref{sec:quadratic-bridge} after forgetting contact.
Transfer for arbitrary Liouville embeddings would require additional
restriction maps on the formal-loop side.

\section{The filtered circle comparison}\label{sec:finite-borel}

We prove the filtered assertion of Theorem~\ref{intro:circle}.
The rotation comparison in \cite[Section~8]{LF} uses one
circle. For higher operations the parameter spaces must change.
Two copies of the first operation, for example, do not determine
the secondary differential of Section~\ref{sec:plane}. We use the finite projective spaces
of Section~\ref{sec:finite-models}, keeping track of \emph{two} maps for
each consecutive pair. One cuts by a hyperplane; the other
extends from a transverse hyperplane. This is enough to construct
a filtered circle morphism without extending a chosen comparison
one higher homotopy at a time.

\begin{theorem}[Filtered equivariant Loop--Floer comparison]
\label{thm:eq-general}
In the setting of Definition~\ref{conj:eq-loop-floer}
there is an equivalence of contact-filtered circle complexes over
\(\mathbb Q\)
\[
                     B_\bullet\simeq SC^*(X)_\bullet .
\]
Use the regularization and cofinal choices of \cite{LF}, with
the filtered model of Section~\ref{sec:eq-bounds} below.
On the first pages for the underlying complexes the comparison is logarithmic
PSS. It intertwines the arc map and the map from small
Hamiltonians. On loop and symplectic cohomology it gives a filtered unital
BV algebra isomorphism as in \cite[Theorems~1.1 and~1.2]{LF}.
The comparison applies in parity and in the grading of a volume
form.
\end{theorem}

Consequently Theorems~\ref{thm:equivariant-comparison}
and~\ref{thm:eqgravity} give the three comparisons of equivariant
loop and symplectic cohomology with their natural maps, spectral sequences and gravity
operations. We compare stagewise periodic theories for these
\emph{contact} stages. We do not interchange completion with
a colimit, claim canonical independence of all filtered choices,
or construct an equivalence respecting chain-level products.

\subsection{Finite Floer data and the two bounds}\label{sec:eq-bounds}

We use the finite Borel construction of
\cite[Section~4.1, (4.3)--(4.8)]{Zhao}. We give the data
because the order of the two bounds and the regularity of the
angular families will matter. We use \cite{LF} for the
ordinary signed Floer complexes, the ordered determinant,
the cofinal pairs \(H_1^{(a)},H_2^{(a)}\) of slopes
\(\lambda_a,2\lambda_a\), and their shells and orientations.
On a fixed pair suppress \(a\). Write \(C(H)\) for its
Floer complex with the coherent marker action. The index
\(j\) in \(u^j x\) refers to a projective coordinate, not to
the weight of \(x\).

The arguments may be made on each connected component.
In dimension zero both complexes are ordinary functions on points
with trivial action: all trajectories are constant and every
positive circle operation has negative degree in the integer
grading before periodization. We henceforth work in positive
dimension.

\paragraph{The projective trajectories.}
Use the negative gradient trajectories of
\(\sum_{j=0}^d j |z_j|^2\) on the unit sphere, rescaling the
metric by a constant. These are horizontal for the Hopf
connection and have the explicit form
\begin{equation}\label{eq:borel-flow}
 z_j(s)=\frac{a_j e^{-js}}
                {\big(\sum_l|a_l|^2 e^{-2ls}\big)^{1/2}} .
\end{equation}
Only their projections and a choice of one phase are needed;
we require no flat connection on the Hopf bundle. A trajectory
from \(Z_j\) to \(Z_k\) has all coordinates outside
\([k,j]\) zero, with the two extreme coordinates nonzero.
The unstable cell at \(Z_j\) consists of the points with last
nonzero coordinate \(j\). It has complex dimension \(j\).
Along the lifted trajectory each phase is constant, and
\[
                       \int|\dot z|\,ds\le 2(d+1)
\]
since the logarithmic derivative of each nonzero modulus is
the decreasing weighted mean of the indices minus its own
index. Each modulus is therefore unimodal. This bound also
holds on any subinterval.

On the cylindrical source the equations are
\[
  \partial_s v+J^{z(s)}_t(v)
              (\partial_t v-X_{H^{z(s)}_t}(v))=0,
            \qquad z\ \text{as in \eqref{eq:borel-flow}}.
\]
Use diagonal equivariance
\(H^{ze^{2\pi i\theta}}_t=H^z_{t-\theta}\), and likewise for
\(J\). Near the \(j\)-th critical circle the data are the
ordinary data translated by the phase of \(z_j\). Make the
data compatible with the two coordinate inclusions, shifting
all indices by one on \(z_0=0\). For a trajectory choose
the lift with negative-end phase zero. The other end then
uses the translated orbit, identified by translating the
capping problem. This fixes the free diagonal circle, without
dividing by an orbit multiplicity. For the differential also
divide by simultaneous translation in \(s\) and omit the
constant pairs. For continuation use the same gradient
equation and continuation data depending on \(s\), without
dividing by translation.

Use the complex orientations of the unstable cells for the
moment. The Morse determinant is ordered before the Floer
one, and translation \((\partial_s z,\partial_s v)\) is
first in the parametrized kernel. With output \((x,j)\)
and input \((y,k)\) the unparametrized dimension is
\[
                    |x|-|y|+2(j-k)-1
\]
in the volume grading, with the analogous congruence in
parity. The ordinary cylinder is recovered for \(j=k\).
For \(j>k\) the extra determinant is that of the oriented
unstable cell at \(Z_j\) times the inverse at \(Z_k\).
Indeed the coordinate equations for the two cells are
transverse along their intersection with the stable cells;
the excluded lower coordinates at the positive end give
exactly the second factor. The normal factors for the
inclusion \(z_0=0\) are the same complex line at the two
ends and cancel. Thus the counts depend on \(j-k\), and
orientation concatenation is the ordinary ordered one,
since the additional orbit directions are even.

Identify the generator with these complex orientations with
\((-1)^j u^j x\), in accordance with \(u\) above. To check
the first operator let \(j=1,\ k=0\). In the coordinate
\(z_0/z_1\) simultaneous positive translation increases the
radius, leaving the angle \(\phi\) (in turns) as parameter.
The input data are translated by \(t-\phi\) and the output
is fixed. Replacing \(t\) by \(t+\phi\) gives the fixed
input and output \(t-r\) with \(r=-\phi\).
The factor \(-1\) in the identification for \(j=1\)
therefore gives the positive parameter before the cylinder
determinant, exactly the rotating-output count of
\cite[Section~8]{LF}. In particular this is the native
marker action, not an action defined using a loop comparison.
Ordinary Floer breaking and the two coordinate restrictions
give \(T_{d+1}(C(H))\) and its continuation maps as in
\cite[Section~4.1]{Zhao}. Equivalently one reads
\(D^2=0\) and the continuation identities from the boundary
of the one-dimensional spaces: the intermediate projective
index is between the two given indices, so the two counts
are precisely the two coefficients whose indices add to the
given difference.

\paragraph{Choices through a prescribed precision.}
For each fixed pair prescribe a finite maximum \(d_*\); these
maxima tend to infinity with the pairs. At every \(d\le d_*\)
we keep all the operations and the two consecutive continuations
filtered by contact weight, the continuation to the next pair
being required only through the smaller of the two maxima.
Only the nonautonomous perturbation of the radial Hamiltonian
needs dependence on \(z\). Cut it off in disjoint neighbourhoods
of the critical circles using the shifted time there, extend by
zero, and allow small further variations away from those circles.
Extend the almost complex structures in graph coordinates as
in \cite[Section~8]{LF}. On the linear shell use the prescribed
contact structure and autonomous radial Hamiltonian. For the
cap construction on the compactification use also the small
divisor-preserving far perturbations of \cite[Section~4]{LF},
rotated near the critical circles. For unmarked counts one
extends homogeneously on the completion as in that paper.
The choices agree on the inner side of the shell.

Proceed inductively over the precision. The restrictions on
\(z_0=0\) and \(z_d=0\) agree on their intersection. They extend:
in the two transverse coordinates use the sum of the two
restrictions pulled back by coordinate projections minus the
common restriction, in a frame chart, then a partition of
unity. This applies to small perturbations and to the graph
coordinates. Keep the common near-critical formula on smaller
neighbourhoods for the cylindrical data. The only differential trajectories needing
new regularity at this step run from \(Z_d\) to \(Z_0\).
Their projections are injective immersed curves away from
their ends, and they pass through the free region with both
extreme coordinates nonzero. There one may prescribe any small
variation of the Hamiltonian on a patch of the graph:
use a local phase and a tubular coordinate along the projected
curve to prescribe its \(s,t\) dependence and extend by a
cutoff, then use equivariance. The projection to projective
trajectories is regular by the coordinate Morse--Smale
description; these variations handle the Floer cokernel by
the adjoint argument of \cite[Section~5]{LF}. For continuation
one can vary also in \(s\). In the compact cores of continuation
and homotopy problems impose the ordinary translates on the
critical circles themselves, allowing small variations also
arbitrarily near them, vanishing on the circles and the
prescribed coordinate hyperplanes. Take these variations flat
on the prescribed subsets and use patches away from the gluing
collars. Even if the passage between critical neighbourhoods
is entirely in a prescribed tail, the two extreme coordinates
of a new trajectory are nonzero at every finite time, so that
the core variations are available. Constant projective
trajectories still use the fixed regular ordinary data.
This applies relative to prescribed regular boundary families.
There is room on the target for the variations by the inner
shell estimate, using the slightly wider linear band as in
\cite[Section~5]{LF}. Thus one takes regular data with the
stated constraints. The compatible choices extend to higher
precisions without a smallness requirement beyond the prescribed
maximum.

For clarity, the additional curvature term of this construction
on any given solution is bounded in absolute integral by
\[
            2(d_*+1)\sup\|d_z H^z\|
\]
for a cylinder. On a marked cap the same estimate, with
a fixed cutoff factor, holds if we freeze the parameter
smoothly to \(z(0)\) near the mark. On the fixed transition
regions we also make the ordinary positive curvature error
small. All these conditions involve finitely many parameter
spaces, so one chooses the ordinary perturbations, then the
extensions, small enough for \cite[Sections~4--5]{LF}.
The higher precision on a later pair requires no change in
the earlier data. On a continuation use interpolation between
the endpoint extensions plus small variations supported in
the interior. The change in the autonomous part in the compact
region costs at most the sum of the two small uniform norms
of \cite[Section~4]{LF}. Beyond the common shell the data are
independent of the parameter and the no-escape estimate of
\cite[Section~8]{LF} applies: on the outer rounding the
radial functions commute and the homogeneous terms satisfy
\(2\lambda_a R_a<\lambda_{a+1}R_{a+1}\).
One may keep a small margin in all the original estimates by
reducing the errors before making the finite choices. In
particular, geometric energy is bounded above by input
weight minus output weight plus a number strictly less than
one. Hence all the indicated cylinder maps preserve the
weight bound. The same estimates on disjoint subdomains,
using \eqref{eq:borel-flow}, apply without charging an error
per broken level.

\paragraph{Unmarked levels on the compactification.}
One point needs care when a Borel cylinder breaks off a
marked cap. The small perturbation near \(D\) on the
compactification is time dependent. Its \(z\)-derivative
does not have a prescribed sign. We check that the resulting
unmarked levels in \(X\) are exactly the cylinders on the
completion.

Fix the width of a nonresonant shell with the contact data
independent of \(z\) before making the far perturbation small.
Choose a regular inner level in a first subband. On the part
outside that level the boundary estimate of
\cite[Section~4]{LF} for a cylinder cancels the autonomous
term: on the shell \(\theta(X_H)-H\) is constant. Thus
\[
  0\le E_{\rm geom}(\text{outside})\le
               2(d_*+1)\sup\|d_z H_{\rm far}^z\|.
\]
A crossing of a second, strictly interior subband costs a
fixed positive amount, independently of these far data.
Here and below the same assertion holds for a cap having
contact structures on this shell throughout and Hamiltonian
one-form \(\gamma(s)H^z\,dt\) there and farther out, with
\(\gamma\) decreasing from one to zero, zero near the
mark. Indeed the additional integrand on the outside is
\(\gamma'(s)(H^z+\lambda)\le0\) for the first member, and
likewise with the appropriate slope for the second member.
Use a compact chart at the removable mark in this assertion.

Here are details of the crossing estimate. Otherwise take a
sequence with exterior energy tending to zero and a point
mapping to a fixed middle level. In an open band about this
level the data range over a fixed smooth bounded family.
A point mapping to a smaller closed band has a source disc of
uniform radius on which the maps stay in the open band and
have bounded derivatives on a smaller disc. To see the first
assertion, on discs of radii at most \(2r\) the graph area
over the band is at most \(C(E_{\rm geom}(\text{outside})+r^2)\).
Use the product form \(A\,ds\wedge dt+\omega\) with \(A\)
large: the graph equation is almost complex for the horizontal
distribution of the Hamiltonian one-form and \(J\) vertically,
so this area controls ordinary graph area uniformly.
By integration in the radius, some circle between \(r\) and
\(2r\) has target length inside the band at most
\(C(E_{\rm geom}(\text{outside})+r^2)^{1/2}\).
If the image of this circle misses a fixed small target ball
about the centre value, graph monotonicity in a product ball
there gives a fixed positive lower bound on the area.
The boundary of the graph is disjoint from that ball by the
target condition, irrespective of the size of the source disc.
For this use of monotonicity one can take small coordinate
balls: the integral \(a(t)\) of the product form inside a ball
of radius \(t\) is bounded by a constant times the squared
boundary length, by Stokes with a local primitive and the
length bound for the diameter of each boundary curve. The
boundary length is at most \(C a'(t)\) by coarea and uniform
tameness. Integration gives \(a(t)\ge c t^2\) at a point of
the graph. All radii here can be chosen uniformly inside the
band and source coordinate charts.

Taking \(r\) small and then the energy small, the circle
therefore meets that target ball, and by the length bound
stays in twice the ball. If the disc escaped a slightly
larger ball still in the band, apply the same area bound at
an intermediate target distance separated from the circle.
This proves the first assertion. On the resulting disc the
usual interior estimate follows also by rescaling: unbounded
derivatives on its half disc would, by maximizing the derivative
times distance to the boundary and rescaling by that derivative,
give a bounded-derivative nonconstant holomorphic limit of zero
area. Elliptic estimates now give smooth convergence on smaller
discs to a horizontal section. Its radial coordinate is constant
on the shell. Continue along any fixed finite portion of the
source by these same estimates. For a cylinder one obtains a
period-one orbit on the nonresonant level. For a cap, either
the selected point goes out the negative end, giving the
same contradiction after translation, or the horizontal
section continues to that end from the compact part. This
proves the crossing estimate.

Take the far perturbation sufficiently small for this estimate,
and retain a smaller linear shell on the inner side for
variations. The completion excludes crossing by the usual
zero-error Stokes estimate. Thus the unmarked break spaces
and their linearizations are identical in the two descriptions.
On the cap this argument is needed only for a later choice
of weight-zero data, not for caps with poles.

\paragraph{Cofinality.}
These are cofinal data for the usual circle telescope. We
recall why using successive rounded domains causes no change
here. Identify their completions by the Liouville flow and
fix one reference outer coordinate \(R_0\). On the common
part of two collars the radial functions are homogeneous
of degree one and Poisson commute, being functions of the
commuting squared radii of the same regularization
\cite[Sections~4 and~8]{LF}. Both statements persist on
extending by homogeneity: the symplectic form has degree
one as well. In particular on the completion their linear
Hamiltonian terms preserve \(R_0\). The ratios to \(R_0\)
are bounded above and below uniformly, by the rounding
bounds there. Insert standard radial Hamiltonians with slopes
avoiding the period spectrum between sufficiently separated
members, ordering the homogeneous terms strictly on the
reference end. For the enlarged system take contact-type
structures for \(R_0\) sufficiently far out. This is compatible
with keeping the original inner shell data. A monotone
interpolation of the ordered homogeneous terms \(K_s\) has
\[
  dR_0(X_{K_s})=0,\qquad
  \theta(X_{K_s})=K_s,\qquad \partial_s K_s\le0
\]
on the end, ignoring additive constants. Thus the same Stokes
estimate as in \cite[Section~5]{LF} excludes escape there,
also for homotopies comparing direct with concatenated
continuations. All parameter dependence is inside. Consequently
the ordinary finite Borel continuation construction and its
homotopies apply to this interleaved system: after confinement
the regularity, compactness and gluing problems are the same
compact-region problems. On a fixed pair retain contact type
also on its own shell; counts there do not see the further
extension. Restriction to either subsequence gives the same
circle colimit by the continuation identities. No comparison
of contact filtrations with the interleaved radial system
is used.

\paragraph{A filtered model for the telescope.}
For clarity take the maximum on the \(a\)-th pair to be \(a\),
and write \(C_a=C(H_1^{(a)})\). Use the composite of the two
successive continuations of \cite[Section~8]{LF} as transition.
Use \(\le P\) for the weight subcomplex of a truncation. Put
\[
  W_P=\operatorname{colim}_{a}
      O_a(C_a)_{\le P}.
\]
The arrow applies continuation through precision \(a\),
then includes in \(O_{a+1}\) at the next slope. It commutes
strictly with \(U\), as both operations do. It is not
necessary to have filtered data at all precisions at any
one slope. The maps \(W_P\to W_{P+1}\) are injective by
exactness of filtered colimits. On the graded space \(U\)
is locally nilpotent and surjective on each \(W_P\): move
a representative one step forward before taking a preimage.
For every \(d\) exactness gives
\[
 \ker(U^{d+1}:W_P\to W_P[2d+2])
     =\operatorname{colim}_{a\ge d} O_d(C_a)_{\le P}.
\]
In particular set \(C_P^{\rm F}=\ker(U:W_P\to W_P[2])\),
the ordinary weight stage in direct-limit form.
Choose graded right inverses \(V\) of \(U\) compatibly by
extending successively along \(P\), respecting the weight
filtration and the additive \(G_D\)-labels of \cite[Section~2]{LF}.
This does not require each individual contact vector to be
preserved on the chain level. Then
\[
       W_P=\bigoplus_{j\ge0}V^j C_P^{\rm F}
\]
by local nilpotence and \(UV=1\). Identifying \(V^j x\)
with \(u^{-j}x\), the differential on \(W_P\), which commutes
with \(U\), is exactly a circle differential on \(C_P^{\rm F}\)
by the column argument of Lemma~\ref{lem:eq-lift}. Hence
\(W_P=(C_P^{\rm F})^+\) and the displayed kernel is
\(O_d(C_P^{\rm F})\). Changing the splittings gives a strict
\(U\)-linear isomorphism of orbit complexes, that is, a
filtered circle isomorphism with identity ordinary term.

The union over \(P\) is the orbit complex of the unfiltered
Floer colimit. Indeed extend each vertex and consecutive edge to
all precisions without a weight constraint, using the relative
choices above. The extensions respect every prescribed column.
For these full series the orbit diagrams have commuting arrows
in slope and precision. Every representative has finite weight,
and the diagonal in slope and precision is cofinal. Thus
\[
 \operatorname{colim}_P W_P
 =\operatorname{colim}_a O_a(C_a)
 =\operatorname{colim}_a C_a^+ .
\]
This is a union of finite orbit columns. It does not use an
exchange of a completion and a colimit. One can use the usual telescope in place
of this last colimit: its orbit complex is the cone of
continuation minus the identity on the direct sum of the
orbit complexes. The projection to the colimit is \(U\)-linear
and on \(\ker U\) the ordinary telescope quasi-isomorphism,
since continuation minus the identity is injective on the
direct sum. This identifies the circle objects. The same
statement applies to the diagonal with a fixed weight bound:
for the telescope of \(O_a(C_a)_{\le P}\) first pass to
the direct limit as displayed, since its individual summands
are truncated. In particular we are using a filtration on
the actual Floer circle object, not transporting the loop
action to the abutment.

For any finite line of \(P\)'s the map
\[
          O_d(C_a)_{\le P}\longrightarrow O_d(C_P^{\rm F})
\]
is an objectwise quasi-isomorphism for all sufficiently late
\(a\). Indeed for \(d=0\) the signed continuation triangle
of \cite[Section~8]{LF} gives isomorphisms on the weight
layers and then on their finite extensions. Apply
\eqref{eq:borel-orbit-triangle} inductively for \(d>0\).
These arguments concern the ordinary stage groups, not their
images in the final cohomology. In particular all these
cohomologies are finite dimensional in total.

On the loop side use a strict filtration model
\(A_P\) for \(B_P\). For instance choose circle-complex
models and series for consecutive arrows, and take at
stage \(P\) the finite telescope through this stage, with
no outgoing arrow at its last term. The series projection
to the last term, applying the composites on the earlier
summands, is a circle equivalence, and these projections
commute with the pole transitions. This construction is
also available starting with a coherent line: the ordered
set is freely generated by its consecutive arrows, so their
composites give the same diagram up to equivalence.
We use this strict model when applying Lemma~\ref{lem:eq-lift}.

\subsection{Caps with a free projective endpoint}

Both the pole bound \(P\) and precision \(d\) are finite
for the geometric argument. The freedom of the projective
endpoint is essential. Prescribing a generic point of
\(\mathbb P^d\) instead would miss all lower projective cells.

\begin{proposition}[Finite comparison]\label{prop:finite-borel}
In each finite line of \(P\)'s and for any \(d>0\) the
hypotheses of Lemma~\ref{lem:eq-lift} hold for \(A_\bullet\)
and \(C_\bullet^{\rm F}\). The fibre comparison can be taken
to be the ordinary unary transfers of \cite[Section~8]{LF},
with their fixed logarithmic symbols and product identity
in symplectic cohomology. The two components
on the truncated orbit complexes are isomorphisms in
the derived category of the line.
\end{proposition}

\begin{proof}
Choose one sufficiently late first Hamiltonian \(H_1\) and
its partner covering the rectangle. As in \cite[Sections~4--8]{LF},
choose the finitely many caps and their perturbations
simultaneously, including the ordinary product problems,
before taking transfers.

\paragraph{The space over a formal input.}
On the ordinary one-mark cap attach the half trajectory
\eqref{eq:borel-flow} for \(s\le0\), with limit \(Z_j\)
at the negative end and free endpoint at zero. Choose its
lift with \(a_j>0\). Use the finite Borel equation on the
negative end. In the compact transition region interpolate
to the ordinary holomorphic disc equation and freeze the
trajectory to its value at zero. For instance, evaluate it
at a smooth nondecreasing function of \(s\) equal to \(s\)
well before zero and to zero near zero, and use the standard
cap cutoff on the Hamiltonian. Take diagonal-equivariant cap
data with the original unary cap at every coordinate point.
Away from the end all additional parameter-dependent
perturbations have the free-patch supports of
\cite[Section~5]{LF}. In a frame translated by
\(e^{2\pi i\theta}\) the translated map is \(v(s,t-\theta)\).
Since the coordinate of the mark is \(\exp(-2\pi(s+it))\),
its germ changes by \(r_{\exp(2\pi i\theta)}\).
The evaluation is therefore
\[
            (v,z)\longmapsto[\,z(0),\gamma_v\,]\in\mathcal S_d,
\]
where \(\gamma_v\) is the marked germ in the lifted coordinate.
This also specifies evaluation on a broken configuration,
using the terminal cap alone. Translating that lift at a
break does not change the displayed point.

Use a perturbation ball \(L\) of even dimension \(\ell\)
as in \cite[Section~5]{LF}. The compactified space
\(K_{x,j}\) with output \((x,j)\) is proper over \(L\).
Its vertical dimension before breaks, relative to a
finite factor \(Y\) of the \emph{fibre} \(S\), is
\begin{equation}\label{eq:borel-index}
                  \rho_{x,j}=|x|+2j+\ell-2c_\pi
\end{equation}
in the volume grading. Use the actual dimension with the
corresponding parity otherwise. Its output faces are the
products of a compactified unparametrized Borel cylinder with
a terminal \(K_{y,k}\). We verify the analytic details of
these assertions relative to the ordinary cap argument.

\paragraph{Compactness and faces.}
There are at most \(d\) nonconstant changes of the limiting
critical index in a broken gradient path. More explicitly
\eqref{eq:borel-flow} has limits on compact sets after
subsequences and translations, with successive limits
separated by long intervals in critical charts. To see the
latter assertion, outside fixed disjoint neighbourhoods of
the critical points the gradient has a positive lower bound.
Each passage across the complement costs a positive drop of
the Morse function. In a critical chart the ratios to the
dominant coordinate evolve by the real exponentials in
\eqref{eq:borel-flow}. Thus the entering and leaving tails
are exponentially close to that coordinate line away from
their respective core intervals. The lifted phase there is
constant. Include these core intervals among the translated
pieces in the compactness proof of \cite[Section~4]{LF}.
On the remaining long intervals the Floer data are exactly
constant cylindrical data in the appropriate phase. The
ordinary extraction of Floer levels therefore applies,
retaining also a pair with nonconstant gradient component
even if its Floer map is stationary.

The new term in the curvature estimate was bounded on the
entire trajectory in Section~\ref{sec:eq-bounds}. The shell
inequality for a possible intermediate divisor orbit is
unchanged: on the shell the one-form is the old autonomous
one, the error on the complement of the retained inside
pieces is uniformly small, and a divisor end costs the
slope, larger than the pole bound by more than two. The
local intersection argument of \cite[Section~4]{LF}
thus excludes intersections and concentration away from
the mark and permits the same drop at the mark. The
coefficient-cleared expansions converge on the smaller
marked disc. This proves compactness over compact subsets
of \(L\) and continuity of evaluation. In particular a
trajectory escaping to a lower projective cell has not
been discarded: it occurs among the output breaks. Order
the output pairs first by projective index and at equal
index by action. Every nontrivial break strictly decreases
this order on passing from the output towards the cap.
Hence the break diagram is finite and has no repeated
vertex.

\paragraph{Regularity and gluing.}
At an unbroken cap the projective parameter varies in a
complex \(j\)-cell. It contributes \(2j\) real variables
to the vertical problem, not to the singular parameter
\(Y\). The evaluation need not be submersive over
\(\mathbb P^d\). Trivialize in a local unit frame at \(z(0)\);
then the equations at fixed \(Y\) are the boundary problem
of \cite[Section~5]{LF} with the above extra variables.
One can keep the projective parameter fixed for the
surjectivity argument on an unbroken cap: the Hamiltonian
variations on a free domain patch used there are still
available. Choose them locally in a frame at \(z(0)\),
extend by equivariance and use cutoffs in the projective
variable. At a coordinate point use exactly the ordinary
cap perturbations. On either coordinate hyperplane use the
corresponding lower-dimensional family, hence in particular
its full set of fibre variations. The transverse extension
of the perturbations is as in Section~\ref{sec:eq-bounds}.
At fixed projective parameter one obtains the ordinary
index; allowing its variation gives \eqref{eq:borel-index}.

\paragraph{Projective coordinates in the gluing charts.}
We eliminate the gradient equation before completing the map
variables in Sobolev norm. We give the coordinates and the
uniform estimate, since constancy of a phase along solutions
alone would say nothing about its variations on a long neck.

Let the cylinder levels of a broken cap have successive indices
\(j_0\ge j_1\ge\cdots\ge j_a\), and let the terminal cap have
index \(j_a\). Write \(S_i\) for the centre of level \(i\)
on the glued source, \(S_{a+1}=0\) for the cap centre, and
\(T_i=S_{i+1}-S_i\). On level \(i\) use the complex variables
\[
 w_{i,l}=(z_l/z_{j_{i-1}})(S_i),\qquad j_i\le l<j_{i-1}.
\]
At a strict drop \(w_{i,j_i}\ne0\). Use no variables at an
equal index, and on the cap use
\(w_{a+1,l}=(z_l/z_{j_a})(0)\), \(0\le l<j_a\).
These formulae use the actual ratios on the smoothed trajectory.
Indeed, put \(a_{j_0}=1\) in \eqref{eq:borel-flow} and set
successively
\[
       a_l=a_{j_{i-1}}w_{i,l}\exp((l-j_{i-1})S_i)
\]
on each listed block, including the last one. All other entries
are zero. This triangular reconstruction is inverse to taking
ratios for fixed centres. On a cylinder without a seam
at a strict drop fix the centre by
fixing \(|w_{i,j_i}|\) to its value on the chosen representative:
the derivative of the log modulus with respect to the centre
is \(j_{i-1}-j_i\). At an equal index take the ordinary Floer
translation slice of \cite[Section~5]{LF}. For a full trajectory
ending at a critical point omit the terminal variables and fix
the last index. One overall translation is removed for a
differential. On a continuation component the seam fixes the
centre and we retain all its ratios without imposing a slice,
also at a strict drop.

Here and below use small relatively compact coordinate boxes
on the components, with the nonzero extreme ratios bounded
away from zero. On the \(i\)-th core the ratios in its block
are exactly \(w_{i,l}\exp((j_{i-1}-l)(s-S_i))\). For a coordinate
outside the block one multiplies such ratios through consecutive
blocks, inverting only extreme ratios. The ratio across a gap with a different index
acquires a decaying exponential. More precisely, on a fixed
core the discarded ratios are \(O(\sum_i e^{-T_i})\), and
between consecutive centres the ratios to the common coordinate
\(j_i\), other than the ratio one, are bounded by
\[
 C\big(e^{-(s-S_i)}+e^{-(S_{i+1}-s)}\big).
\]
For example, a higher index \(l>j_i\) contributes a factor
\(e^{-(l-j_i)(s-S_i)}\) relative to its value at \(S_i\).
For \(l<j_i\) use \(S_{i+1}\) instead. These estimates hold
also for the first two derivatives in the ratio variables and
in the local source coordinates. They follow from the same
products with denominators bounded away from zero. Repeated
indices introduce no new denominators.

Choose local real arguments in turns
\(\alpha_i=\arg(a_{j_i})/(2\pi)\), starting with \(\alpha_0=0\).
Each difference \(\alpha_i-\alpha_{i-1}\) is the argument in
turns of the corresponding extreme ratio, or zero at an equal
index. In the neck after level \(i\) use the frame obtained
by \(t\mapsto t+\alpha_i\). Interpolate the two adjacent
angles by a fixed cutoff on the core of that level, and keep
the last angle through the mark. Pull back the source complex
structure, the one-form and the Floer data by this change of
coordinates. The map in the resulting frame is the independent
Banach variable. In particular we never differentiate a
translation of an arbitrary Sobolev trace. Equivariance cancels
the common phase in the data, and the derivative of the interpolating
angle is supported on bounded cores. On the middle of a neck the
critical neighbourhood formula makes the coefficients independent
of \emph{all} the ratios. The final phase fixes the \(j_a\)-th
coordinate at the endpoint, a valid local frame also on the
smoothed maps. On a connected overlap, changing a real lift
by an integer gives a fixed smooth reparametrization with the
same cutoff, equal to the identity on the necks and near the
mark. It preserves the capped orientation: extend the rotations
over the capping discs and interpolate their angles to zero on
the capped surface.

Thus the linearized problem has the ordinary cylindrical operator
on each neck and finitely many additional columns on the cores.
Each block of columns is carried once, on its own core. The
dependence there on the other blocks, after the frame change,
is exponentially small with its first derivative. The component
operators with their ratio variables and slices are the regular
operators above. Adjoin coordinates on their kernels as in
\cite[Section~5]{LF}. For \(T=\min_iT_i\) the spliced inverse
of that section has left and right errors bounded by
\[
                    C\left(T^{-1}+\sum_i e^{-cT_i}\right)
                    \qquad(c>0).
\]
Indeed the cutoff commutators are bounded by \(C/T\), the
ordinary errors have the bounds there, and the new off-block
terms have the preceding bounds on bounded supports. The fixed
core coordinate changes have uniformly bounded first and second
derivatives. Hence the same quadratic remainder estimate applies,
and a Neumann series followed by the contraction argument gives
existence and uniqueness in these charts. For coverage, recover
the centres from the slices of a converging sequence, then recover
its projective solution exactly by the ratios. The ordinary neck
estimate in the fixed frames puts the remaining map in the
uniqueness neighbourhood. The recursion composes under subdivision
into consecutive blocks, so this argument applies on every partial
breaking as well.

Eliminating the gradient equation uses the kernel orientation
of its surjective linearization: in ratios the operators at
\(Z_k\) are \(\partial_s+l-k\) for \(l\ne k\), and the free
directions are exactly the complex variables above before taking
slices. The triangular change at fixed centres is complex
orientation preserving. Translation is taken first as in
Section~\ref{sec:eq-bounds}. Finally, on a terminal cap at
positive index the zeroth ratio is a literal terminal variable.
One can retain it as two of the kernel coordinates by surjectivity
at fixed projective parameter. At terminal index \(d\) one can
retain all \(d\) ratios. The augmented inverse consequently gives
product charts with the required incidences, also at the broken faces.

As in \cite[Sections~5 and~8]{LF} choose the finite
factor refinements on a finite closed shrinking of the
zero-perturbation spaces and make the operators surjective
on those refinements. A frame change at the endpoint
multiplies the \(m\)-th coefficient by a smooth unit to
the \(m\)-th power. Only finitely many such coordinates
enter a prescribed comparison: on a product chart retain
them and the coefficients of the other \'etale lift,
then take that lift. This is a common smooth refinement
in the fibre variables by the section argument of
\cite[Section~5]{LF}, over the parameter. Restrict
to the chosen local unit frames. Thus the finite
refinements and perturbations can include all occurrences
of the two coordinate inclusions, and of the constant
critical caps, at once. Choose directions needed there
on the corresponding smaller pieces and extend them to
all occurrences. Further perturbations restrict to unused
even factors on those pieces. The covers at zero and the
compactness just proved allow the common balls to be
shrunk once at the end. This also gives the stated
product charts after the required closed pole cuts.

\paragraph{Transfer.}
The relative orientation is the ordered cap determinant
with the complex unstable orientation, including the
usual auxiliary ball. In the notation of \cite[Section~6]{LF}
use the multiplier \(\epsilon(\rho_{x,j}-\ell)\),
\(\epsilon(b)=(-1)^{b(b-1)/2}\). Replace the orbit label
\(x\) in the break resolution there by \((x,j)\), of
degree \(|x|+2j\). On a break of cylinder dimension
\(m\) the relation of relative dimensions is
\(\rho_{x,j}=m+1+\rho_{y,k}\). The product orientations
give the same boundary signs: the projective unstable
directions in the two orbit lines are even, and if the
projective path moves the positive translation is exactly
its increasing \(s\) direction. The coherent chains on
cylinder faces are constructed by the same boundary
induction, with the factor
\(\epsilon(m)(-1)^{m|y|}\). Use literally the same
chains on cylinders identified by shifting all projective
indices. This is possible by induction, since every
intermediate index lies between the two endpoints. The break-resolution argument
therefore gives the transfer
\begin{equation}\label{eq:borel-transfer}
    R\Gamma(\mathcal S_d,\mathcal A_d)
                 \longrightarrow T_{d+1}(C(H_1)_{\le P})
\end{equation}
through this finite precision. Here the notation on the
right means the weight subcomplex of the truncation; no
higher coefficients beyond the precision are needed.
In detail, over a frame chart the inverse image of
\(\mathcal A_d\) is the pullback of
\(\omega_Y[-2c_\pi]\). The all-face resolution over \(Y\)
identifies its relative shift with
\(\rho_{x,j}-|x|-2j-\ell=-2c_\pi\). On changing frames use
the preceding smooth refinements over the endpoint. The
kernel sequence removes the complex vertical planes added
to \(Y\); the change of \(\epsilon\) cancels their purity
sign. The comparisons use the actual transition functions
of \(\mathcal S_d\) and the ordinary shifted identifications
before periodization, as in \cite[Section~6]{LF}. The product
description and the coherent break maps thus apply also on
these overlaps. After proper projection to \(L\) the rigid
cylinders give exactly the differential just described.
This construction commutes with closed changes of pole
stage, and at \(d=0\) gives the ordinary unary transfer.

\paragraph{Changing endpoint frames.}
We spell out the dependence on the local unit frame, since
a trajectory approaching a broken path can leave its original
projective cell. Write \(w=[z(0)]\in\mathbb P^d\), evaluated
on the terminal cap. Near a broken point choose an open
projective frame chart about this value, for instance the
chart on which the coordinate belonging to the terminal
index is nonzero. Use it on the \emph{whole} small gluing
neighbourhood. On any face the restriction is the same
frame evaluated at the last endpoint; an earlier break
does not change that endpoint. The terminal index need not
remain the last nonzero coordinate when a break is smoothed.
This prescription uses continuity of \(w\), not a product
projection from a broken neighbourhood to \(\mathbb P^d\).

On an overlap the frames differ by a multiplier \(\lambda(w)\).
First make the comparison over an independent multiplier
using \cite[Sections~9 and~12]{LM} and its semialgebraic
pullbacks; then take inverse image at the indicated value.
In particular we do not differentiate time translation
of an arbitrary Sobolev trace. Keep the analytic gauge on
the cap and multiply each retained coefficient of order
\(m\) by \(\lambda(w)^m\). The finite-factor comparison
uses just these coefficients and the finite \'etale lift.
To check orientations, shrink about the given value
\(\lambda_0\) and include the auxiliary family
\[
  \lambda_t(w)=
    \frac{(1-t)\lambda_0+t\lambda(w)}
             {|(1-t)\lambda_0+t\lambda(w)|},\qquad 0\le t\le1 .
\]
Use the smooth common refinements over this extra parameter.
At each unbroken point, holding the projective parameter
fixed in the relative surjectivity argument suffices for
any of them. At a broken point hold the terminal cell
coordinates fixed for that argument on the last cap,
leaving the preceding regular cylinder problems free.
The inverse estimates with these constraints hold on a
neighbourhood by the same core and neck construction: the
new constraints use only finite jets and the endpoint
on the terminal core. Neither the directions normal to
the lower projective cell nor all the coordinates of a
smoothed trajectory have to be prescribed at a break.
The compact auxiliary interval can thus be included in
the finite shrinking and perturbation choice above.
Use this also on the prescribed pole cuts and transverse
hyperplane and point cuts. At \(t=0\) the comparison is
the fixed smooth-refinement calculation. Its sign is
unchanged at \(t=1\).

Here is the precise uniqueness used in this argument.
On an ordinary lifted product box with projection
\(p:Y\times W\to Y\) and \(W\) a vertical orthant box,
the \emph{internal} derived endomorphism sheaf of
\(p^{-1}\omega_Y\) is the constant sheaf \(\mathbb Q\),
by local contractibility in the second factor and
biduality on \(Y\). The mapping complex therefore has
cohomology \(H^*(Y\times W;\mathbb Q)\); in particular
its negative groups vanish and degree zero consists of
scalars on connected components. Thus an identification
whose scalar is fixed has a contractible space of choices
and of all higher comparisons. For a prescribed closed
trace use adjunction and \(i^!\omega_Y=\omega_{Y'}\) for
\(i:Y'\hookrightarrow Y\), giving the same assertion on
the closed box. The prescribed transverse cuts use
ordinary oriented purity first. These identifications
are compatible with restrictions on an orthant: making
a break mandatory retains the same deepest entry, and
a prefix uses its original oriented cylinder factors.
The last evaluation on that entry uses exactly the
restricted frame just described. This proves compatibility
on multiple intersections as well, since the underlying
multipliers compose and the comparisons have the specified
scalars. In parity all of this uses the ordinary lifted
shifts, including the additive prefix shifts of
\cite[Section~6]{LF}, \emph{before} periodization.

\paragraph{The two hyperplanes and the connecting map.}
For \(z_d=0\), project the output to the indices \(j<d\).
All their gradient components, including all broken pieces,
already lie in this hyperplane. This is restriction on the
left of \eqref{eq:borel-transfer}, and reduction on the right.
The comparison of the corresponding fibres can be made with
supports at \(Z_d\). Indeed, a terminal gradient endpoint
equal to \(Z_d\) forces the entire gradient path, including
all its levels, to be constant at \(Z_d\); there is no higher
index. On the output \(j=d\) the \(d\) complex normal
coordinates to that point are transverse on the cap and
all its faces, by the prescribed-coordinate construction
above. Their zero locus is the original unary problem.
Thus the map of fibres, with the \(u^d\) orientation, is
that same unary map.

More explicitly, take sections with supports in the
inverse image of the point in each term of the finite
break resolution. The inclusion of these sections into the
full complex composes with the restriction to \(z_d=0\)
by the zero map with its support nullhomotopy: all the
retained evaluations miss the support. Hence the map just
described is a map on the fibre of restriction, not merely
a comparison of the images of point classes in cohomology.
On the input the support triangle computes the fibre by
the retraction of the complementary base; on the output
the kernel of projection is literally the top column.
This proves compatibility with the connecting maps.

For \(z_0=0\) the inverse image on \(K_{x,j}\) is empty
if \(j=0\). For \(j\ge1\) it is the problem with index
\(j-1\) for the shifted coordinate inclusion, including
the broken faces. In fact the zeroth coordinate on a
trajectory vanishes at one finite time if and only if
it vanishes identically; if it vanishes on the last cap,
the last index is positive, so all preceding components
omit coordinate zero. Its transverse complex coordinate
on the terminal cap persists in the product charts
through all breaks. Consequently pullback of the
hyperplane Thom class cuts out the lower problem with
multiplicity one, disjoint from all faces ending at
index zero.

We justify the signs of both transverse comparisons.
Use the complex orientations before changing to the
\(u\)-bases. For \(a\) complex normal coordinates the
relative dimension drops by \(2a\), multiplying the
correction \(\epsilon\) by \((-1)^a\).
On a product chart crossing a geometric normal chain
with its ordinary cohomological Thom class and applying
trace contributes exactly \((-1)^a\), since ordinary
purity represents \(1\) by
\(\epsilon(2a)[\mathbb C^a]_{\rm cube}\)
in \cite[Section~6]{LF}. The two factors cancel, and
all normal directions are even. This is a local supported
identity for dualizing complexes: retain the same
non-normal factors and apply the oriented Thom isomorphism
on the normal ball. It commutes with proper face inclusions,
cylinder prefixes and common smooth refinements, hence with
the whole break resolution. Replacing the hyperplane
orientation by its negative, or the point orientation by
\((-1)^d\), is now exactly the change to the orbit bases
\((-1)^j u^j x\). Thus the maps for \(z_0=0\) and the top
point are respectively \(U\) from the lower truncated
negative cyclic complex and \(u^d\) from the underlying one, as
in \eqref{eq:borel-actions}.

\paragraph{A single comparison of arrows.}
We specify the simultaneous derived morphism and the
normalization of its fibre. Suppress the common shift
\([2d]\) on both rows. For precision \(b=d,d-1\) and
pole \(0\le p\le P\), write \(A_{p,b}'\) for the geometric
sections in \eqref{eq:borel-actions}, \(D_{\sigma,p,b}\)
for sections of the all-face complex, \(T_{p,b}'\) for the
twisted sum of cap chains and \(F_{p,b}'\) for the
truncated Floer target, tensored with the shifted chains
of \(L\). The roof used in \cite[Section~6]{LF} here is
\[
  A_{p,b}'\longrightarrow
     \operatorname*{holim}_{\sigma\in\mathcal I_b}
            D_{\sigma,p,b}
       \xleftarrow{\ \sim\ }T_{p,b}'\longrightarrow F_{p,b}' .
\]
Use the same finite string poset \(\mathcal I_b\) at all
poles, allowing the empty cap spaces. The arrows in \(p\)
are closed trace in the first two terms, proper push on
the chains and inclusion on the Floer terms. For the arrow
from \(b=d\) to \(d-1\) use restriction to \(z_d=0\),
restriction of the homotopy limit to the subposet
\(\mathcal I_{d-1}\), and projection to first indices
\(j<d\) in the two sums. These are simultaneous maps of
diagrams, for the following reasons.

\begin{enumerate}
\item On a retained string every optional break, and every
break inside a prefix, still has index less than \(d\).
The spaces, the oriented all-face summands and the prefix
chains there are literally the smaller ones. Mandatory
projections and exterior products are therefore unchanged.
In particular the map from the twisted sum to the limit
commutes with projection: the entry of a retained string
uses only a retained terminal cap. Proper push to \(L\)
also commutes with projection. All these identities commute
with pole changes by composition of closed inclusions and
naturality of the exterior product.
\item On each retained string evaluation factors through
\(z_d=0\). Its section pullback is thus restriction followed
by the smaller evaluation pullback. This is the identity
of inverse-image functors for a composite. It commutes with
closed pole trace by the Cartesian square restricting that
trace to the projective hyperplane. In a product chart this
is the same trace \(\omega_{Y'}\to\omega_Y\) along the
closed pole inclusion, with the direct image understood,
and identity on the projective factor. The relative
orientation comparison with the all-face complex on this
string uses the same vertical kernel and the same ordinary
shift in both rows. These identities persist on common
refinements by the orientation and closed-trace comparisons
in \cite[Section~6]{LF}. In particular they glue as
comparisons of the families before periodization, rather
than by choosing unrelated homotopies at individual \(p\)'s.
\end{enumerate}
This constructs the roof in the diagram with indices
\([0,P]\times[1]\). Invert its backward equivalence in
that diagram, not object by object. The first arrow in the
projective direction identifies with \(q_A\) by the scalar
comparison above, and the last with \(q_C\) after passage
to the stable terms.

For its fibre take supports at \(Z_d\) in the first term
of the upper row and at the inverse images in both middle
terms. In the lower row all these supports are empty. This
gives the canonical zero composite to the lower row:
restriction factors through the complement of the support,
using the localization triangle. On the input it computes
the fibre by the retraction already described. On a
dualizing summand, supported sections are the dualizing
complex of the closed cut, by proper trace. The only
nonempty cuts have \emph{all} indices \(d\), including
optional breaks, since the terminal index is \(d\).
Consequently the supported middle terms and their backward
equivalence are the ordinary ones: prefixes and mandatory
projections are precisely those of the ordinary problem.
Indeed a string with a smaller index has no enlargement
consisting exclusively of indices \(d\), so extending the
supported string diagram by zero adds no terms to its
homotopy limit. On the last term the supported push lands
in the kernel of projection, the column \(u^d\), with
the literal zero composite. The transverse point calculation
above now identifies this subroof, with the support
nullhomotopy, with the map on fibres. For the other
hyperplane use the same roof with supports at \(z_0=0\)
and then forget supports. On each dualizing term this is
proper push from the indicated cut, compatible with the
pole traces by composition of closed inclusions. The
prefix chains are unchanged. Hence the comparison with
\(i\) holds in the derived category of the line.
Lemma~\ref{lem:eq-lift} requires no compatibility between
the choices of homotopy for the two squares.

In particular the fibre map is the very unary \(T_{1,p}\)
of \cite[Section~8]{LF}. To ensure this, take the common
pole, point and hyperplane refinements when choosing the
unary data, including the two ordinary split families.
Use those unary directions at every critical cap and extend
them to the projective parameters. The extra directions
vanish on those caps, so restricting there adds at most
unused even parameter factors. Their trace is one. Thus
for \(p+p'\le P\) the ordinary one-neck continuation to
\(H_2\) and the two-neck product give on cohomology
\[
   c_{12}T_{1,p+p'}(a\cdot b)
    =T_{2,p+p'}(a\cdot b)
    =T_{1,p}(a)\star T_{1,p'}(b).
\]
The two appearances of \(T_{2,p+p'}\) use the same
merged cap from the ordinary families. This proves the
product identity in symplectic cohomology for
the actual fibre map. Finally the fibre comparison is an
isomorphism in the indicated weight range by
\cite[Section~8]{LF}. Exactness of
\eqref{eq:borel-orbit-triangle} and induction prove the
same for the two truncated terms.
\end{proof}

\subsection{The map from small Hamiltonians}\label{sec:eq-arc}

We check the normalization at weight zero. This also makes
precise the arc assertion in the circle category, beyond
its ordinary PSS interpretation. The small Hamiltonian map
is formed by including the ordinary Morse complex of \(X\),
with trivial circle action, by equivariant continuation from
a sufficiently small Hamiltonian.

\begin{lemma}\label{lem:eq-arc}
That map factors through \(C_0^{\rm F}\) by a circle
equivalence
\[
           b:C^*(X;\mathbb Q)_{\rm triv}\longrightarrow
                         C_0^{\rm F}.
\]
In Proposition~\ref{prop:finite-borel} the component at
\(P=0\) on \(H(O_d)\) is \(H(O_d(b))\), using the arc
identification of Proposition~\ref{prop:geometriccircle}.
The same holds after applying Lemma~\ref{lem:eq-lift}.
\end{lemma}

\begin{proof}
We compare first at fixed slope, then in the telescope.

\paragraph{The small complex.}
Use the fixed reference end \(R_0\) of
Section~\ref{sec:eq-bounds}. Choose a Morse function \(m\)
equal to \(R_0-1\) sufficiently far out, and a compatible
time-independent structure of contact type there, so the
negative gradient is Morse--Smale. These data can be chosen
on a compact core with inward negative gradient at its
boundary, standard near the critical points. For example
the usual trajectory transversality proof permits variations
of the compatible structure on patches of a regular trajectory:
symmetric complex-antilinear variations applied to \(X_m\ne0\)
span the tangent space. The end introduces no additional
critical points or connecting trajectories. Take \(h=\eta m\)
for \(\eta>0\) sufficiently small.

We recall the small-Hamiltonian calculation to specify the
circle action here. There are no nonconstant period-one
orbits for small \(\eta\): on the end choose slope below
the smallest Reeb period, and on the fixed compact part use
the circle inequality for the velocity in a chart containing
the short orbit, with the derivative of the vector field
\(O(\eta)\). Use \(h\) and its structure independently of
the projective parameter, and for caps use
\(\gamma(s)h\,dt\) with the decreasing cutoff above.
All cylinders and these smooth caps with small ends stay
in a fixed compact set by the homogeneous Stokes estimate.
Their energy is \(O(\eta)\) by exactness, the critical
actions and the cutoff. Thus \(\sup |dv|\to0\) on cylindrical
charts by the interior estimate (or the same rescaling
argument as for the shell). On the cap use also a compact
chart at the centre, where the equation is holomorphic.

In fact the maps are independent of \(t\). Put
\(\xi=\partial_t v\). The equation and its derivative give
\[
  \partial_s v+J\partial_t v=-\eta\gamma\nabla m,\qquad
  \|\nabla_s\xi+J\nabla_t\xi\|_2
       \le C(\eta+\sup|dv|)\|\xi\|_2 ,
\]
using \(\gamma=1\) for cylinders. Each small loop lies in
a bounded coordinate chart. Its coordinate derivative has
mean zero, so the circle inequality and absorption of the
connection error give
\(\|\xi\|_2\le C\|\nabla_t\xi\|_2\). In expanding the square
on the left, the cross term is bounded in absolute value by
\[
 C\sup|dv|\,\|\xi\|_2\|\nabla\xi\|_2
       +C\sup|dv|^2\|\xi\|_2^2 .
\]
Indeed integrate the alternating pairing by parts once
in each variable; the errors are derivatives of \(J\)
and the curvature commutator. End terms vanish by decay
to the fixed orbit and smoothness at the cap centre.
For small \(\eta\) these inequalities imply \(\xi=0\).
The remaining trajectories are negative gradients. On
mean-zero modes the linearization in a unitary frame along
the solution is \(\partial_s+J_{\rm std}\partial_t\) plus
a perturbation of norm \(O(\eta)\), using parallel transport
for a unitary connection. The first operator is invertible
on the cylinder by Fourier series. For the cap the positive
tail is the holomorphic extension across the mark on these
modes; equivalently the homogeneous solutions there are
exactly its decaying modes. Thus there is no mean-zero
kernel; for incidence caps one can also use the zero
constrained index at the stationary solutions as in
\cite[Section~8]{LF}. The zero-mode regularity is the
Morse--Smale condition. For the cap with a stable cell
constraint the evaluation is the unstable manifold, with
its usual orientation, because the cutoff just reparametrizes
the flow. The rigid counts are the stationary ones with
sign \(+\), by the ordered incidence convention of
\cite[Section~8]{LF}.

This identifies \(C(h)\) with the Morse complex. There
are no higher operations: for a nonconstant projective
path the unconstrained projective factor contributes at
least two dimensions before the single translation
quotient, and the Floer and projective equations are
independent. The same product argument for the small
incidence cap gives only the identity term.

\paragraph{Weight-zero incidence.}
In the cap of Proposition~\ref{prop:finite-borel} at
\(P=0\) there is no pole or nonconstant bubble. The
evaluation on the arc stage is the value at the centre.
The input over the projective space is ordinary cohomology
of \(X\times\mathbb P^d\), by the equivariant contraction
of arcs. To compute the map it suffices to take classes
pulled back from \(X\), since the comparison commutes with
both hyperplane maps and hence with \(U\).
A Morse cocycle on \(X\) imposes its stable cells at the
centre, just as at weight zero in \cite[Section~8]{LF}.
More precisely one uses the closed support by cells of
at least the prescribed index and fixes a common regular
value of the perturbation ball for their pullbacks on
all faces. The map to \(X\) on the thickened cap is a
submersion there by the fixed-jet perturbations. On the
regular fibre a break or a higher-index cell drops dimension
by at least one. The supported proper push in dimension
zero therefore counts the ordinary transverse sheets, by
the same support filtration and excision as in that proof.
The only dimension change is \(2j\) in the cap index,
so the incidence sign calculation is unchanged, with the
factor \((-1)^j\) for the \(u\)-basis. This is the PSS
count with a free projective half-trajectory and Morse
input, in column \(j\).

Interpolate these incidence data to a cap on which the shell
has contact structures throughout and the exterior has the
cutoff form of Section~\ref{sec:eq-bounds}. Keep the negative
end fixed. At weight zero no Laurent boundary problem is
needed in this interpolation. One allows the structure near
the marked point to change among tame structures preserving
the divisor tangents, and uses the free variations away from
the mark for incidence transversality, as in
\cite[Section~8]{LF}. Compactness is the same zero-weight
argument, since the total projective error is uniformly
small. The one-dimensional parametrized spaces have the
two ends and the Floer--projective and Morse breaks, with
the homotopy parameter first. Thus this does not change
the map on cohomology. For the new cap the crossing
estimate applies, so one obtains exactly the incidence count
on the completion. Its data may be extended with contact
type on \(R_0\) far out, keeping contact type also on its
own shell. On the completion the latter shell already
confines the cap by the zero-error Stokes estimate.

\paragraph{Continuation from \(h\).}
On the completion stretch a neck between continuation from
\(h\) to \(H=H_1^{(a)}\) and the small incidence cap. In
the notation of the signed continuation triangle of
\cite[Section~8]{LF} one can take
\[
  K_T=\gamma(s-T)\big((1-\beta(s))H^{z(s)}
                                  +\beta(s)h\big)\,dt .
\]
Take \(\gamma\) from one to zero on \([0,1]\), and
\(\beta\) from zero to one on \([1,2]\). Use the projective
trajectory up to the cap, with its endpoint shifted by
\(T\), freezing it smoothly near that endpoint. Choose
ordinary end data at the two limits and interpolate on
the compact pieces. Take small interior variations for
regularity, using the same freedom on the two caps and
the continuation pieces as before. At \(T=0\) this gives
the preceding count up to a homotopy of cap data. At
infinite length it gives the composite with the small
cap. The intermediate index can be any projective index
between the two endpoints. Near a fixed intervening index
the exponential ratios and the uncoupled neck operator are
those in Proposition~\ref{prop:finite-borel}. Thus there is
one length parameter, and the extra critical orientations
are even. The split end has positive sign: its continuation
has total index zero and increasing length points outwards.
The same oriented boundary identity gives the continuation
composite minus the direct count as a cochain homotopy
boundary.

Here are the bounds for this use of continuation. The small
slope is chosen so that
\(\eta R_0<\lambda_a R_a\) on the common end. The
homogeneous no-escape estimate of Section~\ref{sec:eq-bounds}
applies far out also with the cap cutoff, since the
homogeneous terms are nonnegative and nonincreasing in
\(s\). Near the cap centre use the removable disc chart.
On the compact part \(h\) is uniformly small through all
roundings, since \(R_0\) there is uniformly bounded.
The positive part of \(h-H\) is uniformly small there
and also beyond the shell: its homogeneous linear part
on each ray is decreasing outwards. The same is true
for the negative parts of the Hamiltonians. Consequently
the positive curvature integral is small, including
the \(\beta'\) and \(\gamma'\) contributions and the
projective error. No output of positive weight can
occur, by the integral action gap. The same estimates
hold for the homotopies comparing direct continuation
from \(h\) with continuation through an intervening pair:
use at most three ordered transitions, disjoint at the
broken end, and convex interpolation with the direct one.
On the compact part use the bounds for each transition
and take the original errors sufficiently small. On the
end all the homogeneous terms commute with \(R_0\) and
are ordered. Exactness excludes sphere bubbling. This
proves, through the prescribed precision, the equality of
our map on \(H(O_d)\) with continuation from \(h\) into
weight zero.

\paragraph{The factorization in the circle category.}
Write \(c_a\) for these continuation maps from \(h\) to
\(C_a\) and \(c_{a,a+1}\) for the ordinary two-step system
equipped with its circle maps. Choose homotopies between
\(c_{a+1}\) and \(c_{a,a+1}c_a\), preserving weight zero
through precision \(a\), by the preceding bounds. Extend
the data beyond the required precision without this last
condition, as in Section~\ref{sec:eq-bounds}. On the telescope
of \(O_a(C(h))\) use the maps in each slot to
\(O_a(C_a)_{\le0}\) and these homotopies on the arrows.
This gives a \(U\)-linear map to the telescope of the
latter terms: in the cone of transition minus identity
the homotopy is exactly the off-diagonal entry. Project
to \(W_0\). The source telescope maps by summing to
\(C(h)^+\). Equivalently one can work with the constant
telescope of \(C(h)^+\) and these same maps without
truncating, with target the full Floer telescope. We
explain the passage between the two descriptions.

For orbit complexes the ordinary complex of \(U\)-linear
maps computes derived maps over \(R=\mathbb Q[u]\).
Indeed a free two-term resolution of any such \(W\)
uses
\[
 R\otimes W[-2]\xrightarrow{u\otimes 1-1\otimes U}
                  R\otimes W\longrightarrow W .
\]
This is exact by polynomial division, and the induced
complexes compute maps out by adjunction over the field.
Thus derived maps are computed by the homotopy kernel of
the commutator on ordinary mapping complexes. The
commutator is surjective in each degree by
\(k\mapsto\sum_{j\ge0}V^{j+1}kU^j\), a finite sum on each
input. Hence its strict kernel suffices, and strict maps
and homotopies are precisely series maps and homotopies.
This works for either grading.

The summation map of the truncated source telescope is a
quasi-isomorphism over \(R\), by exactness of filtered
colimits. It can therefore be inverted for the displayed
comparison to \(W_0\), giving a circle morphism \(b\).
Forgetting the weight bound, the inclusion of that
source telescope into the full constant one respects
the slot maps and homotopies and is a quasi-isomorphism.
On the full constant telescope restriction to the first
slot gives the native small-Hamiltonian map. Thus the
constructed morphism factors that actual map. Its
ordinary term is an equivalence by the preceding incidence
calculation at \(d=0\) and \cite[Section~8]{LF}. To see
directly that it induces the specified finite maps, restrict
along the slot \(O_d(C(h))\) at any precision \(a\ge d\).
The composite into \(W_0\) is the corresponding continuation.
The map \(H(O_d(C_0^{\rm F}))\to H(W_0)\) is injective:
any finite string of the inclusion arrows identifies by
Proposition~\ref{prop:finite-borel} with the corresponding
arrows for the trivial arc action, which are injective on
cohomology. This proves the assertion on \(H(O_d)\).
It also proves that the homotopy into \(W_0\) in
Lemma~\ref{lem:eq-lift} preserves this assertion.
\end{proof}

\subsection{One comparison at all poles and precisions}

\begin{proof}[Proof of Theorem~\ref{thm:eq-general}]
The choices at two finite bounds need not have been made
compatibly. We give an algebraic argument for making all
of them simultaneously, retaining the ordinary product.

\paragraph{Finite models.}
For each of our strict filtrations split the underlying
graded vector spaces by weight. In the ordinary complex
of each layer choose a decomposition
\(H\oplus N\oplus M\) with \(H\) representing cohomology
and the only differential an isomorphism \(N\to M\).
Make the choices respecting the \(G_D\)-labels. Extend them
over each \(\mathbb Q[u]/u^{d+1}\) and take all layers
through \(P\), using the same letters for the resulting
summands. The total differential \(D\) projected from \(N\)
to \(M\) is invertible: the other terms either lower
weight or raise the \(u\)-power, and this ideal is nilpotent
in every finite rectangle. Its inverse by a finite geometric
series respects restriction of either bound. Hence
\[
             H\oplus N\oplus D(N)
\]
is another decomposition. The last two summands form a
contractible subcomplex with contraction \(s\) inverting
\(D:N\to D(N)\). Pass to the quotient, which is \(H\)
with an induced differential \(\widehat D\). A chain
section is obtained from the graded section \(j\) by
\[
       j-s(Dj-j\widehat D),
\]
since the defect is closed in the mapping complex into the
contractible summand. All these maps are filtered, linear
over the truncated polynomial ring and compatible under
restriction. They therefore give series maps at all orders.
Each new finite model is finite dimensional: its ordinary
layers are the finite-dimensional first pages. Its
differential vanishes on the ordinary associated graded.

\paragraph{Finite isomorphisms.}
Apply Proposition~\ref{prop:finite-borel} and
Lemma~\ref{lem:eq-lift}, then compose with the sections
and projections just constructed. For every \(P,d\) this
gives a filtered isomorphism of the two finite models
modulo \(u^{d+1}\). Indeed its degree-zero coefficient on
each ordinary layer is the prescribed logarithmic map, so
invertibility follows by the same nilpotent ideal.
Require the following conditions:
\begin{enumerate}
\item the ordinary layer maps are the prescribed ones;
\item in weight zero the maps on \(H(O_j)\), \(0\le j\le d\),
are the fixed small-Hamiltonian maps of Lemma~\ref{lem:eq-arc};
\item the ordinary stage maps identify the kernels of passage
to full cohomology and preserve ordinary products modulo
these kernels whenever the sum of the two bounds is at most
\(P\).
\end{enumerate}
For the second condition the conclusion at \(j=d\) implies
it also for the lower \(j\)'s by the injections in the
proof of Lemma~\ref{lem:eq-arc}. For the third, first
increase the bound so that the specified ordinary kernels
are realized by passage to that bound on both sides, which
is possible by finite dimensionality, and then restrict.
The product identity in Proposition~\ref{prop:finite-borel}
uses the very same fibre map; the correction in
Lemma~\ref{lem:eq-lift} preserves this map in the derived
line. Hence there are isomorphisms satisfying all the
conditions in every rectangle.

\paragraph{Passage to the limit.}
Such isomorphisms are a torsor under the corresponding
automorphisms of the loop model. Each automorphism is
the identity modulo the nilpotent ideal of terms lowering
weight or raising the \(u\)-power. Logarithm identifies
this group as a set with a vector space: require commuting
with \(\widehat D\), zero ordinary layer maps, zero induced
maps on the specified weight-zero groups, preservation of
the ordinary kernels and the Leibniz rule on the ordinary
products modulo them. Necessity follows by applying the
conditions to integral powers of an automorphism and
differentiating its polynomial power at zero. Conversely
these linear conditions give nilpotence by the first
layer condition, and exponentiation preserves the products
by the iterated Leibniz rule and all other prescribed data
by linearity. On a smaller rectangle restriction of
logarithms is linear. Therefore the descending images of
these groups stabilize, since the finite models have
finite dimension. The descending nonempty cosets of
isomorphisms stabilize as well. Choose successively along
the diagonal within these stable images; each such choice
lifts to the next stable image by taking a sufficiently
large common rectangle.

The compatible coefficients are a filtered circle isomorphism
of the reduced models, hence give the required filtered
circle equivalence on composing with the projections and
sections. There is no completion in weight. The ordinary
isomorphism has the fixed logarithmic comparison on the
layers and the prescribed product on passage to the
colimit. It preserves the unit, and the first circle
equation identifies the two BV maps. The layer morphisms
are circle equivalences: the source has the indicated
weighted action by Theorem~\ref{thm:contactfixed} and the
target has its marker action by construction.

Finally the normalization at weight zero gives the stated
map of circle objects, not just its ordinary term.
Indeed both weight-zero objects are equivalent to the
trivial circle complex on \(H^*(X)\), by
Proposition~\ref{prop:geometriccircle} and
Lemma~\ref{lem:eq-arc}. Between trivial complexes with zero
differential, a series map is determined by its map on
orbit cohomology, by reading off the columns. Thus the
second finite condition exactly identifies the arc
inclusion with the small-Hamiltonian map. This finishes
the proof.
\end{proof}

\begin{corollary}[Gravity operations on the Floer contact pages]
\label{cor:floer-contact-gravity}
In the integer grading and with the compatible filtrations
of Theorem~\ref{thm:eq-general}, the linear Floer comparison
identifies both contact spectral sequences of
Theorem~\ref{thm:eq-contact-gravity} with their Floer
counterparts from the first page, including the gravity
operations. The abutments have the same qualifications
on the contact shifts as in that theorem. In particular,
for the complement of a smooth plane cubic with the
grading and polarization of Proposition~\ref{prop:plane-contact},
both equivariant Floer contact sequences degenerate at \(E_1\).
\end{corollary}
\begin{proof}
Use the matched contact indices of Theorem~\ref{thm:eq-general}
and apply the negative cyclic and shifted cyclic constructions
to the filtered circle equivalence. Exactness identifies
the corresponding layers and hence the first pages,
compatibly with the maps of the Gysin and periodicity
triangles. On the underlying contact pages the comparison
preserves multiplication and rotation by
\cite[Theorem~1.2]{LF}, since it induces the prescribed
logarithmic map on the first page and each subsequent map
is induced on cohomology. Thus the brackets defined by
\eqref{eq:page-gravity} correspond on every page, using
the pair-of-pants product on the underlying Floer pages.
This requires no comparison of products on cochains.
The filtered equivalence identifies the pole colimits.
The last assertion now follows from
Proposition~\ref{prop:plane-contact}.
\end{proof}

\section{The linear telescope and the quadratic circle complex}
\label{sec:quadratic-bridge}

We prove the second assertion of Theorem~\ref{intro:circle},
comparing the Floer models before applying the three cyclic functors.
There are two choices to compare. The projective trajectories in
Section~\ref{sec:eq-bounds} parametrize marker rotation differently
from the decorated cylinders of \cite[Section~4.3]{Ganatra}.
Moreover a single quadratic Hamiltonian sees arbitrarily long orbits.
We first match the parameters and orientations at finite slope.
We then use a family of radial action functionals to exhibit the
quadratic complex as a union of linear complexes, simultaneously
at every order of the circle action.

\begin{theorem}[Change of Floer model]\label{thm:quadratic-bridge}
On a finite-type Liouville completion with compatible regular data as
specified below, let $SC^*_{\rm lin}$ be the
circle telescope of a cofinal sequence of radial linear-at-infinity
Hamiltonians with the projective data of
Section~\ref{sec:eq-bounds}. Let $SC^*_{\rm quad}$ be the direct-sum
Floer complex of \cite[Sections~4.1.1 and~4.3]{Ganatra} with its
decorated-cylinder action, in the left differential and positive
marker conventions specified below. There is an equivalence of circle complexes
\[
                SC^*_{\rm lin}\simeq SC^*_{\rm quad}
\]
inducing the ordinary continuation identification. The comparison
can be taken under the small-Hamiltonian complex and works in either
grading. For quadratic data with the small autonomous core
chosen below, the small-Hamiltonian map is the inclusion of the
trivial Morse subcomplex of \cite[Section~4.4]{Ganatra}.
In particular, after forgetting the contact filtration,
Theorem~\ref{thm:eq-general} gives a comparison with this quadratic
model, including the three cyclic theories and their natural maps.
\end{theorem}

We use the positive marker convention of Section~\ref{sec:eq-bounds}
on both sides. On the quadratic side we specify the regular
representative in detail below. Changes of admissible data are
understood in the sense of \cite[Proposition~5]{Ganatra}. We use no
filtration on the quadratic complex corresponding to a chosen divisor.

\subsection{Changing the parameters at finite slope}

We spell out the compatibility with continuation in the comparison of
parameters of \cite[Remark~41]{Ganatra}. Normalize the lift of
\eqref{eq:borel-flow} from $Z_p$ to $Z_0$ by $a_0=1$, fixing the
\emph{input} frame. For $p>0$ take ordered heights
$h_1\le\cdots\le h_p$ and angles $\theta_1,\ldots,\theta_p$
in turns. Set
\[
 b_0=1,\qquad b_j=\exp(h_p+\cdots+h_{p+1-j}),\qquad
 a_j=e^{2\pi i\theta_{p+1-j}}x_j\quad(1\le j\le p),
\]
where $x_p=b_p$ and
\[
 x_j=b_j-b_{j-1}b_{j+1}/b_j
     =b_j(1-e^{h_{p-j}-h_{p+1-j}})\quad(0<j<p).
\]
Translation of all heights translates the trajectory. We retain it
for continuation and divide it out for the differential. The output
frame is rotated by $\theta_1$.

These formulas give coordinates on the trajectories with the arguments
of vanishing intermediate coordinates retained. Indeed, given the
$x_j$, solve for $y_j=\log b_j$ with fixed endpoints by
\[
 y_j=\log\left(\frac{x_j+\sqrt{x_j^2+4e^{y_{j-1}+y_{j+1}}}}{2}\right).
\]
The right side is increasing in each neighbour, with derivatives at
most $1/2$. Iteration from the affine interpolant of the endpoints
increases and is bounded above by that interpolant plus $Cj(p-j)$
for $C$ large. The discrete maximum principle gives uniqueness and
invertibility of the linearization, also when some $x_j=0$.
The equations imply concavity of $y_j$, giving the ordered heights.
Thus at a zero gap the angle of precisely the omitted coordinate
is forgotten, as in \cite[(4.40)]{Ganatra}.

For a gap $h_{p+1-j}-h_{p-j}$ tending to infinity the trajectory
breaks at $Z_j$. On the upper cylinder use coordinates $0,\ldots,j$,
and on the lower cylinder divide coordinates $j,\ldots,p$ by $a_j$
and shift indices. The factor $x_j/b_j$ tends to one. In the two
translated frames the discarded coordinates tend to zero exponentially
on compact sets, by the products defining the $b_l$. The remaining
coordinates give the two lower-order formulas in the limit,
with the common angle subtracted in the lower frame. This gives
\cite[(4.36)]{Ganatra} and applies at several gaps at once. For
continuation the transition region stays on the component at finite
height. The same formulas describe marks escaping either end of that
component.

Pull projective data back to these parameters. On a coincident-height
face they are independent of the forgotten angle. They need not be
the particular lower-order data prescribed by \cite[(4.45)]{Ganatra}.
For the comparison allow the weaker independence condition on both
differential and continuation families. It suffices: a zero gap loses
a real parameter and forgetting its angle loses another one. Thus,
for spaces of dimension at most one, regularity on the reduced face
gives the empty set there. On the projective side impose regularity
also on trajectories with specified intermediate coordinates zero,
using the same free extreme-coordinate patch as in
Section~\ref{sec:eq-bounds}. On the decorated side with prescribed
lower data the reduced problem is the lower-order problem, of
expected dimension smaller by two. For an interpolating family impose
regularity first on the reduced faces and then in the interior.
On intersecting faces one forgets all the corresponding angles.

More explicitly, use continuation cylinders from the pulled-back
data to the decorated data, with ordinary continuation fixed at
order zero. On a broken configuration prescribe the product of
the data on its components. On the other faces extend on the
quotients forgetting the specified angles, starting at intersections.
These conditions commute with breaking by the two-frame formula.
Extend over collars and the interior by interpolating Hamiltonians
and using graph coordinates for the complex structures. The
projective end data are constant in translated frames near the
critical circles. On a long neck the middle coordinate dominates
away from its ends. On each bounded core the discarded coordinates
tend smoothly to zero in the exponential gap variables.

For clarity we explain the freedom in these finite-slope
comparisons. At each pair of slopes use a radius \(r_f\)
beyond which all the data are linear with fixed contact
structure, taking a common larger radius when comparing finitely
many edges. The slope \(\ell(s)\) is stationary or changes
monotonically, \(\ell'\le0\), by a translated cutoff strictly
decreasing in its transition. In a square for a change of
parameters only one seam changes the slope. The additive
constants can be subtracted on the end in the energy calculation.
Thus the homogeneous Stokes estimate of
Section~\ref{sec:eq-bounds} at all regular levels above \(r_f\)
gives \(r\le r_f\). For the new comparison families allow all
compactly supported variations in \(r<r_f\) on an open source
strip at a free seam, flat at the prescribed faces. A solution
cannot have \(r=r_f\) on the whole strip: there the radial
equation gives
\[
                (\partial_s^2+\partial_t^2)r
                   =|v_s|^2-r\ell'(s),
\]
so a constant radius forces a horizontal section at a constant
slope, which is nonresonant. Therefore there is a free patch
on the graph. Hamiltonian variation there kills the adjoint
cokernel as in Section~\ref{sec:eq-bounds}. The same argument
applies on the reduced faces, with their own free seam.
The frozen interior and intermediate collars used later for
the decorated exhaustion are required here only on the prescribed
end families. At fixed order-zero identity data use the regular
ordinary cylinder. Compactness and gluing use the fixed end
frames, with the perturbations flat at broken faces. Zero gaps
give no boundary terms by the dimension count above.

\paragraph{Orientations of the two cylinder problems.}
We give the determinant conventions for the induced line maps
in \cite[(4.4), (4.56)]{Ganatra}. There are two signs to keep
track of, one from the quotient by translation and one from
evaluating a parameter determinant. The input-degree twist in
that reference is a separate cochain convention.

Write \(\lambda V=\det_{\mathbb R} V\), with parity \(\dim V\).
We use the ordered gluing of capping lines of \cite[Section~2]{LF}.
For a regular family over \(P\) the parameter exact sequence
and capping give
\[
 \lambda T\mathcal M\otimes o_{\rm in}
       \simeq \lambda TP\otimes o_{\rm out},
\]
where \(\mathcal M\) is the universal solution space, with
translation restored if it is still to be divided out. See
\cite[Lemma~C.4, Corollary~C.5 and Remark~C.6]{AbouzaidOrient}
for the determinant construction. The parameter is first on
both sides of the stabilization. We specify the evaluation
of the parameter line, since \cite[Remark~39]{Ganatra} specifies
the orientation of the base and \cite[(4.56)]{Ganatra} refers
to the induced line maps.

For a positive frame \(e_1,\ldots,e_d\) remove the parameter
directions by the ordered graded contractions
\(\iota_{e_1^*}\cdots\iota_{e_d^*}\). Relative to ordinary
volume evaluation on \(e_1\wedge\cdots\wedge e_d\) this contributes
\[
                   \epsilon(d)=(-1)^{d(d-1)/2}.
\]
Indeed the last contraction acts first and passes \(d-1\)
lines. Equivalently, cancellation in two successive ordered
stabilizations of sizes \(a,b\) passes \(b\) dual lines across
\(a\) lines and gives
\(\epsilon(a+b)=(-1)^{ab}\epsilon(a)\epsilon(b)\).
The factors from a change of frame and its dual cancel. Below
we check this convention on the boundary determinant lines.
For the projective family before the translation quotient the
parameter dimension is \(2p\). The factor
\(\epsilon(2p)=(-1)^p\) is \emph{already} the change of
generators from \(k\) to \(j=k+p\) in
Section~\ref{sec:eq-bounds}. We use it once.

\begin{lemma}\label{lem:marker-sign}
With the ordinary positive translation \(\partial_s v\) and
positive output marker, the projective and decorated problems
give the same oriented line maps on the common open parameters.
Their conventions agree for continuation and for homotopies
of continuation.
\end{lemma}
\begin{proof}
Put \(\Omega_p=\bigwedge_{i=1}^p(dh_i\wedge d\theta_i)\).
The unquotiented change of variables above preserves complex
orientation. Reversing pairs is even. In the reversed heights
the transformation to \(y_j=\log b_j\) is triangular with
diagonal one. For \(j<p\) the row of the derivative of \(x\)
with respect to \(y\) has diagonal \(b_j+c_j\) and adjacent
entries \(-c_j\), where \(c_j=b_{j-1}b_{j+1}/b_j<b_j\).
The last row has diagonal \(b_p\) alone. Deforming the off-diagonal
entries to zero preserves strict diagonal dominance, so the
determinant is positive. Polar coordinates and holomorphic
division by \(a_p\) preserve orientation. Passing from a lift
with fixed output phase to one with fixed input phase translates
the cylinder and the capping operators together. The translated
identifications compose and a whole turn acts by the identity
on the parametrized capping problem. The frame change on the
linearization has this identification on its diagonal, with
phase derivatives only in a triangular off-diagonal block.

For \(p>0\) put \(H=\sum_i\partial_{h_i}\).
The decorated base of \cite[Remark~39]{Ganatra} has orientation
\(\iota_H\Omega_p\). By \eqref{eq:borel-flow}, replacing
\(z(s)\) by \(z(s+c)\) decreases all heights by \(c\).
Thus the translation vector of the full problem is
\[
                S=(-H,\partial_s v).
\]
In a slice for the heights its map to the translation line in
the base has sign \(-1\). The map component of \(S\) is a shear
in this splitting, with determinant one. On the quotient the
projective sign relative to ordinary evaluation of the decorated
orientation is therefore
\[
                 -\epsilon(2p)=\epsilon(2p-1).
\]
The right side is exactly the ordered evaluation on the decorated
base of dimension \(2p-1\). For \(p=0\) both sides use the
ordinary cylinder and \(\partial_s v\). For \(p=1\) the quotient
gives \(d\theta_1\), the positive output angle. For \(p=2\) put
\(t_0=(h_1+h_2)/2,\ g=h_2-h_1\). Then
\[
 \Omega_2=-dt_0\wedge dg\wedge d\theta_1\wedge d\theta_2 .
\]
The translation reversal contributes a minus on the projective
side, and \(\epsilon(3)=-1\) on the decorated side. For a seam
there is no translation quotient and both bases have dimension
\(2p\). For a homotopy put the interval first on both sides,
giving \(\epsilon(2p+1)=(-1)^p\).

Here is a check on broken faces using full frames. Their mark
factors are \((-1)^p\Omega_p\) with \(S\) first in the kernel
for an unseamed cylinder. At a breaking we order the two operators
as output level \(L\), then input level \(R\), using the capping
identifications in this order. The mark factors concatenate:
the blocks are even, the angular change is triangular with
diagonal one, and \((-1)^{i+j}=(-1)^i(-1)^j\). The same rule
holds for a level without marks, with \(S=\partial_s v\) there.
Overall translation and the outward direction of increasing
separation are \(S_L+S_R\) and a positive multiple of
\(S_L-S_R\) modulo translation. Their wedge is a negative
multiple of \(S_L\wedge S_R\), independently of the split.
Thus every breaking has the same relative sign in \(D^2\).
For a fixed seam the outward direction is \(S_L\) at an
output break and \(-S_R\) at an input break, giving
\(D' f-fD=0\). In the homotopy the interval passes one odd
translation at an output break, giving the same negative sign
as at an input break. The endpoint terms therefore give
\(f_{\rm end}-f_{\rm start}=D'K+KD\). At a separation into
two seamed levels the outward length is first and the remaining
even mark blocks give the composite. This checks the determinant
identifications before counting and hence also when some counts
vanish.
\end{proof}

In particular the evaluation above realizes the coherent signs
of \cite[Lemma~6 and Proposition~5]{Ganatra}. To see the extent
of the choice, keep the ordered capping maps fixed. Two evaluations
of the oriented parameter lines differ by a constant sign
\(\sigma_p\) on each connected open parameter space. Compatibility
of the boundary line identifications for a split \(i+j=p\)
and for ordinary breaking requires
\(\sigma_i\sigma_j=\sigma_0\sigma_p\). Fixing ordinary translation
and the one-marker operation fixes every sign. An end break gives
the same conclusion for continuations once order zero is fixed.
The explicit evaluation is our convention for implementing these
line maps.

\paragraph{Left and right differentials.}
To convert \cite[(2.9), (2.15), (4.5), (4.56)]{Ganatra} put
\(P x=(-1)^{|x|}x\) on each complex. Write \(D_L\) for the
left differential used here, with the line maps just computed.
The input twist in that reference gives \(D_R=D_L P\).
This is the right tensor convention: applying the parity of
the entire input to the left tensor differential puts the
Koszul sign on the first summand, as in loc.~cit.\ (2.15).
All operations in \(D_L\) are odd and \(u\) is even. Thus
\(D_R^2=-D_L^2\). Degree-zero series maps are unchanged.
More explicitly, for a series of degree \(k\) put
\(F_R=(-1)^k F_L P^k\). Then
\[
 F_R D_R-(-1)^kD'_R F_R
    =(-1)^{k+1}
       \big(D'_L F_L-(-1)^k F_L D_L\big)P^{k+1}.
\]
In particular the homotopy is \(K_R=-K_LP\).
These rules are reversible and preserve composition of
degree-zero arrows, homotopies between them and equivalences.
On the cone with \(D_L(qb)=(c-1)b-qD_Lb\), \(|q|=-1\),
applying total input parity and replacing \(q\) by \(-q\)
gives \(D_R(qb)=qD_R b+(c-1)Pb\). The left off-diagonal
entry \(K_L b\) becomes \(K_R P b\). On the three cyclic
complexes the cycle and boundary subspaces agree, and an
odd connecting map obtained by differentiating a lift acquires
the input parity, just as the first circle operator does.
We use left conventions for all these maps, including at the
small vertex. The conversion fixes \(u\) and uses only parity.

\paragraph{Comparison of continuation diagrams.}
Counting the zero-dimensional spaces gives a circle morphism
at each slope, with identity ordinary term for identical ordinary
data. For an edge between slopes stretch two consecutive
continuations, changing parameters first at one end of the edge
and then at the other. Join the two concatenations through a
direct continuation, keeping the slopes ordered. The compactified
one-parameter family has the two concatenations as endpoints.
All other contributing faces are cylinder breakings. Thus for
vertical maps $f_i$, horizontal maps $c_i,c'_i$ and total
differentials $D,D'$ it gives
\[
 f_{i+1}c_i-c'_if_i=D'K_i+K_iD .
\]
On the cone defining the telescope use \(qb\mapsto q f_i b+K_i b\)
on the shifted copy at vertex \(i\), with \(K_i b\) at the next
vertex. The displayed equation is precisely the chain equation
for this entry with convention \(c-1\). The map is an equivalence by the
ordinary telescope comparison. This argument uses only consecutive
edges. It also applies with a fixed initial small Hamiltonian and
its continuation edge. At the small vertex take the autonomous
data of Lemma~\ref{lem:eq-arc} on both parameter spaces. The
positive-order continuation terms for the identity there vanish
by the free parameter, so the comparison is the identity on the
trivial circle model of the small vertex.

\subsection{Radial cutoffs and an exterior action}
\label{sec:weighted-cuts}

We construct one representative for which every linear cutoff
is a circle subcomplex. We will use the same estimate at the
Morse core and on the distant collars. The estimate requires
only a pointwise bound on the perturbing vector field. Integrating an error for each mark separately
would introduce a dependence on the number of marks.

Write \(\lambda=r\alpha\) on the fixed reference end and denote
the Reeb field by \(R_\alpha\). Use the time-independent structure
of Lemma~\ref{lem:eq-arc}, cylindrical on this end, throughout
the construction of the decorated exhaustion. More precisely
\(J(r\partial_r)=R_\alpha\), \(J\) preserves the contact planes,
and the compatible Floer metric is
\[
 g_J=d\lambda(\,\cdot\,,J\,\cdot\,)
      =\frac{dr^2}{r}+r\alpha^2+r g_{\ker\alpha}.
\]
In particular \(|d\sqrt r|=1/2\) and \(|\lambda|=\sqrt r\).
We take \(\iota_{X_H}d\lambda=-dH\) and
\(\mathcal A_H(x)=\int_0^1(H_t(x)-\lambda(\dot x))\,dt\). Hence
\(X_R=R'(r)R_\alpha\) for a radial function \(R\).
The contact manifold is compact. Let \(T_0>0\) be a strict
lower bound for its positive periods.

\paragraph{Profiles.}
Use the small Morse Hamiltonian \(h\) of Lemma~\ref{lem:eq-arc},
equal to \(\eta r+c\) on the end, \(0<\eta<T_0/2\).
Choose an end level \(d_0\). Take \(R=h\) through \(d_0\),
then increase its slope convexly to agree with \(r^2\) at
large radius. For example, on \([d_0,L]\) prescribe \(R''\ge0\)
with integral \(2L-\eta\) and first moment \(L^2+c\), zero near
\(d_0\) and two near \(L\). For large \(L\) the prescribed
mean lies strictly between the endpoints. After subtracting a
short terminal piece, two positive bumps on opposite sides
of the remaining mean realize the two moments.

Beyond this region choose pairwise disjoint compact collars
\(I_m\), \(m\ge1\), escaping to infinity, where \(2r\) avoids
the Reeb period spectrum. They exist since the spectrum is
closed and of measure zero away from zero. The collars can be
arbitrarily thin; we specify their widths below before choosing
any perturbation bounds. Choose levels
\[
       b_m<b'_m<d_m
\]
in the interior of \(I_m\), leaving room on its outer side.
For \(m=0\) choose \(b_0<b'_0<d_0\) in the linear region of
\(h\). Set \(R_0=h,\ R_\infty=R\) locally in this section.
For \(m\ge1\) take \(R_m=R\) through a neighbourhood of \(d_m\),
then flatten its derivative smoothly inside \(I_m\) to a
constant in the same nonresonant gap, with
\(0\le R_m''\le2\) on the flattening region. The functions
and their radial slopes are
ordered by their indices. The latter assertion includes the
linear tails.

Write \(Q_t=R+F_t\) for the ordinary Hamiltonian. All perturbations,
including the decorated ones, vanish through \(d_0\) and on every
\(I_m\). For a decoration \(\mathfrak c\) let \(F_{\mathfrak c}\)
denote the perturbation on the entire source cylinder, with the
ordinary \(F_t\) for no marks. Use
\[
 K_{m,\mathfrak c}=R_m+\zeta_m F_{\mathfrak c},\qquad
 \zeta_0=0,\quad\zeta_\infty=1 ,
\]
where \(\zeta_m\) changes from one to zero inside \(I_m\)
beyond \(d_m\). In particular
\(X_{\zeta_m F_{\mathfrak c}}=\zeta_m X_{F_{\mathfrak c}}\).
Write \(L_m\) for the ordinary Hamiltonian so obtained,
\(L_0=h,\ L_\infty=Q\). An ordinary orbit cannot cross a
frozen radial level, by uniqueness for the Hamiltonian equation.
Flattening introduces no orbit. For \(m\ge1\) the orbits of
\(L_m\) are precisely the orbits of \(Q\) on the bounded side
of \(I_m\), equivalently below \(b_m\). At \(m=0\) the orbits
below \(b_0\) are exactly the critical points of \(h\).
These data have the quadratic end, vanishing perturbation near
arbitrarily large levels and contact structure required in
\cite[(4.6)--(4.8), Remark~40]{Ganatra}.

We include the following seam data in the estimates. Starting
with input \(L_m\), for \(m<j<k\le\infty\) use the interpolation
\begin{equation}\label{eq:ordered-seams}
 K_{m,\mathfrak c}
 +\chi_1(s)(K_{j,\mathfrak c}-K_{m,\mathfrak c})
 +\chi_2(s)(K_{k,\mathfrak c}-K_{j,\mathfrak c}),
 \qquad 0\le\chi_2\le\chi_1\le1 .
\end{equation}
The functions are translates of a decreasing cutoff from one
to zero. Equal translates give a direct seam. Separating them
gives continuation first to \(L_j\), then to \(L_k\), since
the input is at \(+\infty\). Use a single difference for one
seam. The stationary cases \(L_m,Q\) are included as well.
Write \(K_{s,t}=R_s+F_{s,t}\) for radial part and perturbation,
using the very same convex coefficients for both. On the end
\[
              R_s''\ge0,\qquad \partial_s R_s'\le0 .
\]
Primes denote radial derivatives. The second inequality refers
to explicit source dependence. All profiles in the comparison
starting at \(m\) agree up to \(d_m\), and the data there
are independent of the seams.

\paragraph{The action at a cut.}
Fix \(m\) and suppress its index on \(b,b',d\).
Choose a smooth function \(\beta\) zero through \(b\), with
\(0<\beta'\le1\) above \(b\) and \(\beta'=1\) from \(b'\)
on. Define, extending by zero on the inside,
\[
 \lambda_b=\beta(r)\alpha,\qquad
 R_s^b(r)=\int_b^r\beta'(v)R_s'(v)\,dv\quad(r\ge b),\qquad
 g_b=d\lambda_b(\,\cdot\,,J\,\cdot\,).
\]
Then \(0\le g_b\le g_J\), with positive definiteness above \(b\).
Indeed the radial and Reeb terms of \(g_J\) are multiplied by
\(\beta'\), the contact term by \(\beta/r\). We have
\[
 \iota_{X_{R_s}}d\lambda_b=-d R_s^b,\qquad
 \partial_s R_s^b\le0,\qquad
 R_s^b-\beta R_s'=-\int_b^r\beta(v)R_s''(v)\,dv .
\]
In the last identity \(r\ge b\). Denote by \(\|\cdot\|_b\)
the \(L^2(S^1)\) seminorm for \(g_b\). For a loop \(x\) put
\[
 A_b(s,x)=\int_0^1\big(R_s^b(x)-\lambda_b(\dot x)\big)\,dt,\qquad
 E_b(s,x)=\|\dot x-X_{R_s}\|_b .
\]
Extend \(r\) positively over the core with values below \(b_0\),
and put \(r_*=\min_t r(x(t))\).

\begin{lemma}[Uniform defect at a cut]\label{lem:uniform-cut}
There exist \(a_m,\delta_m>0\) such that for every profile
in \eqref{eq:ordered-seams} starting at \(m\), including the
stationary profiles of all indices at least \(m\),
\[
 \max_t r(x(t))\ge d_m,\quad A_b(s,x)\ge-a_m
       \quad\Longrightarrow\quad
       (1+\sqrt{r_*})E_b(s,x)\ge\delta_m .
\]
The constants are independent of the subsequent slopes,
the seam positions and the number of marks.
\end{lemma}
\begin{proof}
Suppose the weighted defect tends to zero on a sequence meeting
\(r\ge d\). On portions above \(b'\), tangency of the radial
field and the metric formula give
\(\left|(\sqrt r\circ x)'\right|\le
|\dot x-X_{R_s}|_{g_b}/2\), with derivative in loop time.
Thus for every fixed \(d'\) strictly between \(b'\) and \(d\)
the entire loop eventually lies above \(d'\), and
\(\sqrt{r_{\max}}\le\sqrt{r_*}+E_b/2\).
On these loops \(|\lambda_b|_{g_b}=\beta/\sqrt r\le\sqrt r\).
Consequently, uniformly even when the radii tend to infinity,
\begin{equation}\label{eq:weighted-defect}
 A_b(s,x)=-\int_0^1\int_b^{r(x(t))}
             \beta(v)R_s''(v)\,dv\,dt+o(1),
\end{equation}
since the error is at most \(\sqrt{r_{\max}}E_b\).

For \(m\ge1\) the inner integral is at least
\(2\int_{b'}^{d'}\beta(v)\,dv>0\) by the common quadratic
collar. Take \(a_m\) smaller than this number. This proof
allows even resonant intermediate slopes on the far end.

For \(m=0\) the common profile is linear through \(d=d_0\).
Write \(v(t)=R_s'(r(x(t)))\ge\eta\).
We claim that eventually \(\int_0^1 v(t)\,dt>(T_0+\eta)/2\).
Otherwise project to the contact manifold and apply the inverse
Reeb flow for time \(\int_0^t v(t')\,dt'\). These times are
bounded. The projected error tends to zero in \(L^1\), since
above \(d'\) the angular terms of \(g_b\) dominate a positive
constant times a fixed contact-manifold metric. The resulting
paths have length tending to zero. Compactness and equality of
the original endpoints give a closed Reeb orbit with period in
\([\eta,(T_0+\eta)/2]\), a contradiction. By convexity and
linearity through \(d\), the inner integral in
\eqref{eq:weighted-defect} is at least
\(\beta(d)(v(t)-\eta)\), also for points below \(d\).
Take \(0<a_0<\beta(d)(T_0-\eta)/2\). This contradicts the
action bound in the remaining case and proves the lemma.
\end{proof}

\subsection{Confinement at every order}
\label{sec:confine-all}

For each cut require the following pointwise bound on the
perturbations of the stationary quadratic data:
\begin{equation}\label{eq:small-cut}
 (1+\sqrt r)\,|X_{F_{\mathfrak c}}|_{g_J}
       \le \xi_m<\delta_m/4\qquad(r\ge d_m).
\end{equation}
Only finitely many inequalities are active on each slab between
successive collars, including the first slab after \(d_0\).
We may fix a strictly positive upper bound smaller than all the
active bounds on each slab, using the largest radius of the slab.
Truncation and the convex formula \eqref{eq:ordered-seams} preserve
the bounds. In particular we can impose the same bounds at every
order. For the cut of index zero write \(\beta=r-\bar b\)
above \(b'_0\). Require also
\begin{equation}\label{eq:ordinary-smallness}
          |F_t|+\bar b|\partial_rF_t|<a_0/2
                              \qquad(r\ge d_0).
\end{equation}
This is an open smallness condition on each closed slab.
We prove existence of regular choices in the next subsection.

\begin{lemma}[Confinement]\label{lem:all-orders}
For stationary data or any of the direct and separated seams
at a cut \(m\), a solution with input inside \(b_m\) stays in
\(r\le b_m\). The same conclusion holds on the portion to the
left of a finite slice lying inside \(b_m\), provided the
negative asymptotic orbit exists.
\end{lemma}
\begin{proof}
Let \(A(s)=A_b(s,v(s,\cdot))\) for the solution \(v\). The
Floer equation gives
\begin{equation}\label{eq:cut-derivative}
 A'(s)=\int_0^1\partial_s R_s^b(v)\,dt
          -\|\partial_s v\|_b^2
          -\int_0^1d\lambda_b(\partial_s v,X_{F_{s,t}})\,dt .
\end{equation}
Indeed \(v_t-X_{R_s}=Jv_s+X_{F_{s,t}}\).
If the last integrand is nonzero anywhere on a slice, the
slice meets \(r\ge d_m\), because the perturbation vanishes
between \(b_m\) and \(d_m\). For \(A(s)\ge-a_m\) the defect
lemma and the triangle inequality then give
\[
 \|X_{F_{s,t}}\|_b\le\frac{\xi_m}{1+\sqrt{r_*}},\qquad
 \|\partial_s v\|_b\ge\frac{\delta_m-\xi_m}{1+\sqrt{r_*}} .
\]
Here \(r_*\) refers to this slice. The last term in
\eqref{eq:cut-derivative} is bounded in absolute value by
\(\xi_m/(\delta_m-\xi_m)\) times the squared seminorm,
since \(J\) is an isometry for \(g_b\). Thus
\[
          A'(s)\le-\tfrac12\|\partial_s v\|_b^2
                     \qquad\text{whenever }A(s)\ge-a_m .
\]
This calculation separates the nonpositive radial curvature
from the perturbation. In particular there is no integral of an
absolute curvature error over a sequence of moving marks.

The action is zero at the indicated slice or in the limit at
the positive end. The differential inequality prevents an
upward crossing of \(-a_m\), so \(A\ge0\) everywhere to its
left. An exterior output would meet \(r\ge d_m\), by the
nonresonant intervening band (sub-Reeb at \(m=0\)).
Its defect for the limiting radial profile is bounded above
by \(\xi_m/(1+\sqrt{r_*})\), contradicting
Lemma~\ref{lem:uniform-cut}. Thus the output is inside and
has action zero as well. Integration gives
\(\|\partial_s v\|_b=0\) on every intervening slice.
On the open exterior the metric is positive, so for each
fixed \(t\) an exterior value would be constant in \(s\)
until the end of the interval, contrary to the inside slice
or limiting orbit. This proves both assertions.
\end{proof}

For comparison with cutting by Stokes, a sharp cut at \(b\)
in a radial region has remaining boundary coefficient
\(c_s=bR_s'(b)-R_s(b)\). After using Stokes on \(c_s\,dt\)
the radial curvature on \(r\ge b\) becomes
\[
 \partial_s\big(R_s(r)-R_s(b)+bR_s'(b)\big)
       =\int_b^r\partial_s R_s'(v)\,dv+b\partial_s R_s'(b)\le0 .
\]
Only the radial part enters this inequality. In the smooth
exterior action its counterpart is
\(\int_b^r\beta'(v)\partial_s R_s'(v)\,dv\).
The field error in \eqref{eq:cut-derivative} is controlled
separately by \eqref{eq:small-cut}. Hence the same bound
works at arbitrary seam separation, even when a slope
between the two end slopes belongs to the period spectrum.

\subsection{Regular data relative to the collars}
\label{sec:relative-regularity}

We now give the promised regularity argument. The ends of a decorated
cylinder carry prescribed data. We need variations on the part of
the source where the data can still change.

\begin{lemma}\label{lem:relative-regularity}
The ordinary perturbation and all the stationary decorated
perturbations can be chosen regular with
\eqref{eq:small-cut}, fixed \(J\), the indicated frozen target
regions, and the end, breaking and coincidence conditions
of \cite[(4.42)--(4.45)]{Ganatra}. Their truncations and the
seams \eqref{eq:ordered-seams} are regular as well.
\end{lemma}
\begin{proof}
\emph{Width of the frozen collars.}
Fix \(0<\rho_0<\rho_1<\cdots\) increasing to a finite \(\rho\).
We first arrange that a source strip of width \(2\rho_0\)
cannot lie entirely in any single frozen \(I_m\), \(m\ge1\).
Choose a central radius \(r_m\) with \(2r_m\) nonresonant.
In a sufficiently small fixed neighbourhood of it there is
a positive lower bound \(\nu_m\) for the \(L^2(g_J)\) defect
of loops there for \(r^2\). Otherwise loops with defect tending
to zero have a uniformly convergent subsequence by the
one-dimensional Sobolev estimate. The integral equation gives
a periodic orbit in a closed nonresonant band.

On a strip mapped into \(I_m\), use bars for the average in
loop time. The ordinary action of the slice satisfies
\[
 \mathcal A_Q=-\partial_s\bar r-\overline{r^2},
       \qquad -\partial_s \mathcal A_Q=\int_0^1|v_s|_{g_J}^2\,dt .
\]
The first identity follows from \(\lambda(Jv_s)=dr(v_s)\).
For a fixed nonnegative smooth bump \(\varphi\) of integral one
in the strip, translated with its centre, this implies
\[
 \nu_m^2\le \int\varphi\int_0^1|v_s|_{g_J}^2\,dt\,ds
  =\int\varphi''(\bar r-r_m)\,ds
       -\int\varphi'(\overline{r^2}-r_m^2)\,ds .
\]
Shrinking \(I_m\) about \(r_m\) makes the right side smaller
than \(\nu_m^2\). Do this before specifying the levels and
constants of the preceding two subsections. The remaining
width is positive and can accommodate all the specified cuts.

\emph{Ordinary cylinders.}
Allow ordinary time-dependent Hamiltonian perturbations in
the open slabs between the frozen regions, arbitrarily small
in the bounds above. Choose first nondegenerate orbits. Indeed
the only orbits meeting the frozen regions are the prescribed
small ones: a trajectory meeting a radial level there remains
on it, and the slope has no period there. In the core use the
small-Hamiltonian calculation. The other orbits lie in open
slabs, where a variation in a short time interval gives any
variation of the return point by transport under the Hamiltonian
flow. Transversality to the diagonal gives nondegeneracy on
each compact exhaustion. There are finitely many orbits
between any two frozen levels by compactness and isolation.

We detail the localization of the fixed-\(J\) argument of
\cite[Theorem~4.3 and proof of Theorem~5.1(ii)]{FHSCyc}.
Keep the orbits and their linearizations fixed in the next
variations by using test functions supported off their graphs.
Small inputs are handled by Lemma~\ref{lem:all-orders} at
\(m=0\) and Lemma~\ref{lem:eq-arc}. The linearization at a
stationary cylinder is invertible by nondegeneracy. For a
nonstationary cylinder with exterior input a whole positive
tail lies in one open target slab. Let \(w\) annihilate the
universal image. It solves the adjoint equation and
\[
              \int d f_t(v)w\,ds\,dt=0
\]
for the allowed Hamiltonian variations \(f_t\). Regular injective
points of \((s,t)\mapsto(t,v(s,t))\) avoiding the limiting
graphs are dense on the tail by the cited injective-point
theorem. One may also avoid the other orbit graphs, since
coincidence with any one on an open set forces a stationary
cylinder by unique continuation. At such a point, if \(w\)
were independent of \(v_s\), prescribe a normal derivative
in that direction along the embedded patch, with a nonnegative
bump there, and zero value along the patch. Its support can be
chosen to have no other preimage. This contradicts the integral.
Hence \(w\) and \(v_s\) are dependent everywhere on the tail.

If \(w\ne0\), its zeros and those of \(v_s\) are isolated by
the similarity principle for the adjoint and linearized
equations. Choose a whole circle in the tail missing both zero
sets. The proportionality factor there is continuous, nonzero
and of constant sign. But
\(\int_0^1\langle w,v_s\rangle\,dt\) is constant in \(s\),
by the adjoint equation and \(D_v v_s=0\), and zero by
integrability on the tail. This contradiction proves
surjectivity using only the allowed tests. One can work
locally around each nondegenerate choice and then use
Sard--Smale, as in the cited proof. The injective-point
and adjoint arguments take place on compact images, by
Lemma~\ref{lem:all-orders} at a larger cut.

\emph{Stationary decorated families.}
Use the actual end pullbacks of
\cite[(4.33)--(4.34), (4.42)--(4.43)]{Ganatra}. In particular
the chart with angular component \(t+\theta_1\) gives
\(F_{t-\theta_1}\) in the global variable on the negative
end. Put \(\theta_{p+1}=0\). A starting family for \(p\)
marks is
\begin{equation}\label{eq:decorated-seed}
 F_t+\sum_{i=1}^p \chi(s-h_i)
             \big(F_{t-\theta_i}-F_{t-\theta_{i+1}}\big)
\end{equation}
with \(\chi\) decreasing from one to zero in
\((-\rho_0,\rho_0)\). This is a convex combination since
the cutoffs are ordered. At equal heights the later angle
cancels. Across a large gap the formula is the two formulas
on the components, translated by the common frame angle.
These statements apply at simultaneous faces.

At order \(p>0\) allow corrections in the source windows
\[
        W_p=\bigcup_{i=1}^p\{|s-h_i|<\rho_p\}\times S^1
\]
and the open target slabs. They are invariant under simultaneous
translation of the source and heights, equivalently defined
in a slice for that translation. Outside these windows the
data are exactly the translated ordinary data on the appropriate
end or neck. At a coincidence prescribe the lower family after
forgetting the later angle and at a breaking concatenate the
lower families in their translated frames. This is consistent
at intersections by deletion of equal heights and composition
of the angle changes. Use these rules also for the corrections
to \eqref{eq:decorated-seed}, which vanish outside the windows.
Here is a relative extension with room for regularization.
On each slab use successively increasing fractions
\(1-2^{-p-1}\) of its strict bound from
\eqref{eq:small-cut}, starting at \(p=0\). In a corner chart
use the small gaps and the exponentials of the negative large
gaps as boundary coordinates. To extend a face value set
the corresponding coordinates to zero. At a large gap place
the two corrections in their disjoint translated windows.
At small gaps the total displacement of heights can be
taken less than \(\rho_p-\rho_{p-1}\). Extend from the union
of faces by the alternating sum of these pullbacks over
nonempty subsets of the incident faces. Restriction cancels
all terms except the prescribed value. In these formulas use
one fixed height per cluster as origin; changing the origin
translates both source and heights. The face projections then
commute in gap coordinates, with the common angle subtracted
on a lower cluster. Smoothness at infinite gaps is measured
in the separate translated cores, with the intervening neck
ordinary. Near a corner the extension satisfies the new bound
by continuity and the strict margin on the lower data.
Use a convex partition in the configuration variables to
combine these extensions with the starting family in the
interior. This construction may be made separately on each
closed target slab, with perturbations flat at its frozen
edges. Only finitely many slabs occur on each compact target.
Further variations may be flat on all parameter faces and
arbitrarily small in the bounds, with arbitrary compactly
supported tests at each interior configuration. In exponential
gap coordinates flat errors and their derivatives decay faster
than any fixed exponential in the gap.

\emph{A free patch or an ordinary operator.}
Fix an interior configuration. If some point in \(W_p\) maps
to an open target slab, one can vary the Hamiltonian freely
on a patch in \((s,t)\) and in that slab, using a bump in the
parameter slice. This kills a Floer cokernel by the adjoint
equation and unique continuation, since the variation of the
Hamiltonian field along the patch is arbitrary. The parameter
component is the free tangent space of the configuration.
If there is no such point, each connected component of \(W_p\)
maps to one frozen region. Each contains a strip of width
\(2\rho_0\), so the collar calculation puts all of \(W_p\)
in the core through \(d_0\).

Choose one slice in each component whose image lies strictly below
\(d_0\). Such a slice exists since a point at \(d_0\) would
give an interior maximum on that component for the linear radial
equation. In fact there \(\partial_s^2 r+\partial_t^2 r
=|v_s|_{g_J}^2\) in the linear band, by differentiating
\(r_s=\lambda(v_t)-r\eta,\ r_t=-\lambda(v_s)\).
The strong maximum principle and the excluded period \(\eta\)
rule out this maximum. Choose a regular level \(b_*\) between
the maximum on these slices and \(d_0\), in the linear band.

On the intervening cylinders and on the negative half-cylinder
ending at the leftmost chosen slice, apply Stokes above \(b_*\).
The explicit \(s\)-derivative of the Hamiltonian vanishes
along the solution there: outside \(W_p\) it is a fixed translate
on each interval, and inside \(W_p\) the image is in the core.
The contact boundary contribution is nonpositive apart from
\(-c\,dt\). Hence an excursion with both ends inside has zero
energy. An exterior negative orbit \(x_-\), written back in
its ordinary time frame, would give
\[
                0\le E_{\rm ext}\le\mathcal A_Q(x_-)-c<0 .
\]
To check strictness, an exterior orbit lies above \(d_0\) and
has \(A_{b_0}<-a_0\) by the defect lemma and
\eqref{eq:small-cut}. Write \(\beta=r-\bar b\) there for this
cut. Since \(R^b=R-c-\eta\bar b\) there,
\[
 \mathcal A_Q(x_-)-c=A_{b_0}(x_-)
  +\int_0^1\big(F_t-\bar b(R'-\eta+\partial_rF_t)\big)(x_-)\,dt .
\]
Now use \eqref{eq:ordinary-smallness} and \(R'\ge\eta\)
to obtain the strict inequality.
Zero exterior energy precludes regular crossing. It follows
that all visits beyond \(d_0\) take place to the right of
the last window, where the data are the original input data.
Everywhere else the map sees the autonomous core, including
its full linearization. Hence \(v\) solves the ordinary
cylinder equation for \(Q_t\), and the linearization in the
map direction is the surjective ordinary operator. This proves surjectivity also in the alternative
without a free patch.

\emph{Relative choices and seams.}
For clarity, take the generic choices just described on the
countable compact exhaustions in target, parameters and
trajectory norms, for all orders, asymptotic pairs and indices.
One may use a separable space of smooth tests by taking a
countable collection dense on each compact patch in every
finite differentiability norm and summing with rapidly decreasing
positive weights controlling all derivatives and the displayed
bounds. On a sufficiently small open ball the allowed tests
still span each finite cokernel by approximation. Apply
Sard--Smale on each interior stratum, order by order relative
to the lower choices. The ordinary choices can equally be
made first in the open nondegenerate sets for each compact
problem using local continuation of its orbits. Tests off the
graphs fix those orbits. The Baire argument uses the countable
compact problems, with the bounds imposed by the weights in the
test space. At coincident heights the reduced problem is the
regular lower-order problem and the forgotten angles are free.
At breakings the equations are products with matching isolated
orbits. For fixed input choose a cut beyond it. Confinement
leaves finitely many slabs and orbits. On this compact set at
fixed order the data on the translated cores have bounded
derivatives and the complementary long cylinders carry the
ordinary data. The energy identity gives a uniform energy
bound there: the explicit derivative is supported in the
windows of total length at most \(2p\rho\), with bounded
supremum on the compact target. Exactness excludes sphere
bubbles. Ordinary compactness and gluing on the long cylinders
therefore apply, with exponential errors in the end frames.
This verifies the required compactifications for each order.

For input at \(L_m\), Lemma~\ref{lem:all-orders} confines all
stationary, direct and separated problems to the common region
where both the equations and their linearizations agree with
the stationary ones. Thus the truncations inherit regularity.
For continuation one restores the simultaneous translation
when the marked or nonstationary cylinder is unquotiented.
The ordinary constant cylinder has invertible operator.
The separation parameter in a homotopy is free. The affine
formula \eqref{eq:ordered-seams} commutes with deletion of a
coincident angle and with translation to broken components:
a cutoff escaping to an end becomes constant on the other
cores. These facts give regularity and the prescribed boundary
families also for the seams, with no extra variations on their
common inside region.
\end{proof}

\subsection{Continuation, the telescope and the Morse vertex}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:quadratic-bridge}]
Put \(C_m=C(L_m)\) for the decorated complex and
\(C_Q=SC^*_{\rm quad}\). The stationary equations on the
generators of \(C_m\) give their actual differential in \(C_Q\):
the two moduli problems agree by Lemma~\ref{lem:all-orders},
including determinants and asymptotic markers. This holds for
every \(p\) at the same \(m\). Thus each \(C_m\) is a circle
subcomplex of \(C_Q\).

The continuation \(c_m:C_m\to C_{m+1}\) and the direct
continuation \(f_m:C_m\to C_Q\) are the inclusions. Indeed on
these confined solutions the seam is invisible. A configuration
with a mark or a nonconstant cylinder has a free translation
before quotienting, hence cannot be rigid for continuation.
The stationary unmarked cylinders give the oriented identity.
The separated pair in \eqref{eq:ordered-seams} has one further
free length, so the homotopy between \(f_m\) and \(f_{m+1}c_m\)
is zero. This agrees with the strict equality of the maps.
In particular no choice of higher homotopies between unrelated
finite truncations is needed.

At \(m=0\) the same argument confines the stationary and
continuation problems on small inputs to the fixed autonomous
region. Lemma~\ref{lem:eq-arc} identifies the ordinary complex
there with the Morse complex. At positive order the equation is
independent of the marks and the space of marks modulo translation
has dimension \(2p-1>0\). Hence the higher operations vanish.
The map \(C_0\to C_Q\) is the literal inclusion of the trivial
circle subcomplex of \cite[(4.61)--(4.62), Lemma~7]{Ganatra}.
It is also the direct continuation and the composite along
every finite sequence of these cutoffs.

Finally use the cone of continuation minus the identity on
\(\bigoplus_m C_m\), with initial vertex \(C_0\). The \(f_m\)
on its unshifted part and zero on its shifted part give a
circle morphism to \(C_Q\). Its ordinary term is a
quasi-isomorphism: continuation minus the identity is injective
on the direct sum and its cokernel is the union of the
ordinary complexes, exactly the direct-sum orbit generators
of \(Q\) with their differential. Equivalently on orbit columns
we have
\[
                \operatorname{colim}_{m}O_m(C_m)
                        \simeq C_Q^+ ,
\]
since each element has finitely many columns and finite orbit
support in each. The slopes are cofinal. The finite-slope
comparison of parameters and its edge homotopies, together
with the interleaving of Section~\ref{sec:eq-bounds}, identify
the projective telescope with this decorated telescope under
the small vertex. Composing gives the required equivalence.
Applying Theorem~\ref{thm:equivariant-comparison} now gives
the cyclic comparisons. In particular completion is taken on
the full circle object before periodic localization.
\end{proof}

In particular, fix the resulting equivalence \(F\). For every
circle complex \(E\), composition with \(F\) induces a bijection
\[
 \operatorname{Hom}_{D(S^1)}(E,SC^*_{\rm lin})
       \ \xrightarrow{\sim}\
 \operatorname{Hom}_{D(S^1)}(E,SC^*_{\rm quad}),
\]
where \(D(S^1)\) denotes the homotopy category of circle complexes
with quasi-isomorphisms inverted. Thus one can use the target
of \cite[Theorem~1]{Ganatra} with the linear telescope by composing
with \(F^{-1}\). This statement concerns transport of a given
morphism. Comparison with any independent count defining a morphism
into the linear model would require a further geometric argument.

\begin{proof}[\hypertarget{proof-floer-localization}{Proof} of Corollary~\ref{intro:floer-localization}]
Write \(\operatorname{div}_M\Omega=-\sum_i a_iD_i\).
Since \(a_i\le1\) for every \(i\), all contact shifts
\(2\sum_i(1-a_i)v_i\) are nonnegative. Thus
Theorem~\ref{thm:contactfixed} and
Corollary~\ref{cor:boundedlocalization} give a quasi-isomorphism
induced by the arc map
\[
              C^*(X;\mathbb Q)(\!(u)\!)
                    \longrightarrow B_\Omega^\infty .
\]
This is the periodic complex formed after allowing all poles.

By Lemma~\ref{lem:eq-arc} and Theorem~\ref{thm:eq-general},
the comparison of circle complexes identifies the arc map
with continuation from the small-Hamiltonian complex into
the full linear telescope. The source has trivial circle
action. The equivalence of Theorem~\ref{thm:quadratic-bridge}
preserves the map from this same source into the quadratic
complex. Applying Theorem~\ref{thm:equivariant-comparison}
therefore identifies the displayed map with the periodic
continuation map in either model. In particular we complete
each full complex in \(u\) before inverting \(u\).
Taking cohomology gives the asserted isomorphism.
\end{proof}

\begin{corollary}\label{cor:both-models}
The forms models of Corollary~\ref{cor:circle-deRham} and
Theorem~\ref{thm:cyclic-surface} compute both unfiltered Floer
circle complexes under their respective hypotheses.
In the maximal-boundary setting the ternary bracket on negative
equivariant symplectic cohomology with the unit and volume class
marked recovers the loop mirror and its first Nash ideal in either
model, as in Theorem~\ref{thm:reconstruct} and
Corollary~\ref{cor:gravity-nash}.
\end{corollary}
\begin{proof}
Compose the two circle equivalences and apply the Gysin maps.
Use the product on symplectic cohomology, identified on
the quadratic model by ordinary continuation. The small-Hamiltonian
map supplies both marked classes \(1,\omega\). The formula of
Theorem~\ref{thm:eqgravity} therefore identifies the ternary
brackets. Inserting the marked unit recovers the binary bracket
at each step of the Nash ideal calculation.
\end{proof}

\begin{corollary}[Higher Floer differentials and smoothness of the mirror]
\label{cor:rotation-floer}
Use the volume grading and rational coefficients, with either
Floer circle complex \(C\) of Theorem~\ref{thm:quadratic-bridge}
for the affine varieties below. Write \(\Delta_{\rm F}\) for
the BV operator on \(SH^*_\Omega(X)\).
\begin{enumerate}[(i)]
\item For \(X=\mathbb P^2\setminus E\), with \(E\) a smooth
cubic and \(\operatorname{div}\Omega=-E\), the first
differential vanishes on the degree-three row. In the periodic
\(u\)-spectral sequence the differential \(d_2\) from that
row to the degree-zero row is injective with one-dimensional
cokernel, after suppressing powers of \(u\). The negative
theory has the full graded module decomposition of
Corollary~\ref{cor:plane-negative}. In particular it has
infinitely many independent length-two summands, each
generated by a class \(\xi\) with \(u^2\xi=0\) and \(u\xi\ne0\).
\item Under the hypotheses of Theorem~\ref{thm:cyclic-purity},
after forgetting contact there is a circle equivalence
\[
             C\simeq (SH^*_\Omega(X),0,\Delta_{\rm F})
\]
inducing the identity on symplectic cohomology.
Every \(u\)-torsion class of \(H^*(C^-)\) is killed by \(u\).
\item For a connected positive log Calabi--Yau pair with
maximal boundary and \(\operatorname{div}_M\Omega=-D\), the
existence of a class as in \textup{(i)}
in the negative Floer theory implies that the affine loop
mirror is singular.
\end{enumerate}
\end{corollary}
\begin{proof}
Theorems~\ref{thm:eq-general} and~\ref{thm:quadratic-bridge}
give circle equivalences from \(B_\Omega\) to the two models.
Modulo \(u^s\) the comparison preserves the filtration and
induces the Loop--Floer comparison on every coefficient, hence
identifies the spectral sequences from the first page.
The same holds on a Laurent window by shifting the lowest
power of \(u\). For the cubic the four ordinary degrees
\(0,\ldots,3\) suffice, so the periodic differential in question
is computed in such windows. Proposition~\ref{prop:plane-secondary}
therefore gives the assertion about \(d_2\).
The comparison between negative cyclic loop cohomology and negative
equivariant symplectic cohomology is a graded \(\mathbb Q[[u]]\)-module
isomorphism, so it transports the entire decomposition of
Corollary~\ref{cor:plane-negative}. Since \(D\) is injective on
\(\mathbb Q[z]\), the classes \(D(z^m)\otimes 1\) for \(m\ge0\)
generate independent summands \(\mathbb Q[[u]]/(u^2)\).

For \textup{(ii)}, compose the inverse comparison with the
equivalence in Theorem~\ref{thm:cyclic-purity} and then with
the induced BV isomorphism. The resulting map on
symplectic cohomology is the identity. In this model the negative
differential is \(u\Delta_{\rm F}\). If a cycle
\(x=\sum_{r\ge0}u^r x_r\) satisfies
\(u^s x=u\Delta_{\rm F} y\) for \(s\ge1\), comparison of
coefficients gives \(x_r=\Delta_{\rm F} y_{r+s-1}\).
Thus \(ux\) is the differential of
\(\sum_{r\ge0}u^r y_{r+s-1}\). This proves the torsion assertion.
Finally a smooth mirror in \textup{(iii)} implies the purity
of \textup{(ii)} by the proof of Corollary~\ref{cor:circle-deRham}, excluding
such a class.
\end{proof}

\subsection{The image of the marking map}

Can higher circle operations produce an invertible class which
is missed by the BV operator?  Here the relevant theory is
the orbit theory. For either Floer model \(C\) in
Theorem~\ref{thm:quadratic-bridge} write
\[
 \mathbf B:H^1(C^+)\longrightarrow SH^0_\Omega(X)
\]
for the marking map \(M\) of Proposition~\ref{prop:cyclic-sequences}.
On an orbit cocycle \(\sum_{r\ge0}u^{-r}x_r\) it is represented
by \(\sum_{r\ge0}\delta_{r+1}x_r\), as one sees by lifting
through multiplication by \(u\). Both sums are finite.

In the terminology of \cite[Remark~3 and Definition~61]{LiCyclic}, an
invertible value \(h\) of \(\mathbf B\) gives a \emph{cyclic
quasi-dilation}, with \emph{cyclic dilation} reserved for
\(h=1\). The earlier term in \cite[Definition~28]{Li} for
the general case was cyclic dilation. An ordinary
\emph{quasi-dilation} satisfies
\(\Delta_{\rm F}b=h\) for some \(b\in SH^1_\Omega(X)\)
and invertible \(h\) \cite[(1.1)]{Li}. This is
\cite[Lecture~19, (19.5)]{SeidelLectures} with \(b=hB\).
Li proved the equivalence of the two existence conditions
for log Calabi--Yau surfaces with maximal boundary by a
degree bound \cite[Proposition~11]{Li}. Purity allows us
to compare the entire images in higher dimensions.

\begin{corollary}[Two cases of Li's Conjecture~73]
\label{cor:li-marking}
Let \(X=M\setminus D\) be connected, with the compactification
and volume grading of Section~\ref{sec:circleobject} and
\(\operatorname{div}_M\Omega=-\sum_i a_iD_i\).
Use rational coefficients. If every \(a_i\le1\), then
\(1\notin\operatorname{im}\mathbf B\).
\begin{enumerate}[(i)]
\item Suppose \(\operatorname{div}_M\Omega=-D\) and
\(LH^q_\Omega(X)\) is ind-pure of type \((q,q)\) for all \(q\).
Then
\[
             \operatorname{im}\mathbf B
                  =\Delta_{\rm F} SH^1_\Omega(X).
\]
Thus a cyclic quasi-dilation exists precisely when an ordinary
quasi-dilation exists, with the same possible values \(h\),
all different from \(1\).
Under the smooth mirror hypotheses of
Corollary~\ref{cor:circle-deRham}, this applies in every
dimension. Over \(\mathbb C\) the possible values are exactly
the units \(f\in\mathcal O(Y)^\times\) for which
\(f\eta=d_{\rm dR}\alpha\) with
\(\alpha\in\Gamma(Y,\Omega_Y^{n-1})\).
\item If every \(a_i<1\), then \(X\) has log general type,
\(SH^0_\Omega(X)=\mathbb Q\cdot1\) and \(\mathbf B=0\).
In particular there is no cyclic quasi-dilation.
\end{enumerate}
\end{corollary}
\begin{proof}
Suppose first \(a_i\le1\) for all \(i\). Every contact shift
\(2\sum_i(1-a_i)v_i\) is nonnegative, so the arc complex and
all positive layers in Theorem~\ref{thm:contactfixed} have no
negative cohomology. The same holds for \(B_\Omega\) by the
finite stage exact sequences and passage to the colimit.
Theorems~\ref{thm:eq-general} and~\ref{thm:quadratic-bridge}
give the same bound for \(C\), hence also for \(C^-\) by
Proposition~\ref{prop:u-adic-sequence}. The periodicity
sequence therefore gives an injection
\[
 H^0(C^\infty)\lhook\joinrel\longrightarrow H^0(C^+),
 \qquad H^0(uC^-)=H^{-2}(C^-)=0 .
\]
By Corollary~\ref{intro:floer-localization}, the constant
\(1\in H^0(X)\) has nonzero periodic image. Its image in
orbit theory is
\(i(1)\), since reduction modulo \(uC^-\) keeps just the
ordinary continuation of this constant input. Thus \(i(1)\ne0\).
The orbit Gysin sequence gives
\(\operatorname{im}\mathbf B=\ker(i:SH^0_\Omega(X)\to H^0(C^+))\),
proving the exclusion.

In \textup{(i)}, Corollary~\ref{cor:rotation-floer}\textup{(ii)}
lets us compute the marking in the model with differential
\(u\Delta_{\rm F}\). The orbit cocycle above now marks
\(\Delta_{\rm F}x_0\), and every \(x_0\in SH^1_\Omega(X)\)
is a constant orbit cocycle. Naturality of the Gysin sequence
and the identity on symplectic cohomology give the equality.
For a smooth mirror, purity follows as in
Corollary~\ref{cor:circle-deRham}. The image equality persists
over \(\mathbb C\) since orbit cochains use only finite sums
and extension of scalars is exact. The Loop--Floer ring comparison identifies
\(SH^0_\Omega\) with \(\mathcal O(Y)\), and signed contraction
takes \(f\) to \(f\eta\) and \(SH^1_\Omega\) onto all global
\((n-1)\)-forms. In these coordinates \(\Delta_{\rm F}\)
is exterior differentiation. Thus Seidel's criterion
\cite[Lecture~19, (19.2)]{SeidelLectures} for each unit applies
also to the image of cyclic marking.

In \textup{(ii)} every positive contact shift is at least two,
as in the grading of \cite[Theorem~1.1 and (3.15)]{GP}.
The inclusion of arcs is therefore an isomorphism in degree
zero at each finite stage and in the colimit. Ordinary
continuation identifies its generator with the Floer unit.
The exclusion already proved forces the marking map to vanish.
Finally,
\[
              K_M+D\ \sim\ \sum_i(1-a_i)D_i .
\]
For the ample divisor \(A=\sum_i k_iD_i\) supported on \(D\),
subtracting \(\varepsilon A\) on the right leaves an effective
divisor for sufficiently small positive rational
\(\varepsilon\). Hence \(K_M+D\) is big.
\end{proof}

In \textup{(i)} the log canonical divisor is trivial.
Part~\textup{(i)} gives new cases of the second clause of
\cite[Conjecture~73]{Li}. Zhou's obstruction in nonnegative
log Kodaira dimension already excludes the unit under
\(a_i\le1\), since \(K_M+D\sim\sum_i(1-a_i)D_i\) is then
effective up to linear equivalence. Together with Li's
argument it gives the third clause
\cite[Corollary~3.29 and the discussion thereafter]{Zhou}.
For \textup{(ii)} the exclusion of \(1\) suffices because
the grading forces the entire target to be one-dimensional.

\subsection{The cyclic open--closed map}

\begin{corollary}[Cyclic homology of the full wrapped category]
\label{cor:wrapped-cyclic}
Let \(X=M\setminus D\) be as in Theorem~\ref{thm:eq-general},
of dimension \(n\), with a nowhere vanishing algebraic volume
form \(\Omega\). Use the full exact wrapped Fukaya category
\(\mathcal W(X)\) over \(\mathbb Q\) in the Liouville setting
of \cite[Sections~3.3 and~4.1]{Ganatra}. Take oriented Spin
branes cylindrical at infinity, with zero background class
and the grading defined by \(\Omega^{\otimes 2}\).
In the cohomological grading of that reference there are
isomorphisms
\[
 HC^\diamond_{j-n}(\mathcal W(X))
       \ \simeq\ LH^{j,\diamond}_{S^1,\Omega}(X;\mathbb Q),
       \qquad \diamond\in\{+,-,\infty\},
\]
compatible with \(u\), the Gysin sequences and periodicity
with the indicated shift. The same conclusion holds for any
other collection of branes in Ganatra's wrapped setting with
compatible coefficients and grading for which the open--closed
map to \(SH^*_\Omega(X)\) is an isomorphism in every degree.
\end{corollary}
\begin{proof}
First we check why the open--closed isomorphism applies here.
For the ample divisor \(A=\sum_i k_iD_i\) used in the contact
filtration, give \(\mathcal O_M(A)\) a positive metric and let
\(s_A\) be its defining section. On \(X\) the function
\[
                  \phi=-\frac{1}{2\pi}\log\|s_A\|
\]
is a strictly plurisubharmonic exhaustion. Near a boundary
point it is a smooth function plus
\(-\sum_i k_i\log|z_i|/(2\pi)\) in local boundary coordinates.
The unbounded normal derivatives exclude critical points in
a neighbourhood of \(D\). A compactly supported, sufficiently
small \(C^2\) perturbation makes \(\phi\) Morse while preserving
strict plurisubharmonicity. Its critical set is compact and
discrete, hence finite. A regular sublevel above all critical
values therefore gives a finite-type Weinstein presentation.
The compact perturbation leaves the end fixed. The convex
deformation of \cite[Lemma~4.1 and its proof]{LF} identifies
this completion with the one used for the contact comparison
by \cite[Lemma~2.2 and Example~2.3]{SeidelBiased}. We transport
the grading along this deformation.

The cocores are contractible, so they admit the indicated
gradings and Spin structures. Chantraine, Dimitroglou Rizell,
Ghiggini and Golovko \cite[Remark~1.3, Corollary~1.4 and (2)]{CDGG}
give the isomorphism for the full category
\[
 OC:HH_{j-n}(\mathcal W(X))\xrightarrow{\ \sim\ } SH^j_\Omega(X).
\]
Their proof uses the quadratic wrapped model
\cite[Section~11]{CDGG}. The map is Abouzaid's open--closed
map \cite{AbouzaidOrient}. In Ganatra's construction the
inclusion of the usual Hochschild chains into the nonunital
model is a quasi-isomorphism. On these chains the term of
order zero of the equivariant map induces precisely \(OC\)
\cite[Lemma~2, Corollary~7 and the proof of Theorem~1]{Ganatra}.
The shift by \(n\) accounts for the degree of this map.
Thus after shifting, the equivariant map is an equivalence
of circle complexes. For a different collection of branes the
assumed isomorphism gives the same conclusion.

By \cite[Theorem~1 and Corollary~1]{Ganatra} we obtain all
three cyclic comparisons with the quadratic Floer complex,
including their natural maps. Use the differential conventions
above and compose with the inverses of the circle equivalences
of Theorems~\ref{thm:quadratic-bridge} and~\ref{thm:eq-general},
forgetting contact. The compatibilities follow from
Theorem~\ref{thm:equivariant-comparison}.
\end{proof}

\begin{corollary}[Mirror symmetry for cyclic homology]\label{cor:cyclic-mirror}
Let \(X=M\setminus D\), \(\Omega\) and the full wrapped Fukaya
category \(\mathcal W(X)\) be as in
Corollary~\ref{cor:wrapped-cyclic}. Suppose that \(M\) is
connected of dimension \(n>0\), that
\(\operatorname{div}_M\Omega=-D\) and that \(D\) supports
an ample divisor and has a zero-dimensional stratum. The
affine loop mirror of \(X\) is
\[
                  Y=\operatorname{Spec}LH^0_\Omega(X;\mathbb C).
\]
Take \(Z=Y\) if \(Y\) is smooth. In dimension two we also
allow \(Y\) to be singular and take \(Z\to Y\) to be its
minimal resolution.

Extend the morphism spaces of \(\mathcal W(X)\) to
\(\mathbb C\), keeping the same objects, and denote the
result by \(\mathcal W(X)_{\mathbb C}\). Let
\(\operatorname{Perf}(Z)\) be the dg category of perfect
complexes on \(Z\). After forgetting contact, the Hochschild
chains of these two categories are equivalent as circle
complexes over \(\mathbb C\). In particular, for every
\(k\in\mathbb Z\),
\[
 HC^\diamond_k(\mathcal W(X)_{\mathbb C})
     \simeq HC^\diamond_k(\operatorname{Perf}(Z)),
        \qquad \diamond\in\{-,\infty,+\},
\]
compatibly with \(u\), the Gysin sequences and periodicity.
\end{corollary}
\begin{proof}
Write \(CH_*\) for Hochschild chains in cohomological degrees,
with \(K[n]^k=K^{k+n}\). We compare both circle complexes
with \((B_\Omega\otimes_{\mathbb Q}\mathbb C)[n]\).

On the wrapped side, the proof of
Corollary~\ref{cor:wrapped-cyclic} gives the comparison
already over \(\mathbb Q\). Indeed, the term of order zero
of Ganatra's equivariant open--closed map is a quasi-isomorphism
after the shift by \(n\). Composing with the inverses of the
circle equivalences of Theorems~\ref{thm:quadratic-bridge}
and~\ref{thm:eq-general} gives the loop complex with this shift.
Extension of scalars commutes with the direct sums over
words of objects and the tensor products of morphism spaces
in the Hochschild complex. The structure maps and cyclic
permutations extend by linearity. Flatness therefore gives
an equivalence of circle complexes
\[
 CH_*(\mathcal W(X)_{\mathbb C})
       \simeq (B_\Omega\otimes_{\mathbb Q}\mathbb C)[n].
\]
We extend scalars here before forming any power series in \(u\).

On the mirror side \(Z\) is smooth, separated and of finite
type over \(\mathbb C\). Keller's comparison
\cite[\S5.2]{Keller} computes the mixed complex of
\(\operatorname{Perf}(Z)\) by derived global sections of the
sheaf of mixed complexes of functions. On each smooth affine
open the normalized Hochschild--Kostant--Rosenberg map is
\[
 a_0\otimes\cdots\otimes a_p\longmapsto
       \frac{1}{p!}\,a_0\,da_1\wedge\cdots\wedge da_p .
\]
It kills the Hochschild differential by the Leibniz rule and
is a quasi-isomorphism for that differential
\cite[Theorem~5.2]{HKR}. It intertwines Connes' operator
with exterior differentiation. Indeed, the \(p+1\) signed
cyclic terms have the same image after wedging, changing
\(1/(p+1)!\) to \(1/p!\)
\cite[(2.7) and proof of Theorem~2.9]{LodayQuillen}.
These maps commute with restriction, so they give a
quasi-isomorphism of sheaves of mixed complexes. See also
\cite[Theorem~4.1 and Corollary~4.2(i),(iii)]{TV}.

Choose a finite affine open cover \(\mathcal U\) of \(Z\).
All finite intersections are affine by separatedness and
hence acyclic for the quasi-coherent sheaves of forms.
The resulting mixed model for
\(CH_*(\operatorname{Perf}(Z))\) has terms and operators
\[
 \check C^r(\mathcal U,\Omega_Z^p)
 \quad\text{in degree }r-p,\qquad
 d_0=\check\delta,\qquad d_1=(-1)^r d_{\rm dR}.
\]
For smooth \(Y\) use the single open \(Y\). By
Corollary~\ref{cor:circle-deRham} the same forms then model
\(B_\Omega\otimes_{\mathbb Q}\mathbb C\) in degree \(n-p\).
For the resolved surface, Theorem~\ref{thm:cyclic-surface}
gives exactly the displayed \v Cech model in degree \(2+r-p\),
including the classes in \(H^1(Z,\Omega_Z^1)\) of the
exceptional curves. We make the choice of bases on this
summand allowed by that theorem.

In both cases the shift by \(n\) takes \(n+r-p\) to \(r-p\).
It multiplies both odd operators by \((-1)^n\), which is
removed by multiplication by \((-1)^{n(r-p)}\) in degree
\(r-p\). This proves the circle equivalence without any
remaining shift.

Finally, each circle equivalence induces a quasi-isomorphism
modulo \(u^m\) for every \(m\ge1\), by the finite filtration
whose graded maps are shifts of the term of order zero.
The transition maps are surjective in every degree, so the
inverse limits compute the derived inverse limits. This gives
the negative cyclic comparison. Inverting \(u\) gives the
periodic comparison, and passing to the quotient by \(uK^-\)
gives the cyclic one, with the conventions of
Definition~\ref{def:three-flavors}. The maps commute with
\(u\), so naturality of the sequences in
Proposition~\ref{prop:cyclic-sequences} gives the stated
compatibilities.
\end{proof}

By \cite[Theorem~E(ii)--(iii)]{ILMCyc} the same conclusion
holds for the enumerative mirror of Gross and Siebert at
\(Q^\beta=1\), with the indicated minimal resolution in the
singular surface case.

\begin{corollary}[Periodic cyclic homology for log nef pairs]
\label{cor:wrapped-log-nef}
Let \(X=M\setminus D\), \(\Omega\) and the full wrapped Fukaya
category \(\mathcal W(X)\) be as in
Corollary~\ref{cor:wrapped-cyclic}, with \(n=\dim X\).
Suppose that \(\operatorname{div}_M\Omega=-\sum_i a_iD_i\)
with \(a_i\leq1\) for all \(i\). Then for every \(j\in\mathbb Z\)
there is an isomorphism
\[
 HC^\infty_{j-n}(\mathcal W(X))
       \simeq \bigl(H^*(X;\mathbb Q)(\!(u)\!)\bigr)^j .
\]
The superscript \(j\) denotes total degree, so the coefficient
of \(u^p\) lies in \(H^{j-2p}(X;\mathbb Q)\).
\end{corollary}
\begin{proof}
Taking \(\diamond=\infty\) in
Corollary~\ref{cor:wrapped-cyclic} identifies the left-hand
side with \(LH^{j,\infty}_{S^1,\Omega}(X;\mathbb Q)\).
Since every contact shift \(2\sum_i(1-a_i)v_i\) is nonnegative,
Theorem~\ref{thm:contactfixed} and
Corollary~\ref{cor:boundedlocalization} show that the arc map
identifies the right-hand side with the same group.
Under the equivariant Loop--Floer comparison this arc map is
periodic continuation from small Hamiltonians in either model,
as in the proof of Corollary~\ref{intro:floer-localization}.
Composing the first isomorphism with the inverse of the arc
map gives the result.
\end{proof}

We use the comparison on complexes to answer Zhao's questions
\cite[slide~10, Questions~1--2]{ZhaoHodge} in the two cases
of Theorem~\ref{intro:floer-applications}\textup{(iii)}.

\begin{corollary}[Degeneration for the wrapped Fukaya category]
\label{cor:zhao-degeneration}
Let \(X=M\setminus D\) be as in Theorem~\ref{thm:eq-general},
with \(\dim X=n\) and \(\operatorname{div}_M\Omega=-D\).
Take the full wrapped category and brane data of
Corollary~\ref{cor:wrapped-cyclic} over \(\mathbb Q\) in
the integer grading of \(\Omega\). The statement also applies
to the other collections covered by that corollary.
Filter the negative cyclic, periodic and cyclic complexes of
\(\mathcal W(X)\) by retaining exponents of \(u\) at least \(p\).
With the shift of Corollary~\ref{cor:wrapped-cyclic}, their
Hochschild-to-cyclic spectral sequences have
\[
 E_1^{p,m-p}=u^p HH_{m-2p-n}(\mathcal W(X))
 \quad\Longrightarrow\quad HC^\diamond_{m-n}(\mathcal W(X)),
\]
where the columns are \(p\ge0\), \(p\in\mathbb Z\) and \(p\le0\)
for \(\diamond=-,\infty,+\), respectively. In total degree
\(m\) and column \(p\) the loop degree is \(q=m-2p\).
\begin{enumerate}[(i)]
\item If \(LH^q_\Omega(X;\mathbb Q)\) is ind-pure of type
\((q,q)\) for every \(q\), all three sequences degenerate by
\(E_2\). They degenerate at \(E_1\) precisely when the BV
operator on loop cohomology vanishes.
\item For \(X=\mathbb P^2\setminus E\) with \(E\) a smooth
cubic and \(\operatorname{div}_{\mathbb P^2}\Omega=-E\),
all three sequences degenerate precisely at \(E_3\).
In each, \(d_1\ne0\) and \(d_2\) has infinite rank.
More precisely, whenever columns \(p\) and \(p+2\) occur,
\(d_2\) from loop degree three in column \(p\) to loop
degree zero in column \(p+2\) is injective with
one-dimensional cokernel. The class in column zero
corresponding to the Floer unit survives.
\end{enumerate}
\end{corollary}

\begin{proof}
Shift the Hochschild complex so that \(HH_{q-n}\) has degree
\(q\). The equivariant open--closed map of \cite[Theorem~1
and the end of its proof]{Ganatra} is then represented by
a series \(\sum_{i\ge0}u^i f_i\) whose constant term induces
the isomorphism \(OC\) of Corollary~\ref{cor:wrapped-cyclic}.
It preserves the exponent
filtration and acts on the \(p\)-th graded piece by \(u^p x
\mapsto u^p f_0(x)\). The same argument applies to every
arrow of the circle equivalences in the proof of
Corollary~\ref{cor:wrapped-cyclic}. Hence the comparison identifies
each spectral sequence from \(E_1\) onwards with that of the
corresponding equivariant loop complex. We obtain
\[
 E_1^{p,m-p}\simeq u^p LH^q_\Omega(X;\mathbb Q),\qquad
 d_1=u\Delta,\qquad
 d_r\colon (p,q)\longmapsto(p+r,q+1-2r)
\]
in column and loop degree, with zero differential when
the target column is absent.

The spectral sequences converge strongly in each degree. All
contact shifts vanish, so loop cohomology is supported in
\([0,2n]\) as in the proof of Theorem~\ref{thm:cyclic-purity}.
The same bound holds for shifted Hochschild homology.
In total degree \(m\) one may truncate above exponent \(b\)
once \(2(b+1)>m+1\), since the omitted tail has cohomology
in degrees at least \(2(b+1)\) by
Proposition~\ref{prop:u-adic-sequence}. At the other end,
adding columns below \(a\) with \(2n+2(a-1)<m-1\) does
not affect degree \(m\), since each added quotient has zero
cohomology in degrees \(m-1,m\) and filtered colimits are
exact. The same bounds apply to each filtration step.
Thus a finite window computes the filtered abutment in
any fixed finite range of degrees.

Under \textup{(i)}, Theorem~\ref{thm:cyclic-purity} gives
a circle model with total differential \(u\Delta\).
Every \(E_2\) class has a representative \(u^p x\) killed
by this differential, including in the last column of the
cyclic quotient. Hence all \(d_r\) for \(r\ge2\) vanish.
Each sequence contains two consecutive columns, so \(d_1=0\)
if and only if \(\Delta=0\).

For \textup{(ii)} use the calculation in Section~\ref{sec:plane}.
With \(P=\mathbb Q[z]\) the only loop degrees are \(0,1,2,3\).
The only nonzero component of \(\Delta\) is from degree two
to degree one, where
\(\Delta(zb(\alpha))=a(\alpha)\ne0\) for
\(0\ne\alpha\in H^1(E;\mathbb Q)\). Thus \(d_1\ne0\) in
each theory, while the degree-three and degree-zero rows
remain \(Pc\) and \(P\) in every column on \(E_2\).
In the periodic sequence Proposition~\ref{prop:plane-secondary}
gives
\[
 d_2(u^p fc)=u^{p+2}D(f),\qquad
 D:P\longrightarrow P,\qquad
 \ker D=0,\quad \dim\operatorname{coker}D=1 .
\]
The inclusion \(B_\Omega^-\to B_\Omega^\infty\) and the
projection \(B_\Omega^\infty\to B_\Omega^+\) induce the
identity on these two rows in every common column.
Naturality therefore gives the same formula whenever
\(p,p+2\) occur. Take \(p=0\) in the negative cyclic
sequence and \(p=-2\) in the cyclic quotient. Since \(P\)
is infinite dimensional, \(d_2\) has infinite rank in each
theory. For \(r\ge3\) the change \(1-2r\) in loop degree
rules out every differential.

Finally the arc image of \(1\) is nonzero in periodic loop
cohomology by Corollary~\ref{cor:boundedlocalization}.
In degree zero the first positive filtration step vanishes,
since \(H^0(uB_\Omega^-)=H^{-2}(B_\Omega^-)=0\).
The arc lift starts with \(1\) in column zero, so this
term survives in the periodic sequence. In particular
\(1\notin\operatorname{im}D\). The same formula for \(d_2\) shows
that it survives in the cyclic quotient, and no differential
can enter column zero in the negative cyclic sequence. The
comparison identifies this class with the inverse image of
the Floer unit under the open--closed isomorphism.
\end{proof}

\section{Tori and the equivariant Loop--Floer comparison}
\label{sec:eq-tori}

We extend Example~\ref{intro:tori} to all algebraic tori.
Winding makes the source action on the leading coefficient
torus explicit. The two comparisons identify this calculation with
both Hamiltonian models of the cotangent torus.

Let $T=(\mathbb C^*)^n$ with the ordered logarithmic volume
$\bigwedge_i dx_i/x_i$. Write $N=\mathbb Z^n$ for its lattice of
windings, $V=\operatorname{Hom}(N,k)$, and $K=(S^1)^n$.
Put $R_-=k[[u]]$, $R_{\infty}=k(\!(u)\!)$ and
$R_+=R_{\infty}/uR_-$. A graded power series complex uses the
product totalization in the $u$-direction.

\begin{proposition}\label{prop:eq-tori}
The circle complex of $T$ has a mixed model
\[
 \bigoplus_{\vct\in N} e_{\vct}\bigwedge V,\qquad d=0,\qquad
 \Delta(e_{\vct}\alpha)=e_{\vct}\iota_{\vct}\alpha,
\]
where $e_{\vct}$ records the winding and each generator of $V$ has degree one.
For $\vct=0$ the three equivariant loop cohomology groups are
$\bigwedge V\otimes R_\diamond$ with $\diamond=-,\infty,+$.
For $\vct\ne0$ put $K_{\vct}=\ker(\vct:V\to k)$ and take $b_{\vct}\in V$
with $b_{\vct}(\vct)=1$. The winding-$\vct$ summands in negative cyclic,
periodic and cyclic loop cohomology are, respectively,
\[
 \bigwedge K_{\vct},\qquad 0,\qquad b_{\vct}\wedge\bigwedge K_{\vct}
\]
with the indicated exterior degrees and with $u$ acting by zero.
The last identification intrinsically uses
$\bigwedge V/\bigwedge K_{\vct}$. In the integer grading the total groups are the direct sums
of these winding contributions in each degree.
\end{proposition}

\begin{proof}
Use the rectangular pole filtration in the $n$ coordinates and their
inverses. It is cofinal among the product bounds.
On the reduction of each winding component the formal loop is uniquely
\[
 x_i(t)=a_i t^{v_i}\bigl(1+\textstyle\sum_{j>0}b_{ij}t^j\bigr),
 \qquad a_i\in\mathbb C^* .
\]
The normalized dualizing system computes ordinary cochains on the leading
coefficient torus: use the finite factors of \cite[Example~4.9]{LM}
in each coordinate. Their reductions are a torus times affine spaces,
the nilpotent factors have one analytic point, and all contact shifts
are zero. Increasing the pole bound is the identity on existing
reduced winding components under these identifications. Rotation acts
with weights $v_i$ on $a_i$ and $j$ on $b_{ij}$. Projection to the
leading coefficients and radial contraction of the remaining coordinates
are equivariant, as is retraction of the leading coefficient torus to $K$.
Thus we obtain cochains on $K$ with circle acting by translation by $\vct$.

Here is a rational mixed model for this last circle action. Cochains on a
compact torus may be modeled by the exterior algebra on its degree-one
primitive generators, with coproduct
$\alpha\mapsto\alpha\otimes1+1\otimes\alpha$.
Indeed its classifying space has polynomial model on generators of degree
two, and the standard Koszul model of its universal bundle transgresses
the degree-one generators to those generators. These models are functorial
for integral homomorphisms of tori (on generators they induce the lattice
maps). Pullback along the homomorphism $S^1\to K$ given by $\vct$ sends the
transgressions to $\alpha(\vct)u$. Equivalently the coaction for translation
takes $\alpha$ to $1\otimes\alpha+\alpha(\vct)\theta\otimes1$, with
$\theta$ the positive generator of $H^1(S^1;k)$. This gives the asserted
mixed model and agrees with \cite[Proposition~12.15]{LM} when $n=1$.
For $\vct\ne0$, write
$\bigwedge V=\bigwedge K_{\vct}\oplus b_{\vct}\wedge\bigwedge K_{\vct}$.
On the second summand $u\Delta$ maps to the first by multiplication by $u$.
On $R_-$ this has cokernel $k$, on $R_{\infty}$ it is invertible,
and on $R_+$ it is surjective with kernel $k\cdot1$.
The underlying exterior degrees lie uniformly in $[0,n]$. Consequently
in any fixed total degree only finitely many powers of $u$ occur, and
taking the winding direct sum commutes here with these totalizations.
\end{proof}

For $\mathbb C^*$ a nonzero winding $m$ gives the two-generator block
$D\eta_m=mu e_m$. Its negative cyclic loop cohomology is generated by $e_m$,
and its cyclic loop cohomology by $\eta_m$. The integral weight $m$ records
the multiplicity of the orbit before extension to $k$.
It is the same coefficient that occurs in Seidel's bracket
on $T^*S^1$ \cite[second erratum to \S8b]{SeidelBiased}.

\begin{theorem}[The common circle model for tori]\label{thm:eq-torus-floer}
Let \(T=(\mathbb C^*)^n\) with \(\Omega=\bigwedge_i dx_i/x_i\)
and the standard graded cotangent Liouville structure of
\(T^*K\). Use rational coefficients and forget the pole and
action filtrations. The loop complex and both the linear and
quadratic Floer complexes are equivalent as circle complexes.
In winding \(\vct\in\mathbb Z^n\) their common model is
\[
          (\bigwedge V,0,\iota_{\vct}),\qquad
          V=\operatorname{Hom}(\mathbb Z^n,\mathbb Q)
          \text{ in degree one}.
\]
For \(\vct\ne0\) put \(K_{\vct}=\ker(\vct:V\to\mathbb Q)\).
The winding-\(\vct\) summands in negative cyclic, periodic
and cyclic loop cohomology are respectively
\[
 \begin{aligned}
 LH^{*,-}_{S^1,\Omega}(T)_{\vct}&\simeq\bigwedge K_{\vct},&
 LH^{*,\infty}_{S^1,\Omega}(T)_{\vct}&=0,&
 LH^{*,+}_{S^1,\Omega}(T)_{\vct}&\simeq
      \bigwedge V\,/\,\bigwedge K_{\vct}.
 \end{aligned}
\]
Here \(u\) acts by zero and the quotient is taken in graded
vector spaces. Winding zero has trivial rotation and contributes
\(\bigwedge V\otimes R_\diamond\) in each theory.
The equivalences identify these groups and the maps between
them with their symplectic counterparts.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:eq-general} applies to the linear telescope.
For the coordinate boundary in
\((\mathbb P^1)^n\) take the product polarization with
equal weights and the product toric metric. In moment
coordinates centred at the middle of the moment box, the
primitive on the dense torus is \(\sum_i p_i\,dq_i\), with
\(q_i\) the angular coordinates in turns. The completion
of a star-shaped rounding of the box is \(T^*K\) by radial
extension, and \(d\log x_i\) give its standard grading.
Theorem~\ref{thm:quadratic-bridge} now gives the quadratic
comparison. Both arrows preserve free homotopy classes here:
on the cylinder the class is constant, and a marked cap in
the toric compactification has outgoing winding equal to its
signed contact orders by the argument principle in each
coordinate. Equivalently the additive contact labels of
\cite[Section~2]{LF} are the winding lattice in this example.
Apply Theorem~\ref{thm:equivariant-comparison}.
\end{proof}

\part{Hodge theory, mirror families and curve counting}

\section{Weights from the equivariant small-Hamiltonian map}
\label{sec:weight-test}

Theorem~\ref{thm:weight-test} and
Corollary~\ref{cor:finite-arrows} together prove
Theorem~\ref{intro:weight-test}. The map from constant
orbits remembers how far an ordinary class can be divided by \(u\)
after localization. We express that depth by one computation at
finite precision. This gives the individual weight spaces needed
for the mirror polynomial in the next section.

Let \(X=M\setminus D\) have a volume form with divisor \(-D\).
Use either of the two unfiltered Floer circle models of Part~II,
denoted by \(C\), with the small-Hamiltonian map defined by
continuation. Write
\[
 \rho_j:H^j(X;\mathbb Q)\longrightarrow H^j(C^-),\qquad
 \rho_j^\infty:H^j(X;\mathbb Q)\longrightarrow H^j(C^\infty)
\]
for the maps obtained on the constant power of \(u\) and then
by localization. For \(p\ge0\) define the subspace
\[
 \mathcal F^p_j=\ker\!\left(
 H^j(X;\mathbb Q)\xrightarrow{\,u\rho_j\,} H^{j+2}(C^-)
          \longrightarrow H^{j+2}(T_{p+1}(C))\right).
\]
The truncated complex \(T_{p+1}(C)\) uses powers \(1,u,\ldots,u^p\).
This definition makes sense before choosing any splitting on a mirror.

For \(p\ge1\), let \(\rho_j^{(p)}\) be the composite
\[
 H^j(X;\mathbb Q)\xrightarrow{\rho_j}H^j(C^-)
                 \longrightarrow H^j(T_p(C)),\qquad
                  T_p(C)=C^-/u^pC^- .
\]
Thus \(\rho_j^{(1)}\) is the ordinary small-Hamiltonian map.
The normalization at the small complex will allow us to omit
the factor \(u\) and use one fewer column.

\begin{theorem}[The weight filtration from successive truncations]
\label{thm:weight-test}
Suppose \(LH^q_\Omega(X)\) is ind-pure of type \((q,q)\) in
each degree. This holds in particular under the smooth mirror
hypotheses of Corollary~\ref{cor:circle-deRham}.
For \(j\ge0\), \(\mathcal F^0_j=H^j(X;\mathbb Q)\) and for
\(p\ge1\) one has
\[
\begin{aligned}
 W_{2j-2p}H^j(X;\mathbb Q)
   &=\ker\rho_j^{(p)}
    =\rho_j^{-1}\bigl(u^p H^{j-2p}(C^-)\bigr)
    =\mathcal F_j^p\\
   &=(\rho_j^\infty)^{-1}
         \operatorname{im}\!\left(
           H^j(u^p C^-)\longrightarrow H^j(C^\infty)\right).
\end{aligned}
\]
For \(j\ge2\) the truncation modulo \(u^{\lfloor j/2\rfloor}\)
with its quotient maps suffices to determine every weight
subspace of \(H^j(X;\mathbb Q)\). In degrees zero and one
the filtration is determined by the degree alone.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:eq-general} identifies the map from arcs with
the small-Hamiltonian map as a map of circle complexes, including
the normalization at the source in Lemma~\ref{lem:eq-arc}.
Theorem~\ref{thm:quadratic-bridge} preserves that map. We can
therefore use the arc map on the constant coefficient of
\(H^j(X;\mathbb Q)\) at every truncation, as well as after
localization.

With \(m=j\) the \(H^j(X)\) summand of
\eqref{eq:cyclic-arc} has twist zero. By
\eqref{eq:cyclic-weight} its inverse image of \(U^p\) is
\(W_{2j-2p}H^j(X)\). This proves the periodic description.
To compare it with \(\mathcal F_j^p\), write \(v=\rho_j(x)\).
The periodic condition says that \(v-u^p y\) is killed by
localization for some \(y\in H^{j-2p}(C^-)\). The kernel of
localization consists of \(u\)-torsion and is killed by \(u\)
by Corollary~\ref{cor:rotation-floer}\textup{(ii)}. Thus the
condition is equivalent to \(uv=u^{p+1}y\) for some \(y\).
The exact sequence for reduction modulo \(u^{p+1}\) identifies
this with \(x\in\mathcal F^p_j\), also for \(p=0\).

To test \(v\) itself, consider the finite complex \(T_p(B)\).
Proposition~\ref{prop:cyclic-Hodge} gives the filtration and
the arc map in mixed Hodge structures at each pole bound.
Taking the filtered colimit is exact in ind-mixed Hodge
structures and computes this finite truncation by
Section~\ref{sec:cyclic-theories}. On arcs the constant
coefficient is the pullback from \(X\) to
\(X\times\mathbb P^{p-1}\), hence a morphism of mixed Hodge
structures. In total degree \(j\) the first page on loops has
terms
\[
              u^r L^{j-2r}(-r),\qquad 0\le r<p .
\]
Their weights are \(2(j-2r)+2r=2j-2r\), all at least
\(2j-2p+2\). Each graded piece of \(H^j(T_p(B))\) is a
subquotient of the corresponding term. Exactness of the
weight filtration therefore gives
\(W_{2j-2p}H^j(T_p(B))=0\). Functoriality now shows that
\(W_{2j-2p}H^j(X)\subseteq\ker\rho_j^{(p)}\).

Conversely, by the exact sequence of
\(0\to C^-[-2p]\xrightarrow{u^p}C^-\to T_p(C)\to0\),
vanishing of \(\rho_j^{(p)}(x)\) is equivalent to
\(v\in u^pH^{j-2p}(C^-)\). Its localization then lies in
\(U^p\), giving the reverse inclusion. This argument uses
the weights on the finite arc map to handle the possible
torsion in \(v\).

Smoothness of \(X\) bounds the weights in degree \(j\)
between \(j\) and \(2j\), and they are even by
Theorem~\ref{thm:cyclic-purity}. The step \(p=0\) is the
whole space and all steps with \(p>\lfloor j/2\rfloor\)
vanish. The remaining tests are projections of the indicated
truncation. In degrees zero and one the only possible weights
are zero and two, respectively.
\end{proof}

In particular \(W_{2j-2}H^j(X)=\ker\rho_j^{(1)}\). Through
degree three this determines all proper weight steps.
In degree four one obtains the first possible refinement
\[
 W_4H^4(X)=\ker\rho_4^{(2)}
       \ \subseteq\ W_6H^4(X)=\ker\rho_4^{(1)} .
\]

\begin{corollary}[Mirror cohomology from finite Floer data]
\label{cor:floer-columns}
Under the smooth mirror hypotheses of Corollary~\ref{cor:circle-deRham},
for \(0\le q\le n\),
\[
 H^{n-q}_{\rm dR}(Y)\simeq
   \bigoplus_{0\le d\le (n-q)/2}
   \left(\mathcal F^{d}_{q+2d}/\mathcal F^{d+1}_{q+2d}\right)
                         \otimes_{\mathbb Q}\mathbb C .
\]
The term \(d=0\) is the top Hodge step. An equivalence of the
graded Floer circle complexes of two such complements under an
identification of their small-Hamiltonian complexes preserves
the weight filtrations on ordinary cohomology. In particular
it determines the same mirror Betti numbers in equal dimensions.
\end{corollary}
\begin{proof}
Put \(j=q+2d\) in \eqref{eq:cyclic-Y}. Weight \(j+q\) equals
\(2j-2d\), and the preceding odd weight has the same filtration
step as \(2j-2d-2\). Terms with \(j<q\) vanish by the upper
weight bound. The assertion for \(d=0\) follows from
Proposition~\ref{prop:cyclic-top}. For the last assertion pass to
the trivial models on ordinary cohomology at the two small
vertices. The identification there may be a series
\(A(u)=\sum_{i\ge0}u^iA_i\). On the periodic groups the
commutative square preserves \(U^p\) in both directions.
In degree \(j\) include the \(H^j\) summand of
\eqref{eq:cyclic-arc} on the source and project to that summand
on the target. These two maps preserve the weight filtration by
the direct sum of mixed Hodge structures in that formula.
The resulting map is \(A_0\), since the positive terms land in
summands of ordinary degree \(j-2i\). By \eqref{eq:cyclic-weight}
it preserves every weight step. Applying this to the inverse
gives equality.
\end{proof}

\subsection{Invariance at finite precision}

There is a way to read all the available weight steps from
one truncated map on cohomology, even if the identification
of the small complexes mixes powers of \(u\). Write
\[
 S_N(X)=H^*(X;\mathbb Q)[u]/(u^N),\qquad
 s_N:S_N(X)\longrightarrow H^*(T_N(C))
\]
for the full equivariant small-Hamiltonian map modulo \(u^N\).
Thus \(s_N\) on constants in degree \(j\) is \(\rho_j^{(N)}\).
Let \(\operatorname{pr}_0:S_N^j(X)\to H^j(X;\mathbb Q)\)
be reduction modulo \(u\).

\begin{corollary}[Weights from a single truncated map]
\label{cor:finite-arrows}
Under the purity hypothesis of Theorem~\ref{thm:weight-test},
for \(1\le p\le N\) one has
\[
\begin{aligned}
 W_{2j-2p}H^j(X;\mathbb Q)
   &=\ker\bigl(u^{N-p}\rho_j^{(N)}\bigr)\\
   &=\operatorname{pr}_0\ker\!\left(
      S_N^j(X)\xrightarrow{\,u^{N-p}s_N\,}
      H^{j+2(N-p)}(T_N(C))\right).
\end{aligned}
\]
Consequently any isomorphism of two such maps \(s_N\) by
graded \(\mathbb Q[u]/(u^N)\)-module isomorphisms induces,
by reduction at the source, an identification of these
weight subspaces. For complements of the same dimension \(n\),
\(N=\max(1,\lfloor n/2\rfloor)\) suffices for the full
filtration. Under the smooth mirror hypotheses on both sides
the mirrors then have equal Betti numbers. If each pair
satisfies the full polynomial identity of
Theorem~\ref{intro:pw}, their mirror mixed Hodge numbers
also agree.
\end{corollary}
\begin{proof}
If \(x\) is in the indicated weight step, then
\(\rho_j^{(p)}(x)=0\) by Theorem~\ref{thm:weight-test}.
Multiplication by \(u^{N-p}\) defines a map of degree
\(2(N-p)\) from \(T_p(C)\) to \(T_N(C)\) carrying this
image to \(u^{N-p}\rho_j^{(N)}(x)\). This gives the first
inclusion. The kernel on constants is contained in the
projected kernel by taking constant lifts.

For the reverse inclusion take
\(z=\sum_{r=0}^{N-1}u^r x_r\in S_N^j(X)\) in the last
kernel. Lift the same polynomial on the small complex and put
\[
 v=\sum_{r=0}^{N-1}u^r\rho_{j-2r}(x_r)\in H^j(C^-).
\]
Since \(u^{N-p}v\) vanishes modulo \(u^N\), exactness gives
\(u^{N-p}v=u^N y\) for some \(y\in H^{j-2p}(C^-)\).
After localization the image of \(v\) therefore belongs to
\(U^p V^j=W_{2j-2p}V^j\) by \eqref{eq:cyclic-weight}.
In \eqref{eq:cyclic-arc} its projection to the untwisted
summand is \(x_0\). This projection preserves weights, which
proves the formula. In particular the division by \(u^{N-p}\)
has taken place only in periodic loop cohomology.

A graded \(u\)-linear isomorphism of the maps identifies the
kernels in the second line and descends to the quotient of
each source by \(u\). This proves invariance even for a change
of source \(A_0+uA_1+\cdots+u^{N-1}A_{N-1}\), which induces
\(A_0\) on that quotient. Since \(X\) is affine,
\(H^j(X)=0\) for \(j>n\), so the bound follows from
Theorem~\ref{thm:weight-test}. Apply
Corollary~\ref{cor:floer-columns} for the Betti numbers and
Corollary~\ref{cor:floer-hodge} below for the mixed Hodge
numbers.
\end{proof}

\subsection{The correction for a singular surface loop mirror}

For the surface of Theorem~\ref{thm:cyclic-surface}, extend
the continuation maps to complex coefficients. Let
\(R=SH^0_\Omega(X;\mathbb C)\) and write
\[
 a:H^2(X;\mathbb C)\longrightarrow SH^2_\Omega(X;\mathbb C)
\]
for ordinary continuation. Retain the minimal resolution
\(Z\to Y\), with \(r_y\) irreducible exceptional curves above
each singular point \(y\). The exceptional contribution to
\(SH^2_\Omega\) was computed in \cite[Theorem~C]{ILMCyc}.
Lai and Zhou's root criterion
\cite[Proposition~6.21 and Remark~6.22]{LZ} detects whether
there are exceptional curves. The map \(a\) recovers their
number even without the module structure.

\begin{corollary}[Continuation and the exceptional curves]
\label{cor:surface-rank}
Put \(T=\operatorname{tors}_R SH^2_\Omega(X;\mathbb C)\).
Then
\[
 \mathcal F^1_2\otimes\mathbb C=\ker a,\qquad
 W_2H^2(X;\mathbb C)=a^{-1}(T),
\]
and there is an exact sequence
\[
 0\longrightarrow\ker a\longrightarrow W_2H^2(X;\mathbb C)
   \xrightarrow{\,a\,} T\longrightarrow0 .
\]
In particular
\[
 \dim W_2H^2(X)-\dim\mathcal F^1_2=\sum_y r_y,\qquad
 \operatorname{rank}_{\mathbb C}a=1+\sum_y r_y .
\]
Thus \(Y\) is smooth precisely when \(a\) has rank one.

For \(x\in\ker a\), the image \(\rho_2^{(2)}(x)\) determines
a class \(\bar c(x)\) in the vector space
\(Q=R/\Delta_{\rm F} SH^1_\Omega(X;\mathbb C)\).
Writing \(E_i\) for the exceptional curves, we have
isomorphisms of complex vector spaces
\[
\begin{aligned}
 \mathbb C\oplus\ker a
 &\xrightarrow{\ \sim\ } Q,
   &&(t,x)\longmapsto t[1]+\bar c(x),\\
 Q
 &\xrightarrow{\ \sim\ }
 \ker\!\left(H^2_{\rm dR}(Z)\longrightarrow
                   \bigoplus_i H^2_{\rm dR}(E_i)\right),
   &&[f]\longmapsto [f\eta].
\end{aligned}
\]
\end{corollary}
\begin{proof}
The Loop--Floer ring comparison identifies \(a\) with the arc
map and \(\ker a\) with \(K_{\mathbb C}\) in
Theorem~\ref{thm:cyclic-surface}. Its proof shows that
\(K_{\mathbb C}\subset W_2H^2(X;\mathbb C)\), that this
weight step surjects onto \(T\) and that
\(\dim T=\sum_y r_y\). If \(a(x)\in T\), subtract a preimage
in the weight step. The difference lies in \(\ker a\), so
\(x\) also belongs to the weight step. This proves the
preimage formula and exactness. The quotient of \(H^2(X)\)
by \(W_2\) is one-dimensional, from the cycle of boundary
curves. The rank formula follows, and each Du Val singularity
has at least one exceptional curve.

Use the strict model on symplectic cohomology from
Theorem~\ref{thm:cyclic-surface} and
Corollary~\ref{cor:both-models}. Its differential is
\(u\Delta_{\rm F}\) and its underlying degrees are \(0,1,2\).
In particular all \(u\)-torsion in \(H^*(C^-)\) is killed by \(u\),
by the coefficient argument of
Corollary~\ref{cor:rotation-floer}\textup{(ii)}.
Modulo \(u^2\), \(u\rho_2(x)\) is represented by \(u a(x)\).
No boundary can enter this term since \(SH^3_\Omega(X)=0\). This gives the formula for
\(\mathcal F^1_2\), and hence the dimension difference.

Finally the exact sequence
\[
       0\longrightarrow C[-2]\xrightarrow{u} T_2(C)
                   \longrightarrow C\longrightarrow0
\]
has connecting map \(\Delta_{\rm F}:SH^1_\Omega\to R\).
Thus the kernel of reduction in degree two is canonically
\(R/\Delta_{\rm F}SH^1_\Omega\) via the first arrow.
For \(x\in\ker a\) define \(\bar c(x)\) as the unique class
mapping to \(\rho_2^{(2)}(x)\). In the strict model the
equivariant continuation of \(x\) is \(u c(x)\) with
\(c(x)\in R\), since all higher coefficients would have
negative degree in symplectic cohomology. Hence \(\bar c(x)\) represents
\(u^{-1}\rho_2^\infty(x)\) in periodic degree zero.
The comparisons preserve the small map, so this is precisely
the division on arcs in Corollary~\ref{cor:cyclic-surface}.
That corollary identifies the unit and these divided classes
with the kernel of restriction by signed contraction, giving
both isomorphisms independently of the bases for the
exceptional summands.
\end{proof}

\section{The numerical mirror \texorpdfstring{\(P=W\)}{P=W} identity}\label{sec:pw}

We prove the specialization, the surface formula and the
low-dimensional reciprocal case of Theorem~\ref{intro:pw-basic}.
A single smooth mirror gives the sums
of certain Hodge numbers. For reciprocal pairs we get both row
and column sums. The top Hodge step then supplies the entries
on the outer diagonal.

Let \(U\) be a smooth \(n\)-fold with proper affinization map.
Embed the affine base in affine space, and let \(U_i\) be the
inverse image of a general linear flag of codimension \(i\), with
\(U_0=U\). We use the flag description of the perverse Leray
filtration \cite[Theorem~4.1.3]{DCM}, indexed as in
\cite[Definition~1.1]{HKPCyc},
\[
 P_rH^s(U)=\ker\bigl(H^s(U)\longrightarrow H^s(U_{r+1})\bigr).
\]
Here \(P_{-1}=0\), with \(U_i\) empty beyond the dimension of
the image. We first use \(X,Y\) as in
Corollary~\ref{cor:circle-deRham}.

\subsection{A specialization and the reciprocal case}

For the polynomial of Harder, Katzarkov and Przyjalkowski
\cite[Definition~1.1 and Conjecture~1.2]{HKPCyc},
\eqref{eq:cyclic-Y} implies
\begin{equation}\label{eq:cyclic-HKP}
       PW_Y(1,t,1,p)=t^n PW_X(t^{-2},t,p,1).
\end{equation}
Indeed, for a smooth affine \(n\)-fold the flag filtration of
the identity contributes \(p^{n-j}\) on \(H^j\): a general
successive hyperplane cut is injective in degree \(j\) down
to dimension \(j\) by affine weak Lefschetz, and vanishes
in this degree below dimension \(j\). A Tate piece of weight
\(2a\) in \(H^j(X)\) therefore contributes
\(t^{n+j-2a}p^{2a-j}\) on the right, exactly as on the left.

\begin{corollary}[Reciprocal pairs of small dimension]
\label{cor:cyclic-reciprocal}
Suppose both \(X\) and \(Y\) admit positive smooth log
Calabi--Yau compactifications with maximal boundary as above,
and that each is isomorphic to the smooth affine loop mirror
of the other for the given volumes. If \(n\le5\), then
\[
  PW_Y(h,t,w,p)=h^nt^n PW_X(h^{-1}t^{-2},t,p,w).
\]
\end{corollary}
\begin{proof}
Both sides have Hodge--Tate cohomology. For \(0\le j,k\le n\)
with \(j+k\ge n\) and \(j+k\equiv n\bmod 2\), put
\[
  a_{jk}=\dim\gr^W_{n+j-k}H^j(X),\qquad
  b_{jk}=\dim\gr^W_{n+k-j}H^k(Y).
\]
These exhaust the Hodge numbers by affineness and the
weight bounds. Substitution in the polynomial shows that
the required assertion is \(a_{jk}=b_{jk}\). Equation
\eqref{eq:cyclic-Y} in both directions gives equality of
the row sums and the column sums. Proposition~\ref{prop:cyclic-top}
gives equality on \(j+k=n\). Regard the remaining pairs as
edges of a bipartite graph with vertex sets indexed by
\(j\) and \(k\). An edge has \(j+k\ge n+2\).
A row of degree at least two must have \(j\ge4\);
two such rows in a cycle would need the same parity,
which requires \(n\ge6\). The graph is therefore a forest.
Since every vertex sum of \(a-b\) is zero, deleting leaves
gives zero on every edge.
\end{proof}

\subsection{The surface resolution}
Use the notation of Theorem~\ref{thm:cyclic-surface}.
In this case \(Z\) has affinization \(Y\), and the contribution
of the exceptional classes can be calculated explicitly.

\begin{corollary}[The surface polynomial]\label{cor:cyclic-surface-hkp}
The four-variable identity of \cite[Conjecture~1.2]{HKPCyc}
holds for \(X,Z\), including when \(Z\) is not affine.
For \(\ell=\dim H^1(X)\) and \(b=\operatorname{rank}P\),
\[
       PW_X(u,t,w,p)=PW_Z(u,t,w,p)=
               p^2+\ell u t w p+b u t^2+u^2t^2w^2 .
\]
\end{corollary}
\begin{proof}
By \cite[Theorem~1.8]{LZ}, applied to the identity fibre as
in the proof of \cite[Theorem~C]{ILMCyc}, \(X\) and \(Z\)
admit smooth rational compactifications with anticanonical
cycles of rational curves. The two pairs are deformation equivalent.
We compute the Betti numbers using the resolved circle model.
The first Betti numbers of \(X\) and \(Z\) agree by
Corollary~\ref{cor:cyclic-surface}. By that corollary the
second Betti number of \(Z\) is \(1+\dim K+\sum_y r_y=1+b\).
Neither surface has cohomology above degree two: \(X\) is affine,
and for \(Z\) use the de Rham calculation in the same corollary.
For both, the
residue sequence gives \(H^1\) of type \((1,1)\);
\(H^2\) has weight-two part of type \((1,1)\) of dimension \(b\)
by the quotient by the boundary classes, no weight three since
the components are rational, and one weight-four class of type
\((2,2)\) since their dual graph is a cycle.

The affinization of \(Z\) is the proper map \(\pi\).
For its flag filtration, \(H^1(Z)\) injects on a general
affine hyperplane section of \(Y\) pulled back to \(Z\).
Here is a direct check. On a rational compactification
the residue sequence realizes \(H^1\) by logarithmic differentials
of units: integral relations among the boundary classes are
principal divisors, since the Picard group injects into integral
cohomology. These units descend to \(Y\) by normality.
On the normalization of a projective closure of \(Y\), any
nonconstant unit has a nonzero order on some prime at infinity;
otherwise it and its inverse extend to the proper variety.
A general hyperplane avoids the finite singular locus in \(Y\)
and meets each such boundary curve transversely at smooth general
points, away from the others. The residues on the cut therefore
detect all these orders, proving injectivity over \(\mathbb Q\).
A second general cut is finite nonempty, and the first cut is
a smooth affine curve, with no \(H^2\). Thus the flag contributes
\(p^{2-j}\) on \(H^j\), as for \(X\). This gives the polynomial,
which satisfies the claimed identity by substitution.
\end{proof}

\subsection{The mixed Hodge numbers of a smooth affine loop mirror}

\begin{corollary}[Mirror Hodge numbers from finite equivariant Floer data]
\label{cor:floer-hodge}
Let \(Y\) be a smooth affine loop mirror as in
Corollary~\ref{cor:circle-deRham}. Suppose the full polynomial
identity of Theorem~\ref{intro:pw} holds for \(X,Y\).
For \(0\le k\le n\), \(0\le 2d\le k\) and \(j=n-k+2d\),
\[
 h^{k-d,k-d}\bigl(H^k(Y)\bigr)
       =\dim_{\mathbb Q}\bigl(\mathcal F_j^d/\mathcal F_j^{d+1}\bigr).
\]
All other mixed Hodge numbers vanish. In particular the
truncated small-Hamiltonian maps of Theorem~\ref{thm:weight-test}
on \(X\) determine the mixed Hodge numbers of \(Y\).
\end{corollary}
\begin{proof}
Write \(h^{a,b}(H^k)=\dim_{\mathbb C}\gr_F^a\gr^W_{a+b}H^k_{\mathbb C}\).
The cohomology of \(X\) is Hodge--Tate by
Corollary~\ref{cor:circle-deRham}. In degree \(j\) the only
possible types are \((j-d,j-d)\), \(0\le 2d\le j\).
Since the weights are even, Theorem~\ref{thm:weight-test}
identifies the multiplicity of this type with
\[
 m_{j,d}=\dim\gr^W_{2j-2d}H^j(X)
        =\dim\bigl(\mathcal F_j^d/\mathcal F_j^{d+1}\bigr).
\]
The affine flag computation above gives the contribution
\(m_{j,d}h^{j-d}t^jw^{j-2d}p^{n-j}\) to \(PW_X\).
In \(h^nt^nPW_X(h^{-1}t^{-2},t,p,w)\) it becomes
\[
 m_{j,d}h^{n-j+d}t^{n-j+2d}w^{n-j}p^{j-2d}
     =m_{j,d}h^{k-d}t^kw^{k-2d}p^{n-k},
 \qquad k=n-j+2d .
\]
Here \(0\le j\le n\) since \(X\) is smooth affine. The change
of indices is bijective onto \(0\le 2d\le k\le n\).
On \(Y\) the perverse exponent in degree \(k\) is \(n-k\).
The remaining exponents specify Hodge index \(k-d\) and
weight \(2k-2d\), hence exactly the asserted type. Equality
of the polynomials gives every coefficient and excludes all
other types. When \(d=\lfloor j/2\rfloor\), the denominator
\(\mathcal F_j^{d+1}\) is zero by the weight bound, so no
further truncation is needed.
\end{proof}

\section{Monodromy on a coefficient line}
\label{sec:moment}

We first prove the one-parameter monodromy assertion of
Theorem~\ref{intro:family} when every fibre is smooth, by an
independent argument that also bounds the individual weights.
The de Rham comparison gives dimensions. We can
also use it to compute an operator, up to conjugacy.
The device is to vary a line bundle on the source
and to take products with a \emph{common} coefficient
on the mirror. This also gives tests for the full
mirror polynomial in dimensions greater than five.

Retain the assumptions of
Corollary~\ref{cor:circle-deRham}. For a line bundle
\(L\) on \(M\), let
\[
 p_L:\mathcal Y_L\longrightarrow S=\mathbb C^*
\]
be the coefficient family of loop mirrors of \cite[Sections~7--8]{ILMCyc}
with parameters \(q^\beta=z^{-L\cdot\beta}\).
It is flat by the theta basis and its fibre at \(1\)
is \(Y\). For \(0\le k\le n\) put
\[
 A^k=\bigoplus_{j\equiv n-k\ (2)}
          \gr^W_{n+j-k}H^j(X;\mathbb Q),\qquad
 C^k_L=c_1(L|_X)\smile- .
\]
The operator on \(A^k\) increases \(j\) by two; we
suppress Tate lines. The dimension of \(A^k\)
is \(b_k(Y)\) by \eqref{eq:cyclic-Y}.

\begin{theorem}[Monodromy on a smooth coefficient line]
\label{thm:moment}
Assume \emph{all} the fibres of \(p_L\) are smooth.
Then \(R^k p_{L*}\mathbb Q\) are local systems with
base change to every fibre, underlying variations
of mixed Hodge structure. The monodromy \(T_k\) around
zero is unipotent and \(\log T_k\) on \(H^k(Y;\mathbb Q)\)
has exactly the Jordan block sizes of \(C^k_L\),
with multiplicities.
\end{theorem}

This neither fixes a sign for an isomorphism of
connections nor identifies a marked lattice.
No properness or simultaneous boundary resolution of
the affine family is assumed.

\begin{proof}
\emph{The common parameter.}
For a list of nonzero integers \(d=(d_1,\ldots,d_m)\)
use the line bundle \(L_d=\boxtimes_i L^{d_i}\)
on \(M^m\). Put \(U_d=(L_d|_{X^m})^\times\), with
the product volume wedged with the logarithmic fibre
differential. Its affine loop mirror is
\begin{equation}\label{eq:moment-line}
 Y_d=\prod_{i,S} [d_i]^*\mathcal Y_L,\qquad
                    [d_i](z)=z^{d_i}.
\end{equation}
Here and below a product indexed by \(S\) means a
fibre product over \(S\).

Indeed the proof of the winding theorem
\cite[Theorem~8.1]{ILMCyc} applies to a single
arbitrary line bundle: compactification by a projective
line bundle preserves positivity and maximal boundary,
and a lift through a specified output exists uniquely
if and only if the sum of the input windings is the
degree of that line bundle on the projected map.
Injectivity on curve classes is only needed to read
the individual coefficients back from the windings,
not to obtain the algebra. For the product pair the
two- and three-input counts factor over the same
general pointed line by taking the projections of
the map, with the same rule of omitting zero labels
as in that proof. One can choose the same general
pointed line for all factors since there are finitely
many of them and finitely many relevant degrees for
fixed labels. The winding is the sum of the degrees
weighted by the \(d_i\). Thus the algebra on the right
has the same two- and three-input traces as that on
the left in the labelled bases, extracting the
constant winding and all zero labels. The nondegenerate
pairing of \cite[Theorem~7.13]{ILMCyc} on \(U_d\)
identifies the multiplications. This proves
\eqref{eq:moment-line} for either sign of each exponent.
Since \(p_L\) is smooth, so is \(Y_d\).

Write \(A_m^k\) for the direct sum of the tensor
products \(\bigotimes_i A^{k_i}\) with \(\sum k_i=k\).
Let \(C_d\) act on each tensor product by the sum
of \(d_iC^{k_i}_L\) acting in the respective factors.
By \eqref{eq:cyclic-Y} for \(U_d,Y_d\),
\begin{equation}\label{eq:moment-betti}
 b_k(Y_d)=
 \dim\ker(C_d|A_m^k)+\dim\ker(C_d|A_m^{k-1}).
\end{equation}
Indeed K\"unneth identifies \(A_m^k\) with the
corresponding sum for \(X^m\). In the Gysin sequence
for \(U_d\), \(H^j(U_d)\) is an extension of the
kernel of Chern multiplication on \(H^{j-1}(X^m)(-1)\)
by its cokernel in \(H^j(X^m)\).
Taking weight \(mn+1+j-k\) by strictness gives the
kernel on \(A_m^k\) and the cokernel on \(A_m^{k-1}\)
upon summing. Negative indices give zero.
Rescaling on the \(j\)-summands of each factor
conjugates \(C^k_L\) to any nonzero multiple of
it, over \(\mathbb C\). Thus these Betti numbers
are independent of \(d\) for each \(m\).

\emph{No jumps at infinity.}
Consider first \(m=1\) and the degree-\(r\) cyclic
covers of \(S\), \(r>0\). The total cohomology
with compact supports of the pullbacks has bounded
dimension, by smoothness, duality and
\eqref{eq:moment-betti}. Put
\(\mathcal F=R^i p_{L!}\mathbb Q\), constructible
with base change. Each of
\[
                 H_c^a(S,[r]^*\mathcal F),\quad 0\le a\le2,
\]
has bounded dimension as \(r\) varies. In fact the
term for \(a=2\) is bounded by the generic rank by
restriction to the local-system open and duality.
In the compact-support Leray spectral sequence
column one survives and the only possible differential
from column zero goes to column two. This proves
the other bounds.

The sheaf \(\mathcal F\) has no nonzero sections
supported at a point, since their pullbacks would
give \(r\) independent compactly supported sections.
Thus its stalk at each exceptional point injects into
the invariants of the local system on a punctured
disc. Its compact Euler characteristic is zero:
pullback multiplies that characteristic by \(r\)
by additivity on strata. Since \(\chi_c(S)=0\),
this says that the sum of the stalk ranks minus
the generic ranks over the exceptional points is
zero. Each difference is nonpositive and hence zero.
The local monodromies are trivial there and the
stalk injections are isomorphisms. This proves that
all \(\mathcal F\) are local systems. Duality for the
smooth map gives the same assertion for ordinary
direct image with the claimed base change: the
relative trace pairing with compact supports on
stalks is the ordinary Poincar\'e pairing on each
fibre. In detail, the dual of \(Rp_{L!}\mathbb Q\)
relative to the constant sheaf is
\(Rp_{L*}\mathbb Q[2n]\) up to Tate twist.
Taking the dual now commutes with stalks, so the
map to the fibre dual induced by trace is an
isomorphism. The Hodge assertion follows from
\cite[{\rm(C1)}, Theorems~1--2 and Corollary~1]{MomentSaito},
since perverse cohomology is ordinary cohomology
shifted by the base dimension on local systems.
This argument also gives ordinary base change for
all the \(Y_d\), by compact-support K\"unneth over
\(S\) and duality.

\emph{Unipotence.}
The ordinary Leray sequence over \(S\) now gives
\eqref{eq:moment-betti} with \(A_m^k\) replaced by
\(H^k(Y^m)\) and \(C_d\) replaced by
\(\bigotimes_i T_{k_i}^{d_i}-1\) on the corresponding
K\"unneth summands: the two columns are invariants
and coinvariants. Inducting in \(k\) identifies the
kernel dimensions themselves in each total degree.

For \(m=1\) this excludes nonidentity eigenvalues of
finite order, since taking a power divisible by their
order would increase the kernel. For \(m=2\) compare
\((1,-1)\) with \((1,-r)\) for large \(r>0\).
For two eigenvalues \(\lambda,\mu\), coincidence
\(\lambda=\mu^r\) for arbitrarily large \(r\) requires
\(\lambda=\mu=1\). The contribution of \((1,1)\)
is unchanged: on the two unipotent parts one
takes the kernel of the difference of the logarithms
on the two factors with the second rescaled by \(r\),
which does not change its Jordan form. Every other
eigenvalue occurring in degree \(k\) contributes
a positive kernel in degree \(2k\) at \(r=1\)
by pairing it with itself. This contradicts
invariance. Hence all monodromies are unipotent.

\emph{The character argument.}
Use now \(d_i=1\) for all \(i\). The kernel on the
mirror is that of the sum of the logarithms.
For a nilpotent operator use the \(\mathfrak{sl}_2\)
character associating to a block of size \(l\)
\[
                 u^{l-1}+u^{l-3}+\cdots+u^{1-l}.
\]
It multiplies under tensor product with the sum
operator, and its coefficients at \(u^0,u^1\) add
to the kernel dimension. These are the elementary
irreducible decomposition rules, using the raising
operator on each block. Sum the characters on the
two sides with coefficients \(t^k\), obtaining
\(P(t,u)\) for the Chern operators and \(Q(t,u)\)
for the logarithms. Thus for every \(m\ge1\)
\[
          ([u^0]+[u^1])P(t,u)^m=
          ([u^0]+[u^1])Q(t,u)^m .
\]

Fix \(t>0\). These are the moments at
\(u=e^{i\theta}\) with respect to
\((1+\cos\theta)d\theta/\pi\) on \([0,\pi]\).
Both functions are real by symmetry. They have the
same distribution by polynomial approximation
on a compact interval. The constant case is immediate.
Otherwise the positive exponents on each side have
greatest common divisor \(e=1\) or \(2\), by the
character formula. Nonnegativity of the coefficients
shows that the maximum occurs only at \(0\), and
also at \(\pi\) if \(e=2\). The second derivative at
zero is strictly negative. Thus for a level just
below the common maximum, if \(\theta_0\) is its
small positive inverse, the probability above that
level is
\[
      \frac{\theta_0+\sin\theta_0}{\pi}\quad(e=1),
      \qquad \frac{2\theta_0}{\pi}\quad(e=2).
\]
The two values of \(e\) must agree. Otherwise,
say \(Q(t,u)=Q_0(u^2)\) has \(e=2\) and \(P\)
has \(e=1\). Matching tails gives the analytic
identity
\[
             P(t,u)=Q_0\big(u\exp((u-u^{-1})/2)\big)
\]
near \(1\), hence on \(\mathbb C^*\). This is
impossible on the positive axis tending to infinity.
With equal \(e\) the inverse branches agree, hence
the characters coincide. Vary \(t\) and compare
coefficients. The character determines all block
multiplicities, proving the theorem.
\end{proof}

\begin{corollary}[A cup product test in every dimension]
\label{cor:moment}
Let \(X,Y\) be a reciprocal pair as in
Corollary~\ref{cor:cyclic-reciprocal}, without a
dimension bound, and use \(a_{jk},b_{jk}\) as
in its proof. For every \(L\) satisfying
Theorem~\ref{thm:moment}, every \(k\) and every
set \(I\) of \(d\) row indices in column \(k\),
\begin{equation}\label{eq:moment-capacity}
        \sum_{j\in I} b_{jk}\le
                     \dim\ker (C^k_L)^d .
\end{equation}
There are corresponding row inequalities on
interchanging the two varieties.

In particular the full mirror polynomial identity
of Corollary~\ref{cor:cyclic-reciprocal} holds if,
for each \(k\), there is a line bundle \(L\)
as above for which
\[
 c_1(L|_X)\smile -:
  \gr^W_{n+j-k} H^j(X)
      \longrightarrow \gr^W_{n+j+2-k} H^{j+2}(X)
\]
is surjective for every \(j=n-k,n-k+2,\ldots\)
with \(j+2\le n\). No assumption about coefficient
lines on \(Y\) is required here.
\end{corollary}

\begin{proof}
In degree \(k\) the weight pieces of \(Y\) are
Hodge--Tate by reciprocity, with dimensions
\(b_{jk}\) in descending weight order for increasing
\(j=n-k,n-k+2,\ldots\). Monodromy on each such
piece preserves a definite polarization and is
unipotent, so is the identity. Thus its logarithm
takes each step to the next smaller weight step.
For any operator \(N\) with this property, the
rank of \(N^d\) is at most the sum of the dimensions
of the pieces outside \(I\). Indeed split off the
pieces preceding the first selected one, then
apply \(N\) to the remaining subspace, skipping
the first selected piece. Repeat at each selected
index and count all dimensions not skipped.
This gives \eqref{eq:moment-capacity} by
Theorem~\ref{thm:moment}.

Under the stated surjectivity the image of
\((C^k_L)^d\) is the sum of all pieces after
the first \(d\), so the sum of any initial
segment of \(b\) in that column is at most the
corresponding sum of \(a\). This also holds
through any fixed row number if the disallowed
entries are filled with zeros. Sum through that
row over the columns. Equality of the row sums
from \eqref{eq:cyclic-Y} in the reverse direction
forces equality in each column separately.
Taking successive differences gives \(a=b\).

More generally one may test uniqueness of the
nonnegative integral array with the prescribed
margins and top entries by adjoining any of the
inequalities \eqref{eq:moment-capacity}. Even
without the full surjectivity hypothesis, it is
a finite test with any supplied finite list of
smooth coefficient lines and cup matrices:
the array \(a\) itself satisfies the column bounds
by its grading, and uniqueness under those bounds
forces \(b=a\).
\end{proof}

\section{Local systems on the coefficient torus}
\label{subsec:moment-torus}

We prove the local-system and simultaneous monodromy statements
of Theorem~\ref{intro:family}, and derive criteria for
Theorem~\ref{intro:pw} using several Chern classes. In any number of
parameters we assume smoothness of the \emph{total space}.
We will also see what this assumption forces on the
singularities of individual fibres.

Use a connected positive smooth log Calabi--Yau pair
\((M,D,\Omega)\) of dimension \(n\) with maximal
boundary as in Corollary~\ref{cor:circle-deRham}, now
without assuming smoothness of the mirror of \(X\).
For \(r\ge1\) and arbitrary line bundles \(L_1,\dots,L_r\)
on \(M\), put
\[
    T=(\mathbb C^*)^r,\qquad
    p:\mathcal Y\longrightarrow T,\qquad
    q^\beta=\prod_{i=1}^r z_i^{-L_i\cdot\beta}.
\]
This is the pullback of the numerical family; it
is flat by the theta basis. In particular it is
smooth of relative dimension \(n\) over each
smooth fibre, in the sense of smoothness at its points.

\begin{theorem}\label{thm:moment-torus}
If \(\mathcal Y\) is smooth, the ordinary and compactly
supported direct images \(R^j p_*\mathbb Q\) and
\(R^j p_!\mathbb Q\) are unipotent local systems on
all of \(T\), underlying variations of mixed Hodge
structure. The compactly supported groups specialize
to those of every fibre, and the ordinary groups
to those of every smooth fibre. Moreover, for every
nontrivial rank-one complex character \(\chi\) of
\(\pi_1(T)\) with local system \(\mathcal L_\chi\),
\[
        H^*(\mathcal Y,p^*\mathcal L_\chi)=0 .
\]
\end{theorem}

\begin{proof}
Write \(U\) for the product over \(X\) of the punctured
line bundles \(L_i|_X\), with the product logarithmic
volume as in \cite[Theorem~8.1]{ILMCyc}. Then
\(\mathcal Y\) is its affine loop mirror. The proof
of the cited theorem works with these arbitrary
bundles: there is one winding condition per bundle
and each lift of the fixed-source map through
the output is unique if the conditions hold.
Thus extracting constant winding sums the numerical
coefficients with the indicated degrees, with
the minus sign as in \eqref{eq:moment-line}.
One still has the same two- and three-input traces
and the nondegenerate loop pairing. Injectivity of
the degree map is not needed for this comparison.

Put \([b](z)=z^b\) coordinatewise for \(b\ge1\).
The cover \([b]^*\mathcal Y\) is smooth, and is
the mirror of \(U_b\) defined by \(L_i^{\otimes b}\).
The map \(U\to U_b\) given by taking tensor powers
is a finite \'etale torsor under \(\mu_b^r\). Its
pullback is an isomorphism on rational cohomology:
each deck transformation belongs to the connected
fibrewise torus action, so acts trivially.
It is therefore an isomorphism on mixed Hodge
structures. The two punctured bundle spaces admit
the positive maximal compactifications by projective
line bundles of the winding theorem. Applying
\eqref{eq:cyclic-Y} to them yields
\[
                 b_j([b]^*\mathcal Y)=b_j(\mathcal Y)
                                      \quad\text{for all } b,j .
\]
The direct image along the cover is the sum over
characters of its deck group after complexification.
Consequently, writing \(\mathcal L_\chi\) for a
rank-one system of character \(\chi\) on \(T\),
\[
 H^j(T,Rp_*\mathbb C\otimes\mathcal L_\chi)
       =H^j(\mathcal Y,p^*\mathcal L_\chi)=0
\]
for every nontrivial torsion character \(\chi\)
and every \(j\). By Budur--Wang
\cite[Theorem~1.4.1(1)]{MomentBW}, the nonvanishing
locus on the right is a finite union of torsion
translates of subtori: apply the theorem on the smooth
total space to the constant complex, and take the
inverse image under the homomorphism of character
groups. Such inverse images have the same property
by elementary integer diagonalization. Torsion
points are dense on each translate, so the
vanishing holds for \emph{every} \(\chi\ne1\).

We recall why this proves the assertion about
ordinary direct images, following Liu--Maxim--Wang
\cite[Corollary~6.10, Proposition~6.11 and
Theorem~5.5]{MomentLMW}. For each simple constituent
\(\mathcal P\) of any perverse cohomology sheaf
of \(Rp_*\mathbb C\), the locus of characters
where \(H^0(T,\mathcal P\otimes\mathcal L_\chi)\ne0\)
is contained in \(\{1\}\) by the first two results.
The Euler characteristic of \(\mathcal P\) is zero
by generic vanishing (loc.\ cit., Corollary~4.8).
By the third result this locus is the translate
of the character torus of the quotient from which
\(\mathcal P\) comes by shifted pullback and a
rank-one twist. Thus the quotient is a point and
the twist is trivial. All constituents are
\(\mathbb C_T[r]\). Taking successive extensions
and then ordinary cohomology shows that the direct
images are unipotent local systems, also over
\(\mathbb Q\) by taking successive invariants.

By Verdier duality on the smooth total space and
base,
\[
 R p_*\mathbb Q[2n]\simeq
        R\mathcal Hom(Rp_!\mathbb Q,\mathbb Q_T)
\]
on the underlying rational complexes. Dualization
therefore gives the assertion for compact supports.
The latter direct image commutes with base change
to every point. At a smooth fibre the trace pairing
identifies the ordinary base change morphism with
the Poincar\'e dual comparison, hence it too is an
isomorphism. Indeed, replace the compact-support
factor by that from the smooth locus of the map:
its stalk is unchanged at the point in question.
Trace is compatible with extension by zero there
and the smooth trace commutes with base change.
This proves the assertion without supposing a
proper family. The variation assertion follows
from \cite[{\rm(C1)}, Theorems~1--2 and
Corollary~1]{MomentSaito} as before.
\end{proof}

\subsection{Simultaneous Chern operators from the two torus actions}
\label{subsec:moment-mellin}

We give a direct comparison for the full tuple of
operators, rather than its individual restrictions
to one-parameter subgroups. The distinction is that
the same change of basis works for all windings.
The extra action is the fibrewise torus action on
the punctured line bundles. Unlike source rotation,
it acts by automorphisms of fusion.

Use the notation of Theorem~\ref{thm:moment-torus}.
For \(0\le k\le n\) put
\[
 A_X^k=\bigoplus_{j\equiv n-k\ (2)}
             \gr^W_{n+j-k}H^j(X;\mathbb Q),
 \qquad C_i=c_1(L_i|_X)\smile- .
\]
Here \(C_i\) raises \(j\) by two and preserves \(k\);
we suppress Tate lines. Write \(T_i\) for monodromy
of \(R^k p_*\mathbb Q\) along the positive \(i\)-th
circle in \(T\); \(z_i\) is its coordinate.

\begin{theorem}\label{thm:moment-mellin}
Suppose the total space \(\mathcal Y\) is smooth.
The rational local system \(R^k p_*\mathbb Q\) is
isomorphic to the one with fibre \(A_X^k\) and
monodromies \(\exp(C_i)\). The simultaneous
isomorphism is not asserted to be canonical,
integral or filtered for the Hodge filtrations.
In particular, if the fibre \(Y\) at \(1\) is
smooth this describes the full action on
\(H^k(Y;\mathbb Q)\).
\end{theorem}

\begin{proof}
Put \(N=n+r\) and write \(L^\bullet\) for the
volume-graded loop cohomology of the product \(U\)
of punctured line bundles over \(X\). We use
\(s_i\) for the degree-two equivariant variable
of the \(i\)-th fibre rotation, \(u\) for that
of the source rotation, and \(t_i=s_i/u\) after
inverting \(u\). The proof first identifies the
differential contributed by a fibre rotation.
We then compute the same completed module from
arcs and from the mirror.

\emph{The fibre operation.}
Let \(b_i\) be the degree \(-1\) operator read
from the positive angular class, in the same
pullback convention as \(\Delta\), for multiplication
of the \(i\)-th fibre coordinate by \(\lambda\).
Use the compactification by the projective line
bundles over a corner refinement of the base, so
all the actions preserve the pole and contact cuts
and the volume. In particular the two vertical
boundary divisors in each direction are unchanged
as zero and infinity sections. Such a refinement
can be made on the base alone: the closed strata
in the projective bundle product over a stratum
are obtained by fixing some fibre coordinates at
sections and retaining the other projective bundles.
Connected intersections on the refined base give
connected intersections upstairs.

The operators \(b_i\) are derivations of fusion.
Here the action must be used in a family, not just
at the individual values of \(\lambda\).
Indeed fibre scaling acts on the whole binary
collision over the product of the collision line
with \(\mathbb G_m\); it fixes the source markings
and hence intertwines the separated factorization
with the diagonal action on the inputs. To see
the induced compatibility on complexes, use
the relative compact-support objects and trace
comparisons of \cite[Sections~2 and~6.1]{DR},
transporting the atlases by fibre scaling as in
Proposition~\ref{prop:cyclic-Hodge}. This is an
algebraic automorphism over the parameters. The
relative volume index is unchanged: in the
relative tangent direction the volume is invariant,
and the pole cuts and all the contact labels
are preserved. The same comparison for the collision
commutes with restriction to the two fibres defining
fusion. Explicitly, before dualizing, restriction
of sections along the collision line to zero is
invertible also over the parameter: the separated
part is constant along the punctured line by
factorization, and extension by zero of a constant
complex there has zero ordinary direct image along
the line. This follows equally by taking the
constant diagram times \(\mathbb G_m\) and by
transporting it through the action. Restriction
at one after that inverse therefore intertwines
the comparisons over \(\mathbb G_m\). Dualizing
relatively and taking sections shows that the
coaction is multiplicative, with cup product in the
parameter by its diagonal. The coefficient of its
degree-one class is a derivation by the tensor
sign. This also shows on arcs that \(b_i\) is
the ordinary fibre action.

Use the maps \(\beta_q\) of
Corollary~\ref{cor:circle-deRham} for \(U,\mathcal Y\).
We claim
\begin{equation}\label{eq:moment-fibre-form}
       \beta_{q-1} b_i(a)
                = d\log z_i\wedge\beta_q(a).
\end{equation}
Here the \(z_i\) are the actual winding units.
Both sides correspond to degree \(-1\) derivations
of the algebra of polyvectors. For the right hand
side this is contraction by the indicated one-form:
moving the one-form past the contractions produces
\((-1)^{q-1}\), cancelled by the sign of \(\beta\).
On a smooth affine variety such a derivation is
determined by its value on a nowhere zero top
polyvector: it vanishes on functions, and the
algebra is the exterior algebra of the projective
module of vector fields. Thus it suffices to check
the claim on the arc volume \(v\in F_0 L^N_\mathbb C\),
normalized by \(\beta_N(v)=1\).

The class \(b_i(v)\) lies in \(F_0\). So does
\[
         a_i=\beta_{N-1}^{-1}(d\log z_i)
             =\epsilon\, z_i^{-\epsilon}
                               \Delta(z_i^\epsilon v)
                         \qquad(\epsilon=\pm1),
\]
the first assertion by Proposition~\ref{prop:cyclic-top}
since an invertible regular function has logarithmic
differential at infinity, and the equality by the
divergence formula. At any corner choose \(\epsilon=1\)
at the zero section of this factor and \(-1\) at
the infinity section. The leading term of
\(z_i^\epsilon=\vartheta_{(0,\epsilon e_i)}\)
is the ray monomial of precisely that section,
by the winding basis and the contact symbol
\cite[Sections~16--17]{LM}. On this face that
monomial times the restriction of \(b_i(v)\)
equals the restriction of
\(\epsilon\Delta(z_i^\epsilon v)\) on the leading
page. Indeed in a normal coordinate the fibre
action has exponent \(\epsilon\), and source
rotation at this ray has exponent \(1\);
the other coordinates are fixed for both
calculations. The restrictions of the arc
coefficient are the usual pullbacks, the angular
generator coming first in both operations
\cite[Section~5]{DR}. Multiplication by the ray
monomial is invertible on the open corner torus.
The restrictions of \(b_i(v)\) and \(a_i\) there
therefore coincide. This applies at every corner,
using \emph{both} signs, so the detection in the
proof of Proposition~\ref{prop:cyclic-top} proves
\eqref{eq:moment-fibre-form}.

\emph{Finite Borel bases.}
For \(b,d\ge0\) use the base
\[
          B_{b,d}=\mathbb P^b\times(\mathbb P^d)^r
\]
for the source and fibre rotations respectively,
with each equivariant class the first Chern
class of the tautological line. On it use the
normalized coefficient complex of
Proposition~\ref{prop:cyclic-Hodge} for the
product action. To be precise, in every degree
of the frame nerve replace the frame space by
the product of the frame spaces and the multipliers
by tuples of multipliers. Their successive products
act by the commuting substitutions and fibre
scalings. They are genuine automorphisms over
the parameters, preserving the indices as above.
The same multiple common refinements, forgetting
and repeating frames, give descent over this product
base and all coordinate restrictions. Relative
duality cancels the full base twist and shift.
On a frame chart the resulting complex is pulled
back from the ordinary Hodge complex of the pole
stage; this uses exactly the trace, realization
and descent operations of that proposition.
Its ordinary cohomology systems are constant,
including their Hodge filtrations, since these
local descriptions are constant and the base
is simply connected.

Take the Leray spectral sequence of this coefficient
complex for sections over \(B_{b,d}\), then the
filtered colimit in the pole bound. This is a
spectral sequence of ind-mixed Hodge structures:
use perverse truncation with the base dimension
shift, which is ordinary truncation on these
locally constant complexes. The columns of odd
base degree vanish and the others are
\[
   E_2^{2p,q}= H^{2p}(B_{b,d})\otimes L^q,\qquad
           d_2=u\Delta+\sum_i s_i b_i .
\]
Indeed cup product from the base acts on the
spectral sequence by functoriality on the
truncated coefficients, so one checks the
differential only from base degree zero. Restriction
to the individual projective lines detects every
component there, giving the single-circle
transgression of \eqref{eq:borel-actions},
with the same sign in every factor. Equivalently
one may reverse the common sign of this differential
without changing its homology. Since \(\mathcal Y\)
is smooth, \(L^q\) is pure of type \((q,q)\) as
in Corollary~\ref{cor:circle-deRham}. Thus this
term has type \((p+q,p+q)\) and the target of
\(d_{2a}\) has type smaller by \(a-1\) in each
index. There are no further differentials. In
each total degree the surviving terms are the
actual weight quotients by strictness: their
weights decrease strictly with \(p\).

Keep \(d\) fixed and first let \(b\) increase by
restriction. In any fixed total degree everything
stabilizes, since \(0\le q\le 2N\) and all terms
in that degree and its neighbours stabilize on
the displayed page. Then invert \(u\) by taking
the direct limit from total degree \(m+2l\)
with twist \((l)\) as \(l\) increases. Cup product
by \(u\) respects the coefficient truncations and
shifts base degree by two. In total degree \(m\)
after localization the column \(p\in\mathbb Z\)
therefore has terms
\[
     u^p L^{m-2p}\otimes R_d,\qquad
     R_d=\mathbb Q[t_1,\dots,t_r]/(t_1^{d+1},\dots,t_r^{d+1}),
       \qquad t_i=s_i/u.
\]
Here the notation \(u^p\) includes the twist
\((-p)\); the \(t_i\) have degree and weight
zero. Only a bounded interval of columns is
needed in any fixed range of total degrees.
Taking \(m=q,p=0\), the weight \(2q\) quotient
of the localized result is consequently
\[
     H^q\left(L^\bullet\otimes R_d,\
                          \Delta+\sum_i t_i b_i\right),
\]
with differential lowering the indicated index
by one. The superscript is the index of the
cycles, not a reversal of the displayed terms.

\emph{Arcs with the fibre action.}
The localized arc inclusion is an isomorphism
here as well. At a fixed pole bound, first push
to \((\mathbb P^d)^r\) along \(\mathbb P^b\).
Over each fibre-frame chart this is the constant
single-source Borel calculation. On stalks the
restriction tower in \(b\) stabilizes degreewise,
and the arc comparison becomes an isomorphism
after inverting \(u\) by Theorem~\ref{thm:contactfixed}.
This suffices for sections: in the Leray sequence
over the remaining projective factors there are
only the base degrees \(0,\ldots,2rd\), with
locally constant coefficients; the localized
cone has zero terms on this page. Equivalently
take the limits degree by degree on that
finite-width sequence, whose restriction
systems stabilize in \(b\) before inversion
by the same single-circle bounds. Filtered
colimit over the pole stages is exact and
commutes with this calculation since the
ordinary degree bounds are uniform.

On arcs centre evaluation is equivariant for
the full action, trivial in the source factor.
Thus after inversion the answer in total degree
\(m\) is
\[
     \bigoplus_{j\equiv m\ (2)}
          u^{(m-j)/2}H^j(U_d^{\rm B};\mathbb Q),\qquad
     U_d^{\rm B}=\prod_{i,X}
              \big((L_i^\vee|_X)^{\oplus(d+1)}
                                      \setminus0\big).
\]
Indeed the associated frame space for the
\(i\)-th factor identifies \((z,w)\) with
\((z\lambda,\lambda w)\), where \(w\) is a
nonzero fibre vector. It maps to \(z/w\) in
the indicated sum of dual lines. The tautological
line spanned by \(z\) maps by \(z\mapsto w\)
isomorphically to \(L_i\), so \(s_i\) acts by
\(c_1(L_i|_X)\), with the displayed sign.
These identifications respect the Hodge structures:
on arcs use the relative affine-jet traces over
the frame charts, which descend to the ordinary
coefficient complex of the associated family.
Taking sections is therefore the ordinary
cohomology of its total space.

Take the weight \(2q\) quotient for \(m=q\)
and then the inverse limit as \(d\to\infty\).
Pullback from \(X\) to \(U_d^{\rm B}\) is an
isomorphism up to degree \(2d\), by the fibre
cohomology or the zero-section Gysin sequence.
No extra high-degree terms survive: for each
fixed \(d\), the pullback from a larger stage
factors on cohomology through classes pulled back
from \(X\) as soon as the stable range there
exceeds the cohomological dimension of
\(U_d^{\rm B}\). Hence the limit is
\[
       \bigoplus_{j\equiv q\ (2)}
                   \gr^W_{j+q}H^j(X;\mathbb Q)
\]
with \(t_i\) acting by \(C_i\), suppressing
Tate lines. In particular the finite-stage
homology groups are finite dimensional. On
complexifying, applying \(\beta\) and using
\eqref{eq:moment-fibre-form}, this proves an
isomorphism of \(\mathbb C[[t_1,\dots,t_r]]\)-modules
\begin{equation}\label{eq:moment-completed}
 H^{r+k}\left(
 \Omega^\bullet(\mathcal Y)[[t_1,\dots,t_r]],\
             d_{\rm dR}+\sum_i t_i\,d\log z_i\wedge\right)
       \simeq A_X^k\otimes\mathbb C,\qquad q=n-k .
\end{equation}
Here the forms are global algebraic forms. Taking
the inverse limit on complexes gives the same answer:
reduction is surjective on their terms, and the
finite-dimensional homologies satisfy the
Mittag--Leffler condition. This is completion in
the ratios \(s_i/u\), not an inversion of a
multivariable power series ring.

\emph{The same module on the torus.}
On each row of the Leray sequence we compute the
Mellin transform of Gabber and Loeser \cite{GabberLoeser}
for a local system on the torus, completed at the trivial
character. For the transform and its specialization see
\cite[Proposition~3.1, Definition~3.3, Lemma~3.4 and
Proposition~3.5]{EHMW}. We give the calculation in logarithmic
coordinates to fix the sign and the factor \(2\pi\mathrm i\).

At each finite \(d\) the de Rham complex in
\eqref{eq:moment-completed} reduced to \(R_d\)
computes cohomology with coefficients pulled back
from the local system on \(T\) with commuting
monodromies \(\exp(-2\pi\mathrm i\,t_i)\) on
\(R_d\otimes\mathbb C\). Indeed the local horizontal
trivialization is multiplication by
\(\exp(-\sum t_i\log z_i)\); the comparison with
global algebraic forms follows by filtering by
powers of \((t_1,\dots,t_r)\) and using ordinary
algebraic de Rham comparison on the smooth affine
total space. All comparisons commute with reduction.

Use the ordinary Leray sequence over \(T\) with
these coefficients and take the inverse limit.
This is legitimate on every page and the abutment
by finite dimensionality and the fixed finite
range of degrees. By Theorem~\ref{thm:moment-torus}
and the projection formula, for the stalk \(H\)
of \(R^j p_*\mathbb C\) the row on the second page
is the cohomology of the Koszul cochain complex
on \(H[[t_1,\dots,t_r]]\) for
\[
                   T_i\exp(-2\pi\mathrm i\,t_i)-1 .
\]
This is just the cellular cochain complex of the
product of circles, first with the finite coefficients
and then in the limit. By unipotence, with
\(N_i=\log T_i\), these commuting operators differ
from \(N_i-2\pi\mathrm i\,t_i\) by invertible
commuting factors. The cohomology is concentrated
in base degree \(r\), and there equals \(H\) with
\(t_i=N_i/(2\pi\mathrm i)\). In fact one can divide
successively by the monic linear operators
\(t_i-N_i/(2\pi\mathrm i)\), evaluating the
corresponding variable at the nilpotent matrix;
each operator is injective on the preceding
quotient. This proves the calculation without a
choice of splitting of the derived direct image.

Comparison with \eqref{eq:moment-completed} gives
a simultaneous complex isomorphism between the
\(N_i\) and \(2\pi\mathrm i C_i\). The common
scalar can be removed by rescaling according to
\(\lfloor j/2\rfloor\) on \(A_X^k\). Finally the
linear equations intertwining \(N_i\) with \(C_i\)
are rational. A determinant nonzero somewhere on
the complex solution space is nonzero on some
rational solution. This proves the theorem.
\end{proof}

\begin{corollary}\label{cor:moment-mellin}
Suppose \(X,Y\) are reciprocal as in
Corollary~\ref{cor:cyclic-reciprocal}, without
a dimension bound. Suppose there are line bundles
on \(M\) for which the total coefficient family
above is smooth, and that, in each degree \(k\),
\(A_X^k\) is generated by its term \(j=n-k\)
under all their Chern operators together. Then
\[
         PW_Y(h,t,w,p)=h^nt^n PW_X(h^{-1}t^{-2},t,p,w).
\]
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:moment-mellin} the joint image
of all monomials of degree \(d\) in the \(N_i\)
has dimension \(\sum_{j\ge n-k+2d}a_{jk}\) in
the notation of Corollary~\ref{cor:cyclic-reciprocal}.
But every \(N_i\) lowers weight by two as in
Corollary~\ref{cor:moment}, so the same dimension is
at most \(\sum_{j\ge n-k+2d}b_{jk}\).
The column sums agree. Summing the complementary
initial-segment inequalities at each fixed row
cut and using equality of row sums forces equality
term by term, as before.
\end{proof}

The graded comparison in Section~\ref{subsec:vmhs} will allow
us to use even a single generated column. We record the
criterion here and give its proof after
Corollary~\ref{cor:vmhs}.

\begin{corollary}[A forest criterion and the sixfold case]
\label{cor:moment-six}
Let \(X,Y\) be a reciprocal pair as in
Corollary~\ref{cor:cyclic-reciprocal}, in any dimension.
In the bipartite graph of its proof, delete a column \(k\)
if some choice of line bundles on \(M\) gives a smooth
total coefficient space and generates \(A_X^k\) from its
term \(j=n-k\) by the Chern operators. One may likewise
delete a row \(j\) by the corresponding condition on
\(A_Y^j\). The choices can vary with the vertex.
If the remaining graph is a forest, the full mirror
polynomial identity holds.

In particular, in dimension six it suffices that on
\emph{one} side, say \(X\), a choice of line bundles gives
a smooth total coefficient space and the restricted Chern
classes generate the algebra
\[
                 \bigoplus_d W_{2d}H^{2d}(X;\mathbb Q).
\]
\end{corollary}

\subsection{Obstructions to smoothness of the mirror}

We return to the smoothness question of Gross and Siebert
\cite[Construction~1.21]{GS} for the coefficient families
of loop mirrors. The local-system theorem has two geometric consequences.
The first tests whether the smoothness hypothesis is
possible. The second restricts what can go wrong in a
fibre when it holds.

\begin{corollary}[A Hodge obstruction to smoothness]
\label{cor:family-obstruction}
In the setting of this section, if \(H^*(X;\mathbb Q)\)
is not Hodge--Tate, then the affine loop mirror of \(X\)
is singular and so is the total space of every coefficient
family above. In dimension three this conclusion holds
whenever \(H^3(M;\mathbb Q)\ne0\).
\end{corollary}
\begin{proof}
A smooth affine mirror would force \(H^*(X)\) to be
Hodge--Tate by Corollary~\ref{cor:circle-deRham}.
If \(\mathcal Y\) is smooth, apply the same corollary
to the product \(U\) of punctured line bundles in the
proof of Theorem~\ref{thm:moment-torus}. Thus \(H^*(U)\)
is Hodge--Tate. For a punctured line bundle
\(L^\times\to B\) the Gysin sequence contains
\[
 H^{j-2}(B)(-1)\xrightarrow{\,c_1(L)\smile-\,}H^j(B)
                  \longrightarrow H^j(L^\times).
\]
If the cohomology of \(L^\times\) is Hodge--Tate,
induction on \(j\) gives the same for \(B\), since
Hodge--Tate structures are closed under Tate twists,
subquotients and extensions. Forgetting one bundle at a
time proves the assertion for \(X\).

When \(n=3\), each component \(D_i\) is a rational
surface by Lutz \cite[Proposition~2.11]{LutzTorelli}.
The weight spectral sequence of the complement
\cite[Section~3.2]{DeligneCyc} degenerates at \(E_2\).
Its term \(E_2^{0,3}\) gives
\[
 W_3 H^3(X)=
 \operatorname{coker}\!\left(
   \bigoplus_i H^1(D_i)(-1)\longrightarrow H^3(M)\right)
 \simeq H^3(M),
\]
since every summand on the left of the Gysin map vanishes.
A nonzero piece of weight three rules out Hodge--Tate
cohomology.
\end{proof}

\begin{example}[Blowing up a plane cubic]\label{ex:cubic-blowup}
Take a smooth cubic \(C\) in one coordinate plane of
\(\mathbb P^3\), transverse to its three coordinate lines
and missing their vertices. Blow up \(C\), and denote by
\(H\) the pullback of the hyperplane class on the resulting
threefold \(M\) and by \(E\) the exceptional divisor.
The strict transforms of the four planes form a reduced
divisor \(D\sim4H-E=-K_M\). Near \(C\) one can take
coordinates in which the centre is \(x=y=0\), the first
plane is \(x=0\), and the only other plane, when present,
is \(z=0\). The two blow-up charts therefore give simple
normal crossings. The original triple points survive.

The plane equation and a cubic equation generate the
ideal of \(C\), so \(\mathcal I_C(3)\) is globally generated.
The blow-up is the closure of the graph of the rational
map given by these degree-three sections. In the resulting
embedding in \(\mathbb P^3\times\mathbb P^N\) the second
hyperplane class pulls back to \(3H-E\), so
\(\mathcal O(1,1)\) restricts to \(4H-E\). Thus \(D\)
is ample. The blow-up formula gives
\[
             H^3(M;\mathbb Q)\simeq H^1(C;\mathbb Q)(-1)\ne0.
\]
Corollary~\ref{cor:family-obstruction} applies to this
positive pair with maximal boundary.
\end{example}

\begin{corollary}[No isolated singularities in the fibres]
\label{cor:no-isolated-fibres}
If \(\mathcal Y\) is smooth, no fibre of \(p\) has an
isolated singular point. In particular a fibre with
finite singular locus is smooth.
\end{corollary}
\begin{proof}
Suppose \(y\) is an isolated singular point of the fibre
over \(z\). Flatness makes the pullbacks of local parameters
at \(z\) a regular sequence at \(y\). The fibre germ is
therefore an isolated complete intersection singularity in
the smooth germ \((\mathcal Y,y)\). By generic smoothness
there is a dense open of \(T\) over which \(p\) is smooth.
Take a general line through \(z\) in the ambient affine
space of \(T\) and a small disk \(B\) on it centred at \(z\),
with punctured disk in this open. Use a coordinate \(t\) on
\(B\) vanishing at \(z\).

Let \(q:\mathcal Y_B\to B\) be the restriction. Choose a
relative compactification \(j:\mathcal Y_B\hookrightarrow
\overline{\mathcal Y}_B\) with proper map \(\bar q\) to \(B\),
for instance by taking projective closure over the line
before restricting to \(B\). Set \(K=j_!\mathbb Q\).
By base change for compact supports and
Theorem~\ref{thm:moment-torus},
\[
   R\bar q_*K=Rq_!\mathbb Q\simeq (Rp_!\mathbb Q)|_B
\]
has locally constant cohomology sheaves. Its vanishing
cycles at \(z\) vanish, as is seen by truncation from
the case of a single local system. Proper pushforward
commutes with vanishing cycles
\cite[Example~4.20]{MaximSchuermann}, giving
\[
 R\Gamma\bigl(\bar q^{-1}(z),\varphi_{t\circ\bar q}K\bigr)
               \simeq \varphi_t(R\bar q_*K)_z=0 .
\]

Near \(y\) the complex \(K\) is constant. The stalk
cohomology of \(\varphi_{t\circ\bar q}K\) there is the
reduced cohomology of the local Milnor fibre
\cite[Corollary~4.14]{MaximSchuermann}. Indeed, in a
Milnor ball for the complete intersection the nearby
fibres along our disk are precisely the intersections
of the ball with nearby regular fibres of \(p\). Their
reduced cohomology in degree \(n\) has rank the strictly
positive Milnor number
\cite[Theorems~6.3.1 and~6.3.10]{ICIS}.
At all other points of the central fibre sufficiently
near \(y\), the map \(p\), hence also \(q\), is smooth
and the vanishing cycles are zero. Thus \(y\) is open
and closed in their support. Its stalk is a nonzero
direct summand of the displayed derived global sections,
a contradiction.
\end{proof}

\section{A complex for the entire direct image}
\label{subsec:moment-derived}

We prove the derived assertion of Theorem~\ref{intro:family}.
Even after one knows the monodromies on all
the cohomology sheaves, the direct image on
a torus of rank at least two could involve
extensions not seen on those sheaves. We give
a model retaining the extensions. The same
closed boundary strata and Gysin maps occur in
Deligne's weight spectral sequence
\cite[Section~3.2]{DeligneCyc} and in the Gysin model of
the complement \(X\) \cite[Corollary~9.7]{Morgan},
\cite[Theorem~8.11]{CH}. To compute \(Rp_*\mathbb Q_{\mathcal Y}\)
on the coefficient torus we place all the cohomology
of a given stratum in a single degree and let the restricted
line bundles determine its monodromy.

Keep the setting of Theorem~\ref{thm:moment-torus};
in particular \(\mathcal Y\) is smooth.
Order the components of \(D\), write \(D_I\)
for their closed intersections, with
\(D_\varnothing=M\), and omit empty strata.
Disconnected intersections require no change.
On \(T\) let \(\mathcal G^k\) be the rational
local system with fibre
\[
    G^k=\bigoplus_{|I|=n-k} H^*(D_I;\mathbb Q),
                   \qquad 0\le k\le n.
\]
On the summand indexed by \(I\), positive
monodromy in coordinate \(i\) is
\(\exp(c_1(L_i|_{D_I})\smile-)\).
Give these local systems the differential
\[
   \partial|_I=\sum_{a=1}^{|I|}(-1)^{a-1}
        (D_I\hookrightarrow D_{I\setminus\{I_a\}})_*,
             \qquad I_1<\cdots<I_{|I|},
\]
using ordinary cohomological Gysin maps.
The projection formula makes \(\partial\)
equivariant, and functoriality makes its square
zero.

\begin{theorem}\label{thm:moment-derived}
There is an isomorphism in the rational
constructible derived category on \(T\)
\[
                    Rp_*\mathbb Q_{\mathcal Y}
                           \simeq \mathcal G^\bullet .
\]
It need not be used with any chosen splitting
of the complex into its cohomology sheaves.
No compatibility with cup products, Hodge
filtrations or integral structures is asserted.
\end{theorem}

For instance for any list of windings
\(\ell_a\in\mathbb Z^r\), pullback along the
corresponding torus homomorphism, followed by
derived sections, is computed by the cochain
Koszul complex on \(G^\bullet\) for the
commuting cup products by
\(\sum_i\ell_{ai} c_1(L_i)\). Indeed this is
the cellular calculation for local systems on
a product of circles, replacing each exponential
minus one by its nilpotent exponent times an
invertible factor. This statement concerns
pullback of the direct image; it does not impose
base change at a singular fibre.

\begin{proof}
We first retain the module over the equivariant
variables in Section~\ref{subsec:moment-mellin},
then perform its weight regrading before taking
cohomology. We use a second grading \(w\), the
weight, in addition to cohomological degree.
In the following argument on section complexes
we apply \(\bigoplus_w\gr^W_w\) and forget to
weight-graded rational vector spaces. This is
an exact symmetric monoidal functor on mixed
Hodge structures by strictness and the tensor
filtration. We use it on the complexes at a
point, not on perverse sheaves over a varying
base.

\emph{Modules on the Borel bases.}
Take the coefficient objects on \(B_{b,d}\)
from the proof of Theorem~\ref{thm:moment-mellin}.
For the section complexes use cup product
\emph{from the base}, including its coherences.
More explicitly, in the enhancement of
\cite[\S2.1, Theorem~4.1.1(1)--(2)]{TubachCyc}
pullback is symmetric monoidal, so sections,
its right adjoint, are lax symmetric monoidal.
Thus sections with coefficients form modules over
the cochains of the base, compatibly with the
restriction diagrams and morphisms of coefficients.
This applies also to the truncation triangles
of the locally constant coefficients.
After applying the weight functor just specified,
take the filtered colimit over pole stages and
the inverse limit by restriction over \(b,d\).
All the limits over the projective spaces are
degreewise stable on cohomology: the base
cohomology stabilizes and the ordinary
coefficient degrees are uniformly bounded.
This follows as well by taking the finite
truncation tower one quotient at a time.

The limiting base algebra is
\[
         P=\mathbb Q[u,s_1,\ldots,s_r],
               \qquad |u|=|s_i|=(2,2).
\]
Indeed one maps the free commutative algebra on
these even generators to the limit by the
tautological first Chern classes. In rational
complexes this free algebra is polynomial
(the symmetric group coinvariants are exact);
the map is an equivalence by the cohomology of
projective spaces. Here and below the modules
over this algebra may be computed by ordinary
differential graded \(P\)-modules. In particular
all the free-module attachments below use just
the adjunction of extension and restriction of
scalars. Denote by \(\mathcal B\) the resulting
module of loop sections.

Use the tower by ordinary cohomological truncation
of the coefficients over the bases, as in the
finite Borel calculation. Pullback on these
locally constant objects preserves the truncations;
the successive coefficient systems are constant.
In particular after the limits the \(q\)-th
quotient of the tower is the free \(P\)-module
on \(L^q\) placed in bidegree \((q,2q)\), by
purity. Only \(0\le q\le 2N\) occur.
The entire module consequently has a free model
\begin{equation}\label{eq:moment-linear}
      \mathcal B\simeq
       \big(P\otimes L^\bullet,\quad
                         u\Delta+\textstyle\sum_i s_i b_i\big).
\end{equation}
To verify this, attach the quotients in increasing
order of \(q\). An attaching map out of the free
summand into the earlier terms, of degree one
and weight zero, is represented by cycles.
A coefficient of polynomial degree \(a\) landing
on \(L^j\) must satisfy
\[
           j+2a=q+1,\qquad 2j+2a=2q .
\]
Hence \(a=1,j=q-1\). There is no possible term
landing lower, so the map into the immediately
preceding quotient determines the attachment.
That map is precisely the first differential
of the coefficient truncation tower on sections,
the Leray \(d_2\) computed above. One can check
the identification in base degree zero by
restriction to the individual projective lines;
\(P\)-linearity gives all other degrees. This
gives \eqref{eq:moment-linear} by cones, with
the common transgression sign chosen as above.
In particular degeneration alone is not being
used to replace a filtered module by its pages.

\emph{The arc module.}
Write \(\mathcal A\) for the corresponding
module of arcs. It comes with
\(\mathcal A\to\mathcal B\). It is
\[
    \mathcal A\simeq
          \mathbb Q[u]\otimes\gr^W R\Gamma(X,\mathbb Q)
\]
with \(s_i\) acting by the Chern classes of
\(L_i|_X\), where \(\gr^W\) here denotes the
weight functor on complexes. Indeed on arcs
the coefficients compute ordinary cochains
of the associated families
\(\mathbb P^b\times U_d^{\rm B}\).
The map to \(X\) induces an equivalence on
the fibre-rotation part in the limit by the
stable range \(2d\). The tautological lines
pull back to the indicated bundles. To see
this last identification at module level,
use the cochain algebras of these spaces:
the two algebra maps out of a polynomial
algebra are homotopic once the images of the
free generators agree in cohomology of the
specified weights. Here this agreement holds
already on every finite stage.

We spell out the model of the last factor as
a module over \(\mathbb Q[s_1,\ldots,s_r]\).
For \(a=|I|\) take
\[
          R\Gamma(D_I,\mathbb Q)(-a)[-2a]
\]
with the maps of supports to smaller \(I\).
Form the total cofibre of this cube, including
\(R\Gamma(M,\mathbb Q)\) at \(I=\varnothing\).
It computes \(R\Gamma(X,\mathbb Q)\):
purity identifies the nonempty terms with
cohomology supported on \(D_I\) in \(M\);
Mayer--Vietoris for supports, followed by
restriction to the complement, gives the
assertion. The cube uses the maps of support
functors to each other, so is coherent and
linear over the cochains of \(M\). For the
polynomial action choose the classes on \(M\)
before restriction to \(X\).

After taking weight gradeds the cube can be
replaced, as a diagram of modules, by the
cohomology of its terms with zero internal
differentials. Indeed smooth projectivity gives
purity in cohomological degree at each vertex,
the shifts and twists preserving it. For an
explicit functorial replacement in weight \(w\),
truncate the complexes from above at degree \(w\)
and project to their cohomology in that degree.
Both arrows are quasi-isomorphisms, and both
respect the polynomial module structure since
multiplication by \(s_i\) adds two to both
gradings. One can equally take these truncations
in the module category graded by degree minus
weight, where the polynomial algebra is in
degree zero. Thus this operation also respects
all the diagram maps. The resulting arrows
are the ordinary Gysin maps. In the total
cofibre, \(H^b(D_I)\) now lies in bidegree
\[
                   (j,w)=(b+a,b+2a)
\]
by the additional shift \([a]\) in the cube.

\emph{Regrading and completion.}
After tensoring over \(P\) in the derived sense
with \(\mathbb Q[u]\) by \(s_i=0\), and inverting
\(u\), the arc map is an equivalence. In fact
derived reduction is restriction to the source
projective factor. To see this for both modules,
take the restriction at the coordinate point of
each fibre projective space. On each quotient
of the coefficient truncation tower the claim
is ordinary base change of a free module, hence
it holds on the finite tower. Now use the
localized single-source arc isomorphism and
strictness on the cohomology of the Hodge
complexes, with the same degreewise limits as
in Theorem~\ref{thm:moment-mellin}.

For a bigraded module with \(u\) inverted put a
term of bidegree \((j,w)\) in degree
\(k=n+j-w\) and identify it with its translates
by \(u\). This is exact: simply retain one
representative of each orbit of bidegrees,
for example by \(w\bmod 2\). It leaves an
ordinary complex of modules over
\(S=\mathbb Q[t_1,\ldots,t_r]\), \(t_i=s_i/u\).
The operation commutes with reduction by these
variables in the derived sense, by their Koszul
resolution. On applying this operation, the arc
complex is \(G^\bullet\) with \(t_i\) acting
by the indicated cup products, by the support
calculation and the signs of the alternating
cube. For the loop complex, after complexifying,
\eqref{eq:moment-linear},
\eqref{eq:moment-fibre-form} and the maps
\(\beta_q\) give
\[
  \left(\Omega^\bullet(\mathcal Y)[t_1,\dots,t_r],
                    d_{\rm dR}+\sum_i t_i\,d\log z_i\wedge\right)[r]
\]
(up to the common shift sign, removed by alternating
signs on terms). Indeed \(L^q\) is now in degree
\(n-q\), and corresponds to forms of degree
\(n+r-q\).

The two regraded complexes agree after derived
reduction to \(t=0\), hence also after derived
reduction by \((t_i^{d+1}:1\le i\le r)\) for
every \(d\), by the finite filtrations of those
quotients by copies of the residue field.
Pass to the derived inverse limit. For the arc
complex this gives back \(G^\bullet_\mathbb C\):
its terms are finite with nilpotent variable
actions. Explicitly resolve the power quotient
by the Koszul complex; a transition down to a
smaller exponent multiplies the corresponding
negative-degree generator by the difference
power of \(t_i\). All nonempty exterior terms
are thus pro-zero and degree zero is unchanged.
For the loop complex the terms are free before
completion, with ordinary reductions surjecting
at each step. We obtain an equivalence over
\(R=\mathbb C[[t_1,\ldots,t_r]]\)
\[
    G^\bullet_\mathbb C\simeq
     \left(\Omega^\bullet(\mathcal Y)[[t_1,\dots,t_r]],
                    d_{\rm dR}+\sum_i t_i\,d\log z_i\wedge\right)[r].
\]

\emph{Recovering the direct image.}
Put \(\Lambda=\mathbb Q[h_1^{\pm1},\ldots,h_r^{\pm1}]\)
and take the complex of derived sections \(K\)
on the universal cover of \(T\) of the pullback
of \(Rp_*\mathbb Q\). Keep the deck action,
using the convention in which \(h_i\) acts by
positive monodromy. This is a complex of
\(\Lambda\)-modules representing the full direct
image on descent, not just its stalk cohomology.
Indeed use a functorial resolution on the cover.
Evaluation from the constant complex of its
derived sections is equivariant and an equivalence
there: its cohomology sheaves are constant by
Theorem~\ref{thm:moment-torus} and the cover is
contractible. Descend this evaluation.
The complex \(K\) is perfect over \(\Lambda\)
since it has bounded finite-dimensional cohomology
and the Laurent polynomial ring is regular of
finite global dimension. Use a bounded finite
projective representative.

As at the end of the proof of
Theorem~\ref{thm:moment-mellin}, de Rham comparison
with the truncated logarithmic local systems
is compatible with every reduction. At level
\(d\) the cochain complex on the torus is the
Koszul cochain complex on
\(K\otimes_\mathbb Q(R_d\otimes\mathbb C)\)
for
\[
               h_i\exp(-2\pi\mathrm i\,t_i)-1 .
\]
Here \(R_d\) is the truncated rational ring
used there. This calculation applies to the
entire complex by the cellular resolution on
the universal cover, using the projection
formula. With the shift \([r]\) this Koszul
complex maps by its top quotient to
\(K\otimes_\Lambda(R_d\otimes\mathbb C)\)
with \(h_i\mapsto \exp(2\pi\mathrm i\,t_i)\).
It is a quasi-isomorphism: for a free summand
one is dividing successively by Laurent variables
minus units over the coefficient ring, a regular
sequence even with the truncation; then take
direct summands and total complexes. This
quotient map commutes with reduction. Thus the
completed complex just obtained is
\[
              K\otimes_\Lambda R,\qquad
              h_i\longmapsto\exp(2\pi\mathrm i\,t_i).
\]
On the complexified group ring this map is the
flat completion at the augmentation, followed
by an invertible formal change of parameters.
Restriction of scalars recovers \(K_\mathbb C\),
since its cohomology is unipotent and hence
annihilated by a power of the augmentation ideal.

On \(G^\bullet_\mathbb C\) the corresponding
actions are \(\exp(2\pi\mathrm i C_i)\).
Rescaling by powers of \(2\pi\mathrm i\)
according to \(\lfloor w/2\rfloor\) conjugates
them simultaneously to \(\exp(C_i)\), since
\(w=b+2|I|\) is unchanged by the differential
and increases by two under all \(C_i\).
Finally the resulting isomorphism descends in
the sense of existence over \(\mathbb Q\).
Indeed derived Hom between these perfect
complexes commutes with scalar extension,
by the finite projective models. Take a finite
rational span of morphisms whose complex span
contains an isomorphism. Invertibility on all
cohomology groups is a nonempty rational open
condition, so some rational combination works.
Passing to the corresponding complexes of
local systems completes the proof.
\end{proof}

\section{The moving Hodge flag and the Chern submodule}
\label{subsec:vmhs}

We finish Theorem~\ref{intro:family} and prove the remaining
cases in Theorem~\ref{intro:pw-further}. Retain the notation and the
smooth total-space hypothesis
of Theorem~\ref{thm:moment-torus}. We now determine which
directions move the period of the top form, and which
part of each Hodge diamond is forced by the Chern
operators. No reciprocal mirror is required. It matters
here that the completed comparison has a particular
reduction at the origin. An abstract simultaneous Jordan
description would not suffice.

Write \(V^k\) for the rational stalk of \(R^kp_*\mathbb Q\)
at \(1\), with its mixed Hodge structure, and \(F\) for
the Hodge filtration. Even at a singular fibre we use
the stalk, not the cohomology of that fibre. On the
universal cover write
\[
  z_i=\exp(2\pi\mathrm i\,\tau_i),\qquad
  P_\tau:V^k\longrightarrow (R^kp_*\mathbb Q)_z
\]
for forward parallel transport from \(\tau=0\). Put
\(N_i=\log T_i\), \(q=n-k\), and write
\[
 A_X^k=\bigoplus_{d\ge0} A_d,\qquad
 A_d=\gr^W_{2q+2d}H^{q+2d}(X;\mathbb Q).
\]
The notation \(A_d\) is local to the fixed column \(k\).

\begin{theorem}\label{thm:vmhs}
For \(0\le k\le n\),
\begin{equation}\label{eq:vmhs}
    P_\tau^{-1}F_z
          =\exp\Big(-\sum_i\tau_iN_i\Big)F_1 .
\end{equation}
Each \(N_i\) has Hodge bidegree \((-1,-1)\).
Moreover \(F^k V^k_{\mathbb C}\to
\gr^W_{2k}V^k_{\mathbb C}\) is an isomorphism.
There is an identification of \(A_0\otimes\mathbb C\)
with \(F^k V^k_{\mathbb C}\) under which
\[
  \mathbb C[C_1,\ldots,C_r](A_0\otimes\mathbb C)
      \simeq \mathbb C[N_1,\ldots,N_r]F^k V^k_{\mathbb C}
\]
as graded polynomial modules, taking \(C_i\) to \(N_i\)
and placing the generating spaces in degree zero.
On the right degree \(d\) lies in the Deligne space of
type \((k-d,k-d)\); in particular it injects into
\(\gr^W_{2k-2d}V^k_{\mathbb C}\).
\end{theorem}

\begin{proof}
\emph{The flag.}
We recall the torus case of Hain and Zucker
\cite[Theorem~1.6]{HainZucker}, \cite[(4.11)]{HainZuckerGuide},
as in \cite[Remark~2.2 and Theorem~2.3]{EHMW}. To fix our
parallel transport convention, we derive \eqref{eq:vmhs} for
any graded-polarizable admissible variation on \(T\) with
unipotent monodromies. The variations in question have
these properties by Theorem~\ref{thm:moment-torus} and
the mixed Hodge module formalism
\cite[(C1), Theorems~1--2 and Corollary~1]{MomentSaito}.
On a pure weight quotient the invariant space is a Hodge
substructure by evaluation of global flat sections at a
point, a morphism of mixed Hodge structures. Its orthogonal
complement for a polarization is invariant. If nonzero,
it too would have a nonzero invariant vector by commuting
unipotence, an impossibility. Thus each pure quotient is
constant, also for its Hodge filtration by the same
evaluation.

Fix all but one coordinate. By admissibility at both
ends, the relative monodromy filtration exists, and
\(F\) extends in Deligne's canonical extension with
locally free double graded terms for \(F,W\)
\cite[Definition~3.3]{MomentGK}. A lattice if needed
is obtained by taking all translates of a rational
basis: the binomial expansions in the commuting
\(T_i-1\) have bounded denominators. As the graded
monodromies are trivial, the relative filtration
induces on \(\gr_j^W\) the one-step filtration in
degree \(j\), hence equals \(W\) by a splitting of
two filtrations. Thus \(N_i W_j\subset W_{j-2}\).
In the single-valued frame
\(P_\tau\exp(-\sum_i\tau_iN_i)\) the connection has
logarithmic poles with nilpotent residues, so the
extended bundle on this projective line is trivial.
The extended \(F^a\) is a subbundle with trivial
successive weight quotients, by constancy on the
graded terms and local freeness at both ends.
It is trivial since \(H^1(\mathbb P^1,\mathcal O)=0\),
hence constant in this frame. Varying one coordinate
at a time proves \eqref{eq:vmhs}. The minus sign
uses \(P_{\tau+e_i}=P_\tau T_i\).
Griffiths transversality gives \(N_i F^a\subset F^{a-1}\);
thus \(N_i:V^k\to V^k(-1)\) is a morphism of mixed
Hodge structures, giving the bidegree by functoriality
of Deligne's splitting.

\emph{An edge map.}
A general fibre is smooth by dominance and generic
smoothness, and affine. Hence \(W_{2k}V^k=V^k\) and
\(F^{k+1}V^k_{\mathbb C}=0\), by constancy on the
graded terms and the smooth-fibre assertion of
Theorem~\ref{thm:moment-torus}. Put
\(I V^k=\sum N_i V^k\). This is a substructure,
and the quotient is a constant variation by
\eqref{eq:vmhs}. Projection induces an isomorphism
of mixed Hodge structures
\[
   H^r(T,R^k p_*\mathbb Q)
                  \ \simeq\ (V^k/I V^k)(-r):
\]
it is the top cellular quotient on the product of
circles, using their given order. Now the map from
the last Leray column to the abutment gives
\begin{equation}\label{eq:vmhs-edge}
         \theta:V^k(-r)\longrightarrow
                         H^{k+r}(\mathcal Y;\mathbb Q).
\end{equation}
Indeed the terms are zero beyond column \(r\);
thus we first divide by the incoming differentials
and then include the last filtered piece. This is
a mixed Hodge construction: use perverse truncations,
which up to shift are ordinary truncations here since
the direct images are local systems on the smooth
base, and \cite[Corollary~1]{MomentSaito}.

Suppressing the twist,
\[
        \ker\theta\subset W_{2k-1}V^k,\qquad
        F^k(\ker\theta)_{\mathbb C}=0 .
\]
For \(IV^k\) this follows from the bidegree. For
the incoming differentials, the possible sources
are subquotients of Leray terms in total degree
\(k+r-1\). By filtering their coefficient variations
by weight, these terms have a filtration by
subquotients of products of \(H^a(T)\) with constant
graded pieces of \(V^b\), \(a+b=k+r-1\). Hence the
weight is at most \(2(k+r-1)\) and the Hodge index
at most \(k+r-1\). Now apply strictness.

\emph{Reduction of the completed comparison.}
Take the complex isomorphism
\(\Phi:A_X^k\otimes\mathbb C\to V^k_{\mathbb C}\)
in the proof of Theorem~\ref{thm:moment-mellin},
before the final rescaling. Thus
\(N_i\Phi=2\pi\mathrm i\,\Phi C_i\).
Under \eqref{eq:cyclic-Y} for \(U\) with smooth
mirror \(\mathcal Y\), the composite \(\theta\Phi\)
is, up to the common nonzero torus normalization,
\[
    \bigoplus_{j\equiv q\ (2)}
      \gr^W_{j+q}H^j(X;\mathbb C)
            \longrightarrow
    \bigoplus_{j\equiv q\ (2)}
      \gr^W_{j+q}H^j(U;\mathbb C)
\]
induced by pullback. To see this, reduce the
\emph{complex} of \eqref{eq:moment-completed}
modulo all the \(t_i\). On the Borel side this is
restriction to projective frame factors of dimension
zero. The stable pullbacks from \(X\) to the spaces
\(U_d^{\rm B}\) restrict to pullback to \(U\) there,
using the dual-frame identification in that proof.
On the torus side the map of Leray sequences from
the completed row calculation to its stage zero
on the \(r\)-th column is precisely projection of
\(V^k_{\mathbb C}\) to its coinvariants on the second
page. The source is concentrated in that column
from that page onwards. On the abutment the map is
therefore \eqref{eq:vmhs-edge}, without assuming
degeneration at stage zero.

We check that the comparison on the Borel side at stage zero
is precisely the one in \eqref{eq:cyclic-Y} for \(U\).
Write \(\mathcal E\) for the source-rotation coefficient
complex on \(\mathbb P^b\), taking the pole colimit in cohomology.
In total degree \(m\) compare column \(2p\) of Leray with
column \(p\) of the finite \(u\)-window, and set \(l=m-2p\).
A representative from \(\tau_{\le l}\mathcal E\) lifts uniquely
in cohomology to the pair
\((\mathbb P^b,\mathbb P^{p-1})\): on the smaller space this
truncation has no cohomology in degrees \(m-1,m\). Here
\(\mathbb P^{-1}=\varnothing\). Restrict this lift to
\((\mathbb P^p,\mathbb P^{p-1})\). Its value in
\(u^p L^l\) is exactly its Leray leading term, since the pair
has just the \(2p\)-cell and
\(H^{2p}(\mathbb P^b)\to H^{2p}(\mathbb P^p)\) is an isomorphism.
On forgetting the truncation this is the leading term for
the window as well: by \eqref{eq:borel-actions} restriction to
\(\mathbb P^{p-1}\) is reduction modulo \(u^p\), with the same
relative orientation. Changing the lift for the full complex
changes the cell value only by an incoming boundary on passage to
the surviving quotient. This identifies the two edge calculations
on all surviving classes, since Leray representatives exhaust
each filtration step and both filtrations give the weight steps
by strictness. The comparison commutes with shifting by \(u\).
The uniform degree bounds of Section~\ref{sec:cyclic-weights}
therefore give the claim in the Laurent window, in particular
on the ordinary arc summand.

Pullback on \(A_0\) is injective: for each punctured
line bundle the Gysin kernel in degree \(q\) comes
from degree \(q-2\) with twist \((-1)\), of weight
at most \(2q-2\). By Proposition~\ref{prop:cyclic-top}
on \(U\), the \(j=q\) summand on the right is
\(F^{k+r}H^{k+r}(\mathcal Y)\), injecting into the
top weight. Consequently
\[
    \Phi^{-1}(\ker\theta_{\mathbb C})
                \subset\bigoplus_{d>0} A_d\otimes\mathbb C ,
    \qquad
    \theta\Phi(A_0\otimes\mathbb C)
                =\theta(F^k V^k_{\mathbb C}),
\]
the second equality by strictness and the direct
sum by \(j\). Since \(\theta\) is injective on
\(F^k\), that space injects into \(\gr^W_{2k}\);
it surjects as the latter is of type \((k,k)\).
For \(a\in A_0\otimes\mathbb C\) denote by \(v(a)\)
the unique lift in \(F^k\) of \(\theta\Phi(a)\).
This gives the asserted identification of generators.

\emph{The relations.}
For \(|\alpha|=d\) and generators \(a_\alpha\),
compare
\[
       \sum_\alpha N^\alpha v(a_\alpha)
       \quad\text{and}\quad
       (2\pi\mathrm i)^d\Phi
               \Big(\sum_\alpha C^\alpha a_\alpha\Big).
\]
Their difference belongs both to
\(W_{2k-2d-1}\) and to
\(\Phi(\bigoplus_{e>d}A_e\otimes\mathbb C)\),
since \(v(a)-\Phi(a)\in\ker\theta_{\mathbb C}\).
The first sum has Deligne type \((k-d,k-d)\)
and the second lies in \(\Phi(A_d\otimes\mathbb C)\).
Thus either sum vanishes if the other does, by
the respective direct sum decompositions.
This proves the assertion in every degree.
\end{proof}

To apply the theorem, fix just one \(k\). If \(A_X^k\)
is generated by \(A_0\), the graded module of
Theorem~\ref{thm:vmhs} has dimension \(\dim A_X^k\).
By Theorem~\ref{thm:moment-mellin} this is the entire
dimension of \(V^k\). Thus the Deligne decomposition has
only types \((k-d,k-d)\), with multiplicities \(\dim A_d\).
These dimensions are constant in the variation, so at
every smooth fibre \(Y_z\) we have, for \(j=n-k+2d\),
\begin{equation*}\tag{27a}\label{eq:generated-column}
    \dim\gr^W_{n+k-j}H^k(Y_z)
            =\dim A_d
            =\dim\gr^W_{n+j-k}H^j(X).
\end{equation*}
Here we used smooth-fibre base change from
Theorem~\ref{thm:moment-torus}. The same equality for
\(d=0\) holds without any generation assumption, by
the identification of \(F^k\) with the top weight.

\begin{corollary}[A one-sided generation criterion]
\label{cor:vmhs}
Under the hypotheses of Theorem~\ref{thm:vmhs},
if in every column \(A_X^k\) is generated by \(A_0\)
under the Chern operators, every smooth fibre \(Y_z\)
has Hodge--Tate cohomology and
\[
   PW_{Y_z}(h,t,w,p)
         =h^nt^n PW_X(h^{-1}t^{-2},t,p,w).
\]
\end{corollary}
\begin{proof}
Apply \eqref{eq:generated-column} in every column.
The source \(X\) is Hodge--Tate by
Corollary~\ref{cor:family-obstruction}. Substitution
using the affine flag exponents, as in
Corollary~\ref{cor:cyclic-reciprocal}, gives the identity.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:moment-six}]
In the notation of Corollary~\ref{cor:cyclic-reciprocal},
each deleted column satisfies \(a_{jk}=b_{jk}\) by
\eqref{eq:generated-column} at the smooth fibre \(Y\)
over \(1\). Interchanging the two varieties gives the
same assertion for every deleted row. On the remaining
graph the vertex sums of \(a-b\) are still zero, since
they were zero before deletion and the diagonal
\(j+k=n\) was already known. In a forest the edge at a
leaf must then carry zero. Removing such edges successively
proves equality throughout.

For \(n=6\), any row on a cycle must have index at least
four, and all rows on the cycle have the same parity.
Thus the only possible rows are \(4,6\), and likewise for
the columns. The last column \(A_X^6\) is the algebra in
the statement, since \(W_{2d-1}H^{2d}(X)=0\).
Generation by the indicated classes is precisely generation
of this column from \(1\). Its deletion removes the only
possible cycle, as does the deletion of the last row.
\end{proof}

\begin{corollary}[Periods of the top line]\label{cor:vmhs-line}
Let \(R\subset H^{2*}(X;\mathbb Q)\) be the graded
subalgebra generated by \(c_i=c_1(L_i|_X)\), in
degree one. Without any generation hypothesis, the
span of the moving \(F^n\) lines on the universal
cover identifies with \(R\otimes\mathbb C\), under
which the period map is
\[
           \tau\longmapsto
            \Big[\exp\Big(-\sum_i\tau_i c_i\Big)\Big].
\]
In particular, let \(T_0\subset T\) be the connected
subtorus with cocharacter space the kernel of
\((a_i)\mapsto\sum a_i c_i\) over \(\mathbb Q\).
Two marked periods agree modulo deck transformations
exactly when their parameters agree in \(T/T_0\).
The same criterion holds for equality of all the
marked flags together modulo deck transformations.

The locus where \(F^n V^n_{\mathbb C}\) is a rational
line, if nonempty, is one translate of the preimage
of \((T/T_0)_{\rm tors}\). The same alternative
holds separately for rational splitting of \(V^n\)
by weight and for simultaneous rational splitting
of all the \(V^k\). Any two of these loci that are nonempty
coincide. Here the conditions at \(z\)
refer to the transported structures with flag
\(P_\tau^{-1} F_z\). If \(\dim T/T_0>0\), there are
continuum many isomorphism classes of rational mixed
Hodge structures on the middle cohomology of smooth
fibres, and each such class occurs densely.
\end{corollary}

\begin{proof}
In column \(n\) the generating space is the line
of the unit. Its module is \(R\), since products
of \(d\) Chern classes are of weight \(2d\),
the lowest possible weight in degree \(2d\).
Send a polynomial in the \(c_i\) to the same
polynomial in the \(N_i\) applied to a chosen
nonzero vector of \(F^n_1\). Theorem~\ref{thm:vmhs}
gives the claimed model: the exponential values
span by taking derivatives. Their constant and
linear terms give the stated equality test on the
cover, and an integral change of lift accounts
for the deck group. A combination killing the
unit kills the whole cohomology algebra, hence
the corresponding combination of logarithms is
zero in every column by
Theorem~\ref{thm:moment-mellin}.

A rational change of \(\tau\) acts on every flag
by a rational exponential preserving \(W\).
Conversely, if two top lines are rational, choose
generators with the same rational projection to the
one-dimensional \(\gr^W_{2n}\). The difference,
projected to \(\gr^W_{2n-2}\), is
\(-\sum_i(\tau'_i-\tau_i)N_i\) applied to that common
projection. This linear map of the shift is rational
and injective modulo the indicated kernel by
Theorem~\ref{thm:vmhs}. Thus the shift is rational
modulo the complexified kernel. A rational splitting
forces a rational top line since \(F^n\) is just its
top graded step. Consequently each nonempty locus consists exactly
of the translates of any one of its points by the indicated
subgroup. Simultaneous splitting implies middle splitting,
which in turn implies rationality of the top line. The loci
are therefore nested, and two nonempty cosets of the same
subgroup with nonempty intersection are equal.

Finally the rational linear
group is countable, whereas the moving line takes
continuum many values even over a smooth parameter
open. Torsion translates of each parameter are
Zariski dense and the smooth-fibre locus is
constructible containing a dense open. This proves
the final assertion with Zariski density.
\end{proof}

\begin{corollary}[Infinitesimal mirror periods from the Floer map]
\label{cor:period-directions}
Assume the total space \(\mathcal Y\) of the coefficient family
of Theorem~\ref{thm:moment-torus} and its fibre \(Y\) at \(1\)
are smooth. Let \(\mathrm{Per}_{\rm top}\) be the period map of
Corollary~\ref{cor:vmhs-line}, in the coordinates
\(z_i=e^{2\pi\mathrm i\tau_i}\). Use either Floer model on \(X\)
and complexify the maps of Section~\ref{sec:weight-test}.
For \(a=(a_i)\in\mathbb C^r\) put \(c(a)=\sum_i a_i c_i\),
where \(c_i=c_1(L_i|_X)\). Then \(\rho_2^{(1)}(c(a))=0\)
for every \(a\), and
\[
 \ker\!\bigl((d\mathrm{Per}_{\rm top})_0\bigr)
   =\{a\in\mathbb C^r\mid \rho_2^{(2)}(c(a))=0\}.
\]
In particular the rank of this differential is the dimension
of the span of \(\rho_2^{(2)}(c_i)\) in \(H^2(C^-/u^2 C^-)\).
\end{corollary}
\begin{proof}
The \(c_i\) are restrictions of degree-two classes on the
smooth projective \(M\). By functoriality of weights they
belong to \(W_2H^2(X)\). The smooth mirror hypothesis gives
the purity required in Theorem~\ref{thm:weight-test}.
Taking \(j=2\), first with \(p=1\) and then with \(p=2\), gives
\[
  \ker\rho_2^{(1)}=W_2H^2(X;\mathbb C),\qquad
  \ker\rho_2^{(2)}=W_0H^2(X;\mathbb C)=0 .
\]
Thus the first map kills every \(c(a)\) and the second kills
\(c(a)\) precisely when \(c(a)=0\).
To see explicitly where the information lies, use the sequence
\[
  0\longrightarrow C[-2]\xrightarrow{\,u\,} T_2(C)
            \longrightarrow C\longrightarrow0 .
\]
Its connecting map is \(\Delta_{\rm F}\), since the differential
of a constant lift of an ordinary cycle reduces to \(u\delta_1\)
modulo \(u^2\). Exactness thus identifies the kernel of
\(H^2(T_2(C))\to SH^2_\Omega(X;\mathbb C)\) with
\(SH^0_\Omega(X;\mathbb C)/\Delta_{\rm F}SH^1_\Omega(X;\mathbb C)\)
via multiplication by \(u\). This is the space in which the
first correction to the image of \(c(a)\) at \(u=0\) is defined.

In the identification of Corollary~\ref{cor:vmhs-line}, the
period line along \(\tau=sa\) is spanned by
\(1-s c(a)+O(s^2)\). Its derivative sends the generator \(1\)
to \(-c(a)\) modulo \(\mathbb C1\). Since the unit lies in
\(H^0(X)\) and \(c(a)\) lies in \(H^2(X)\), the derivative vanishes
precisely when \(c(a)=0\). This proves the equality of kernels.
The rank assertion follows by applying rank--nullity to the
two maps with common source \(\mathbb C^r\).
\end{proof}

The same comparison detects higher derivatives once we
supply ordinary cup products. We fix the lift of the
projective period to make these derivatives unambiguous.

\begin{corollary}[Relations among higher period derivatives]
\label{cor:period-relations}
Under the hypotheses of Corollary~\ref{cor:period-directions},
choose \(0\ne v\in F^n_1\) and put
\[
             s(\tau)=\exp\Big(-\sum_i\tau_iN_i\Big)v .
\]
For a homogeneous polynomial \(P\) of degree \(d\ge1\)
in \(r\) variables over \(\mathbb C\), put
\(x=P(c_1,\ldots,c_r)\in H^{2d}(X;\mathbb C)\).
Then \(\rho_{2d}^{(d)}(x)=0\) and
\[
\begin{aligned}
 \rho_{2d}^{(d+1)}(x)=0
   &\ \Longleftrightarrow\ x=0
      \ \Longleftrightarrow\ P(N_1,\ldots,N_r)F^n_1=0\\
   &\ \Longleftrightarrow\ 
        \bigl(P(\partial_{\tau_1},\ldots,\partial_{\tau_r})s\bigr)(0)=0.
\end{aligned}
\]
Thus every nonzero product class of degree \(2d\) in the
\(c_i\) first has nonzero continuation image modulo
\(u^{d+1}\).
\end{corollary}
\begin{proof}
Since each \(c_i\) has weight two and cup product
respects weights, \(x\in W_{2d}H^{2d}(X;\mathbb C)\).
For \(j=2d\), Theorem~\ref{thm:weight-test} identifies
the kernels at \(p=d\) and \(p=d+1\) with \(W_{2d}\)
and \(W_{2d-2}=0\), respectively. All earlier truncations
factor through that at \(p=d\). The module identification
of Corollary~\ref{cor:vmhs-line} takes \(x\) to \(P(N)v\).
Since the \(N_i\) commute, the derivative in the display
equals \((-1)^dP(N)v\), proving all the equivalences.
\end{proof}

\subsection{The numerical mirror \texorpdfstring{\(P=W\)}{P=W} identity for threefolds}

In dimension three the lower columns can be determined
even without generation or a reverse mirror construction.

\begin{corollary}[The threefold identity without reciprocity]
\label{cor:pw-threefold}
Let \(n=3\) and suppose the total space \(\mathcal Y\) is
smooth. If \(c_i=c_1(L_i|_X)\) span \(W_2H^2(X;\mathbb Q)\),
every smooth fibre \(Y_z\) is Hodge--Tate and satisfies
\[
   PW_{Y_z}(h,t,w,p)
      =h^nt^n PW_X(h^{-1}t^{-2},t,p,w).
\]
The spanning condition holds in particular for line
bundles generating \(\operatorname{Pic}(M)\) over \(\mathbb Q\).
\end{corollary}
\begin{proof}
By affineness,
\[
             A_X^3=H^0(X)\oplus W_2H^2(X).
\]
The hypothesis gives generation from \(1\), so
\eqref{eq:generated-column} gives the third column.
For \(k\le2\), the term \(d=0\) is already known.
The isomorphism from \(F^k\) to the top weight excludes
any other type \((a,b)\) with \(a\ge k\), and conjugation
on the pure weight quotients excludes \(b\ge k\).
Smoothness of \(Y_z\) requires \(a+b\ge k\). These bounds
leave only \((1,1)\) for \(k=2\), with multiplicity
\(\dim A_X^2-\dim A_0=\dim A_1\) by
Theorem~\ref{thm:moment-mellin}, since \(H^j(X)=0\)
for \(j>3\). Thus \eqref{eq:generated-column} holds in
every column, and the same substitution as in
Corollary~\ref{cor:vmhs} proves the formula.

Finally \(W_2H^2(X)\) is the image of \(H^2(M)\)
by the weight spectral sequence
\cite[Section~3.2]{DeligneCyc}. This quotient is of
type \((1,1)\) by Corollary~\ref{cor:family-obstruction}.
The surjection splits in rational polarizable pure Hodge
structures, for instance by taking the orthogonal
complement of its kernel for a polarization. The Lefschetz
\((1,1)\) theorem therefore lifts a basis of the quotient
to rational divisor classes on \(M\).
\end{proof}

\section{Logarithmic descendants and Fano periods from gravity}
\label{sec:gravity-enumerative}

We prove the equivariant refinement of the Frobenius formula
in Theorem~\ref{intro:enumerative}. It recovers individual
logarithmic curve counts and regularized quantum periods as
coefficients of equivariant operations. The
difficulty with using a differential to read a period is that the
coefficient of the unit disappears. We keep the curve class as a
winding, so the desired output has nonzero differential. We also
show how a single extra circle factor reduces the calculation to
the binary gravity bracket. In the Fano case finitely many
iterations of a single such bracket determine the quantum
period with all numerical curve classes distinguished. If
some maximal boundary on \(M\) is admissible, the same
iterates determine Gromov--Witten theory in every genus.

\subsection{A coefficient for each numerical class}

Let \((M,D)\) be a connected smooth projective pair of dimension
\(n>0\), with reduced simple normal crossings boundary supporting
an ample divisor, a zero-dimensional stratum, and a volume form
with \(\operatorname{div}_M\Omega=-D\). Put \(X=M\setminus D\).
Choose line bundles \(L_1,\ldots,L_r\) giving a basis of
\(N^1(M)_{\mathbb Q}\), and put
\[
 V=L_1^\times|_X\times_X\cdots\times_X L_r^\times|_X,\qquad
 \ell(\beta)=(c_1(L_i)\cdot\beta)_i .
\]
Here \(L_i^\times\) is the complement of the zero section and
\(\beta\) is an integral numerical curve class. Thus \(\ell\)
is injective. In local fibre coordinates \(w_i\) use the volume
\(\Omega_V=\Omega\wedge\bigwedge_i d\log w_i\), independent of
the frames. Compactify by the product over \(M\) of the projective
line bundles, adding the zero and infinity sections and the inverse
image of \(D\). The volume has precisely these simple poles. The
sum of the section divisors is relatively ample, so adding a large
multiple of the pullback of an ample boundary gives positivity.
The zero-dimensional strata lift to zero-dimensional strata.

Write \((p,a)\) for a contact label on this pair. Here \(p\)
is a contact label on \((M,D)\), including its stratum component,
and \(a\in\mathbb Z^r\) records fibre orders, positive at zero.
We use complex coefficients. Denote by \(x_{p,a}\) the unique
lift of \(\vartheta_{(p,a)}\) to negative cyclic loop cohomology
\(LH^{0,-}_{S^1,\Omega_V}(V)\). Indeed loop cohomology is nonnegative by the contact
description, so the first Gysin sequence makes reduction an
isomorphism in degree zero. On the Floer side use the corresponding
marked classes under Theorem~\ref{thm:eq-general}. In either theory
let \(\omega_V\) be the lift of the volume class by the equivariant arc map and put
\[
 {\mathcal D}_V(f)=g_2(\omega_V,f),\qquad
 b_{p,a}={\mathcal D}_V(x_{p,a}).
\]
By Theorem~\ref{thm:reconstruct} the \(b_{p,a}\) for \((p,a)\ne(0,0)\)
form a basis of \(\operatorname{im}{\mathcal D}_V\), in degree
\(n+r-1\). Write \([b_{p,a}]\) for coefficient extraction on
this image. Rescaling the volume class rescales the output and
its basis together.

For \(d\ge2\), let \(L_\beta(p_1,\ldots,p_d)\) be the genus-zero
logarithmic point descendant of \((M,D)\), with the indicated
ordered nonzero contacts, one output of contact zero and numerical
class \(\beta\). Thus one integrates
\(\operatorname{ev}_{\rm out}^*[\mathrm{pt}]\,
\psi_{\rm out}^{d-2}\) against the virtual class of basic stable
logarithmic maps, summing over curve classes of the given numerical
class. The class \(\psi_{\rm out}\) is the first Chern class of the
cotangent line at the output. Write \(N_{p,q}^{s,\beta}\) for
the \(Q^\beta\vartheta_s\)-coefficient of
\(\vartheta_p\vartheta_q\) in the Gross--Siebert algebra with
numerical variables \(Q^\beta\).

\begin{theorem}[Curve coefficients of gravity]\label{thm:gravity-descendant}
For a nonzero effective numerical class \(\beta\) one has
\begin{align}
 L_\beta(p_1,\ldots,p_d)
 &= [b_{0,-\ell(\beta)}]\,
     g_{d+1}(\omega_V,x_{p_1,0},\ldots,x_{p_d,0}),
       \label{eq:gravity-log}\\
 N_{p,q}^{s,\beta}
 &= [b_{s,-\ell(\beta)}]\,
     g_3(\omega_V,x_{p,0},x_{q,0}).
       \label{eq:gravity-punctured}
\end{align}
The second identity also holds for \(\beta=0\) and \(s\ne0\).
Both formulas hold in negative cyclic loop cohomology and in
negative equivariant symplectic cohomology, with no smoothness assumption on the loop mirror.
\end{theorem}

\begin{proof}
Use the degree-zero reduction isomorphism, denoting the lift of
a loop cohomology class \(f\) by \(\widehat f\). By definition of the
operations,
\[
 g_{d+1}(\omega_V,\widehat f_1,\ldots,\widehat f_d)
    ={\mathcal D}_V\bigl(\widehat{f_1\cdots f_d}\bigr).
\]
Indeed both sides are the connecting map of the negative cyclic Gysin sequence applied
to the product of the volume class in loop cohomology with the \(f_i\).
This identity requires no multiplication on negative cyclic loop cohomology.

By the winding isomorphism of \cite[Theorem~8.1]{ILMCyc},
the numerical theta algebra after \(Q^\gamma\mapsto Z^{-\ell(\gamma)}\)
and scalar extension to \(\mathbb C[\mathbb Z^r]\) is the
degree-zero loop cohomology algebra of \(V\), with
\(Z^a\vartheta_p\mapsto\vartheta_{(p,a)}\).
In particular the sign is fixed by the rule that the output
winding is the sum of the input windings minus the degree on
the projected curve. The coefficient of
\(\vartheta_{(s,-\ell(\beta))}\) in the product in loop cohomology is
therefore the single \(Q^\beta\vartheta_s\)-coefficient, by
injectivity of \(\ell\). The sums for fixed inputs are finite.
For \(s=0\) this coefficient is the point descendant by
\cite[Theorem~E(iv)]{ILMCyc}. Applying \({\mathcal D}_V\)
discards only \((0,0)\), which is excluded in the statements.
The comparison transports this computation by
Theorems~\ref{thm:eqgravity} and~\ref{thm:eq-general}.
\end{proof}

\subsection{Fano periods}

Suppose in addition that \(M\) is Fano. For the simple contacts
\(e_i\) along the irreducible components \(D_i\), set
\(\mathcal W=\sum_i x_{e_i,0}\). For \(m=-K_M\cdot\beta\ge2\)
put
\[
 n_\beta=\int_{[\overline{\mathcal M}_{0,1}(M,\beta)]^{\rm vir}}
        \operatorname{ev}^*[\mathrm{pt}]\,\psi^{m-2},
\]
again summing over homology classes above \(\beta\).
These invariants use ordinary stable maps to the compact variety.

\begin{corollary}[A gravity formula for the quantum period]
\label{cor:gravity-period}
The regularized coefficient in numerical class \(\beta\) is
\begin{equation}\label{eq:gravity-period}
 m!\,n_\beta=[b_{0,-\ell(\beta)}]\,
       g_{m+1}(\omega_V,\underbrace{\mathcal W,\ldots,\mathcal W}_{m}).
\end{equation}
Thus \(1+\sum_{\beta:\,m\ge2}m!\,n_\beta\,t^m\) is computed by
the indicated operations on the affine variety \(V\).
\end{corollary}

\begin{proof}
The classwise period identity of Johnston
\cite[Theorem~1.1, Definition~5.2 and the proof in \S5]{Johnston}
identifies \(m!\,n_\beta\) with the coefficient of
\(Q^\beta\vartheta_0\) in \((\sum_i\vartheta_{e_i})^m\);
see also \cite[\S2.1]{EMS} for the passage to numerical classes.
Here the given pair is already log smooth and anticanonical.
Expanding in ordered contacts and applying
\eqref{eq:gravity-log} gives the formula.
\end{proof}

In Johnston's formula the period is a unit coefficient in a
product of theta functions. In \eqref{eq:gravity-period} it is a coordinate
of a class annihilated by \(u\), since \(ue_-=0\). Inverting
\(u\) kills this output. The input markings on the Floer side
include the theta labels supplied by the comparison.

\subsection{Using only the binary bracket}

\begin{corollary}\label{cor:binary-curve}
With the linear external-product maps and the indicated markings,
the binary gravity bracket on \(V\times\mathbb C^*\) suffices to
recover all coefficients above.
\end{corollary}
\begin{proof}
On \(\mathbb C^*\) write \(z\) for the degree-zero winding-one
class and \(\eta\) for the arc class in degree one of circle
period one. Use their lifts to negative cyclic loop cohomology, the
second obtained by the arc map. Define linear maps from
\(LH^0_{\Omega_V}(V)\) to negative cyclic loop cohomology of
the product by
\[
 J(f)=\widehat f\boxtimes\widehat\eta,\qquad
 K(f)=\widehat f\boxtimes\widehat z .
\]
Here \(\boxtimes\) is the external cup map of
Theorem~\ref{thm:kunneth}, composed with the map to the derived
completion. Its reduction is the external product in loop cohomology, so
\(K\) is injective. For the Floer version transport these linear
maps by the circle comparisons on the factors and the product.

In the symmetric gravity convention,
\[
                         g_2(J(f),K(g))=K(fg).
\]
Indeed both sides have degree zero, where reduction is injective.
By \eqref{eq:gysin-factor-rotation} and the BV K\"unneth formula
\cite[Theorem~14.1]{LM}, reduction on the left gives
\(\Delta((fg)\boxtimes\eta z)=(fg)\boxtimes z\):
\(\Delta(fg)=0\) by degree and \(\Delta(\eta z)=z\).
Since \(J(f)\) has degree one, the sign for the Lie bracket is
positive. Starting with \(K(1)\) and successively bracketing
on the left with \(J(f_i)\) gives \(K(f_1\cdots f_d)\).
Taking its coordinates in the basis \(K(\vartheta_{(s,a)})\)
of \(\operatorname{im}K\) proves the assertion.
\end{proof}

For the numerical period, one can fix the left input once and
for all. Suppose \(M\) is Fano and choose the \(L_i\) to give
a basis of the free divisor lattice. Write
\[
 c_1(TM)=\sum_{i=1}^r a_i c_1(L_i),\qquad
 b=\dim H^{\rm even}(M;\mathbb C),\qquad N=b(2b-1-n).
\]
The equality is taken modulo torsion. With independent variables
\(q_1,\ldots,q_r\) put \(q^w=\prod_i q_i^{w_i}\) and set
\[
 P(T,q)=1+\sum_{\beta:\,m(\beta)\ge2}
          n_\beta T^{m(\beta)}q^{\ell(\beta)},\qquad
 m(\beta)=-K_M\cdot\beta=a\cdot\ell(\beta).
\]
We use \(W_0=p_-(\mathcal W)=\sum_i\vartheta_{(e_i,0)}\)
in \(LH^0_{\Omega_V}(V)\), the domain of \(J\) and \(K\).

\begin{corollary}[Finite determination by one binary operator]
\label{cor:binary-finite}
Given \(n,b,r,a\), start with \(v_0=K(1)\) and form
\[
          v_{m+1}=g_2(J(W_0),v_m),\qquad 0\le m<N .
\]
The resulting vectors in the marked basis
\(K(\vartheta_{(s,w)})\) determine \(P(T,q)\) in every degree,
in either theory. This requires no smoothness or spectral
hypothesis on the mirror.
\end{corollary}

\begin{proof}
The identity in the proof of Corollary~\ref{cor:binary-curve}
gives \(v_m=K(W_0^m)\) by induction. For zero base contact the
winding is the negative of the degree vector of the curve.
The classwise period identity used in
Corollary~\ref{cor:gravity-period} therefore gives
\[
 [T^m]P(T,q)=\frac{1}{m!}\sum_{w\in\mathbb Z^r}
     [K(\vartheta_{(0,w)})]\,v_m\,q^{-w}
                 \qquad (2\le m\le N).
\]
Indeed a term at \(w\) comes from a class with
\(\ell(\beta)=-w\) and \(m(\beta)=m\), by balancing against
the \(D_i\) and summing over \(i\). There is at most one such
numerical class. The constant and linear coefficients are \(1\)
and \(0\). These are precisely the Laurent coefficients through
order \(N\) for the divisor list \((c_1(L_i))_i\) in
\cite[Theorem~5.1]{EMS}, which determines the rest of the series.

The spaces on which one needs coordinates can be bounded
in advance. On the compactification of \(V\) by projective lines
with projection \(\pi\) use the sum of the zero and infinity
sections plus \(k\pi^*D\) for \(k\) sufficiently large. Write
\(F_j A_V\) for the contact filtration in degree-zero loop cohomology for
this ample divisor. The simple inputs of \(W_0\) have weight
\(k\), so \(W_0^m\in F_{mk}A_V\) by filtered fusion.
Thus it suffices to know the indicated operator on
\(K(F_{(N-1)k}A_V)\) with values in \(K(F_{Nk}A_V)\).
Both spaces have finite marked bases by the contact description.
\end{proof}

The windings give the period with respect to a full divisor
basis. This allows us to use an admissible boundary even
when it differs from the one defining \(V\). Recall that a
maximal anticanonical boundary is admissible if its loop mirror
is smooth and for some choice of nonzero weights the critical
scheme of the weighted sum of the simple theta functions is
reduced and these functions separate its points
\cite[\S1.1]{EMS}.

\begin{corollary}[Gromov--Witten theory from one binary operator]
\label{cor:binary-closed}
Under the hypotheses of Corollary~\ref{cor:binary-finite},
suppose that some maximal anticanonical boundary \(D'\) on
\(M\) is admissible. In either theory the same finite sequence of
marked vectors determines the Poincar\'e pairing, all stable
Gromov--Witten classes in cohomology and all numerical descendants
in every genus, by numerical curve class. If the classes of
the components of \(D'\) are given in the chosen divisor basis,
it also determines the integral lattice of initial classes,
its signed pairing and its map to absolute period germs for
\(D'\) on compatible logarithmic sheets at \(\chi=1\).
\end{corollary}

\begin{proof}
Corollary~\ref{cor:binary-finite} recovers \(P(T,q)\) from
the coordinates of the iterates at zero base contact. We
apply the argument in the proof of \cite[Corollary~21.9]{EMS}
starting with this numerical period.

Put \(c=c_1(TM)\). For \(D'\) the marked Jacobian comparison
\cite[\S3.1]{EMS} gives vanishing of odd cohomology and
identifies quantum multiplication by \(c\) with multiplication
by the weighted potential on its critical scheme. Near a
reduced separating fibre, the critical points vary holomorphically.
The derivative of each critical value with respect to a weight
is the corresponding simple theta function at that point,
since the differential along the mirror vanishes. Thus the
gradients of the critical values are pairwise distinct.
A perturbation makes the values pairwise distinct
\cite[proof of Lemma~17.2]{EMS}. Hence multiplication by \(c\)
has simple spectrum somewhere in the full divisor parameter
space. The basis used for \(V\) covers this space, so
\cite[Theorem~5.1]{EMS} recovers the marked cup and small
quantum products from the coefficients through order \(N\).

It remains to determine the scale of the pairing without
choosing \(D'\). Normalize the top-degree functional by
\(\int_0 c^n=1\), extending it by zero in other degrees.
The actual pairing is the cup pairing for \(\int_0\) multiplied
by \(d=\int_M c^n\). Choose a point \(\tau\) of simple spectrum
on the logarithmic cover and an admissible phase. Along
\(\tau+c\log t\) the recovered quantum connection and provisional
pairing determine the sectorial solutions normalized to have
leading vectors of square length one, up to signs and order.
Let \(\mathscr A^0\) be the integral span of their initial classes.
With the actual pairing this construction gives the lattice
\(\mathscr A\) common to all admissible boundaries
\cite[Theorem~19.1 and Corollary~19.2]{EMS}. Rescaling the
leading vectors gives \(\mathscr A^0=\sqrt d\,\mathscr A\).
The degree-zero component on \(\mathscr A\) is integral by its
interpretation as pairing with the compact torus, and the
positive thimble realizes \(1\)
\cite[Theorems~18.1 and~21.5]{EMS}. Consequently
\[
             \{[\alpha]_0:\alpha\in\mathscr A^0\}
                         =\sqrt d\,\mathbb Z .
\]
The square of the positive generator gives \(d\). The final
assertion of \cite[Theorem~5.1]{EMS} now recovers the pairing
and the stated Gromov--Witten data.

Finally, given the classes \([D'_i]\), replace each
\(q^{\ell(\beta)}\) in \(P(T,q)\) by
\(\prod_i\lambda_i^{D'_i\cdot\beta}\) and sum equal monomials.
By \cite[Theorem~2.1]{EMS} the coefficient of \(T^m\) times
\(m!\) is the \(m\)-th weighted moment for \(D'\) at \(\chi=1\).
Theorem~E\textup{(ii)} of \cite{EMS} gives the integral period data.
\end{proof}

\begin{corollary}[Equal weights]\label{cor:binary-diagonal}
Let \(M\) be Fano in the setup of this section. Suppose the
loop mirror \(Y\) of \(X\) is smooth and the critical points
of \(W_{\mathbf 1}=\sum_i\vartheta_{e_i}\) are nondegenerate
with pairwise distinct critical values. Use \(J,K\) of
Corollary~\ref{cor:binary-curve} with \(X\) in place of \(V\).
Given \(n,b\), start with \(K(1)\) on \(X\times\mathbb C^*\)
and iterate
\[
     v_0=K(1),\qquad v_{m+1}=g_2(J(W_{\mathbf 1}),v_m),
                  \qquad 0\le m<N=b(2b-1-n).
\]
In either theory retain only the coefficient of \(K(1)\) in
each of \(v_1,\ldots,v_N\) in the basis \(K(\vartheta_p)\).
These \(N\) numbers determine
the graded rational cohomology with unit, cup product,
Poincar\'e pairing and small quantum product, with only
\(c_1(TM)\) marked, and all stable Gromov--Witten classes
and numerical descendants in every genus by numerical curve
class. They also determine the integral period lattice and
its signed pairing, with the absolute period map restricted
to equal weights on compatible logarithmic sheets at \(\chi=1\).
\end{corollary}
\begin{proof}
The external product calculation of
Corollary~\ref{cor:binary-curve} gives \(v_m=K(W_{\mathbf 1}^m)\).
Its coefficient at \(K(1)\) is precisely the unit coefficient
of \(W_{\mathbf 1}^m\). These are the ordinary moments through
order \(N\) required in \cite[Corollary~21.8]{EMS}, which
gives all the assertions.
\end{proof}

\subsection{Two calculations}

For \(\mathbb P^n\) with its coordinate boundary take
\(L_1=\mathcal O(1)\). On the open torus use the section cutting
out the zeroth hyperplane as frame. In the winding lattice of
\(V\simeq(\mathbb C^*)^{n+1}\) the inputs of \(\mathcal W\)
have vectors \((e_i,0)\) for \(1\le i\le n\) and
\((-\sum_{i=1}^n e_i,-1)\) for the zeroth hyperplane:
the chosen frame has a simple zero there. Here \(e_i\) in
the vectors are standard lattice vectors. To reach \((0,-k)\)
one needs exactly \(k\) copies of each input. Torus multiplication
adds windings, so for \(k\ge1\) the coefficient of the gravity
operation is \(((n+1)k)!/(k!)^{n+1}\). This gives the familiar
\(n_{k[\mathrm{line}]}=1/(k!)^{n+1}\).

For a non-toric example blow up \(\mathbb P^2\) at four general
points. Write \(H\) for the pullback of a line, \(E_i\) for the
exceptional curves and \(L_{ij}=H-E_i-E_j\) for the corresponding
strict transforms. Use the anticanonical pentagon
\((E_1,L_{12},E_2,L_{23},L_{14})\) and take the five boundary
bundles for the \(L_i\). Their intersection matrix is the adjacency
matrix of the pentagon minus the identity, of determinant one.
Let
\[
 F=2H-E_1-E_2-E_3-E_4,\qquad F'=H-E_1,\qquad
 \beta=bF+cF',\quad b,c\ge0,\quad s=b+c>0 .
\]
Then \(\ell(\beta)=(s,0,b,c,0)\). The coefficient of
\(b_{0,-\ell(\beta)}\) for the ordered simple contacts with these
multiplicities is
\[
                   L_\beta(e_1^s,e_3^b,e_4^c)=\binom{s}{b},
\]
where powers in the list denote repetitions. To see this, balancing
against each boundary component forces the unit output to have
exactly this numerical class, so one can compute its coefficient
after setting all curve variables to one. Under the marked
identification of \cite[Example~9.1]{LFP}, the theta products
of Gross, Hacking and Keel \cite[Example~3.7, (3.2), and
Example~6.12]{GHK} specialize to
\(y_{i-1}y_{i+1}=1+y_i\). Positive-degree monomials on an
edge have zero unit coefficient \cite[\S10.1]{EMS}. Thus
\[
 y_1^s y_3^b y_4^c=(1+y_2)^b(1+y_5)^c .
\]
In \(y_2^j y_5^k\) replace each pair by \(1+y_1\). If \(j\ne k\)
the remaining terms are supported on an edge with positive degree.
If \(j=k\), the unit occurs once. Summing gives
\(\sum_j\binom bj\binom cj=\binom{s}{b}\).
There are \((2s)!/(s!\,b!\,c!)\) orderings. Formula
\eqref{eq:gravity-period} therefore yields
\[
 \left\langle\psi^{2s-2}[\mathrm{pt}]\right\rangle_{0,1,bF+cF'}
                         =\frac{1}{(b!)^2(c!)^2}.
\]
For \(b=c=1\) the ordered logarithmic coefficient is two,
the regularized coefficient is \(24\), and the ordinary
descendant equals one.

\section{A finite amount of equivariant data for a Fano variety}
\label{sec:finite-gravity}

We prove Theorem~\ref{intro:finite-gravity}. The winding formula of
Section~\ref{sec:gravity-enumerative} reads a prescribed class on
the torus bundle. Here we stay on \(X\) and keep the degrees
against the boundary components. We first bound the contact
orders needed to compute a prescribed number of moments. When
the boundary intersections are connected we can instead find
equations of the loop mirror and recover the trace from them. In
this case the contact bound depends only on the dimension.

\subsection{A bounded multiplication calculation}
Suppose \(M\) is Fano and \(D\) is a reduced simple normal crossings
anticanonical divisor with a zero-dimensional stratum. Keep the
volume and connectedness assumptions of Section~\ref{sec:rec-gravity}.
Use the ample polarization \(D\), giving every component weight one.
In \(A=LH^{0,-}_{S^1,\Omega}(X;\mathbb C)\) use the contact subspaces \(F_sA\) of Section~\ref{sec:eqgravity}.
They have bases the negative cyclic lifts of the theta classes of weight
at most \(s\). Indeed reduction is an isomorphism in degree zero
on each stage and on the colimit by connectivity, so this follows
from the theta basis in loop cohomology \cite[Theorems~1.5--1.7]{LM}.
Let \(\epsilon\) denote extraction of the unit coefficient,
\(E_s=F_sA\cap\ker\epsilon\), and \(\theta_i\) the lifted simple
contacts. All these data are linear markings. On the symplectic
side use the contact-filtered comparison to supply them.
The following statement uses the images in the full groups.

\begin{proposition}\label{prop:bounded-multiplication}
For \(N\ge1\), suppose given \(F_sA\) for \(s\le N\), with
\(1,\epsilon|_{F_NA},\theta_i\), and the maps from \(F_NA\)
to \(LH^{n-1,-}_{S^1,\Omega}(X)\) given by
\[
    \mathcal D(v)=g_3(\omega,1,v)=g_2(\omega,v),\qquad
    T_i(v)=g_3(\omega,\theta_i,v).
\]
These data determine multiplication by every \(\theta_i\) on
\(F_{N-1}A\), and hence every moment
\(\epsilon((\sum_i\lambda_i\theta_i)^m)\) for \(m\le N\).
In this statement one may replace the common target by the span
of the displayed images, or apply reduction \(p_-\) to all the maps.
\end{proposition}

\begin{proof}
There are at least two linearly independent \(\theta_i\).
For \(n\ge2\) use two components at a deepest stratum. In
dimension one the degree formula \(2g(M)-2+\#D=0\) gives two
punctures. Fix \(v\in F_{N-1}A\). Since \(\theta_i v\in F_NA\)
and \(T_i(v)=\mathcal D(\theta_i v)\), Theorem~\ref{thm:reconstruct}
gives a unique preimage of \(T_i(v)\) in \(E_N\), namely
\[
 m_i(v)=(\mathcal D|_{E_N})^{-1}T_i(v)
       =\theta_i v-c_i(v)1,\qquad c_i(v)=\epsilon(\theta_i v).
\]
We know \(m_i(v)\) by linear algebra. To recover \(c_i(v)\)
choose \(j\ne i\). Both \(m_i(v)\) and \(m_j(v)\) are allowed
inputs for the given ternary brackets. In their common target
we obtain
\[
 \begin{aligned}
 T_i(m_j(v))-T_j(m_i(v))
   &=\mathcal D\bigl(\theta_i(\theta_jv-c_j(v)1)
                      -\theta_j(\theta_iv-c_i(v)1)\bigr)\\
   &=c_i(v)\mathcal D(\theta_j)-c_j(v)\mathcal D(\theta_i).
 \end{aligned}
\]
The cubic terms cancel by associativity and commutativity.
The two simple classes are independent modulo the unit, so
their images under \(\mathcal D\) are independent. The
coefficient along \(\mathcal D(\theta_j)\) gives \(c_i(v)\).
This coefficient comparison \cite[Remark~2.9]{FR} recovers
\(\theta_i v\) within the contact bound since \(m_i(v),m_j(v)\in F_NA\).
Starting with \(1\), the \(m\)-th multiplication uses an input
in \(F_{m-1}A\), giving the asserted moments for \(m\le N\).
The same calculation after reduction works because
\(\ker(p_-\mathcal D)=\mathbb C1\) by the proof of
Theorem~\ref{thm:reconstruct}.
\end{proof}

The bound applies to a finite list of vectors even if the
equivariant groups are infinite dimensional. The reduction option
also clarifies what part of the equivariant theory is being used:
these particular coefficients are already visible after reducing
the gravity outputs. The weight test of Section~\ref{sec:weight-test}
instead uses successive powers of \(u\).

\subsection{Consequences of the period reconstruction theorem}
Put \(b=\dim H^{\rm even}(M;\mathbb C)\) and \(N=b(2b-1-n)\).
For an effective numerical class \(\beta\) let
\(\nu_i(\beta)=D_i\cdot\beta\), \(m(\beta)=-K_M\cdot\beta\).
In the notation of Corollary~\ref{cor:gravity-period}, use the
weighted period
\[
 \Pi(T,\lambda)=1+
   \sum_{m(\beta)\ge2} n_\beta\,T^{m(\beta)}
                       \prod_i\lambda_i^{\nu_i(\beta)} .
\]
Two numerical classes with the same boundary degrees contribute
to the same Laurent monomial.

We recall the integral data under the smoothness and critical
point hypotheses of \cite[Theorem~E]{EMS}. At the trivial curve
character \(\chi=1\)
and for large positive \(R\), a relative cycle in
\[
 H_n(Y,\{\operatorname{Re}W_\lambda\ge R\};\mathbb Z),
                 \qquad W_\lambda=\sum_i\lambda_i\theta_i,
\]
gives a solution of the quantum connection by integration
against the decaying exponential. Its initial class at large
radius lies in \(H^*(M;\mathbb C)\). The integral cycles give
a lattice \(\mathscr A\) of such classes, with the signed
intersection pairing \(S\) obtained by continuing the second
cycle through a clockwise half-turn. Cutting at \(W_\lambda=R\)
and suspending by a circle in each conic fibre gives an absolute
cycle on the local mirror
\[
        \{uv=R-W_\lambda\}\subset\mathbb C^2\times Y .
\]
Its period is the integral of \(d\log u\wedge\eta\), where
\(\eta\) is the chamber-normalized mirror volume. To take germs
at infinity one chooses compatible branches of the logarithms
in the two period problems.

\begin{corollary}[Finite gravity data]\label{cor:finite-gravity}
Given \(n,b\), the data in Proposition~\ref{prop:bounded-multiplication}
for this \(N\) determine \(\Pi(T,\lambda)\) in all degrees.
Suppose further that \(Y\) is smooth and, for some choice of
weights with every \(\lambda_i\ne0\), the critical scheme of \(\sum_i\lambda_i\theta_i\)
is finite and reduced and the tuples \((\theta_i(y))_i\) distinguish
its points. Then the same data determine the graded rational
cohomology with its unit, the classes \([D_i]\), the cup product,
the Poincar\'e pairing and the small quantum product up to unique
marked graded isomorphism. Under this identification they also
determine the lattice \(\mathscr A\), its pairing \(S\) and its
map to absolute period germs at \(R=\infty\) on compatible
logarithmic sheets at \(\chi=1\). They determine all stable
Gromov--Witten classes in cohomology and all numerical descendants
in every genus, by numerical curve class.

For smooth \(Y\) the hypothesis on the critical scheme and
separation holds automatically if \(n=2\), or if \(D\) has
exactly \(n\ge2\) components and the intersection of each
nonempty proper subset of them is connected.
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:bounded-multiplication} we recover
\(\epsilon(W_\lambda^m)\) for \(0\le m\le N\) as polynomials
in the independent variables \(\lambda_i\). Indeed the
\(m\)-th multiplication starts with an element of \(F_{m-1}A\),
so all the required multiplications are among those recovered
by the proposition. By \cite[Theorem~2.1]{EMS},
\[
                [T^m]\Pi(T,\lambda)
                      =\frac{\epsilon(W_\lambda^m)}{m!}.
\]
Since \(\sum_i[D_i]=c_1(TM)\), the divisor list \(([D_i])_i\)
with every coefficient one satisfies the hypotheses of
\cite[Theorem~5.1]{EMS}. The resulting truncation therefore
determines the full weighted period.

Under the additional hypotheses \(D\) is an admissible maximal
boundary in the sense of \cite[\S1.1]{EMS}. Our \(b\) is the
even Betti sum in \cite[Theorem~E]{EMS}, and
Proposition~\ref{prop:bounded-multiplication} supplies all
the required moments, including every coefficient in the
independent boundary weights. Theorem~E\textup{(i)--(iii)}
of \cite{EMS} therefore gives the asserted reconstruction,
with numerical curve classes identified as covectors on the
recovered \(H^2(M;\mathbb Q)\). In the two cases stated at
the end of the corollary, \cite[Theorem~9.1]{EMS} gives the
required reduced separating fibre for smooth \(Y\).

We spell out why this application requires no extra intersection
number. The marked products recovered in \cite[Theorem~8.1]{EMS}
determine \(c=\sum_i[D_i]\) and the provisional functional
\(\int_0\) which vanishes outside top degree and satisfies
\(\int_0 c^n=1\). The actual pairing is the resulting cup
pairing multiplied by \(V=\int_M c^n\). At general positive
weights the moments determine the value of the positive minimum
of the potential. Section~21.4 of \cite{EMS} uses the recovered
quantum connection and the provisional pairing to determine,
up to sign, the initial class \(\mathcal A^0_{p,\pm}\) of the
sectorial solution normalized at that minimum \(p\).
Changing from the actual pairing to the provisional one
multiplies the normalized class by \(\sqrt V\) up to sign.
The initial class of the geometric thimble has degree-zero
component \(1\) up to the sign of the orientation
\cite[Theorem~21.5]{EMS}. Consequently
\[
                    V=\bigl([\mathcal A^0_{p,\pm}]_0\bigr)^2 .
\]
This supplies the scale needed in \cite[Theorem~8.1]{EMS}
from the same data. With the actual pairing, the corresponding
sectorial normalizations at all eigenvalues give a basis whose
integral span is \(\mathscr A\) by \cite[Theorem~19.1]{EMS}.
The orientation signs do not
affect this span. For \(\alpha,\beta\in\mathscr A\), put
\(\alpha^\vee=\sum_j(-1)^j\alpha_{2j}\) in cohomological
degrees \(2j\). The pairing is given by \cite[Theorem~18.1]{EMS} as
\[
 S(\alpha,\beta)=(2\pi\mathrm i)^{-n}
                  \int_M \alpha^\vee e^{\pi\mathrm i c}\beta .
\]
The exponential periods of these classes give their absolute
periods by the residue formula of \cite[Theorem~20.1, Lemma~20.2 and \S21.4]{EMS}.
This conclusion requires no
identification of \(\mathscr A\) with a Gamma framing of
topological \(K\)-theory. The bound on the input is finite.
The recovery of the scale uses analytic asymptotics and gives
no bound on the steps needed to evaluate the sectorial limits.
\end{proof}

\subsection{A smaller contact bound for connected intersections}

The proof of Corollary~\ref{cor:finite-gravity} uses only the
scalar moments once they have been computed. The intermediate
vectors carry more information. A linear dependence among them
gives an equation of \(Y\) directly. We use this to obtain a
bound in terms of the incidence of the boundary components.

Let \(\Delta_D\) be the simplicial complex whose faces are the
sets \(J\) for which \(\bigcap_{i\in J}D_i\ne\varnothing\).
A \emph{minimal nonface} is a set outside \(\Delta_D\) all of
whose proper subsets are faces. Fix an integer \(h\ge1\) bounding
the sizes of the minimal nonfaces. One can always take \(h=n+1\),
since every face has at most \(n\) vertices.

\begin{theorem}[Finite determination from the boundary intersections]
\label{thm:connected-gravity}
Suppose every nonempty intersection of components of \(D\) is
connected. The data of Proposition~\ref{prop:bounded-multiplication}
with \(N=h\) determine the filtered algebra \(A\) with its simple
functions, the unit coefficient \(\epsilon\) on all of \(A\), and
the entire weighted period \(\Pi(T,\lambda)\). Thus contact
\(h\) suffices for the variable input of every map, even for
singular \(Y\). In particular the common bound \(n+1\)
requires no incidence list.

If \(Y\) is smooth, the same data give all the conclusions of
Corollary~\ref{cor:finite-gravity}, including the integral and
all-genus assertions.
\end{theorem}

\begin{proof}
\emph{Equations from vectors.}
Let \(B=\mathbb C[X_i\mid D_i\subset D]\) have the total degree
filtration and let \(\rho:B\to A\) send \(X_i\) to \(\theta_i\).
Proposition~\ref{prop:bounded-multiplication} computes the map
\[
               B_{\le h}\longrightarrow F_h A,\qquad
               X^\alpha\longmapsto\theta^\alpha .
\]
Indeed one starts with \(1\) and the last multiplication has
input in \(F_{h-1}A\). We claim that the kernel of this finite
map generates \(\ker\rho\).

The corresponding associated graded description for \(SH^0\)
is due to Pomerleano \cite[Theorems~1.2 and~4.25]{Pomerleano}.
Here, as in the proof of \cite[Theorem~8.4]{EMS}, we use the
face product of \cite[Theorems~1.5--1.6 and \S16.1]{LM} to obtain
\[
 \gr_F A\simeq B/(X_J\mid J\text{ a minimal nonface}),
                  \qquad X_J=\prod_{i\in J}X_i .
\]
In fact a monomial supported on a face gives the unique contact
symbol for that vector of orders, by connectedness. Every other
monomial has zero symbol. Lifting the highest symbol and then
descending in degree gives \(\rho(B_{\le j})=F_j A\) for every
\(j\). In particular for each minimal nonface \(J\) there is
a relation \(X_J-P_J\) with \(\deg P_J<|J|\). This belongs to
the computed kernel. If \(P\in\ker\rho\) has degree \(d\), its
degree-\(d\) part lies in the displayed monomial ideal. Write
that part as \(\sum_J Q_JX_J\) with \(Q_J\) homogeneous of
degree \(d-|J|\). Subtracting \(\sum_J Q_J(X_J-P_J)\) leaves
a relation of smaller degree. This proves the claim by induction.
Hence any basis of the computed kernel gives equations of the
filtered algebra, without having to specify the sets \(J\).

\emph{The trace beyond the given contact levels.}
The presentation determines the Rees algebra and the functions
\[
            \mathcal R=\bigoplus_{j\ge0}s^j F_j A\subset A[s],
                    \qquad z_i=s\theta_i .
\]
We explain why these data select a trace. Use the chamber
construction of \cite[\S2.2]{EMS} at \(\chi=1\). The connected
intersections allow us to use \(D\) itself as polarization
without subdividing. The relative dualizing line of
\(\operatorname{Spec}\mathcal R\) over the \(s\)-line has a
generator restricting off zero to a fixed volume \(\eta\) on
\(Y_{\rm reg}\). Any generator gives the same volume up to a
constant. Indeed \(A\) is integral by \cite[Theorem~A]{ILMCyc},
so a unit of \(\mathcal R\) is independent of \(s\) in \(A[s]\)
and belongs to \(\mathcal R\cap A=F_0A=\mathbb C\).

Choose a face \(I\) of size \(n\) from the central fibre, for
instance by testing which squarefree products of \(n\) distinct
symbols are nonzero. On the open torus of its coordinate
component the \(z_i\) for \(i\in I\) are coordinates. The
family is smooth there and \((s,(z_i)_{i\in I})\) gives an
\'etale map. Fix a product of circles in this torus. Holding
the \(z_i\) fixed lifts it to a torus \(T_s\) in each sufficiently
small nonzero fibre. This is determined as a germ, since the
local analytic inverses agree near their common central points
and the product of circles is compact. Identify the nonzero
fibres with \(Y\) by inverting \(s\) in \(\mathcal R\).

For this particular lift the chamber formula of
\cite[Theorem~2.1 and \S2.2]{EMS} gives
\[
             \epsilon(f)=
             \frac{\displaystyle\int_{T_s} f\eta}
                  {\displaystyle\int_{T_s}\eta}
                       \qquad(f\in A).
\]
To see the role of the coordinates, in the formal chamber
coordinates \(x_i\) the normalized relative form is
\(\bigwedge_{i\in I}d\log x_i\). For each nonunit theta
function of weight \(j\) the lift \(s^j\theta_p\) has zero
constant Laurent coefficient to every order by the cited
construction. Passing to the actual \(z_i=x_i(1+O(s))\)
preserves the constant residue of top forms. Modulo any power
of \(s\) each nonconstant Laurent monomial times the logarithmic
volume is exact, and \(d\log(z_i/x_i)\) is exact by the finite
logarithm. Thus integration in the \(z_i\) coordinates gives
zero Taylor series for the lifted nonunit functions and the
constant \((2\pi\mathrm i)^n\) for the unit, with the chamber
orientation and normalization. Holomorphicity gives the same
identities for small \(s\), and we may divide by \(s^j\) off
zero. The ratio removes both choices of orientation and scale.

In particular, for any relative generator \(\sigma\) and
\(f\in F_j A\) the calculation takes the form
\[
 \epsilon(f)=\frac{[s^j]\operatorname{Res}_z(s^j f\sigma)}
                   {[s^0]\operatorname{Res}_z(\sigma)} ,
\]
where \(\operatorname{Res}_z\) extracts the constant Laurent
coefficient relative to \(\bigwedge_{i\in I}d\log z_i\).
Only the chart modulo \(s^{j+1}\) is needed. It is determined
by the presentation since the inverse on the central torus
lifts uniquely by \'etaleness. This recovers \(\epsilon\) even
if the rest of the fibre has singularities. Applying it to all
\(W_\lambda^m\) gives \(\Pi\) by \cite[Theorem~2.1]{EMS}.

\emph{Smooth mirrors.}
The surjectivity of \(\rho\) makes the simple functions a closed
embedding of \(Y\) into affine space. In particular they separate
points. As in \cite[\S3.3, before Proposition~3.4]{EMS},
the pairs \((y,\lambda)\) with \(d_yW_\lambda=0\), allowing all
weights, form the conormal bundle of this embedding. Its
restriction to the weight torus is smooth. By the marked Jacobian
comparison \cite[\S3.1]{EMS} the projection to the weight torus
is finite flat of rank \(b\) and odd cohomology vanishes.
Generic smoothness in characteristic zero gives a reduced fibre.
Thus the critical-point hypothesis holds and \(b\) itself is
read off from the critical scheme. Since \(n=\dim Y\) and we
now have all the moments, the proof of
Corollary~\ref{cor:finite-gravity} applies.
\end{proof}

\subsection{Cycles with vanishing absolute periods}

The integral period data include a map from cycles to germs.
Distinct cycles may give the same germ. We can detect this
ambiguity from the same finite input.

\begin{corollary}[Kernel of the absolute period map]
\label{cor:gravity-period-kernel}
Assume the smoothness and critical-point hypotheses of
Corollary~\ref{cor:finite-gravity}. Put \(H=H^*(M;\mathbb C)\),
\(c=\sum_i[D_i]\) and let \(B\subset H\) be the unital cup
subalgebra generated by the \([D_i]\). At \(\chi=1\) identify
complexified cycles with their initial classes on a fixed
logarithmic sheet. Let \(\mathcal P\) assign to a locally flat
cycle its absolute period germ in the independent weights and
\(R^{-1}\), retaining the constant and logarithmic terms before
exponentiation. The marked data of
Corollary~\ref{cor:finite-gravity}, or those of
Theorem~\ref{thm:connected-gravity} when the intersections are
connected, determine both kernels
\[
  \ker\mathcal P=(B+c\smile H)^\perp,\qquad
  \ker(\mathcal P|_{\mathscr A})=\mathscr A\cap(B+c\smile H)^\perp,
\]
where orthogonality is for the Poincar\'e pairing. The complex
period map is injective exactly when \(B=H\).
\end{corollary}
\begin{proof}
The cited results recover the marked cup product, the pairing
and \(\mathscr A\). By \cite[Theorem~20.7]{EMS} the complex
kernel is \(\ker(c\smile-)\cap B^\perp\). Cup multiplication
by \(c\) is self-adjoint, so this is \((B+c\smile H)^\perp\).
Restricting to the recovered lattice gives the integral kernel.
If the complex kernel is zero then \(H=B+c\smile H\).
Since \(c\in B\), iteration gives \(H=B+c^j\smile H\) for
all \(j\ge1\). Taking \(j=n+1\) gives \(H=B\). The converse
follows from nondegeneracy of the pairing.
\end{proof}

\subsection{Simple contacts on the pentagon}

For the degree-five del Pezzo pentagon one has \(n=2\), \(b=7\).
The general bound of Corollary~\ref{cor:finite-gravity} is
\(N=77\). Each adjacent pair meets in one point and the minimal
nonfaces are precisely the nonadjacent pairs. Thus \(h=2\)
in Theorem~\ref{thm:connected-gravity}. We can lower the
contact of each function input to one by using the two
components disjoint from any given component.

\begin{corollary}[All genera from simple contacts on the pentagon]
\label{cor:pentagon-gravity}
For the degree-five del Pezzo surface with the anticanonical
pentagon of Section~\ref{sec:gravity-enumerative}, mark the
unit, the volume class \(\omega\) and the simple contact
classes \(x_i=\theta_i\) in cyclic order. The ten vectors
\[
 d_i=g_3(\omega,x_i,1),\qquad
 r_i=g_3(\omega,x_{i-1},x_{i+1}),\qquad i\in\mathbb Z/5\mathbb Z,
\]
in a common target determine the filtered coordinate ring
of the loop mirror, its unit coefficient functional, the
weighted quantum period and all the conclusions of
Corollary~\ref{cor:finite-gravity}, including the integral
period data and all stable Gromov--Witten classes and numerical
descendants in every genus by numerical curve class. This holds
in negative cyclic loop cohomology and in negative equivariant
symplectic cohomology, also after reduction of the outputs.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:reconstruct},
\(d_i=\mathcal D(x_i)\) and
\(r_i=\mathcal D(x_{i-1}x_{i+1})\). The \(d_i\) are independent
since the \(x_i\) are independent modulo the unit. By the
graded face description in the proof of
Theorem~\ref{thm:connected-gravity}, each nonadjacent product
belongs to \(F_1A\). Write
\[
       x_{i-1}x_{i+1}=L_i+c_i1,\qquad
       L_i\in\operatorname{span}_{\mathbb C}\{x_1,\ldots,x_5\}.
\]
Expressing \(r_i\) as a linear combination of the \(d_j\)
gives the coefficients of \(L_i\) in the \(x_j\). No trace
is needed.

To recover the constants, expand the product of \(x_k\) with
its two nonneighbors \(x_{k+2},x_{k-2}\) in the two orders.
Associativity gives
\[
 x_{k+2}L_{k-1}-x_{k-2}L_{k+1}
        =c_{k+1}x_{k-2}-c_{k-1}x_{k+2}.
\]
The left side belongs to \(F_1A\). In its quadratic expansion
the coefficients of squares and adjacent pairs therefore cancel,
since their symbols are independent in \(F_2A/F_1A\). Only
nonadjacent pairs remain, and we know their images under
\(\mathcal D\) from the \(r_i\). Taking the coefficients of
\(d_{k-2}\) and \(d_{k+2}\) in the resulting vector recovers
\(c_{k+1}\) and \(-c_{k-1}\), respectively. Varying \(k\)
recovers every constant. The same proof works after reduction
by the kernel assertion for \(p_-\mathcal D\).

Here \(r_i=d_i\), as one can also check from the pentagon
relations \cite[(3.2)]{GHK}, \cite[Example~9.1]{LFP},
\cite[\S10.1]{EMS}.
Thus \(L_i=x_i\) and the
last identity after applying \(\mathcal D\) becomes
\[
 d_{k-2}-d_{k+2}=c_{k+1}d_{k-2}-c_{k-1}d_{k+2}.
\]
Hence every \(c_i=1\). The five relations
\(x_{i-1}x_{i+1}=1+x_i\) have leading monomials precisely
the minimal nonfaces, so the degree induction in the proof of
Theorem~\ref{thm:connected-gravity} gives the full filtered
presentation. Its trace calculation now recovers \(\epsilon\)
on every contact level and hence the weighted period.

The mirror is smooth. Indeed each open set \(x_i x_{i+1}\ne0\)
is a two-dimensional torus by elimination in the five relations.
If \(x_i=0\) then \(x_{i-1}=x_{i+1}=-1\) and
\(x_{i+2}+x_{i-2}=-1\), so some adjacent pair is nonzero.
Thus these opens cover the mirror. The smooth case of the
argument in Theorem~\ref{thm:connected-gravity} now gives the
integral period data, the anticanonical volume
\(\int_M c_1(TM)^2=5\) and the assertions in every genus.
\end{proof}

\end{document}